\documentclass[11pt,twoside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[margin=25mm,bottom=24mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[pagebackref,bookmarksnumbered,colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{bookmark}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or\space(Cited on p.~#2.)\else\space(Cited on pp.~#2.)\fi}

\allowdisplaybreaks[3]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\ord}{ord}
\newcommand{\ep}{\varepsilon}

\newcommand{\N}{\mathrm N}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\p}{\mathfrak p}
\newcommand{\q}{\mathfrak q}
\newcommand{\ii}{\mathrm i}
\newcommand{\al}{\preccurlyeq}

\hypersetup{pdftitle={A zero-free half-plane for unitary Hecke and Weil L-functions via cubic and sextic metaplectic covers},pdfauthor={Baiying Liu}}
\title[Zero-free half-planes for Hecke and Weil $L$-functions]{A zero-free half-plane for unitary Hecke and Weil $L$-functions via cubic and sextic metaplectic covers}
\author[Baiying Liu]{Baiying Liu}
\date{}
\makeatletter

\renewcommand{\part}{\@startsection{part}{0}{\z@}%
  {1.4\linespacing\@plus.4\linespacing}{.45\linespacing}%
  {\normalfont\large\bfseries\centering}}
\def\l@part{\@tocline{0}{11pt plus 1pt}{0pt}{}{\bfseries}}
\def\l@section{\@tocline{1}{2pt}{1pc}{}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2.6pc}{3.2pc}{}}
\makeatother
\newcommand{\D}{\partial}
\newcommand{\ee}{\mathcal E}
\newcommand{\dfr}{\mathrm d}
\newcommand{\Rcal}{\mathcal R}
\begin{document}
\begin{abstract}
Let $F$ be a number field and $\omega$ a continuous unitary Hecke
character of $F$. Using the finite-order Hecke theorem of OpenAI and
Hu's cubic theta transformation, we obtain a zero-free half-plane
\[
 \Re s>b_\dagger,\qquad
 b_\dagger=0.8626609430078738\ldots<\frac{19}{22}
\]
for $L_F(s,\omega)$. The only possible pole is the simple pole at
$s=1+\ii t$ for $\omega=\N_F^{\ii t}$, where $\mathrm N_F$ denotes
the absolute norm character.

We pair a cubic theta sum with a sextic Kubota residue and
evaluate the resulting sum in two ways. Orbital summation gives
a Mellin integral of the reciprocal Hecke $L$-function. Its error
term depends on the zeros of sextic twists. The second evaluation
uses the cubic theta transformation, a double Dirichlet series of
type $A_2$ and a mixed moment of cubic and sextic sums.

To sharpen the first estimate we compare a Dirichlet polynomial
and its approximate inverse at two real shifts on the same orbit.
Differential identities restrict the lengths and sizes of the
sums. We verify the remaining inequalities over \(\mathbb Q\).
We prove its optimality for the specified moment and counting
inequalities.

For every finite-dimensional continuous unitary representation $V$
of the Weil group of $F$, $L_F(s,V)$ has no zeros in the same
half-plane. In this region its only possible poles are at $1+\ii t$,
where the pole order equals the multiplicity of $\N_F^{\ii t}$ in $V$.
\end{abstract}
\maketitle
{\linespread{0.97}\selectfont\tableofcontents}
\section{Introduction}\label{sec:intro}
In this paper we prove a zero-free half-plane for unitary Hecke
and Weil $L$-functions over arbitrary number fields. The main
case is a prescribed Hecke character of infinite order modulo
norm powers. The two estimates of Section~\ref{sec:twoest} give
the exponent $b_*$. In Part~\ref{part:strict} we use the
relation between a Dirichlet polynomial and its approximate
inverse to improve $b_*$ to $b_\dagger$.

Write \(C_F=F^\times\backslash\mathbb A_F^\times\). Our norm
character and its values at finite primes are
\[
 \N_F(x)=|x|_{\mathbb A_F}^{-1},\qquad
 \N_F(\p)=q_\p=\#(\mathcal O_F/\p).
\]
A unitary Hecke character has finite order modulo norm powers
precisely when it is of the form \(\chi\N_F^{\ii t}\), with
\(\chi\) of finite order and \(t\in\mathbb R\).

\begin{theorem}\label{thm:main}
Put
\begin{gather*}
 \eta_0=\frac{3}{10000},\qquad
 q_c=\frac{2\sqrt{363-39\eta_0}-10}{39},\qquad
 b_\dagger=\frac92-\frac{17}{9q_c^2},\\
 b_*=\frac{2786-935\sqrt3}{1352}.
\end{gather*}
Let $F$ be a number field.
\begin{enumerate}
\item For every continuous unitary Hecke character $\omega$ of $F$,
$L_F(s,\omega)$ is holomorphic and nonzero in $\Re s>b_\dagger$,
apart from the simple pole at $s=1+\ii t$ if $\omega=\N_F^{\ii t}$.
\item For every finite-dimensional continuous unitary representation
$V$ of $W_F$, put $m_V(t)=\dim\operatorname{Hom}_{W_F}(\N_F^{\ii t},V)$.
For $\Re s>b_\dagger$ we have
\[
 \ord_s L_F(s,V)=
 \begin{cases}
 -m_V(t),&s=1+\ii t,\quad t\in\mathbb R,\\
 0,&\Re s\ne1 .
 \end{cases}
\]
\end{enumerate}
\end{theorem}

In the first version of this paper~\cite[Theorem~1.1]{LiuCoversV1}
we obtained \(b_*-\epsilon_0\) for some absolute
\(\epsilon_0>0\). In this revision Part~\ref{part:strict}
gives the explicit choice
\[
 \epsilon_0=b_*-b_\dagger=0.00015894968\ldots .
\]

\subsection{Earlier bounds and the two estimates}
In Section~\ref{sec:twoest} we use the cubic theta method of
OpenAI \cite[Theorem~1.1]{Q}. Hu \cite[Theorems~1.1--1.2]{Hu}
extended this method to the full unitary family and obtained
\(7/8\). The subsequent exponents of
Gao \cite[Theorem~1]{Gao} and the author
\cite[Theorem~7.33]{LiuMixed} are
\[
 \frac{777-\sqrt{1081}}{852}=0.8733819666\ldots,\qquad
 0.873332637445905\quad\text{(rounded)},
\]
respectively.

Gao \cite[Theorem~2]{Gao13} and the author
\cite[Theorems~A and~B]{V} obtained \(13/15\) in two preprints
posted on 17 December 2026. Both arguments use Hu's cubic theta
estimates and the Riemann hypothesis for finite-order Hecke
\(L\)-functions. Neither requires the \(7/8\) zero-free region
\cite[\S1]{Gao13}, \cite[Remark~8.3]{V}.

Gao takes the supremum of the real parts of the zeros of
a single \(L(s,\psi)\). For the twists he shifts the line of
integration separately on each unit interval of heights
\cite[(16)--(20)]{Gao13}. In \cite[(5.1)--(5.2), Lemma~8.2]{V}
we take the supremum over the family
\[
 \mathcal F_\omega
   =\{\chi\omega^e\N^{\ii t}:e=0,\pm1,\
        \chi\ \text{of finite order},\ t\in\mathbb R\}.
\]
For fixed \(\mathcal F_\omega\) and \(B\) as in \cite[\S3.1]{V},
the exponent \(m>0\) in \cite[(3.2)]{V} is uniform in the
normalized twists of infinite order modulo norm powers.
The implied constant may depend on the twist.

Write \(P=Z^\ell\) for the length of the prime sum and
\(X=Y=Z^{(1-\ell)/2}\). Here \(X\) is Gao's \(X_0\) and
\(b=0\) in \cite[\S3.1]{V}. Gao takes \(\ell=1/5\)
in \cite[(6)]{Gao13}. In \cite{V} we let \(\ell\) approach
\(1/5\) from below. The limiting exponents in \cite[\S9]{Gao13}
and \cite[(11.1)--(11.2)]{V} satisfy
\[
 \min_{1/6\le\ell\le1/5}
 \max\left\{\frac{11}{12}-\frac\ell4,\ \frac23+\ell\right\}
 =\frac{13}{15}.
\]
In \eqref{eq:unmod} we pair the cubic theta coefficients with
sextic Kubota residues.
The comparisons in Sections~\ref{sec:twoest} and~\ref{sec:strictintro}
give
\[
 b_\dagger=0.8626609430\ldots<b_*=0.8628198926\ldots
 <\frac{19}{22}<\frac{13}{15}.
\]

\paragraph{Method.}
We first work over \(K\supset\mu_{12}\). For the prescribed
character \(\psi_0\) of infinite order modulo norm powers,
choose \(\psi\in\{\psi_0,\bar\psi_0\}\) as in
Section~\ref{sec:sum}. After the local modifications in
\eqref{eq:fullP}, the nonzero principal frequencies give the Euler
product in \eqref{eq:phtriple}. In Section~\ref{sec:principal}
we extract the factor
\[
 \frac1{L^S(s,\psi)}
   =\sum_a\frac{\mu(a)\psi(a)}{q_a^s}
 \qquad(\Re s>1).
\]

For $D=Z^r$ we evaluate the sum in two orders.
Orbital summation gives a Mellin integral
involving $1/L^S(s,\psi)$ and an error controlled by a density
estimate. Applying the cubic theta transformation first and then
two functional equations of type $A_2$ bounds the whole sum.
The corresponding exponents are
\[
 b_+(r)=\frac{17}4-\frac{3r}2-5\sqrt{\frac{1-r/2}{3}},\qquad
 b_-(r)=\frac{17r}6-\frac76.
\]
For $63/88\le r\le134/187$ we have
\[
 \min_r\max\{b_+(r),b_-(r)\}
   =b_+(r_*)=b_-(r_*)=b_*,\qquad r_*=\frac{770-165\sqrt3}{676}.
\]
Proposition~\ref{prop:optimal} proves sharpness for the moment
inequalities and the length conditions of the zero detector.

In Part~\ref{part:strict} we write \(D=Z^\theta\) and use
\(r\) for a real shift. We compare the ordinary sum and its
approximate inverse on the same orbit. In Section~\ref{loc:long}
a minimizing length at \(r_0\) determines the decomposition of
the inverse polynomial. When a second shift \(r>r_0\) is needed,
we minimize again for the same ordinary polynomial.
Using the differential identities of Sections~\ref{loc:forms}
and~\ref{loc:local}, we obtain
\[
 b_+(\theta_c)-\eta_0(1-\theta_c/2)
     =b_-(\theta_c)=b_\dagger
\]
at the scale \(\theta_c\) of Section~\ref{sec:strictintro}.

\paragraph{Optimality.}
At each density $0\le\delta\le5/6$, Proposition~\ref{prop:fixedopt}
gives the exact maximum \eqref{eq:optranks} for each of two
first moments under the numerical inequalities of
Section~\ref{sec:strictintro}. If we retain proportions
$c_1,c_2\in[0,1]$ of the two improvements in \eqref{eq:rectanglecount},
the optimal exponent is
\[
 B\bigl(\eta_0\min\{c_1,c_2\}\bigr),\qquad
 B(0)=b_*,\qquad B(\eta_0)=b_\dagger.
\]
In each case the minimizing scale in $1/2\le r\le4/5$ is unique.
The examples proving sharpness are numerical. They give no
lower bound for the real parts of zeros.

Proposition~\ref{prop:old23} gives the minimum $159812/185229$
when we use only the direct estimate, two restrictions on the
minimizing length, sixteen module inclusions and seven systems
of Laurent identities. The further restrictions in
Sections~\ref{loc:norm} and~\ref{loc:local} sharpen this comparison.

\subsection{Finite-order characters and the cubic theta method}
In this subsection we distinguish the two uses of the finite-order
theorem in Sections~\ref{sec:not} and~\ref{sec:descent}.
For \(\theta\) of finite order, OpenAI
\cite[Theorem~1.1 and Corollary~1.2]{E} gives
\[
 L_K(s,\theta\N_K^{\ii t})=L_K(s-\ii t,\theta)\ne0
 \qquad(t\in\mathbb R,\ \tfrac12<\Re s<1).
\]

\paragraph{Finite-order ERH and the prescribed character.}
OpenAI \cite[\S1.2, Table~2.1 and Lemma~3.3]{E} adapts
Stepanov's multiplicity argument for curves \cite{Stepanov},
in Bombieri's formulation \cite[\S\S I--II]{Bombieri}, to a
weighted count of primes in a Frobenius conjugacy class.
Class field theory associates a cyclic extension to
\(\ker\theta\) \cite[Ch.~V, Theorems~5.3 and~5.5]{Milne}.
The factorization in Section~\ref{ss:finiteorder} shows that
the Dedekind zeta case suffices. For another proof of that case
see \cite[Theorem~1.1]{LiuERH}.

For $\psi$ of infinite order modulo norm powers, every norm
twist of $\psi$ has infinite image. In this case we apply
the finite-order theorem only to auxiliary characters. We keep
the phases $\psi(\p)$ in the inverse Dirichlet polynomial.

After orbital summation in \eqref{eq:phorbit}, we separate two
sums in Sections~\ref{sec:highnative} and~\ref{sec:highextra}.
Away from the excluded primes their arithmetic coefficients are
\[
 \xi_v(a),\qquad \mu(a)\psi(a)\overline{\xi_v(a)} ,
\]
where $v=w_0$ in Section~\ref{sec:highnative} and $v=w_0B_X$
in Section~\ref{sec:highextra}. In the latter case principality
depends on the class of $w_0B_X$ in $K^\times/K^{\times6}$.

For nonprincipal $\xi_v$, \eqref{eq:grh} gives square-root
cancellation up to $Z^\ep$ in the first sum.
For the second we use Theorem~\ref{thm:density} and its
fixed-twist form, Lemma~\ref{lem:extradensity}, retaining all
relative archimedean parameters of $\psi$.

\paragraph{The cubic transform and the sextic functional equation.}
The cubic transformation goes back to Patterson's cubic
theta series \cite{Patterson} and the metaplectic theta
representations of Kazhdan and Patterson \cite{KP}, \cite{KPcorr}.
We use Hu's transformation with a prescribed divisor
\cite[Theorem~3.5]{Hu}. In Section~\ref{sec:not} we derive
the orbital summation formula of \cite[Lemma~3.6]{Hu}.

For the large sieves of de Faveri
\cite{dF} and Goldmakher and Louvel \cite{GL}, the choice of
generators enters the characters. Appendices~\ref{app:exterior-higher}
and~\ref{app:exterior-quadratic} prove the required estimates
directly for our choice.

Sections~\ref{sec:projection}, \ref{sec:sfr} and~\ref{sec:cubmix}
adapt Hu's arguments \cite[Theorems~4.1--4.2 and Lemma~4.8]{Hu}
to the moments needed here. Section~\ref{sec:compositemark} proves the additional
mixed moment. In Section~\ref{sec:rankone} we extend the
construction of Brubaker and Bump \cite[\S\S2--5]{BB} to obtain
the sextic functional equation for a continuous character.

For $\psi$ the iteration of Section~\ref{sec:prescribed} starts
with absolute convergence in $\Re s>1$. It uses neither the
$7/8$ bound nor the $13/15$ bound as a hypothesis.
Theorem~\ref{thm:strict} gives the exponent $b_\dagger$ over
$K\supset\mu_{12}$.
Section~\ref{sec:descent} deduces the assertions for arbitrary
number fields and Weil representations.

\subsection{Structure of the paper}
Sections~\ref{sec:not} and~\ref{sec:outline} fix the notation
and outline the two evaluations of the common sum.

Part~\ref{part:moments} (Sections~\ref{sec:sum}--\ref{sec:twoest})
establishes the density estimate and formulates the two bounds
needed for nonvanishing. Part~\ref{part:equations}
(Sections~\ref{sec:rankone}--\ref{sec:localmatrix}) develops
the sextic and two-variable functional equations.

Part~\ref{part:orbital} (Sections~\ref{sec:physical}--\ref{sec:principal})
constructs the common sum and evaluates it by orbital summation.
Part~\ref{part:reflection} (Sections~\ref{sec:cubmix}--\ref{sec:prescribed})
bounds the reflected sum and proves the explicit exponent $b_*$.

Part~\ref{part:strict} (Sections~\ref{sec:strictintro}--\ref{sec:descent})
improves the exponent to $b_\dagger$ and proves Theorem~\ref{thm:main}.
Appendices~\ref{app:exterior-quadratic} and~\ref{app:exterior-higher}
prove the quadratic and cubic large sieve estimates, respectively.

\paragraph{Acknowledgments.}
OpenAI Codex (GPT-6.3 Astra, Medium-Ultra) and Anthropic Claude
(Opus 5.5, Fable 5.2, Medium-High) assisted with drafting, checking
references, reasoning, and auditing.

\section{Notation and preliminaries}\label{sec:not}
In this section we fix the generators and power residue symbols
used in Section~\ref{sec:sum}. We also record the consequences of
finite-order Hecke ERH and the orbital summation formula used in
Sections~\ref{sec:sfr} and~\ref{sec:highnative}.

\subsection{Prescribed generators and reciprocity}\label{ss:generators}
In this subsection we choose generators so that the sextic residue
symbol in Section~\ref{sec:sum} is symmetric. This choice also
determines the local classes in Section~\ref{sec:rankone}.

Let $K$ contain $\mu_{12}$. Choose $S$ as in
\cite[\S3, Proposition~3.1]{Hu}, with $R=\mathcal O_{K,S}$
principal. Include the infinite places, all primes above $6$ or
dividing the different, the finite ramification of the fixed
characters and all exceptional places of the cubic theta data.
Make these enlargements before choosing generators.

Unless otherwise specified, ideals are integral outside $S$.
A star restricts a sum to squarefree ideals. We write
\[
 q_a=\N a,\qquad a\sim X\ \Longleftrightarrow\ q_a\asymp X,\qquad
 A\al B\ \Longleftrightarrow\
 |A|\ll_\ep Z^\ep B\quad\text{for every }\ep>0.
\]
The constants in $q_a\asymp X$ are fixed. All lengths are of
polynomial size in $Z$.

Put $K_S=\prod_{v\in S}K_v$ and $|y|_S=\prod_{v\in S}|y_v|_v$,
using squared absolute values at complex places. Let $\ell_x$ have
finite components one and equal positive complex components,
with $|\ell_x|_S=x$. Write
\[
 T_0=\ker(|\cdot|_S:K_S^\times\to\mathbb R_{>0}),\qquad
 \Gamma=(R^\times)^6,\qquad V_S=K_S^\times/(K_S^\times)^6 .
\]
By \cite[Proposition~3.1]{Hu}, for the product $H_S$ of the
sextic Hilbert symbols on $S$ one has an isotropic decomposition
$V_S=E\oplus B$, $E=[R^\times]\simeq R^\times/\Gamma$.
Indeed for $l=2,3$, writing $r_2=[K:\mathbb Q]/2$, one has
\[
 \dim_{\mathbb F_l} K_S^\times/(K_S^\times)^l=2(|S_f|+r_2),
 \qquad
 \dim_{\mathbb F_l} R^\times/(R^\times)^l=|S_f|+r_2,
\]
where \(S_f\) is the set of finite places in \(S\).
Indeed \cite[Ch.~II, Proposition~5.7 and Corollary~5.8]{Neukirch}
gives, for \(v\in S_f\),
\[
 \dim_{\mathbb F_l}K_v^\times/(K_v^\times)^l
   =\begin{cases}
      2+[K_v:\mathbb Q_l],&v\mid l,\\
      2,&v\nmid l .
    \end{cases}
\]
For the second formula use the \(S\)-unit theorem
\cite[Theorem~5.11]{MilneANT} and \(\mu_l\subset K\).

If \(\epsilon\in R^\times\cap(K_S^\times)^l\), then
\(K'=K(\sqrt[l]{\epsilon})\) is unramified and split at \(S\).
By class field theory \cite[Ch.~V, Theorems~5.3 and~5.5]{Milne},
\[
 1=\operatorname{Cl}(R)
  =\operatorname{Cl}(\mathcal O_K)/\langle[\p]:\p\in S_f\rangle
  \twoheadrightarrow\operatorname{Gal}(K'/K).
\]
Thus \(R^\times\cap(K_S^\times)^l=(R^\times)^l\).

The product formula for Hilbert symbols
\cite[Ch.~VIII, 5.7--5.10]{Milne} makes \(E\) isotropic.
The perfect local pairings are alternating since
\(-1\in K^{\times6}\). Choose an isotropic complement for each
of \(l=2,3\) and take their direct sum.

Multiplying any generator by a unit to remove its $E$-component
specifies a generator of class in $B$, unique modulo $\Gamma$.
This choice is multiplicative modulo $\Gamma$.

Fix an embedding $\mu_{12}(K)\hookrightarrow\C^\times$.
For $p\notin S$ take the sextic symbol of exponent $(q_p-1)/6$
and extend it multiplicatively in the modulus. Every power of a
character modulo $a$ vanishes on nonunits, including powers
divisible by six. For coprime prescribed generators, reciprocity gives
\[
 \chi_a(b)=\chi_b(a).
\]
For $u\in K^\times$, away from its support $\xi_u(a)=\chi_a(u)$
is the character of \(K(\sqrt[6]{u})/K\) given by
\[
 \sigma\longmapsto\frac{\sigma(\sqrt[6]{u})}{\sqrt[6]{u}},
 \qquad
 \frac{\operatorname{Frob}^{\rm ar}_p(\sqrt[6]{u})}{\sqrt[6]{u}}
     \equiv u^{(q_p-1)/6}\pmod{\mathfrak P}
 \quad(\mathfrak P\mid p).
\]
Here we use arithmetic Frobenius
\cite[Ch.~I, Theorem~1.1 and Ch.~VIII, 5.1--5.5, 5.8--5.10]{Milne}.
With geometric Frobenius \cite[(1.4.1)]{TateWeil} as in
Section~\ref{sec:descent}, the same ideal values correspond
to the inverse Galois character.

Deleting finitely many primes does not affect principality.
Indeed enlarge the deleted set to contain $S$ and all ramification.
By weak approximation \cite[Theorem~7.20]{MilneANT}, multiply
any id\`ele by a principal one to put its components there
in the open local kernels. The
remaining value is a product of exterior ideal values. Thus
by surjectivity of reciprocity for this cyclic extension,
\[
 \xi_u\text{ is principal}\quad\Longleftrightarrow\quad
 u\in K^{\times6},\qquad R^\times\cap K^{\times6}=\Gamma .
\]
For $u\in R\setminus\{0\}$ we keep the zero values at primes
dividing $u$. The exterior conductor divides $\operatorname{rad}(u)$
by tame ramification, and the conductors at $S$ are bounded since
the local characters factor through sixth-power classes.

\subsection{Finite-order characters and vertical bounds}\label{ss:finiteorder}
In this subsection we derive the estimates for auxiliary
characters used in Sections~\ref{sec:highnative}
and~\ref{sec:highextra}. Our starting point is
\cite[Theorem~1.1 and Corollary~1.2]{E},
\[
 L_K(s,\xi)\ne0
 \qquad\bigl(\tfrac12<\Re s<1,\quad \xi\text{ of finite order}\bigr).
\]
Here $\xi$ is trivial on $K^\times$ and has finite image.
At a finite place $v$ our Euler denominator is
$1-\xi_v(\pi_v)q_v^{-s}$ if $\xi_v$ is unramified and $1$
otherwise. Either convention for reciprocity gives the same
assertion, since inversion permutes these characters.

The assertion for Dedekind zeta functions alone suffices. For the
cyclic extension \(K'/K\) cut out by \(\xi\) of order \(d\)
\cite[Ch.~V, Theorems~5.3 and~5.5]{Milne},
\[
 \zeta_{K'}(s)=\prod_{j=0}^{d-1}L_K(s,\xi^j).
\]
For ramification index \(e_v\) and residue degree \(f_v\), the
\(d/e_v\) characters trivial on inertia take each \(f_v\)th root
of unity \(d/(e_vf_v)\) times on Frobenius. Hence
\[
 \prod_{j=0}^{d-1}L_v(s,\xi^j)^{-1}
   =\prod_{\zeta^{f_v}=1}(1-\zeta q_v^{-s})^{d/(e_vf_v)}
   =(1-q_v^{-f_vs})^{d/(e_vf_v)}
   =\prod_{w\mid v}\zeta_{K',w}(s)^{-1}.
\]
All factors are holomorphic in the open strip by
\cite[Theorem~4.4.1 and \S4.5]{TateThesis}, so any zero of
\(L_K(s,\xi)\) there is a zero of \(\zeta_{K'}\).

\paragraph{The boundary and growth.}
For a unitary Hecke character $\lambda$, let $L(s,\lambda)$
denote the primitive product over finite places and $L^\Sigma$
the product with the places in $\Sigma$ omitted.
The former is entire unless $\lambda=\N^{\ii t}$,
when the pole at $1+\ii t$ is simple
\cite[Theorem~4.4.1 and \S4.5]{TateThesis}. A norm twist reduces
nonvanishing on the line $\Re s=1$ to the point $1$. If $\Sigma$
contains the ramified places, then for $x>1$
\[
 \zeta_K^\Sigma(x)^3 |L^\Sigma(x,\lambda)|^4
             |L^\Sigma(x,\lambda^2)|\ge1,
 \qquad 3+4\cos t+\cos(2t)=2(1+\cos t)^2 .
\]
A zero at $1$ would force $\lambda^2=1$. For a nontrivial
quadratic character and its class field $K'/K$
\cite[Chapter~V, Theorems~5.3 and~5.5]{Milne}, the Euler factors give
\[
 L(1,\lambda)=
 \frac{\operatorname{Res}_{s=1}\zeta_{K'}(s)}
      {\operatorname{Res}_{s=1}\zeta_K(s)}\ne0.
\]
Omitted finite factors do not affect orders in $\Re s>0$.

Fix the archimedean type and put
\[
 \mathcal C(t)=q_{\mathfrak f_\lambda}(3+|t|)^{[K:\mathbb Q]},
 \qquad \mathfrak f_\lambda=\operatorname{cond}(\lambda).
\]
In any fixed vertical strip away from the pole,
\(L(s,\lambda)\ll\mathcal C(\Im s)^{O(1)}\).
Indeed, the two truncated integrals in
\cite[\S4.4]{TateThesis} are bounded in such a strip for each
\(\lambda\). After division by the gamma factors, Stirling's
formula gives at most exponential growth in \(|\Im s|\).

To obtain uniformity in \(\mathfrak f_\lambda\), enclose the strip
between \(\Re s=-A,1+A\), with \(A>1\). Set
\[
 F(s)=L(s,\lambda)
 \begin{cases}
 (s-s_0)/(s-s_0+2A+3),&\lambda=\N^{\ii t_0},\quad s_0=1+\ii t_0,\\
 1,&\text{otherwise}.
 \end{cases}
\]
By the Euler product, the functional equation and Stirling's
formula there is a fixed \(B>0\) such that
\[
 \max_{\sigma=-A,\,1+A}|F(\sigma+\ii t)|
   \ll q_{\mathfrak f_\lambda}^{A+1/2}(1+|t|)^B .
\]
Apply the maximum principle to
\(q_{\mathfrak f_\lambda}^{-A-1/2}(s+A+2)^{-B}F(s)e^{\eta s^2}\)
on \(-A\le\Re s\le1+A,\ |\Im s|\le T\).
First let \(T\to\infty\) for each \(\lambda\), then let
\(\eta\downarrow0\). The resulting bound depends only on the
bounds on the vertical sides. Away from \(s_0\) we can divide
by the factor removing the pole.

Suppose $L(s,\lambda)$ is holomorphic and nonzero in
$\Re s>\theta$, $1/2\le\theta\le1$. Then for fixed $0<\delta<1/4$
and any $\ep>0$,
\begin{equation}\label{eq:logbound}
 |L(s,\lambda)|+|L(s,\lambda)|^{-1}
 +|(L'/L)(s,\lambda)|\ll_{\delta,\ep}\mathcal C(\Im s)^\ep
 \quad(\Re s\ge\theta+\delta).
\end{equation}
For \(\Re s\ge2\) use absolute convergence. Otherwise put
\(z_0=2+\ii t\) and take the branch of \(\log L\) determined by
the Euler product at \(z_0\). Write
\[
 R_j=2-\theta-2^{-j}\delta\quad(1\le j\le3),\qquad
 M(u)=\max_{|s-z_0|\le u}|\log L(s,\lambda)|.
\]
By Borel--Carath\'eodory and Hadamard's three-circles theorem
\cite[\S\S5.5 and~5.3, pp.~174 and~172]{Titchmarsh},
\[
 \begin{aligned}
 M(1/4)&\ll1,\qquad
 M(R_2)\ll_\delta 1+\max_{|s-z_0|\le R_3}\log^+|L(s,\lambda)|
                      \ll_\delta\log\mathcal C(t),\\
 M(R_1)&\le M(1/4)^{c_{\theta,\delta}}M(R_2)^{1-c_{\theta,\delta}}
     \ll_\delta(\log\mathcal C(t))^{1-c_{\theta,\delta}},\qquad
 c_{\theta,\delta}=\frac{\log(R_2/R_1)}{\log(4R_2)}>0 .
 \end{aligned}
\]
Exponentiation and Cauchy's formula on discs of radius
\(\delta/2\) give \eqref{eq:logbound}. Under the finite-order
theorem the same argument applies to \(\zeta_K\) for
\(|t|\ge3,\ \theta=1/2\). Its reciprocal is regular also at \(1\).

\paragraph{Smoothed sums.}
For nonprincipal finite-order $\xi$ of conductor norm $Z^{O(1)}$
we obtain
\begin{equation}\label{eq:grh}
 \sum_a \xi(a) W(q_a/X)\al \sqrt X
\end{equation}
for $W\in C_c^\infty(0,\infty)$ and $X\gg1$. We use
$\widehat W(s)=\int_0^\infty W(x)x^s\,dx/x$.
Mellin inversion and \eqref{eq:logbound} with \(\theta=1/2\) give
\[
 \sum_a\xi(a)W(q_a/X)
   =\frac1{2\pi\ii}\int_{\Re s=1/2+\delta}
     L^S(s,\xi)\widehat W(s)X^s\,ds
   \ll_{\delta,\ep} X^{1/2+\delta}Z^\ep .
\]
The rapid decay of \(\widehat W\) justifies the shift from
\(\Re s=2\) and requires only finitely many seminorms of \(W\).
Take \(\delta\) sufficiently small in terms of \(\ep\) and the
polynomial range of \(X\).
For $q_E\le Z^{O(1)}$,
\[
 \prod_{\p\mid E}(1-q_\p^{-1/2})^{-1}=Z^{o(1)}
\]
by separating the finitely many small primes. Thus additional
omissions at \(E\) are allowed. The ideal-counting theorem
\cite[Ch.~VI]{Lang} and partial summation give
\[
 \sum_{q_a\le X}1\ll_K X,\qquad
 \sum_{q_a\le X}q_a^{-1}\ll_K\log(2X)\qquad(X\ge1).
\]

\subsection{Orbital summation and Mellin transforms}
In this subsection we prove the orbital summation formula of
\cite[Lemma~3.6]{Hu}. We use it with the trivial character in
Section~\ref{sec:sfr} and with a twist in Section~\ref{sec:dual}.

Use the standard trace character $e$ and self-dual additive measures.
The exterior test function $\prod_{v\notin S}\one_{\mathcal O_v}$ is self-dual
of integral one. Hence adelic Poisson summation
\cite[Lemma~4.2.4]{TateThesis} gives the self-dual lattice $R\subset K_S$
of covolume one. The quotient $T_0/\Gamma$ is compact by the
\(S\)-unit theorem \cite[Theorem~5.11]{MilneANT}. Use counting
measure on \(\Gamma\) and transport
Haar measure on $T_0$ to $X_x=\ell_x T_0$.

Let $\chi$ be a smooth unitary character on $K_S^\times$ trivial
on $\Gamma$. For $\varphi\in\mathcal S(K_S)$ put
\[
 W(x)=\int_{X_x}\bar\chi(y)\varphi(y)\,d^\times y,\qquad
 \widetilde W(x)=\int_{X_x}\chi(y)\widehat\varphi(y)\,d^\times y,
\]
where $\widehat\varphi$ uses $e(-xy)$. For a $\Gamma$-invariant
function $f$ on $R/cR$ set
$\widehat f_d(h)=\sum_{a\bmod c}f(da)e(ha/c)$.
Given a squarefree ideal $J$, write $[k]$ for a nonzero orbit
modulo $\Gamma$. For $L>0$ we have
\begin{align}
 &\sum_{[k]}\chi(k)f(k)\one_{(k,J)=1} W(q_k/L)\notag\\
 &\quad=\frac L{q_c}\sum_{d\mid J}\frac{\mu(d)\chi(dc)}{q_d}
       \sum_{[h]}\bar\chi(h)\widehat f_d(h)
         \widetilde W\left(\frac{Lq_h}{q_dq_c}\right)+Z_0,
         \label{eq:orbitformula}\\
 Z_0&=\chi(\ell_L)\one_{\chi|_{T_0}=1}\operatorname{vol}(T_0/\Gamma)
 \sum_{d\mid J}\mu(d)\left\{\frac{L\widehat\varphi(0)}{q_c q_d}
              \widehat f_d(0)-\varphi(0)f(0)\right\}.\notag
\end{align}
Indeed expand the coprimality condition first. For $u\in T_0$
Poisson summation on each coset of $cR$ gives
\[
 \sum_{n\in R}f(dn)\varphi(dnu/\ell_L)
 =\frac L{q_d q_c}\sum_{h\in R}\widehat f_d(h)
                      \widehat\varphi(\ell_L h/(dcu)).
\]
Multiply by $\chi(\ell_L)\bar\chi(u)$ and integrate over $T_0/\Gamma$.
Both sums converge absolutely and uniformly on compact sets of
representatives. A change of variables shows that $\widehat f_d$
is $\Gamma$-invariant.

Unfold the nonzero orbits using $y=dnu/\ell_L$
on the left and $y=\ell_L h/(dcu)$ on the right. The two zero
terms give $Z_0$ by character orthogonality. This proof allows
$(d,c)\ne1$.

For a smooth compactly supported test function $W$ on $(0,\infty)$ choose
$\varphi_0\in C_c^\infty(T_0)$ of integral one and take
\[
 \varphi(y)=\chi(y)W(|y|_S)\varphi_0(y/\ell_{|y|_S}),
\]
extended by zero.

For \(j\ge0\), \(A>0\) and some \(C=C(S)\),
\[
 |(x\,d/dx)^j W(x)|+|(x\,d/dx)^j\widetilde W(x)|
   \ll_{A,j}\begin{cases}
       x^{-A},&x\ge1,\\
       (1+|\log x|)^C,&0<x<1.
   \end{cases}
\]
Indeed, partition the logarithms of the local norms into unit
intervals with lower endpoints \(n_v\in\mathbb Z\). Put
\(t=\log x,\ P=\sum_v\max(n_v,0)\). Then
\[
 P\ge\max(0,t)-|S|,\qquad
 \#\{(n_v):t-|S|\le\textstyle\sum_v n_v\le t,\
                \textstyle\sum_v(n_v)_+=P\}
 \ll_S(1+P+|t|)^{O_S(1)} .
\]
Taking one complex norm as dependent gives bounded measure
on \(X_x\) for each such set. Schwartz decay gives
\(O_{A,j}(e^{-AP})\) there, also after differentiation along
\(\ell_x\). Sum over \(P\), increasing \(A\) if necessary.

For a sum over prescribed generators insert the factor
\[
 \one_{[y]_S\in B}
 =\frac1{|V_S/B|}\sum_{\eta\in\widehat{V_S/B}}\eta([y]_S),
 \qquad [y]_S=y(K_S^\times)^6 .
\]
For $\chi=1$ denote the dual test function of the above lift of
$w\in C_c^\infty(0,\infty)$ by $\widetilde w$.
The Mellin transforms satisfy
\[
 \widehat{\widetilde w}(s)=c_S(s)\widehat w(1-s),\qquad
 c_S(s)>0\quad (0<s<1).
\]
Indeed the local Fourier transform of $|y|_v^{s-1}$ is a positive constant
times $|x|_v^{-s}$. At a complex place this follows by integrating
the Gaussian Fourier identity against positive powers of the scale.
At a finite place expand
\[
 |y|_v^{s-1}=(1-q_v^{s-1})
       \sum_{j\in\Z}q_v^{j(s-1)}\one_{|y|_v\le q_v^j}
\]
and transform each ball. Applying these identities to the lift of
$w$ and integrating along the norm fibres proves the formula.
All transform bounds used here allow polynomial dependence on
finitely many test seminorms.

\section{Outlines of the proofs}\label{sec:outline}
In this section we outline the proof of Theorem~\ref{thm:main}.
The two evaluations of $\mathcal P(W,I)$ in
Sections~\ref{sec:physical}--\ref{sec:principal}
and~\ref{sec:contour}--\ref{sec:dual} first give $b_*$.
Section~\ref{sec:strictintro} explains which term in the first
evaluation must be improved.

\subsection{Part I. Moments and the two estimates}
By Section~\ref{sec:descent} it suffices first to work over
$K\supset\mu_{12}$. Section~\ref{sec:not} treats characters of
finite order modulo norm powers. In the remaining case choose
$\psi=\psi_0$ or $\bar\psi_0$ so that
$\vartheta=\bar\Lambda\bar G\psi$ has nonzero angular vector.

Fix \(W\ge0,\ W\not\equiv0\), vary \(I\), and put
\[
 D=Z^r,\qquad 63/88\le r\le134/187,\qquad h_0=1-r/2.
\]
The moments \eqref{eq:denm} and \eqref{eq:denl} yield the
partition in Theorem~\ref{thm:density}, with
\[
 \#\mathcal V_\delta\al T^{1-d(\delta)},\qquad
 \mathcal B_v(N)\al N^{\delta/2}\quad
 (v\in\mathcal V_\delta,\ 1\le N\le Z).
\]
At $U_0=Z^{h_0}$ the largest exponent over the density classes is
\[
 s(1/h_0)=\max_{0\le\delta\le1}
       \left(\frac{\delta}{2h_0}-d(\delta)\right).
\]
The comparison in Section~\ref{sec:twoest} requires two estimates
for the same $\mathcal P(W,I)$. The first isolates a Mellin
integral of $1/L^S(s,\psi)$ with an error governed by this maximum.
The second bounds the whole sum.

\subsection{Part II. Functional equations and residues}
In Sections~\ref{sec:rankone} and~\ref{sec:reslocal} we separate
the local classes in the functional equation \eqref{eq:rankone}.
This allows a continuous Hecke character at infinity.

For \(\nu=1\) the residue at \(u=1/6\) gives
\eqref{eq:rrpulse}. At \(p\nmid a\), the local relations
\eqref{eq:rrlocal} pair \(j\) with \(4-j\) and shift the class
by \([p]^{-j-1}\) for \(0\le j\le4\). The two reflections act by
\[
 \begin{aligned}
 s_1(x,y)&=(-x,x+y),& s_2(x,y)&=(x+y,-y),\\
 (s_2s_1)(x,y)&=(y,-x-y),&
 (s_2s_1)(x,1/6)&=(1/6,-x-1/6).
 \end{aligned}
\]
The residue identity \eqref{eq:atwo10} and the local matrices
of Section~\ref{sec:localmatrix} retain the phases at the
omitted primes.

\subsection{Part III. Orbital evaluation of the common sum}
Sections~\ref{sec:physical} and~\ref{sec:primelocal} determine
the local factors of the sum \eqref{eq:unmod}. The resulting
sum \eqref{eq:fullP} gives both the reciprocal Hecke series and
the coefficients of Part~\ref{part:equations}. The divisibility
conditions in the marked cubic transformation apply to the full
index $cj^3$.

Expanding the residue by \eqref{eq:rrpulse} and applying
\eqref{eq:phorbit} to its argument gives the lengths
\[
 M_0=D^{1/2},\qquad U_0=M_0Z/D=Z^{h_0}.
\]
The principal terms produce the integral $\mathcal I_I(Z)$
of \eqref{eq:highgoal} with multiplier $H_*$. For the other
characters, Sections~\ref{sec:projection}--\ref{sec:density}
bound long inverse sums by grouping twists according to their
zeros. Assuming nonvanishing for $\Re s>\sigma_0$,
$7/8\le\sigma_0\le1$, Sections~\ref{sec:highnative}--\ref{sec:principal}
give
\[
 D^{-11/12}\mathcal P(W,I)-C_W\mathcal I_I(Z)
 \al Z^{b_+(r)-5/6}+Z^{\sigma_0-h_0/30-5/6}.
\]
Here the density maximum in \eqref{eq:denlong} enters through
$b_+(r)=4/3-2r/3+h_0s(1/h_0)$.

\subsection{Part IV. Reflection and the explicit exponent}
In Section~\ref{sec:contour} we first apply the cubic theta
transformation. The sextic functional equation and the two
reflections of type $A_2$ in Section~\ref{sec:atwo} give
\[
 C=D^2/Z,\qquad N=C^3/D,\qquad M=(NC)^{1/2},\qquad
 U=NM/C,\qquad UM=N^2.
\]
Sections~\ref{sec:contour} and~\ref{sec:dual} apply the mixed
moment of Section~\ref{sec:cubmix} to obtain
\[
 D^{-11/12}|\mathcal P(W,I)|\al D^{-11/12}\sqrt{DU}
 =Z^{b_-(r)-5/6}.
\]
Since $C_W\ne0$, the Mellin criterion \eqref{eq:mellincriterion}
and variation of $I$ give the iteration
\[
 \sigma_0\longmapsto\max\{b_+(r),b_-(r),\sigma_0-h_0/30\}.
\]
Six steps from \(1\) give a bound at most \(7/8\), since
\(1-6h_0/30\le7/8\). At \(r_*\) one more step gives
\[
 \max\{b_+(r_*),b_-(r_*),7/8-(1-r_*/2)/30\}=b_*.
\]

\subsection{Part V. Refinement of the density argument and descent}
We keep the reflected bound of Section~\ref{sec:prescribed}.
At the scale of Proposition~\ref{prop:fixedopt} it suffices
to prove \eqref{eq:strictnp}. The mixed moment of
Section~\ref{sec:compositemark} allows independent heights in
each factor.

If \eqref{eq:strictnp} fails, Section~\ref{loc:red} gives an
orbit on which the inverse sum is large.
Sections~\ref{loc:norm} and~\ref{loc:long} normalize the ordinary
polynomial to $1+N$ and write its approximate inverse as
$1-N+U+B$. Thus
\[
 Y=(1+N)(1-N+U+B)-1,\qquad \ee=B(NB-Y).
\]
Let \(\nu_s\) denote the order at shift \(s\) of
Section~\ref{loc:norm}. Take \(w,\beta\) as in \eqref{loc:params}
and let \((t_0,\alpha_0),(t,\alpha)\) be the parameters of
\eqref{loc:alpha} at \(r_0,r\), respectively.
By Lemma~\ref{loc:split} and \eqref{loc:transfer},
\[
 \nu_s(\ee)\le sw+\beta\quad(s\ge0),\qquad
 (r-r_0)t\le r\alpha-r_0\alpha_0\le (r-r_0)t_0 .
\]
At \(r>r_0\) we either keep the first decomposition or split the
inverse polynomial again. In Sections~\ref{loc:forms}--\ref{loc:certificate}
we obtain lower bounds from the differentiated identities.
Section~\ref{sec:strictproof} shows that these bounds contradict
the preceding inequalities. Section~\ref{sec:descent} concludes
by abelian base change, induction and Frobenius reciprocity.

\part{Moments, zero detection and the two estimates}\label{part:moments}
\section{Gauss factors and character sums}\label{sec:sum}
In this section we choose the twist $\vartheta$ in the cubic
transformation of Section~\ref{sec:projection} so that
$\gamma_1(a)\gamma_2(a)\vartheta(a)=\mu(a)\psi(a)$ for squarefree $a$.
We compute the Euler factors used in Sections~\ref{sec:physical}
and~\ref{sec:principal} and introduce the Dirichlet polynomials
of Section~\ref{sec:density}.

Let $\psi_0$ be a unitary Hecke character of infinite order modulo
norm powers, unramified outside $S$. For $\psi=\psi_0$ or
$\bar\psi_0$, put $\vartheta=\bar\Lambda\bar G\psi$ as in
Hu~\cite[before (3.7)]{Hu}, with $\Lambda,G$ as constructed below.
For a character $\nu$ unramified outside $S$ we write
\[
 \nu(aR)=\nu_S(a)^{-1},\qquad
 \mathbf m(\nu)=\text{angular vector of }\nu_S^{-1}.
\]
Thus Hu's period character is $\mathcal L_1=\vartheta_S^{-1}$,
whereas $\lambda$ in Section~\ref{sec:rankone} denotes $\nu_S$.

Put $\mathbf b=\mathbf m(\Lambda)$. Following
Hu~\cite[just before Proposition~3.2]{Hu}, take
\[
 \psi=
 \begin{cases}
 \psi_0,&\mathbf m(\psi_0)\ne\mathbf b,\\
 \bar\psi_0,&\mathbf m(\psi_0)=\mathbf b .
 \end{cases}
 \qquad
 \mathbf m(\vartheta)=\mathbf m(\psi)-\mathbf b\ne0.
\]
Indeed, each component of $\mathbf b$ is $\pm1$ and $G$ has finite
order. We fix this choice without restricting the relative radial
parameters. Since
\[
 L^S(s,\bar\psi_0)=\overline{L^S(\bar s,\psi_0)},
\]
the same zero-free half-plane holds for $\psi_0$.

\subsection{Gauss factors and the angular character}
With the trace character and generators of Section~\ref{sec:not},
we prove the Gauss sum identities in Hu~\cite[Proposition~3.1]{Hu}
and identify the associated Hecke characters. See also
OpenAI~\cite[Lemmas~3.2--3.4]{PRtheta}.

For squarefree $a$ and $1\le j\le5$ put
\[
 \gamma_j(a)=q_a^{-1/2}\sum_{x\bmod a}\chi_a(x)^j e(x/a).
\]
Then $|\gamma_j(a)|=1$. At an exterior prime $p$ write
$\chi=\chi_p$, $\rho=\chi^2$, $\phi=\chi^3$ and $q=q_p$.
Write $J(\alpha,\beta)=\sum_x\alpha(x)\beta(1-x)$ over the residue
field. Since $-1$ is a sixth power, the Gauss sum identities give
\[
 \gamma_j(p)\gamma_{6-j}(p)=1,\qquad
 \gamma_2(p)^3=q^{-1/2}J(\rho,\rho).
\]
With $t=2x-1$ and $u=t^2$ we obtain
\[
 J(\chi,\chi)=\bar\chi(4)\sum_u(1+\phi(u))\chi(1-u)
             =\bar\chi(4)J(\phi,\chi).
\]
Thus $\gamma_1(p)^2/\gamma_2(p)
=\bar\chi(4)\gamma_3(p)\gamma_1(p)/\gamma_4(p)$, whence
\[
 \gamma_1(p)\gamma_2(p)=\gamma_2(p)^3 G(p),\qquad
 G(p)=\bar\chi_p(4)\gamma_3(p).
\]

Let $\mathfrak l$ be the prime of $K_0=\mathbb Q(\mu_3)$ below $p$.
It has a unique generator $\pi_+(\mathfrak l)\equiv1\bmod 3$,
since the Eisenstein integers are Euclidean and their six units
map bijectively onto the units modulo $3$. For the cubic character
$\rho_0$ at $\mathfrak l$ and $q_0=\N\mathfrak l$, we have
\[
 J(\rho_0,\rho_0)\equiv
 \sum_{x\in k(\mathfrak l)}(x(1-x))^{(q_0-1)/3}
 \equiv 0\pmod{\mathfrak l}.
\]
Indeed, $\sum_x x^j=0$ in $k(\mathfrak l)$ for
$1\le j\le 2(q_0-1)/3<q_0-1$.
To compute the Jacobi sum modulo $3$, write
$\rho_0(x)=\zeta_3^{a_x}$ for $x\ne0$, $a_x\in\{0,1,2\}$.
Each exponent occurs $(q_0-1)/3$ times and $a_1=0$. Thus
\[
 \sum_{x\ne0,1}(a_x+a_{1-x})=2\sum_{x\ne0}a_x
     =2(q_0-1)\equiv0\pmod3.
\]
Since $\zeta_3^a\equiv1+a(\zeta_3-1)\pmod{(1-\zeta_3)^2}$ and
$((1-\zeta_3)^2)=(3)$, we have
\[
 J(\rho_0,\rho_0)\equiv q_0-2\equiv-1\pmod3.
\]
As $|J(\rho_0,\rho_0)|^2=q_0$, the prescribed generator gives
$J(\rho_0,\rho_0)=-\pi_+(\mathfrak l)$.

Let $f=[k(p):k(\mathfrak l)]$. Since $\rho$ is the norm lift
of $\rho_0$ and $\rho_0,\rho_0^2$ are nontrivial, the
Davenport--Hasse lifting formula \cite[(0.8)]{DH}, in the form
of Hoshi and Kanai~\cite[Theorem~1.1]{HK}, gives
\[
 J(\rho,\rho)=(-1)^{f-1}J(\rho_0,\rho_0)^f
       =-\pi_+(\mathfrak l)^f,\qquad
 \gamma_2(p)^3=-\Lambda(p).
\]
This is the cubic case of Weil's interpretation of Jacobi sums as
Hecke characters \cite{WeilJacobi}. Here $\Lambda$ is the pullback
under $\N_{K/K_0}$ of the unitary character $\pi_+/|\pi_+|$ on
ideals of $K_0$ prime to $3$. Each complex place contributes the
given embedding or its conjugate, hence angular weight $1$ or $-1$.

We recall Monsky's proof of the lifting formula as given by
Ireland and Rosen~\cite[Ch.~11, \S4, pp.~163--166]{IR}.
Let $\xi$ be a nontrivial multiplicative character of $\mathbb F_Q$
and $e_0$ a nontrivial additive character. For a monic $P$ of degree
$n>0$ put
\[
 w(P)=\xi((-1)^nP(0))e_0(-[t^{n-1}]P(t)),\qquad w(1)=1.
\]
The weight $w$ is multiplicative. For $n\ge2$ the two coefficients
vary independently, so orthogonality gives
\[
 \prod_{\pi\ {\rm monic\ irreducible}}
  (1-w(\pi)z^{\deg\pi})^{-1}=\sum_P w(P)z^{\deg P}
                 =1+g(\xi,e_0)z .
\]
Here $g(\xi,e_0)$ is the Gauss sum. Each monic irreducible $\pi$
of degree $d\mid f$ has $d$ roots in $\mathbb F_{Q^f}$, each
contributing $w(\pi)^{f/d}$ by the norm and trace formulas. Thus
\[
 \begin{aligned}
 g(\xi\circ\N,e_0\circ\operatorname{Tr})
 &=\sum_{d\mid f}d\sum_{\deg\pi=d}w(\pi)^{f/d}\\
 &=[z^f]\,z\frac{d}{dz}\log(1+g(\xi,e_0)z)
   =(-1)^{f-1}g(\xi,e_0)^f .
 \end{aligned}
\]
Using the same additive character for $\rho_0$ and $\rho_0^2$
gives $J(\rho,\rho)=g(\rho)^2/g(\rho^2)=(-1)^{f-1}J(\rho_0,\rho_0)^f$.

For the quadratic Gauss sum let $u=\prod p^{j_p}$ in prescribed
generators, with $[u]=1$ in $V_S$. Write $\chi_u^{(2)}=(\,\cdot\,,u)_2$.
This character is trivial at $S$. If $u$ is nonsquare,
$K'=K(\sqrt u)$ splits over $S$. Outside $S$ the extension is
unramified for $j_p$ even and tamely ramified for $j_p$ odd.
Consequently
\[
 \mathfrak f(\chi_u^{(2)})=\mathfrak d_{K'/K}
   =\prod_{j_p\ {\rm odd}}p,\qquad
 L^{\rm comp}(s,\chi_u^{(2)})
   =\frac{\zeta_{K'}^{\rm comp}(s)}{\zeta_K^{\rm comp}(s)} ,
\]
where the superscript denotes completion. For square $u$ the
completed $L$-function is $\zeta_K^{\rm comp}(s)$. In both cases
the global root number is one.

By Tate's local functional equation \cite[\S\S2.4--2.5]{TateThesis},
with the conventions of Watkins~\cite[\S6.1]{WatkinsJ}, the local
root numbers at $S$ and at exterior primes of even valuation are
one. For odd $j_p$ the conductor is $p$, the unit restriction is
$\chi_p^3$ and the value at $p$ is $\chi_p(u/p^{j_p})^3$.
The conductor-one Gauss integral gives
\[
 1=\prod_{j_p\,\mathrm{odd}}\gamma_3(p)\chi_p(u/p^{j_p})^3
   =\prod_p\gamma_3(p)^{j_p}.
\]
Indeed, the additive character at $p$ has conductor zero and
$e(x/p)=e_p(-x/p)$ for $x\in R$. For distinct $p,p'$ the two
cofactor signs cancel by $\chi_p(p')^3\chi_{p'}(p)^3=1$.

Write $\gamma_3^{\rm mult}$ for the completely multiplicative
extension from primes. For prescribed generators $a,b$ of equal
class, $[ab^5]=1$, so
\[
 1=\gamma_3^{\rm mult}(ab^5)
   =\gamma_3^{\rm mult}(a)\gamma_3^{\rm mult}(b)^{-1}.
\]
Thus $\gamma_3^{\rm mult}$ factors through $B$. Weak approximation
gives every class, since sixth powers clear exterior denominators.
The trivial extension across $E$ is trivial on $R^\times$ and
defines a finite-order Hecke character. As $4$ is an $S$-unit,
$p\mapsto\bar\chi_p(4)$ is a Kummer character unramified outside
$S$. Hence $G$ has finite order and
\begin{equation*}
 \gamma_3^{\rm mult}=G\,\xi_4,\qquad
 (\gamma_3^{\rm mult})^2=1 .
\end{equation*}

Finally, for coprime squarefree $a,b$, the Chinese remainder
theorem and reciprocity give, as in Hu~\cite[(3.5)]{Hu},
\[
 \gamma_j(ab)=\chi_a(b)^{2j}\gamma_j(a)\gamma_j(b),\qquad
 \gamma_1(a)\gamma_2(a)=\mu(a)\Lambda(a)G(a).
\]

\subsection{Local Fourier coefficients}
In the orbital summation of Section~\ref{sec:physical} the two
Gauss sums occur together. We compute their finite Fourier
coefficients and sum the local terms at the principal frequencies
of Section~\ref{sec:principal}.

Let $m,c$ be squarefree and $h$ arbitrary. For $A=ch^3$ and $u\in R$ put
\[
 f_{m,A}(u)=\frac1{\sqrt{q_{mA}}}\sum_{x\bmod mA}
 \overline{\chi_m(x)}\chi_A(x)e(-ux/(mA)).
\]
We compute the Euler factors of
\[
 \left(\frac{q_h}{q_{mA}}\right)^{1/2}
  \gamma_1(m)\gamma_2(c)\vartheta(A) f_{m,A}(u)
 \qquad(u\ne0).
\]
Put $i=\ord_v m$, $j=\ord_v c$, $l=\ord_v h$,
$A_v=j+3l$, $a=i+A_v$, $d=i-A_v$, $q=q_v$, and $e=\ord_v u$.
For $a>0$ the local weight is
\begin{equation}\label{eq:table}
 q^{l/2}\gamma_1(v)^i\gamma_2(v)^j\vartheta(v)^{A_v}
 \begin{cases}
 q^{-1/2}\gamma_{-d}(v)\chi_v(u/v^{a-1})^d\one_{e=a-1},&6\nmid d,\\
 \one_{e\ge a}-q^{-1}\one_{e\ge a-1},&6\mid d .
 \end{cases}
\end{equation}
Here the index $-d$ of $\gamma_{-d}$ is taken modulo six.
We evaluate the first character only for $e=a-1$.
For distinct primes $v,v'$,
\[
 d_va_{v'}+d_{v'}a_v\equiv 2i_vi_{v'}+4j_vj_{v'}\pmod6 ,
\]
so the mixed factors cancel by reciprocity. The sum over lifts
vanishes for $e<a-1$. For $e\ge a-1$ the remaining sum is a Gauss
sum if $6\nmid d$, and otherwise equals
$q\one_{e\ge a}-1$ before normalization. This proves
\eqref{eq:table}. For $a=0$ the local factor is one.

By $\gamma_1(v)\gamma_{-1}(v)=1$ and
$\gamma_1(v)\gamma_2(v)=-\Lambda(v)G(v)$
(cf.\ Hu~\cite[Proposition~3.1, (3.3)]{Hu}), the only nonconstant
terms for $e=0$ are
\[
 q^{-1/2}\xi_u(v),\qquad -q^{-1/2}\psi(v)\bar\xi_u(v).
\]
For $e\ge1$ and $a>0$ the nonzero factors in \eqref{eq:table}
have moduli
\[
\begin{array}{c|c|c}
 l&\text{conditions}&\text{modulus}\\\hline
 2b+1&6b+2\le e\le6b+4&q^b\\
 2b&6\nmid d,\ e=6b&q^{b-1/2}\\
 2b&6\mid d,\ e=a-1&q^{b-1}\\
 2b&6\mid d,\ e\ge a&(1-q^{-1})q^b .
\end{array}
\]
Thus $a\le e+1$ and the modulus is at most $q^{\lfloor e/6\rfloor}$.
For $e=1$ only $i=j=1$, $l=0$ contributes, with modulus $q^{-1}$.

\paragraph{The principal Euler factors.}
For $u=f^6$ there is one orbit per exterior ideal $(f)$,
since replacing $f$ by an $S$-unit multiple changes $u$ by
an element of $\Gamma$.
Weight the product of \eqref{eq:table} by
$q_m^{1/2-w}q_A^{1/2-s}q_f^{-z}$.
At $v$ put
\[
 r=q^{-z},\quad X=q^{-w},\quad Y=-\psi(v)q^{-s},\quad
 U_v=\vartheta(v)^6q^{4-6s},\qquad \rho=1-q^{-1}.
\]
Equation~\eqref{eq:table} forces $l=2b$ and $b\le\ord_v f$.
Summing first over $\ord_v f$ gives
\[
\begin{array}{c|c}
 (i,j),b&\text{contribution}\\\hline
 (0,0),0 &(1-r)^{-1}\\
 (0,0),b>0 &\rho(U_vr)^b/(1-r)\\
 (1,0),b\ge0 &X(U_vr)^b\\
 (0,1),b\ge0 &Y(U_vr)^b\\
 (1,1),b\ge0 &\rho qXYr(U_vr)^b/(1-r).
\end{array}
\]
The terms $(1,0)$ and $(0,1)$ require $\ord_v f=b$, while
$(1,1)$ requires $\ord_v f\ge b+1$. Summing the series gives
\[
 F_v=\frac{N_v}{(1-r)(1-U_v r)},\qquad
 N_v=1-U_v r/q+(X+Y)(1-r)+(q-1)XYr .
\]

\subsection{Ordinary and inverse Dirichlet polynomials}
We introduce the two Dirichlet polynomials used in the zero
detector of Section~\ref{sec:density}. We also record how their
moment bounds extend to shorter lengths and to sums with finitely
many Euler factors omitted.

Fix a nonnegative nonzero $W\in C_c^\infty(0,\infty)$ and arbitrary
$I,J_0\in C_c^\infty(0,\infty)$. For each nonzero orbit $[v]$ set
\[
 \lambda_v(a)=\psi(a)\overline{\xi_v(a)},\quad
 M_v(Y)=\sum_a\frac{\mu(a)\lambda_v(a)}{\sqrt{q_a}}J_0(q_a/Y),\quad
 L_v(Y)=\sum_a\frac{\lambda_v(a)}{\sqrt{q_a}}J_0(q_a/Y).
\]
For a sufficiently large fixed $C$ put
\[
 B_{v}=\sup_{\substack{0<N\ll Z\\ q_E\le Z^{C}}}
 \left|\sum_{(a,E)=1}
 \frac{\mu(a)\lambda_{v}(a)}{\sqrt{q_a}}I(q_a/N)\right|.
\]
The omitted primes may depend on $v$.

For $p\ge1$ and an interval $D$ of length $\log2$, the Sobolev
inequality gives
\[
 \sup_{y\in D}|F(y)|^p\ll_p\int_D (|F(y)|^p+|F'(y)|^p)\,dy .
\]
Taking $Y=e^y$ replaces $J_0(x)$ by $-xJ_0'(x)$ under
differentiation. We sum over dyadic intervals, using the same
moment estimate at the upper length bound for both weights.
The replacement $J_0(x)\mapsto x^{\ii t}J_0(x)$ introduces at most
polynomial dependence on $t$.

Omission of the primes dividing $E$ amounts to convolution with
the coefficients of $\prod_{\p\mid E}(1-\lambda_v(\p)q_\p^{-s})^{\pm1}$.
In particular, writing $M_v^{[E]}$ for $M_v$ restricted to
$(a,E)=1$, we obtain
\[
 \begin{aligned}
 M_v^{[E]}(Y)&=\sum_{d\mid E^\infty}
  \frac{\lambda_v(d)}{\sqrt{q_d}} M_v(Y/q_d),\\
 \sup_{\substack{Y\le X\\q_E\le Z^C}}|M_v^{[E]}(Y)|
 &\le\sup_{q_E\le Z^C}\prod_{\p\mid E}(1-q_\p^{-1/2})^{-1}
          \sup_{Y\le X}|M_v(Y)|.
 \end{aligned}
\]
By Section~\ref{sec:not} the Euler product is $Z^{o(1)}$
uniformly in $E$. Thus we may choose $E$ separately for each
orbit before taking moments.

Finally, let $A_1,A_2>0$ and $\mu_j(a)=\mu(a)g(q_a/A_j)$,
where $g$ is smooth, equal to one on $[0,1]$ and zero on
$[2,\infty)$. For $q_a\le A_1A_2$ we have
\[
 \mu=\mu_1+\mu_2-\mu_1*\mu_2*\one,
\]
since $(\mu-\mu_1)*(\mu-\mu_2)*\one$ vanishes there. Here $\one$
in the convolution denotes the constant function one.

\section{A cubic second moment with a squarefree divisor}\label{sec:projection}
In this section we adapt Hu's second-moment estimates
\cite[Lemmas~4.7 and~4.8]{Hu} to the sums in
Sections~\ref{sec:sfr} and~\ref{sec:compositemark}. After the
cubic transformation, the sum contains both quadratic and cubic
characters. We apply the two large sieves
\eqref{eq:cubsieve}--\eqref{eq:cubquadsieve} of Section~\ref{sec:cubmix}.

Write $\Lambda_3(A,B)=A+B+(AB)^{2/3}$. In inequalities between
positive quantities an ideal may stand for its norm. All lengths
have bounded logarithms to base $Z$.

\subsection{A quadratic and cubic large sieve estimate}
We apply the quadratic large sieve of Section~\ref{sec:cubmix}
to the squarefree part of $nb$. The cubic large sieve then
bounds the sum of squares of the resulting coefficients.

Let $d,n,A$ be squarefree and $b$ unrestricted, with
$d\ll D_0$, $n\sim N_0$, $A\sim L_0$, $b\sim B_0$.
Suppose that $a(A)$ and $\beta(n,b)$ depend only on the indicated
variables and have modulus at most one. Then
\begin{align}
 &\sum_d^*\left|\sum_A^*\frac{a(A)}{\sqrt A}\one_{(A,d)=1}
    \sum_n^*\sum_b\beta(n,b)
       \chi_d(nb)^3\chi_A(n)^{-2}\one_{(A,b)=1}\right|^2
       \notag\\
 &\hspace{22mm}\al (D_0+N_0 B_0)B_0\Lambda_3(N_0,L_0).
 \label{eq:onehybrid}
\end{align}
The estimate also holds with the opposite cubic exponent.
Using
\[
 \one_{(A,d)=1}=\sum_{j\mid(A,d)}\mu(j),
 \qquad A=jP,\quad d=jd_1,
\]
apply Cauchy's inequality over $j\mid d$. For fixed $j$ the
coefficient of $\chi_{d_1}(nb)^3$, apart from $\mu(j)j^{-1/2}$, is
\[
 B_j(n,b)=\beta(n,b)\chi_j(nb)^3\chi_j(n)^{-2}\one_{(j,b)=1}
  \sum_{(P,j)=1}^*\frac{a(jP)}{\sqrt P}
         \chi_P(n)^{-2}\one_{(P,b)=1}.
\]
Retain $(d_1,j)=1$ and write
\[
 b=gt^2,\quad g\ \text{squarefree},\qquad
 c=(n,g),\quad n=cm,\quad g=ch.
\]
Then $c,m,h$ are squarefree and pairwise coprime, and
\[
 nb=(ct)^2mh,\qquad
 \chi_{d_1}(nb)^3=\chi_{d_1}(mh)^3\one_{(d_1,ct)=1}.
\]
On dyadic intervals $g\sim G$, $t\sim T_1$, $c\sim C$ we have
$GT_1^2\asymp B_0$. Expand $\one_{(d_1,c)=1}$ over $r\mid(d_1,c)$
and apply Cauchy's inequality over $r\mid d_1$. Write $d_1=rd_2$,
$c=rc'$. A second application over $t,c'$ contributes a factor
\[
 \sum_{t\sim T_1}\sum_{c'\sim C/r}1\ll T_1C/r.
\]

For fixed $j,r,t,c'$ the conditions
$(r d_2,t)=(r d_2,j)=(d_2,r)=1$ restrict only $d_2$.
Group the remaining terms by the squarefree product
$mh\ll N_0G/C^2$ and use the divisor bound for its factorizations.
By the quadratic sieve \eqref{eq:cubquadsieve} the contribution
for fixed $j$ is
\[
 \al\frac1j\sum_{t\sim T_1}\sum_r^*
 \frac{T_1 C}{r}
 \left(\frac{D_0}{jr}+\frac{N_0G}{C^2}\right)
 \sum_{c',m,h}|B_j(rc'm,rc'ht^2)|^2 ,
\]
with the original restrictions on the coefficients.

For fixed $h,t,r,j$ the dependence on $P$ in $B_j$ simplifies by
\[
 \chi_P(rc'm)^{-2}\one_{(P,rc'ht^2)=1}
 =\chi_P(r)^{-2}\one_{(P,ht)=1}\chi_P(c'm)^{-2}.
\]
The last symbol vanishes if $(P,c')\ne1$. Grouping by $c'm$
introduces at most a divisor factor. Since
\[
 \sum_{P\sim L_0/j}^*\frac{|a(jP)|^2}{P}\ll1,\qquad
 \sum_{h\sim G/C}^*1\ll G/C ,
\]
reciprocity, conjugation and the cubic sieve \eqref{eq:cubsieve}
on squarefree indices give
\[
 \sum_{c',m,h}|B_j(rc'm,rc'ht^2)|^2
 \al \frac GC\Lambda_3(N_0/r,L_0/j).
\]
We round lengths below one up to one on nonempty annuli.
After summation over $t$, the factor multiplying the cubic
sieve bound at fixed $j,r$ is at most a constant times
\[
 \frac{T_1^2G}{jr}\left(\frac{D_0}{jr}+\frac{N_0G}{C^2}\right)
 \ll \frac{B_0}{jr}(D_0+N_0 B_0).
\]
Monotonicity of $\Lambda_3$ in both variables and harmonic
summation over $j,r$ now give \eqref{eq:onehybrid}.

\subsection{The cubic transformation under a divisibility condition}
We apply \eqref{eq:onehybrid} after reflecting the cubic sum
with the divisibility condition $P\mid cn^3$. The case $P=1$
suffices in Section~\ref{sec:sfr}. Section~\ref{sec:compositemark}
requires a sum over squarefree $P$.

\begin{lemma}\label{lem:onemark}
Fix a prescribed generator $J_0$ of a nonzero integral exterior
ideal of polynomial norm and put $W_0=\log_Z q_{\operatorname{rad}(J_0)}$.
Let $M,N,z_0\ge0$ be bounded. Suppose the coefficients $a(P)$
on squarefree ideals are bounded and supported on $q_P\ll Z^{z_0}$.
Both $J_0$ and $a(P)$ are independent of $k$. For $A=cn^3$ set
\[
 \mathcal T(k)=
 \sum_c^*\sum_n
 \frac{\gamma_2(c)\vartheta(A)\chi_A(kJ_0)}{\sqrt{q_c}\,q_n}
 V(q_A/Z^N)\sum_{P\mid A}^* a(P).
\]
Here $V$ is smooth and supported on a fixed compact annulus,
and $\vartheta$ is chosen as in Section~\ref{sec:sum}. Then
\begin{equation}\label{eq:onemark}
 \sum_{0<q_k\ll Z^M}^{[\,]} |\mathcal T(k)|^2
 \al Z^{\max\{M+z_0,\ 2M+2W_0+2z_0-N,\ M+W_0+2z_0-N/2\}} .
\end{equation}
If $a(P)$ is supported on $P=1$, take $z_0=0$ and omit the
last term in the maximum.

More precisely, write $(k)=gsd$, with
\[
 g=\prod_{\ord_\p k\ge2}\p^{\ord_\p k},\qquad
 s=\prod_{\substack{\p\mid J_0\\ \ord_\p k=1}}\p,\qquad
 d=\prod_{\substack{\p\nmid J_0\\ \ord_\p k=1}}\p .
\]
In the reflected sum of Hu~\cite[Theorem~3.5]{Hu}, let
$f\mid\operatorname{rad}(gJ_0)$ and $A_1\mid P$ be the products
of the primes at which the local summation variable is nonzero,
respectively over $gJ_0$ and $P$. In particular,
$\p\mid f$ whenever $\p\mid gJ_0$ and $6\nmid\ord_\p(kJ_0)$.
On dyadic intervals write
\[
 g\sim Z^O,\quad d\sim Z^H,\quad f\sim Z^{F_0},\quad
 A_1\sim Z^z,\quad c'\sim Z^v,\quad n'\sim Z^\ell .
\]
Set
\[
 T_0=2H+2F_0+2z-N,\qquad u=\min\{v,z,(v+z)/3\}.
\]
Up to $O(1/\log Z)$,
\[
 O+H\le M,\qquad F_0\le O/2+W_0,\qquad z\le z_0 .
\]
For fixed $\eta>0$ the terms with $v+3\ell>T_0+\eta$ contribute
$O_A(Z^{-A})$ for every $A>0$. The squared norm on each remaining
dyadic range, summed also over $g,s$, is $\al Z^{E_\theta}$ for
$\theta\in\{0,1/4\}$, where
\begin{equation}\label{eq:oneblock}
 E_\theta=O/2+\max(H,v+\ell)+z-u-\ell
              -2\theta(T_0-v-3\ell)_++2\theta F_0 .
\end{equation}
The same estimates hold if we retain only $A_1=P$.
The implied constants depend polynomially on finitely many test
seminorms. On fixed annuli the test function may also depend smoothly on
the normalized norms of $P$ and $k$, with the same convention
for seminorms.
\end{lemma}
\begin{proof}
Expand the divisor sum. If $(P,kJ_0)\ne1$, the symbol vanishes.
For the remaining $P$ the inner sum is $T_{\mathcal Q}(X;m,r,V)$
of \cite[Theorem~3.5]{Hu} with
\[
 X=Z^N,\quad m=kJ_0,\quad (m)=h d,\quad
 h=g s (J_0),\quad r=1,\quad \mathcal Q=\operatorname{supp}P .
\]
Indeed $(h,d)=1$, every prime of $d$ has valuation one in $m$,
and $\mathcal Q$ is disjoint from the support of $hd$.
The condition $P\mid cn^3$ allows $c,n$ to have common factors.

If $m=\upsilon m_0$ with $m_0$ prescribed, Hu~\cite[(3.4)]{Hu}
gives
\[
 \chi_{cn^3}(\upsilon)=H_S(\upsilon,cn^3)^{-1}.
\]
This changes only the finite character of the period, so the
angular component of Section~\ref{sec:sum} remains nonzero for
every $k$. The smooth weight $V$ satisfies Hu's support condition.
Bounded dilations on fixed annuli require only a common compact
interval and the same finite set of characters.

Fix $g,s$ and the unit class of $m$. We have
\[
 q_f\le q_{\operatorname{rad}g}\,q_{\operatorname{rad}(J_0)}
      \le q_g^{1/2}Z^{W_0},\qquad
 \#\{(s,f):s\mid J_0,\ f\mid\operatorname{rad}(gJ_0)\}\al1
\]
by the divisor bound. Write $P=IA_1$. The primes in $I$ contribute
$1/q_I$. By the triangle inequality in $\ell^2(d)$ their sum contributes
a factor $\sum_{q_I\ll Z^{z_0}}1/q_I\al1$.
For fixed $I$ we impose $(d,I)=1$ and include
$\one_{(A_1,I)=1}$ in the coefficient $a(IA_1)$.

Fix the full ideal $a'$ supported on $f$ in
\cite[(3.21)--(3.27)]{Hu}. The local majorant $\beta_f$
in (3.26) of that paper satisfies
\begin{equation}\label{eq:onebeta}
 \sum_{a'}\beta_f(a')q_{a'}^\theta\al q_f^\theta
                \qquad(\theta=0,1/4).
\end{equation}
Indeed the local factor at a prime of norm $Q$ is
\[
 1+\frac{Q^\theta+Q^{-1/2+3\theta}}{1-Q^{-1+3\theta}}
 \ll Q^\theta .
\]
The product of the implied constants is $Z^{o(1)}$ by the
divisor bound. The argument of the transform is
\[
  t=\frac{Z^N q_{a'} q_{c'}q_{n'}^3}{(q_dq_fq_{A_1})^2}
  \asymp q_{a'}Z^{v+3\ell-T_0}.
\]
By Hu~\cite[(3.8)]{Hu} the transform and each fixed Euler derivative
are
\[
 \ll_A\min(t^{1/4},t^{-A})
 \ll q_{a'}^\theta Z^{-\theta(T_0-v-3\ell)_+}.
\]
If $v+3\ell>T_0+\eta$, then $t>Z^{\eta/2}$ for large $Z$.
One inverse power of $t$ ensures absolute convergence in $c',n',a'$
by Hu~\cite[(3.30)]{Hu}. The remaining factors, including
$\sum_{q_P\ll Z^{z_0}}\sum_{I\mid P}1$, have total absolute value
$\ll Z^{C}$ for some fixed $C$. Taking $A$ arbitrarily large in
$Z^Ct^{1-A}\le Z^{C-(A-1)\eta/2}$ proves the assertion.

Fix the unit class of the frequency and the local classes of
$d,A_1,c',n'$ so that $\kappa$ in Hu~\cite[(3.21)]{Hu} is constant.
Fourier inversion in the logarithms separates the four normalized
norms. Integration by parts gives the same bound for the $L^1$
norm of the Fourier transform, including the stated smooth
dependence on $P,k$.

In Hu~\cite[(3.22)--(3.25)]{Hu}, $\rho_t(d)$ depends only on $d$,
$\pi_t(A_1)$ is independent of $d,c',n'$, and $\lambda_t(c')$
and $\Omega_t$ are independent of $d,A_1$. After extracting the
transform bound and $\beta_f(a')Z^{-v/2-\ell}$ we may therefore
apply \eqref{eq:onehybrid} at each Fourier frequency with
\[
 (d,A,n,b)=(d,A_1,c',n'),\qquad
 (D_0,L_0,N_0,B_0)=(Z^H,Z^z,Z^v,Z^\ell).
\]
Both coprimality conditions $(A_1,d)=(A_1,n')=1$ and the weight
$q_{A_1}^{-1/2}$ occur in \eqref{eq:onehybrid}.
Apply the triangle inequality to the Fourier integral and the
sum over $a'$, using \eqref{eq:onebeta}. Since
$\Lambda_3(Z^v,Z^z)\ll Z^{v+z-u}$, the exponent of the squared
norm at fixed $g$ is at most
\[
 -v-2\ell+\max(H,v+\ell)+\ell+v+z-u
 -2\theta(T_0-v-3\ell)_++2\theta F_0 .
\]
Write $g=x^2y^3$ with $y$ squarefree. Then
\[
 \#\{g\sim Z^O:g\ \mathrm{powerful}\}\ll
 Z^{O/2}\sum_{q_y\ll Z^{O/3}}q_y^{-3/2}\ll Z^{O/2}.
\]
The sets of $k$ for distinct $g$ are disjoint, proving
\eqref{eq:oneblock}.

Take $\theta=0$. For $H\ge v+\ell$,
$E_0\le O/2+H+z\le M+z_0$ up to $O(1/\log Z)$. Otherwise
\[
 E_0=O/2+v+z-u,\qquad
 v\le T_0+\eta\le2M-O+2W_0+2z-N+\eta+O(1/\log Z).
\]
Hence, up to $\eta+O(1/\log Z)$,
\[
 E_0\le
 \begin{cases}
 2M+2W_0+2z_0-N,&u=z,\\
 M+W_0+2z_0-N/2,&u<z,
 \end{cases}
\]
since $u<z$ implies $u\ge v/2$. If $P=1$, then $u=z=0$.
Summing over the dyadic intervals and taking $\eta$ sufficiently
small in terms of $\ep$ gives \eqref{eq:onemark}.
\end{proof}

\section{The second moment of a twisted inverse sum}\label{sec:sfr}
In this section we deduce the second moment of a twisted inverse
sum from the cubic estimate of Section~\ref{sec:projection}.
Section~\ref{sec:density} uses the case $g=1$, while
Section~\ref{sec:highextra} requires the additional sextic twist
$\chi_a(g)$.

For an exterior ideal $g$ put $Q=q_{\operatorname{rad}(g)}$ and
\[
 \lambda_{v}^{(g)}(a)=\psi(a)\bar\xi_v(a)\chi_a(g),\qquad
 M_{v}^{(g)}(X)=\sum_a\frac{\mu(a)\lambda_{v}^{(g)}(a)}{\sqrt{q_a}}W_1(q_a/X).
\]
Here $W_1$ is smooth and compactly supported in $(0,\infty)$.
All moduli, lengths and norms are polynomially bounded in $Z$.
As in Section~\ref{sec:sum}, finite Euler products and Sobolev's
inequality allow omitted primes and suprema over shorter lengths.
For $g=1$ this gives $M_v$ with test function $W_1$.

\begin{lemma}\label{lem:twistedinv}
Fix $\Delta>0$. Uniformly for exterior ideals $g$ of polynomial
norm, independent of $[v]$, we have
\begin{equation}\label{eq:twistedinv}
 \sum_{0<q_v\le T}^{[\,]} |M_{v}^{(g)}(A)|^2\al T
              \qquad(1\ll A\le T Q^{-1}Z^{-\Delta}).
\end{equation}
\end{lemma}
\begin{proof}
We adapt Hu's inverse moment argument \cite[\S4.5]{Hu}, retaining
$\chi_a(g)$ in both applications of Poisson summation. In estimates
we write ideals for their norms.

Choose $0<\sigma\ll\min(\Delta,\ep)$ and then $0<\eta\ll\sigma$.
We induct on intervals of width $\sigma/2$ in $\log_Z A$. For
$A\le Z^\sigma$ the elementary bound $O(TA)$ suffices.
At each step we sum over $0<q_v\le T$, majorizing the indicator
by the orbital sum of the nonnegative Schwartz function constructed
before Lemma~\ref{lem:cubordinary}. This function vanishes at the
origin. Its construction uses the fact that $K\supset\mu_{12}$
has at least two complex places.

\subsection{First summation and the cubic coefficients}
We first apply the orbital summation formula of Section~\ref{sec:not}
in $v$. The resulting Gauss sums convert the inverse coefficients
into the cubic coefficients of Section~\ref{sec:projection}.

Write the two indices in the square as $Ca,Cb$ with $(a,b)=(ab,C)=1$.
Use $\one_{(v,C)=1}=\sum_{e\mid(v,C)}\mu(e)$ and put $v=ev_1$.
The zero frequency requires $a=b=1$ and contributes $\al T$.
For the other frequencies the modulus is $ab$ and the dual length,
up to $Z^\eta$, is
\[
 K_1=\frac{A^2e}{C^2T}\asymp\frac{ab}{T/e}.
\]
The factors from the Chinese remainder theorem cancel by reciprocity.
We use
\[
 \mu(a)\psi(a)\bar\gamma_1(a)=\gamma_2(a)\vartheta(a),
 \qquad
 \gamma_2(tx)=\gamma_2(t)\gamma_2(x)\chi_x(t)^{-2}\quad((t,x)=1).
\]
After the transformation expand $\one_{(a,b)=1}$ over $t\mid(a,b)$
and put $a=tx$, $b=ty$. Write
\[
  N=A/(Ct),\quad m_j=j e^5 t^4 C^6 g,\qquad
  \mathcal T_j(N)=
   \sum_x^*\frac{\gamma_2(x)\vartheta(x)\chi_x(m_j)}{\sqrt x}
                       W_2(x/N).
\]
For each unit class of $j$, separate the norms of $x,y,j$ on
dyadic intervals by Fourier inversion, with a common upper bound
on $q_j$ on each interval. Applying Cauchy's inequality in $j$
and then $|\chi_t(j)|^2\le1$ reduces the estimate to sums of the form
\begin{equation}\label{eq:momentfirst}
 \sum_{C,t}\sum_{e\mid C}\frac{T}{eAt}
   \sum_{0<q_j\ll K_1 Z^\eta}^{[\,]}|\mathcal T_j(N)|^2 .
\end{equation}
Indeed, for $a=tx$, $b=ty$ and $x,y\asymp N$ the product of the
original weight and the Poisson factor is
\[
 \frac1{C\sqrt{ab}}\frac{T}{e\sqrt{ab}}
 =\frac{T}{eCt^2xy}\asymp\frac{T}{eAt\sqrt{xy}} .
\]
Absorb the smooth ratios into $W_2$. These annular weights have
polynomial seminorm bounds. By Hu~\cite[Lemma~3.6]{Hu} the Fourier
weights decrease rapidly up to $Z^{O(\eta)}$. The symbols still
vanish at the primes dividing $C,t,g$.

\subsection{Completion by cubes}
For $Ct<Z^\sigma$ we complete the sum over $x$ by adjoining a
cube. This gives the indices $xb^3$ of Section~\ref{sec:projection}
and permits an application of Lemma~\ref{lem:onemark}.

Put $\rho_j(b)=\vartheta(b)^3\chi_b(m_j)^3$. We have
\begin{align*}
 \mathcal F_j(X)&=\sum_x^*\sum_b
  \frac{\gamma_2(x)\vartheta(x)\chi_x(m_j)\rho_j(b)}{\sqrt x\,b}
  W_2(xb^3/X),\\
 \mathcal T_j(N)&=\sum_h\frac{\mu(h)\rho_j(h)}h\mathcal F_j(N/h^3).
\end{align*}
Indeed, for $H=hb$ the coefficient in the second sum is
\[
 \sum_{hb=H}\frac{\mu(h)\rho_j(h)\rho_j(b)}{hb}
 =\frac{\rho_j(H)}H\sum_{h\mid H}\mu(h)=\one_{H=1},
\]
also when $\rho_j(H)=0$. Cauchy's inequality with weights $1/h$
introduces a logarithmic factor.

For $h\le Z^\sigma$ and $X=N/h^3$ we claim
\begin{equation}\label{eq:terminal}
 \sum_{0<q_j\ll K_1 Z^\eta}^{[\,]}|\mathcal F_j(X)|^2
     \al Z^{O(\sigma+\eta)}(K_1+K_1^2 Q^2/X).
\end{equation}
Apply \eqref{eq:onemark} with $P=1$ only and
\[
  J_0=e^5t^4C^6g,\qquad Z^M=\max(1,K_1 Z^\eta),\qquad
  Z^{N_*}=\max(1,X).
\]
Here $N_*$ is the exponent of the completed length. On a nonempty
range $K_1Z^\eta,X\gg1$, so rounding up to one requires only
bounded dilations. The symbols at $x$ and $b$ have argument $jJ_0$
and retain all their zeros. Since $e\mid C$,
\[
 Z^{2W_0}=q_{\operatorname{rad}(J_0)}^2
       \le(CtQ)^2\le Q^2 Z^{2\sigma}.
\]
Thus the two terms of \eqref{eq:onemark} give \eqref{eq:terminal}.

Substituting $X=A/(Cth^3)$ in \eqref{eq:momentfirst}, we obtain
\[
 \frac{T}{eAt}\left(K_1+\frac{K_1^2Q^2}{X}\right)
 =\frac{A}{C^2t}+\frac{A^2Q^2eh^3}{C^3T}.
\]
Use $e\mid C$, $Ct\le Z^\sigma$ and the weight $1/h$. Since
\[
 \sum_C\frac{\tau(C)}{C^2}\ll1,\qquad
 \sum_{t\le Z^\sigma}1\ll Z^\sigma,\qquad
 \sum_{h\le Z^\sigma}h^2\ll Z^{3\sigma},
\]
the contribution is
\[
 \al Z^{O(\sigma+\eta)}(A+A^2 Q^2/T)
 \ll T Z^{O(\sigma+\eta)}(Z^{-\Delta}+Z^{-2\Delta})\ll T
\]
since $A Q\le T Z^{-\Delta}$ and $Q\ge1$.

\subsection{Second summation and induction}
Applying the orbital summation formula of Section~\ref{sec:not}
a second time, now in $j$, gives a shorter inverse sum. We verify
that its length and range satisfy the hypotheses of
Lemma~\ref{lem:twistedinv}.

For $Ct\ge Z^\sigma$ put $H=1$. For $Ct<Z^\sigma$ and $h>Z^\sigma$,
expand $\mathcal F_j$ in $b$ and use Cauchy's inequality with
weights $1/b$. Each pair $h,b$ then has weight $1/H$, where $H=hb$.
At fixed $h,b$ we bound the common factor $|\rho_j(H)|^2$ by one
after squaring.

In either case the squarefree variable has length
$N_H=A/(CtH^3)$. Apply orbital summation in $j$ with a nonnegative
majorant at $K_2=K_1 Z^{2\eta}$. For fixed $H$ the zero frequency
contributes, before multiplication by $1/H$,
\[
 \al Z^{O(\eta)}\sum_{C,t}\sum_{e\mid C} A/(C^2t)
                \al A Z^{O(\eta)}.
\]
Summing the weights over all factorizations gives
\[
 \sum_{H\ll A^{1/3}}\frac{\tau(H)}H
 =\sum_{hb\ll A^{1/3}}\frac1{hb}\ll\log^2(2+A).
\]

At a nonzero frequency $w$ write the two indices as $D'z,D'z'$
with $(z,z')=1$. Expand $\one_{(j,D')=1}$ over $e'\mid D'$.
The identity $\gamma_2(z)\gamma_1(z)\vartheta(z)=\mu(z)\psi(z)$
restores the inverse coefficients. Their phase at $z$ is
\[
 \chi_z(g)\bar\chi_z(e)\chi_z(tD')^{-2}
                 \chi_z(e')\bar\chi_z(w)
  =\chi_z(g)\bar\chi_z\big(w e e'(tD'/e')^2\big)
\]
on the indicated coprime set. Expand $\one_{(z,z')=1}$ over
$b'\mid(z,z')$ as before. The length $A'$, argument $v'$ and
multiplier before $1/H$ satisfy
\begin{align*}
 A'&=A/(CtH^3D'b'),\qquad v'=w e e'(tD'/e')^2,\\
 q_w&\ll N_H^2 e' Z^\eta/((D')^2 K_2),\qquad
 q_{v'}\ll T H^{-6}Z^{O(\eta)},\\
 \frac{T}{eAt}\frac{K_2}{e'N_H b'}&=\frac{H^3Z^{2\eta}}{C e'b'} .
\end{align*}
Before regrouping, separate the weights on each dyadic rectangle
by Fourier inversion in the logarithms of the norms. At fixed
Fourier parameters the shorter sums have a common annular weight.
Rapid decay of the transforms absorbs the polynomial growth of
its seminorms.

For fixed $C,H,b'$ and $[v']$, the ideals $e,e',t,D'/e'$ divide
$(v')$ and determine $[w]$. Thus the multiplicity is at most
$\tau((v'))^4$. Put $T'=TH^{-3}Z^{c\eta}$ for a sufficiently large
fixed $c$. Since $Ct\ge Z^\sigma$ or $H>Z^\sigma$, we have
\[
 A'\le\min\{A/H^3,AZ^{-\sigma}\},\qquad
 T'/A'\ge T/A\ge QZ^\Delta .
\]
Apply the induction hypothesis over $0<q_{v'}\ll T'$ with the
supremum over lengths up to this minimum. As in Section~\ref{sec:sum},
finite Euler products and Sobolev's inequality allow the omitted
primes to depend on $v'$. Now
\[
 \frac{H^3 Z^{2\eta}}{Ce'b'}\,T'
   =\frac{T Z^{(c+2)\eta}}{Ce'b'}
   \le\frac{T Z^{(c+2)\eta}}{Cb'} .
\]
The remaining sums with weights $1/C,1/b',1/H$ are harmonic
up to divisor factors.

There are $O(1+\sigma^{-1}\log_Z A)$ steps, and completion
contributes $Z^{O(\sigma)}$ only at the final step. Choose $\sigma$
first, then $\eta$ and the exponents in the individual estimates
sufficiently small in terms of $\ep$. Starting with the shortest
sums, the seminorm bounds determine the required orders of Fourier
decay at each successive step. This proves the lemma.
\end{proof}

\section{Long inverse sums in the sextic family}\label{sec:density}
In this section we extend the estimate of Section~\ref{sec:sfr}
to longer inverse sums $M_v$ as defined in Section~\ref{sec:sum}.
We combine Lemmas~\ref{lem:twistedinv} and~\ref{lem:cubordinary} with the sixth-power amplification of
OpenAI~\cite[Lemma~17.6]{Q} and Hu~\cite[Lemma~5.1]{Hu}.

For zero detection we adapt the arguments of
OpenAI~\cite[Lemmas~8.1--8.2 and Proposition~8.3]{Q},
Hu~\cite[Proposition~6.3 and \S7.1]{Hu} and the author's earlier
paper~\cite[\S7.1, Lemmas~7.1--7.2]{V}. We partition the twists
starting at $\Re s=1/2$, independently of the $13/15$ bound.

\subsection{Moments and the density bound}
We partition the sextic twists according to the real parts of
their zeros. A second moment for $M_v$ and a fourth moment for
$L_v$ bound the size of each class. Section~\ref{sec:highnative}
also uses the pointwise estimate for $M_v$ in each class.

Let $v$ run over the orbits with $(v)$ sixth-power-free.
Use $M_v,L_v,\lambda_v$ of Section~\ref{sec:sum}. Write
$\mathcal B_v(N)$ for $B_v$ with the supremum restricted to
lengths $\ll N$ and with the same range of omitted primes. Set
\[
 d(\delta)=
 \begin{cases}
 10\delta/(15-6\delta),&0\le\delta\le5/6,\\
 \delta,&5/6\le\delta\le1.
 \end{cases}
\]
\begin{theorem}\label{thm:density}
Let $T\ge Z^{1/100}$ be of polynomial size. For every $\ep>0$
there is a partition of the orbits $v\sim T$ into $O_\ep(1)$
classes $\mathcal V_\delta$, each with $\delta\in[0,1]$, such that
\begin{equation}\label{eq:dens}
 \#\mathcal V_\delta\ll_\ep Z^\ep T^{1-d(\delta)},\qquad
 \mathcal B_v(N)\ll_\ep Z^\ep N^{\delta/2}
 \quad(v\in\mathcal V_\delta,\ 1\le N\le Z).
\end{equation}
\end{theorem}
\begin{proof}
For $r,m\ge0$ in fixed bounded intervals we first prove
\begin{align}
 \sum_{v\sim T}|M_v(T^r)|^2&\al T^{e(r)},&
 e(r)&=\max\{1,(1+5r)/6\},\label{eq:denm}\\
 \sum_{v\sim T}|L_v(T^m)|^4&\al T.\label{eq:denl}
\end{align}
For \eqref{eq:denl} enlarge the sum to all orbits of norm $\ll T$
and apply Lemma~\ref{lem:cubordinary} with $j=-1$, $\theta=\psi$,
$Q=1$, $E=1$ and equal weights.

To prove \eqref{eq:denm}, take $X=T^r$ and
\[
 H=\max(T,X^{1+c}),\qquad B=(H/T)^{1/6},
\]
where $c>0$ can be arbitrarily small. For each ideal $b$ with
$q_b\le B$, use its prescribed generator to write
\[
 M_v(X)=\sum_{a\mid\operatorname{rad}b}
  \frac{\mu(a)\lambda_v(a)}{\sqrt{q_a}} M_{vb^6}(X/q_a).
\]
Indeed, $\lambda_{vb^6}(d)=\lambda_v(d)\one_{(d,b)=1}$, so this
identity separates the primes of $b$ in the squarefree index,
including the vanishing factors at primes dividing $(v)$.

There are $\gg B$ such ideals. In the orbital formula of
Section~\ref{sec:not} take modulus one, the trivial character
and a nonnegative nonzero smooth weight supported in $(1/2,1)$.
The zero frequency contributes a positive multiple of $B$, the
others $O_A(B^{-A})$. Each ideal has $[R^\times:\Gamma]$ orbits
of generators. For bounded $B$ use the unit ideal.
Since $(v)$ is sixth-power-free, $([v],b)\mapsto[vb^6]$ is
injective. Cauchy's inequality and averaging over $b$ give
\[
 \sum_{v\sim T}|M_v(X)|^2
 \al B^{-1}\sum_{[u]:\,q_u\ll H}\sup_{Y\le X}|M_u(Y)|^2
 \al H/B=T^{1/6}H^{5/6}.
\]
Indeed, with $\Delta=c/(200(1+c))$,
\[
 H\ge T\ge Z^{1/100},\qquad
 X/H\le H^{-c/(1+c)}\le Z^{-2\Delta}.
\]
Apply Lemma~\ref{lem:twistedinv} with $g=1$ and Sobolev's inequality
in $\log Y$ as in Section~\ref{sec:sum}. Taking $c$ sufficiently
small in terms of $\ep$ gives \eqref{eq:denm}.

\subsection{Height intervals and the zero detector}
In this subsection we use a zero of $L^S(s,\lambda_v)$ to find
a product of two large Dirichlet polynomials. We specify the
height intervals so that the same argument applies to the
additional twists of Section~\ref{sec:highextra}.

First fix $C_0$ in the detector below for heights at most $T$.
Choose $\eta>0$ small in terms of $C_0,\ep$, then an integer
$J>2/\eta$. After fixing the exponents and seminorm orders in
the moment estimates, take $\kappa>0$ sufficiently small with
$(J+1)\kappa<1$. For each $v$ put
\[
 \delta_j=\max\big(\{0\}\cup
 \{2\Re\rho-1:L^S(\rho,\lambda_v)=0,\ |\Im\rho|\le T^{j\kappa}\}\big),
 \qquad 1\le j\le J+1 .
\]
The Euler product omits the primes dividing $(v)$, since
$\lambda_v$ vanishes there. Only the compact rectangle
$1/2\le\Re\rho\le1$, $|\Im\rho|\le T^{j\kappa}$ matters in the
maximum. Since $0\le\delta_1\le\cdots\le\delta_{J+1}\le1$, choose
$j\le J$ with
\[
 \delta_{j+1}-\delta_j\le1/J<\eta,\qquad
 \delta=\eta\lfloor\delta_j/\eta\rfloor,\qquad
 \sigma=(1+\delta)/2 .
\]
Partition by $j,\delta$. Since
$\delta\le\delta_j\le\delta_{j+1}<\delta+2\eta$, we have
\begin{align*}
 L^S(s,\lambda_v)&\ne0
   &&(\Re s>\sigma+\eta,\ |\Im s|\le T^{(j+1)\kappa}),\\
 L^S(\rho,\lambda_v)&=0\quad\text{for some }\rho=\beta+\ii\tau,
   \quad\beta\ge\sigma,\quad |\tau|\le T^{j\kappa}
   &&(\delta>0).
\end{align*}

On $\Re s\ge\sigma+2\eta$, $|\Im s|\le T^{(j+1)\kappa}/2$ we have
\[
 |L^S(s,\lambda_v)|^{\pm1}\ll T^{o(1)} .
\]
Indeed, the conductor norm is $\ll T$, the archimedean character
is fixed, and the product of the norms of the omitted primes is
polynomially bounded. For $s_0=2+\ii\Im s$ set
\[
 R_a=2-\sigma-a\eta,\qquad
 M(r)=\max_{|w-s_0|\le r}|\log L^S(w,\lambda_v)|.
\]
The Euler branch is holomorphic on the disc of radius $R_{5/4}$
for large $T$. There $\Re\log L^S\ll\log T$ by polynomial growth,
while $M(1/4)\ll1$ by absolute convergence. The
Borel--Carath\'eodory and Hadamard three-circles theorems
\cite[\S\S5.5 and~5.3]{Titchmarsh} give successively
\[
 M(R_{3/2})\ll_\eta\log T,\qquad
 M(R_2)\ll_\eta(\log T)^{1-c_\eta}
\]
for some $c_\eta>0$, uniformly in $1/2\le\sigma\le1$.
For $\Re s\ge2$ use the Euler product directly.

For zero detection choose $J_0$ equal to one on the support
of the fixed smooth dyadic partition in each variable. The
test function $I$ in $\mathcal B_v$ remains arbitrary. Let $M_v^*,L_v^*$
denote the suprema over weights multiplied by $x^{\ii t}$ with
$|t|\le4T^{j\kappa}$, keeping the underlying weight fixed.
For polynomial $X\ge1$ we obtain
\begin{equation}\label{eq:stand}
 M_v^*(X)+L_v^*(X)\ll X^{\delta/2+2\eta}T^{o(1)}.
\end{equation}
Write the Mellin integral on $\Re s=1$ with the factor
$L^S(1/2+s-\ii t,\lambda_v)^{\pm1}$. Truncate the transform of
the original weight at height $T^{(j+1)\kappa}/3$ and move only
this segment to $\Re s=\delta/2+2\eta$. The translated arguments
lie in the required rectangle, since for $T^\kappa\ge24$
\[
 4T^{j\kappa}+T^{(j+1)\kappa}/3
 =T^{(j+1)\kappa}(4T^{-\kappa}+1/3)
 \le T^{(j+1)\kappa}/2.
\]
Rapid decay makes the original tails and the horizontal integrals
negligible for polynomial $X$. Omitting further Euler factors
introduces at most
$\prod_{\p\mid E}(1-q_\p^{-1/2})^{-1}=Z^{o(1)}$.
Applying the same argument to $I$ proves the second assertion
of \eqref{eq:dens}.

The moments \eqref{eq:denm}--\eqref{eq:denl} apply to $M_v^*,L_v^*$
with an additional factor $T^{O(J\kappa)}$ by Sobolev's inequality
on unit intervals in $t$ and polynomial dependence on the test
seminorms. This is why we choose $\kappa$ after fixing the
exponents in the moment estimates.

If $\delta=0$, the ideal count suffices. Otherwise put
\[
 b=\min\{5/(5-2\delta),3/2\}.
\]
Take $g$ smooth on $[0,\infty)$, equal to one on $[0,1]$ and zero
on $[2,\infty)$. At the chosen zero we have
\[
 \left(\sum_a\mu(a)\lambda_v(a)q_a^{-\rho}g(q_a/T^b)\right)
 \left(\sum_h\lambda_v(h)q_h^{-\rho}g(q_h/T^{C_0})\right)
 \ll T^{-5}
\]
for sufficiently large fixed $C_0$. The first factor is
$\ll T^{b/2}$. In the second factor move the Mellin line to
$\Re s=-1$. The residue is $L^S(\rho,\lambda_v)=0$ and the new
integral is $\ll T^{-C_0+O(1)}\ll T^{-10}$ by polynomial growth,
uniformly for $(J+1)\kappa<1$.

On the support of $g(2q_aq_h/T^b)$ we have $q_a,q_h\le T^b$,
so both original cutoffs equal one since $C_0\ge3/2$.
The part with this additional factor is
\[
 \sum_n\lambda_v(n)q_n^{-\rho}g(2q_n/T^b)
                    \sum_{a\mid n}\mu(a)=1
\]
for large $T$, also for the imprimitive character $\lambda_v$.
The complementary sum therefore has modulus $\gg1$. On some
smooth dyadic rectangle $a\sim T^r$, $h\sim T^m$ with
\[
 r,m\ge0,\qquad r\le b+O(1/\log T),\qquad
 r+m\ge b-O(1/\log T),
\]
we obtain
\[
 M_v^*(T^r)L_v^*(T^m)\gg T^{(r+m)\delta/2-o(1)} .
\]
Indeed, separate the scaled cutoffs and real powers by Fourier
inversion in the two logarithmic coordinates, keeping fixed,
slightly larger annular weights. The scaled weights, including
$1-g(2q_aq_h/T^b)$, have uniformly bounded derivatives. Truncate
both integrals at $T^{j\kappa}$. Since $m\le C_0+O(1/\log T)$,
the sum of absolute values on a rectangle is $\ll T^{(b+C_0)/2}$.
The Fourier tails contribute
\[
 \ll_A T^{(b+C_0)/2-Aj\kappa}\ll_A T^{-2}
 \qquad\bigl(A\kappa>(b+C_0)/2+2\bigr),
\]
where $A$ is chosen after $\kappa$.

By \eqref{eq:stand},
\[
 M_v^*(T^r)\gg T^{r\delta/2-O(C_0\eta)-o(1)},\qquad
 L_v^*(T^m)\gg T^{m\delta/2-O(C_0\eta)-o(1)}.
\]
Thus, up to arbitrarily small powers of $Z$, the two moments
bound the number of such $v$ on a fixed rectangle by
\[
 T^{\min\{e(r)-r\delta,\,1-2m\delta\}}.
\]

For $r\le1$ the smaller exponent is $1-\delta\max(r,2m)$.
Here $b-O(1/\log T)\le r+m\le\tfrac32\max(r,2m)$ and
\[
 \frac{2b\delta}{3}
 =\min\left\{\frac{10\delta}{15-6\delta},\delta\right\}
 =d(\delta).
\]
Thus the exponent is at most $1-d(\delta)+o(1)$.
For $1\le r\le b+o(1)$ use
\[
 e(r)-r\delta\le
 1-\delta+(5/6-\delta)_+(b-1)+o(1)=1-d(\delta)+o(1).
\]
Summing over the $O((1+\log T)^2)$ rectangles and combining the
classes with the same $\delta$ proves \eqref{eq:dens}.
\end{proof}

\subsection{A first moment over sixth powers}
We now sum over all orbits by separating the sixth-power part.
The factor $\min(q_f,A^{1/6})$ comes from the local Fourier
coefficients in Section~\ref{sec:highnative}.

\begin{corollary}\label{cor:density}
Write $u=vf^6$ with $(v)$ sixth-power-free. For $4/3\le R_0\le5/3$
put $T_0=Z^{1/R_0}$. Then
\begin{equation}\label{eq:denlong}
 \sum_{[u]:\,q_u\ll T_0}
 \sup_{1\le A\le Z}\min(q_f,A^{1/6})\mathcal B_v(Z/A)
 \al T_0^{1+s(R_0)},\qquad
 s(R_0)=\frac54\left(\sqrt{R_0}-\frac2{\sqrt3}\right)^2 .
\end{equation}
In particular,
\[
 s(187/120)=347/96-(5/6)\sqrt{187/10}<11/1000<1/80 .
\]
\end{corollary}
\begin{proof}
Take $v\sim T$, $f\sim F$, so $TF^6\ll T_0$.
For $T<Z^{1/100}$ use $\mathcal B_v(Z/A)\ll\sqrt{Z/A}$ and
$\min(q_f,A^{1/6})A^{-1/2}\le1$. The contribution is
\[
 \ll FT\sqrt Z\ll T_0^{1/6}T^{5/6} Z^{1/2}
     \le T_0^{1/6} Z^{1/2+1/120}.
\]
Here
\[
 1+s(R_0)-1/6-61R_0/120=5/2+89R_0/120-5\sqrt{R_0/3}
  \ge269/72-5\sqrt5/3>0
\]
by monotonicity on $[4/3,5/3]$.
For $T\ge Z^{1/100}$ apply Theorem~\ref{thm:density}. Write
$d=d(\delta)$. On the class $\mathcal V_\delta$ we obtain, up
to arbitrarily small powers of $Z$,
\[
 \begin{aligned}
 F^2 T^{1-d} Z^{\delta/2}
 &\ll T_0^{1-d} Z^{\delta/2} &&(\delta\le1/3),\\
 F T^{1-d} Z^{\delta/2}
 &\ll (T_0^{1-d}+T_0^{1/6}) Z^{\delta/2}
 &&(\delta\ge1/3).
 \end{aligned}
\]
The first line uses $d\le2/3$, the second $A^{1/6-\delta/2}\le1$,
and both use $TF^6\ll T_0$. Since $1/6+R_0/2\le1$, we have
$T_0^{1/6}Z^{\delta/2}\le T_0$.

It remains to maximize $R_0\delta/2-d(\delta)$. For $0\le\delta\le5/6$,
\[
 \frac{d}{d\delta}\bigl(R_0\delta/2-d(\delta)\bigr)
 =\frac{R_0}2-\frac{150}{(15-6\delta)^2}.
\]
The derivative decreases strictly from a nonnegative value to
a negative one. For $5/6\le\delta\le1$ the slope is $R_0/2-1<0$.
Thus
\[
 \max_{0\le\delta\le1}\left(R_0\delta/2-d(\delta)\right)=s(R_0),
 \qquad \delta_{\rm max}=\tfrac12(5-10/\sqrt{3R_0}).
\]
This proves \eqref{eq:denlong}.
\end{proof}

\section{The two estimates for a sextic residue}\label{sec:twoest}
In this section we reduce nonvanishing to two estimates for the
same sum of sextic Kubota residues and cubic theta coefficients.
One uses the density theorem of Section~\ref{sec:density}, the other
the functional equations of Sections~\ref{sec:rankone}--\ref{sec:atwo}.
We compare them in Section~\ref{sec:prescribed}.

\subsection{Lengths and the initial residue sum}
We introduce the lengths in the two evaluations of the sum.
The orbital summation of Section~\ref{sec:physical} leads to
$U_0$, while the two reflections and the final Poisson summation
in Section~\ref{sec:dual} lead to $U$.

Let $r$ be a real parameter in the interval
\[
 \frac{63}{88}\le r\le\frac{134}{187}.
\]
Put
\begin{equation}\label{eq:twoscale}
 \begin{gathered}
 D=Z^r,\quad M_0=D^{1/2},\quad U_0=M_0Z/D=Z^{h_0},\quad h_0=1-r/2,\\
 C=D^2/Z,\qquad N=C^3/D,\qquad M=(NC)^{1/2},\qquad U=NM/C.
 \end{gathered}
\end{equation}
At $r=134/187$ the lengths are powers of $Z^{1/187}$ with exponents
\[
 \begin{array}{c|rrrrrrr}
 &D&M_0&U_0&C&N&M&U\\ \hline
 \text{exponent}&134&67&120&81&109&95&123 .
 \end{array}
\]
For an exterior generator $a\ne0$, put
\begin{align*}
 g(a,m)&=\sum_{v\bmod m}\chi_m(v)e(av/m),&
 F_a(t)&=\sum_m \frac{g(a,m)}{q_m^{1+t}},&
 \rho(a)&=\operatorname*{Res}_{t=1/6}F_a(t).
\end{align*}
Here $m$ runs over exterior ideals with their prescribed generators
and $\chi_m(v)=\left(\frac{v}{m}\right)_6$. We call $\rho(a)$ the
\emph{sextic Kubota residue}. For the construction of the
metaplectic Eisenstein series see Kubota~\cite{Kubota}.
In the notation of Section~\ref{sec:rankone},
$F_a(t)=\sum_{\beta\in B}Z_{1,\beta}(a,t)$ before completion.

In the normalization of Brubaker and Bump~\cite[(2)--(3), Theorem~1]{BB},
\[
 n=6,\qquad 2s=1+t,\qquad
 \rho(a)=2\operatorname*{Res}_{s=7/12}F_a(2s-1).
\]
Set $\Psi=1$ on the representatives in $B$ and extend by
$\Psi(\epsilon c)=H_S(c,\epsilon)^{-1}\Psi(c)$ for $[\epsilon]\in E$.
Isotropy makes this extension consistent, with weight one on our
generators. For the trivial twist the factor in \eqref{eq:rrweight} is
\[
 A_1(t)=G_0(t)^{r_2}\zeta_K^S(1+6t)
 =G_0(t)^{r_2}\zeta_K(1+6t)\prod_{v\in S_f}(1-q_v^{-1-6t}).
\]
We pair $\rho(a)$ with the cubic theta sum $\Theta_a(I;Z)$ and put
\begin{align}
 \Theta_a(I;Z)&=\sum_c^*\sum_j
 \frac{\gamma_2(c)\vartheta(cj^3)\chi_{cj^3}(a)}
      {\sqrt{q_c}\,q_j}I(q_{cj^3}/Z),\notag\\
 \mathcal P_0(W,I)&=\sum_{[a]}W(q_a/D)q_a^{1/12}\rho(a)
                 \Theta_a(I;Z).\label{eq:unmod}
\end{align}
\paragraph{The cubic and sextic covers.}
In \eqref{eq:unmod} the annular weight is the only restriction on
$a$. The sextic cover gives $\rho(a)$, and the cubic cover gives
the transformation of $\Theta_a(I;Z)$. Both evaluations require
the local coefficients at primes dividing the summation variables.

Replace \eqref{eq:unmod} by the sum with local factors in
\eqref{eq:fullP} and expand $\rho(a)$ by \eqref{eq:rrpulse}.
Each of the two sums has length $M_0$ in
$m$. Orbital summation in $a$ gives
\[
 q_m\asymp M_0,\quad q_{cj^3}\asymp Z
 \quad\Longrightarrow\quad
 \frac{q_{mcj^3}}D\asymp\frac{M_0 Z}D=U_0.
\]
The main term contains $1/L^S(s,\psi)$.

In the other order, transform the theta sum in \eqref{eq:unmod}
by Hu~\cite[Theorem~3.5]{Hu}. For squarefree $(a)$ the length is
$C=D^2/Z$. The local relations for $\rho(a)$ and two reflections
of the double Dirichlet series of type $A_2$ introduce the third
power of the local parameter. The successive lengths are
\[
 N=C^3/D,\qquad M=(NC)^{1/2},\qquad U=NM/C,
\]
where $M$ comes from a second sextic residue and $U$ from ordinary
Poisson summation. This gives a bound for the entire sum.

\paragraph{The choice of the sextic cover.}
At an exterior prime $p$, the characters of the two Gauss sums
in \eqref{eq:unmod} are $\kappa=\chi_p^2$ and $\chi_p$. Their product
$\phi=\chi_p^3$ is quadratic. For coprime squarefree $a,b$ the
reciprocity factor in $\gamma_1(ab)\gamma_2(ab)$ is
$\chi_a(b)^{2(1+2)}=1$. By Section~\ref{sec:sum},
\[
 \gamma_1(a)\gamma_2(a)\vartheta(a)
 =\mu(a)\Lambda(a)G(a)\vartheta(a)=\mu(a)\psi(a).
\]
Keeping the cubic character $\kappa$ in \eqref{eq:unmod} fixed
determines the other character uniquely, since
\[
 \lambda\kappa=\phi
 \quad\Longrightarrow\quad
 \lambda=\phi\bar\kappa=\chi_p,\qquad
 \operatorname{ord}(\lambda)=\operatorname{lcm}(2,3)=6.
\]
Indeed, $\lambda\kappa$ is trivial or cubic for cubic $\lambda$
and has order twelve for quartic $\lambda$. A character of order
twelve cannot replace $\chi_p$ with $\kappa$ fixed either.

For $\eta$ of order twelve with $\eta^2=\chi_p$,
\[
 (\eta^2,\eta^4)=(\chi_p,\kappa),\qquad
 \eta\eta^5=\phi,\quad\operatorname{ord}(\eta^5)=12 .
\]
The cubic theta transformation therefore does not apply to
the second factor of $(\eta,\eta^5)$. This argument concerns only
direct substitution in \eqref{eq:unmod} and leaves other pairings
open.

\subsection{The Mellin criterion}
In Section~\ref{sec:prescribed} the two estimates bound a Mellin
integral containing $1/L^S(s,\psi)$. We show that varying its
test function excludes poles of this reciprocal in the stated
half-plane.

With $s(R_0)$ as in \eqref{eq:denlong}, put
\begin{align*}
 b_+(r)&=\frac43-\frac{2r}3+h_0s(1/h_0)
       =\frac{17}4-\frac{3r}2-5\sqrt{\frac{1-r/2}{3}},\\
 b_-(r)&=\frac{17r}6-\frac76,\qquad
 b(r)=\max\{b_+(r),b_-(r)\}.
\end{align*}
\begin{proposition}\label{prop:twocompare}
Fix $W$ as in Section~\ref{sec:sum}. Suppose that for each test
function $I$ the same quantity $\mathcal P(W,I)$ satisfies
\begin{align}
 \mathcal P(W,I)
 &= c_W D^{11/12}\int_{(2)}
 Z^{s-5/6}\widehat I(s-5/6)
 \frac{\mathcal H_*(s)}{L^S(s,\psi)}\,\frac{ds}{2\pi\ii}
 +O_\ep\big(Z^\ep\sqrt{DU_0}\, U_0^{s(1/h_0)}\big),
 \label{eq:highgoal}\\
 |\mathcal P(W,I)|&\al\sqrt{DU}.\label{eq:lowgoal}
\end{align}
Here $c_W\ne0$ and $\mathcal H_*$ is independent of $Z,I$,
holomorphic, bounded and nonvanishing on $\Re s>5/6$. Then
$L^S(s,\psi)\ne0$ for $\Re s>b(r)$.
\end{proposition}
\begin{proof}
Directly from \eqref{eq:twoscale},
\[
 \sqrt{DU_0}\,U_0^{s(1/h_0)}=D^{11/12}Z^{b_+(r)-5/6},
 \qquad \sqrt{DU}=D^{11/12}Z^{b_-(r)-5/6}.
\]

Let $\mathcal I_I(Z)$ denote the integral in \eqref{eq:highgoal}
for $Z>0$. Since $c_W\ne0$, the two estimates imply
$\mathcal I_I(Z)\al Z^{b(r)-5/6}$ for $Z\ge1$.
More generally, for $5/6\le B<1$ we claim
\begin{equation}\label{eq:mellincriterion}
 \bigl(\mathcal I_I(Z)\al Z^{B-5/6}\text{ for every }I\bigr)
 \quad\Longrightarrow\quad L^S(s,\psi)\ne0\quad(\Re s>B).
\end{equation}
Moving the line to the right gives $\mathcal I_I(Z)\ll_{A,I} Z^A$
for $0<Z\le1$ and every $A>0$. We obtain
\[
 \int_0^\infty \mathcal I_I(Z)Z^{5/6-s}\frac{dZ}Z
   =\widehat I(s-5/6)\frac{\mathcal H_*(s)}{L^S(s,\psi)}
                 \qquad(\Re s>B).
\]
Indeed, on a compact subset $D_0$ of $\Re s>B$ take
\[
 0<\ep<\min_{s\in D_0}(\Re s-B),\qquad
 A>\max_{s\in D_0}(\Re s-5/6).
\]
Both tails converge uniformly on $D_0$. Fourier inversion in $\log Z$
gives the identity on $\Re s=2$, and meromorphic continuation
extends it to $\Re s>B$.

If $L^S(s_0,\psi)=0$ with $\Re s_0>B$, choose
\[
 I(x)=x^{5/6-s_0}W(x),\qquad
 \widehat I(s_0-5/6)=\widehat W(0)>0 .
\]
Since $\mathcal H_*(s_0)\ne0$, the right side has a pole at $s_0$,
contrary to holomorphy of the integral. Apply
\eqref{eq:mellincriterion} with $B=b(r)$.
\end{proof}

\subsection{The optimal common exponent}
We determine the scale at which the two bounds of
Proposition~\ref{prop:twocompare} agree. This gives the first
exponent used in Section~\ref{sec:prescribed}.

At $r=134/187$, \eqref{eq:denlong} gives
\[
 b_+(r)< b_-(r)=19/22.
\]
On $63/88\le r\le134/187$ we have
\[
 b_+'(r)=-\frac32+\frac{5}{4\sqrt{3(1-r/2)}}<0,
 \qquad b_-'(r)=\frac{17}6>0 .
\]
Since $65-52r>0$ on this interval,
\[
 \begin{aligned}
 b_+(r)=b_-(r)
 &\iff 65-52r=60\sqrt{(1-r/2)/3}\\
 &\iff 2704r^2-6160r+3025=0.
 \end{aligned}
\]
Only the smaller root lies in the interval. It gives
\begin{equation}\label{eq:contact}
 r_*=\frac{770-165\sqrt3}{676},\qquad
 b_*=\frac{2786-935\sqrt3}{1352}
     =0.86281989269\ldots .
\end{equation}
Thus $\min_r\max\{b_+(r),b_-(r)\}=b_*$. To obtain the zero-free
half-plane, we need both \eqref{eq:highgoal} and \eqref{eq:lowgoal}
for the same arithmetic sum at $r=r_*$.

\subsection{Sharpness for the separate moment bounds}
We determine the best exponent implied by the separate moments
and length conditions of Section~\ref{sec:density}, without using
identities between the ordinary and inverse polynomials.

Fix $T>1$ and $0\le\delta\le1$. On a finite index set $\mathcal V$
let $A_i(x),B_i(y)\ge0$ for $x,y\ge0$, with
\begin{align*}
 A_i(x)&\le T^{x\delta/2},&
 \sum_i A_i(x)^2&\le T^{e(x)},\qquad
 e(x)=1+\tfrac56(x-1)_+,\\
 B_i(y)&\le T^{y\delta/2},&
 \sum_i B_i(y)^4&\le T .
\end{align*}
Suppose that for every $b>0$ there exist $x,y$ with
\[
 0\le x\le b,\qquad y\ge0,\qquad x+y\ge b,\qquad
 A_i(x)B_i(y)=T^{(x+y)\delta/2}\quad(i\in\mathcal V).
\]
These conditions describe the exponents on a single dyadic
rectangle, up to factors $T^{o(1)}$. The upper bound uses only
one cutoff, so the dyadic subdivision in Section~\ref{sec:density}
leaves the exponent unchanged.

\begin{proposition}\label{prop:optimal}
For $4/3\le R\le5/3$ the supremum over these data satisfies
\[
 \sup_{\delta,\mathcal V,A,B}\sum_{i\in\mathcal V} A_i(R)
 \asymp T^{1+s(R)} .
\]
With the second estimate \eqref{eq:lowgoal} fixed, the least
exponent in the resulting comparison is $b_*$, attained only at
$r=r_*$. The same optimum holds if we also impose the numerical
mixed bounds of Corollary~\ref{cor:sfmarked},
\[
 \sum_i A_i(x)^2 C_i(y)^2
 \le T^{1+\frac56\max\{0,x+2y-1,(2x+8y)/3-1\}},
 \qquad C=A,B .
\]
\end{proposition}
\begin{proof}
At a common pair $(x,y)$ the two pointwise bounds are equalities.
Taking $b=\min\{5/(5-2\delta),3/2\}$ as in
Theorem~\ref{thm:density}, we obtain
\[
 \#\mathcal V\le T^{\min\{e(x)-x\delta,\,1-2y\delta\}}
 \le T^{1-d(\delta)}.
\]
Consequently, by Corollary~\ref{cor:density},
\[
 \sum_{i\in\mathcal V} A_i(R)
 \le T^{1+R\delta/2-d(\delta)}\le T^{1+s(R)}.
\]

Conversely, put $m=\sqrt{R/12}$, $\delta=5/2-5/(6m)$ and
$D_1=d(\delta)$. Then
\[
 2m\le1\le3m\le R,\qquad
 D_1=2m\delta=3m\delta-\tfrac56(3m-1).
\]
On $\lfloor T^{1-D_1}\rfloor$ indices take
\[
 A_i(x)=T^{x\delta/2}\one_{\{x/m\in\{0,1,2\}\cup[3,\infty)\}},
 \qquad B_i(y)=T^{y\delta/2}\one_{\{y/m\in\{0,1\}\}} .
\]
On these supports $2y\delta\le D_1$ and
\[
 x\delta-\tfrac56(x-1)_+\le
 \begin{cases}
 2m\delta,&x\le2m,\\
 3m\delta-\tfrac56(3m-1),&x\ge3m
 \end{cases}
 \quad =D_1,
\]
since $\delta\le5/6$. For every $b>0$ take
$x=m\lfloor b/m\rfloor$, $y=m$.

For the mixed bound put $a=x/m$, $t=y/m$. Since
$m\delta=5(3m-1)/6$, it suffices to prove
\[
 (3m-1)(a+t-2)\le\max\{0,m(a+2t)-1\}.
\]
This holds for $a+t\le2$. Otherwise, on the indicated supports
the difference between the second entry and the left side is
\[
 (1-2m)(a-3)+(1-m)t\ge
 \begin{cases}
 0,&t=0,\ a\ge3,\\
 3m-1,&a,t\ge1,\\
 4m-1,&a=0,\ t>2.
 \end{cases}
\]
All three bounds are nonnegative. Since the functions are the
same for every $i$ and the upper bounds are nondecreasing in the
lengths, the estimates hold also for suprema over shorter lengths.
As $R\ge3m$, we obtain
\[
 \sum_i A_i(R)\asymp T^{1-D_1+R\delta/2}=T^{1+s(R)} .
\]

With $R=1/h_0$ and $T=U_0$, the choice $f=1$, $A=1$ in
\eqref{eq:denlong} already permits this exponent.
Fixing $\delta_*=\tfrac12(5-10\sqrt{h_*/3})$, $h_*=1-r_*/2$,
in the maximum gives
\begin{align*}
 b_+(r)&\ge \tfrac43-\tfrac{2r}3+\tfrac{\delta_*}2-h_0d(\delta_*)
       =b_*+\big(\tfrac23-\tfrac12d(\delta_*)\big)(r_*-r),\\
 b_-(r)&=b_*+\tfrac{17}6(r-r_*).
\end{align*}
Since $0\le d(\delta_*)\le1$, both coefficients of the differences
are positive. Hence $r_*$ is the unique minimizer, with minimum
$b_*$, even on $1/2\le r\le4/5$, corresponding to $4/3\le R\le5/3$.
\end{proof}

We use the arithmetic estimates only for $63/88\le r\le134/187$.
The functions $A_i,B_i$ above need not arise from Hecke characters.
In Sections~\ref{sec:strictintro}--\ref{sec:strictproof} the
relation between the ordinary and inverse sums leads to a stronger
estimate.

\part{The sextic functional equation and the two-variable series}\label{part:equations}
\section{The sextic Dirichlet series with a Hecke character}\label{sec:rankone}

We follow Kubota~\cite{Kubota} in realizing the series of Gauss sums
as Fourier coefficients of an Eisenstein series. We prove the
functional equation for a unitary Hecke twist and retain the
individual sixth-power classes for the residues in
Section~\ref{sec:reslocal} and the two reflections in
Section~\ref{sec:atwo}.

We use the sextic cover of Brubaker and Bump~\cite[\S\S2--5]{BB},
with $2s=1+u$ in their notation. References to \cite{BB} follow
the preprint of March 8, 2006. Their Theorem~1 treats the spherical
case. For a general character at infinity we continue the Eisenstein
series in the required compact types, compute the scattering matrix
at $S$ and obtain bounds uniform in the Fourier index $a$.

\subsection{Conventions and the functional equation}

We specify the local pairings and measures in the notation of
Section~\ref{sec:not}. The choice of generators determines the
unit factors in the functional equation and in the residue formulas
of Section~\ref{sec:reslocal}.

Let $e=\prod_{v\in S}e_v$ be the standard trace character and take
self-dual additive measures. We include in $S$ all primes ramified
over $\mathbb Q$. By \cite[Proposition~3.1(i)--(iii) and (3.4)]{Hu},
the diagonal lattice $R\subset K_S=\prod_{v\in S}K_v$ is self-dual
of covolume one. We have
\[
 V_S=K_S^\times/(K_S^\times)^6=E\times B,\qquad
 E=[R^\times],\qquad H_S(x,y)=\prod_{v\in S}(x_v,y_v)_{6,v}.
\]
Here $[\,\cdot\,]$ denotes the class in $V_S$. The pairing $H_S$
is alternating, with complementary maximal isotropic subgroups
$E,B$. We use the conventions
\[
 \chi_m(\upsilon)=H_S(\upsilon,m)^{-1}\quad(\upsilon\in R^\times),
 \qquad (x,p)_{6,p}=\chi_p(x)\quad(x\in\mathcal O_p^\times)
\]
at every exterior prime $p$. Unless otherwise specified, we use
the generator of each exterior ideal whose class lies in $B$,
unique modulo $\Gamma=(R^\times)^6$.

For $0\ne a\in R$ write $q_a=|a|_S=\N(aR)$ and put
\[
 g(a,m)=\sum_{v\bmod m}^{\times}\chi_m(v)e(av/m),\qquad
 Z_{\nu,\beta}(a,u)=\sum_{[m]=\beta}
      \frac{\nu(m)g(a,m)}{q_m^{1+u}},\qquad \beta\in B .
\]
The second sum is over exterior ideals $mR$ with $\nu(m)=\nu(mR)$.
Each summand is invariant under multiplication of either $a$ or $m$
by an element of $\Gamma$. For $\upsilon\in R^\times$,
\begin{equation}\label{eq:rrshift}
 Z_{\nu,\beta}(\upsilon a,u)=H_S(\upsilon,\beta)Z_{\nu,\beta}(a,u).
\end{equation}
Indeed, the substitution $v\mapsto\upsilon^{-1}v$ multiplies the
Gauss sum by $\bar\chi_m(\upsilon)$. At an exterior prime put
\[
 \gamma_j(p)=q_p^{-1/2}\sum_{v\bmod p}^{\times}\chi_p(v)^j e(v/p)
 \quad(1\le j\le5),\qquad
 \gamma_j(p)\gamma_{6-j}(p)=1,
\]
where the last identity uses $-1\in\Gamma$.

Let $\nu$ be a fixed unitary Hecke character unramified outside $S$.
We assume that $\nu$ is trivial or has infinite order modulo norm
powers. In the applications $\nu\in\{1,\omega,\bar\omega\}$, with
$\omega$ of infinite order modulo norm powers.
Put $\lambda=\nu_S$, so $\nu(aR)=\lambda(a)^{-1}$ for $a\in K^\times$
and $\lambda(R^\times)=1$. At a complex place set
\[
 \lambda_v(x)=|x|_v^{\ii\tau_v}(x/|x|)^{k_v},\qquad
 |x|_v=|x|^2,\quad z_v=u+\ii\tau_v,\quad \ell_v=|k_v|.
\]
Write $r_2=[K:\mathbb Q]/2$ and define
\begin{equation}\label{eq:rrweight}
 \begin{aligned}
 G_\ell(z)&=(2\pi)^{-5z}\frac{\Gamma(6z+3\ell)}{\Gamma(z+\ell/2)},\\
 A_\nu(u)&=L^S(1+6u,\nu^6)\prod_{v\mid\infty}G_{\ell_v}(z_v),\\
 C_{\nu,\beta}(a,u)&=A_\nu(u) Z_{\nu,\beta}(a,u).
 \end{aligned}
\end{equation}
All finite factors at $S$ are omitted from $L^S$.

\begin{theorem}\label{thm:rankone}
For $0\ne a\in R$ with $[a]\in B$ and $\beta\in B$, the function
$C_{\nu,\beta}(a,u)$ extends holomorphically to $\C$ except for
possible simple poles at $u=\pm1/6$ when $\nu=1$. It satisfies
\begin{equation}\label{eq:rankone}
 C_{\nu,\beta}(a,u)=q_a^{-u}\nu(a)
 \sum_{\beta'\in B}M_{\nu;\beta,\beta'}([a],u)
                  C_{\bar\nu,\beta'}(a,-u).
\end{equation}
The matrix $M_\nu$ is meromorphic in $u$, holomorphic for
$\Re u<1/6$ and bounded there on each closed vertical strip,
together with its derivatives of every fixed order. For $h\in B$,
\begin{equation}\label{eq:oldcov}
 M_{\nu;h\beta,h\beta'}(h^2[a],u)
       =M_{\nu;\beta,\beta'}([a],u).
\end{equation}
For $u=\sigma+\ii t$ with $\sigma$ in a compact interval $J$,
\begin{equation}\label{eq:rrgrowth}
 \left|(u^2-1/36)C_{\nu,\beta}(a,u)\right|
 \ll_{\nu,J,\ep}
 q_a^{\max(0,\,1/4-\sigma/2,\,-\sigma)+\ep}
 (1+|t|)^{A_{\nu,J}}\exp(-5\pi r_2|t|/2).
\end{equation}
We write $c=5\pi r_2/2$ for the exponential decay rate.
By \eqref{eq:rrshift}, the bound and the assertion on poles
hold for all $0\ne a\in R$.
\end{theorem}

\subsection{The sextic cover and the constant terms}\label{ss:constantterms}

The proof of Theorem~\ref{thm:rankone} begins with the Eisenstein
series on the sextic cover. We determine its constant term, keeping
the normalization at $S$ explicit for the local calculation in
Section~\ref{sec:reslocal}.

\begin{proof}
Put
\[
 n(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix},\qquad
 h(t)=\begin{pmatrix}t&0\\0&t^{-1}\end{pmatrix},\qquad
 w=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
For $g$ with lower entries $(c,d)$ put $X(g)=c$ if $c\ne0$
and $X(g)=d$ otherwise, place by place. On $\mathrm{SL}_2(K_S)$
we use the cocycle and splitting of \cite[Theorems~4 and~5]{BB},
\[
 \sigma(g,g')=H_S\left(\frac{X(gg')}{X(g)},
                              \frac{X(gg')}{X(g')}\right),\qquad
 \kappa(\gamma)=
 \begin{cases}\chi_c(d),&c\ne0,\\1,&c=0,\end{cases}
 \qquad \gamma\in\Delta=\mathrm{SL}_2(R).
\]
Thus $\gamma\mapsto(\gamma,\kappa(\gamma))$ is a homomorphism.

To check the sign, write $(\, ,\, )$ for the local symbol. The
elements for which the cocycle identity holds in the last variable
are closed under multiplication. For the generator $n(x)$ use
$X(gn(x))=X(g)$. For the other generator $w$ put
\[
 A=X(gh)X(hw),\qquad B=X(ghw)X(h).
\]
Alternation and bilinearity give
\[
 \frac{\sigma(g,h)\sigma(gh,w)}{\sigma(g,hw)\sigma(h,w)}
        =\big(X(g)/A,B/A\big).
\]
If $c_g=0$, the lower entries of $gh$ are proportional to those
of $h$, so $A=B$. Otherwise
\[
 X(g)=c_g=c_{gh}d_h-d_{gh}c_h .
\]
For $c_{gh}d_h d_{gh}c_h\ne0$ we have $c_g=A-B$,
so the quotient is $(1-B/A,B/A)=1$ by the Steinberg relation.
If one of these entries vanishes, then $c_g=A$ or $c_g=-B$,
again giving one.

For $g\in\mathrm{SL}_2(\mathcal O_p)$ at an exterior prime put
\[
 \kappa_p(g)=
 \begin{cases}
 (d_g,c_g)_{6,p},&0\ne c_g\in p\mathcal O_p,\\
 1,&\text{otherwise}.
 \end{cases}
\]
We claim that
$\kappa_p(gh)=\kappa_p(g)\kappa_p(h)\sigma_p(g,h)^{-1}$.
By elementary elimination it suffices to multiply on the right by
$n(t)$, $t\in\mathcal O_p$, and by $w$. The former fixes $c_g$
and $d_g\bmod c_g$. The latter sends $(c_g,d_g)$ to $(d_g,-c_g)$,
so $\kappa_p(gw)/\kappa_p(g)$ equals $(c_g,d_g)_{6,p}$ if
$c_gd_g\ne0$ and one otherwise. This is $\sigma_p(g,w)^{-1}$.

For $\gamma\in\Delta$ we have
$\prod_{p\notin S}\kappa_p(\gamma)=\kappa(\gamma)$.
The product formula for $\sigma$ therefore gives the splitting
over $S$.

We lift the indicated elements by $g\mapsto(g,1)$ and let the
central kernel $\mu_6$ act through the given embedding. For
$\Omega=R^\times(K_S^\times)^6$ consider smooth genuine sections
satisfying
\[
 f_u(h(t)n(y)g)=|t|_S^{1+u}\lambda(t) f_u(g),\qquad t\in\Omega .
\]
Isotropy makes this law consistent. At each complex place we fix
the $\mathrm{SU}(2)$-type of highest weight $\ell_v$. At the finite
places we take invariants under a split principal congruence subgroup,
increasing its local depths $N_v>2\ord_v(6)$ as necessary. On this
subgroup both diagonal entries lie in
\[
 1+\p_v^{N_v}\subset K_v^{\times6}
\]
by Hensel's lemma. Hence the splitting factor in
\cite[Lemma~5, (14)]{BB} is one.

We also verify the splitting directly. Let $c_1,c_2,c_{12}$
be the lower left entries of the two matrices and their product.
If $c_1c_2c_{12}\ne0$, put $z=d_1c_2/(c_1a_2)$. As $a_2,d_1$ are
sixth powers, the local cocycle reduces to
\[
 (1+z,1+z^{-1})_{6,v}=(1+z,z)_{6,v}^{-1}=1
\]
by the Steinberg relation and $-1\in K_v^{\times6}$. If
$c_1c_2=0$ one argument is a sixth power. If $c_{12}=0$ with
$c_1c_2\ne0$, the two arguments agree modulo sixth powers.

For every $g$ the canonical lifts satisfy
\[
 (g,1)^{-1}(n(x),1)(g,1)=(g^{-1}n(x)g,1).
\]
Indeed $\sigma(g^{-1},n(x))=1$. At a place where $cx\ne0$,
the remaining symbol is $(cx,-cx)_{6,v}=1$, and for $cx=0$
the identity follows by alternation. Conjugation by $w$ gives
the same assertion for the lower unipotent subgroup. Both
conjugates therefore lie in the split level for sufficiently small
parameters, uniformly for $g$ in compact sets.

At a finite place take the split principal congruence subgroups
$K_N$ of sufficiently large depth as a neighborhood basis of the
identity in the cover. For fixed $g,N$ the preceding calculation
gives $m\ge N$ such that conjugation by a lift of $g$ sends both
unipotent subgroups of depth $m$ into $K_N$. Together they generate
a subgroup containing $K_{2m}$. Indeed, for $x,y\in\p_v^m$ and
$t=1+xy$,
\[
 h(t)=n(x)\bar n(y)n(-x/t)\bar n(-yt)
\]
in the split $K_m$, with $\bar n$ lower unipotent. This gives
every $t\in1+\p_v^{2m}$, and elimination at the upper left entry
gives the containment. Thus conjugation is continuous and the
projection is a local homeomorphism. In particular the inverse
image of the open Bruhat cell is dense.

By Iwasawa decomposition, a section is determined on one translate
of the compact subgroup for each class in the finite quotient
$\Omega\backslash K_S^\times$. We first take holomorphic families
with these coordinates fixed apart from the inducing powers.
Meromorphic linear combinations then give the general case.

Let $\Delta_\infty$ be the upper triangular subgroup of $\Delta$.
For $\Re u>1$ put
\[
 \mathcal E_\nu(g,u,f)=
    \sum_{\gamma\in\Delta_\infty\backslash\Delta}
                   \kappa(\gamma) f_u((\gamma,1)g),\qquad
 I_\nu(u)f(g)=\int_{K_S} f_u(wn(x)g)\,dx .
\]
The sum is well defined since $\lambda|_{R^\times}=1$.
We prove absolute convergence below. The integral converges for
$\Re u>0$, and $x\mapsto t^2x$ gives the reflected inducing
parameters $\lambda^{-1},-u$. Unfolding as in the spherical
calculation of \cite[Proposition~9]{BB} gives
\begin{equation}\label{eq:rrct}
 \begin{aligned}
 \int_{K_S/R}\mathcal E_\nu(n(x)g,u,f)\,dx
    &=f_u(g)+\mathcal T_\nu(u)f(g),\\
 \mathcal T_\nu(u)&=
   \frac{L^S(6u,\nu^6)}{L^S(1+6u,\nu^6)} I_\nu(u).
 \end{aligned}
\end{equation}

Indeed, if $(c,d)$ is primitive, $c\ne0$ and $ad-bc=1$, then
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
   =n(a/c)h(c^{-1})wn(d/c).
\]
The lifts multiply without a central factor since the first
argument of the cocycle for $h(c^{-1}),w$ is one and both unipotent
multiplications contribute one. Fix $c$ modulo $R^\times$.
Writing $d=d_0+cr$ unfolds the translates by $r\in R$ with weight
$\chi_c(d_0)$. By character orthogonality
\[
 \sum_{d_0\bmod c}^{\times}\chi_c(d_0)=
 \begin{cases}
 \#(R/cR)^\times,&cR=l^6R,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Taking $c=l^6$ in the first case gives the factor
\[
 \sum_l\frac{\nu(l)^6\,\#(R/l^6R)^\times}{q_l^{6(1+u)}}
     =\frac{L^S(6u,\nu^6)}{L^S(1+6u,\nu^6)}
\]
in \eqref{eq:rrct}.

At a finite place the integral over bounded $x$ gives a finite
sum of norm powers on each of the compact sets above.
For large $|x|_v$ use
\[
 wn(x)=n(-1/x)h(1/x)
                \begin{pmatrix}1&0\\1/x&1\end{pmatrix}.
\]
After conjugation by the compact argument, the last factor lies
in the level. Its cocycle factor is $(1/x,x)_v=1$.
Thus the integrand is $|x|_v^{-1-u}\lambda_v(x)^{-1}$ times a
function of the local sixth-power class and the other coordinates.

Let $I_j$ be the integral over $\ord_v x=j$, for $j$ sufficiently
negative. Invariance of the class under multiplication by sixth
powers of units gives
\[
 I_j=0\ \text{if }\lambda_v^6\text{ is ramified},\qquad
 I_{j-6}=\lambda_v(\pi_v)^6q_v^{-6u}I_j .
\]
It follows that $\prod_{v\in S_f}L_v(6u,\lambda_v^6)^{-1}$
reduces the finite part of $I_\nu$ to a finite sum of norm powers,
also with simultaneous conditions on the local sixth-power classes.

At a complex place write the Iwasawa factors as
$n(x)h(\sqrt y)k$, with lower entries $c_k,d_k$ of $k$.
For $k_v\le0$ take the vector $y^{1+z_v}c_k^{\ell_v}$, and
for $k_v>0$ conjugate only the monomial. The reflected torus
weight has multiplicity one in this type and the right diagonal
weight is unchanged. The image is therefore proportional to
$y^{1-z_v}\bar d_k^{\ell_v}$ or $y^{1-z_v}d_k^{\ell_v}$,
respectively. Evaluation at the identity gives the scalar
\begin{equation}\label{eq:rrarch}
 \int_{\C}(1+|x|^2)^{-1-z_v-\ell_v/2}\,2\,d\Re x\,d\Im x
             =\frac{2\pi}{z_v+\ell_v/2}.
\end{equation}
Right translations by the compact group span the type.

Multiply \eqref{eq:rrct} by $L^S(1+6u,\nu^6)$. If $\nu\ne1$,
the hypothesis on $\nu$ excludes
$\nu^6=\N^{\ii t}$ since this would give
$(\nu\N^{-\ii t/6})^6=1$. The completed Hecke function of
$\nu^6$ is therefore entire by
\cite[Theorem~4.4.1 and \S4.5]{TateThesis}.

In the outgoing term, writing $L^S(6u,\nu^6)$ in terms of the
completion cancels the finite denominators just computed. At infinity,
$1/\Gamma(6z_v+3\ell_v)$ cancels the pole of \eqref{eq:rrarch}.
Thus both scaled terms are entire for $\nu\ne1$. For $\nu=1$
the two simple poles of the completed Dedekind zeta function allow
at most simple poles at $0,1/6$ in $\Re u\ge0$.

\subsection{Continuation by the truncated resolvent}

We subtract the constant term \eqref{eq:rrct} high in each cusp.
The resolvent on the subspace of functions with zero constant term
there gives meromorphic continuation. Green's identity then controls
the poles and yields the functional equation used in
Section~\ref{ss:whit}.

The compact types and $\tau_v$ may vary with $v$, subject to
$\lambda(R^\times)=1$. Additive approximation and generation by
upper and lower unipotent matrices give
\[
 \overline R=\prod_{v\in S_f}K_v,\qquad
 \overline\Delta=\prod_{v\in S_f}\mathrm{SL}_2(K_v)
\]
in the respective finite products. We may therefore take the finite
argument to be the identity modulo the level, retaining the central
character. For a level inside
$\prod_{v\in S_f}\mathrm{SL}_2(\mathcal O_v)$ the group acting at
infinity is a finite-index subgroup of $\mathrm{SL}_2(\mathcal O_K)$,
with a unitary multiplier.

Choose an integral representative $\mathfrak a$ of each ideal
class. Every nonzero pair $(c,d)\in K^2$ can be scaled to generate
one of these ideals. For such a pair,
\[
 c\mathfrak a^{-1}+d\mathfrak a^{-1}=\mathcal O_K
 \quad\Longrightarrow\quad
 \begin{pmatrix}a&b\\c&d\end{pmatrix}\in\mathrm{SL}_2(K)
 \quad\text{for some }a,b\in\mathfrak a^{-1}.
\]
The inverse of one such matrix times another for the same
$\mathfrak a$ lies in $\mathrm{SL}_2(\mathcal O_K)$.
Thus the pairs generating $\mathfrak a$ form one orbit.

For $g$ at infinity, Minkowski's theorem applied to
$\mathcal O_K^2g$ gives a nonzero integral pair with
$\|(c,d)g\|\ll_K1$. Scaling to the chosen ideal increases the
product of the squared local lengths by a factor at most
$\max_{\mathfrak a}\N\mathfrak a$. In the corresponding cusp put
\[
 Y=\prod_{v\mid\infty}y_v,\qquad
 Y^{-1}=\prod_{v\mid\infty}\|(c_v,d_v)g_v\|^2
\]
for the scaled pair. Hence finitely many cusp charts with $Y$
bounded below suffice. For two distinct directions,
\[
 1\le |N_{K/\mathbb Q}(c_1d_2-c_2d_1)|\le (Y_1Y_2)^{-1}.
\]

Translations form a lattice, and reduction by units gives
$y_v\asymp Y^{1/r_2}$. At finite index the same assertions follow
by taking coset representatives and finite-index subgroups of the
translations and units. Hence the high cusps are disjoint modulo
their stabilizers and the complement is compact. Since $R$ is
principal, we may choose cusp representatives in $\Delta$, changing
the heights by fixed factors and the finite arguments by fixed
matrices. After reduction by units, the radial measure is a constant
multiple of $Y^{-2}dY/Y$.

For a finite argument $g_f$ choose a compact open additive
subgroup $J_f$ so small that $g_f^{-1}n(J_f)g_f$ lies in the
level with the prescribed splitting. If $\mathcal A$ is a
fundamental domain for $K_\infty/(R\cap J_f)$, additive
approximation makes $\mathcal A\times J_f$ a fundamental domain
for $K_S/R$. Thus \eqref{eq:rrct} gives the normalized translation
average in each cusp, up to the fixed multiplier of the lift.

If $R\cap J_f$ has finite index in the translation lattice, the
average on the corresponding finite cover equals the original
normalized average for trivial translation multiplier and vanishes
by orthogonality otherwise.

For absolute convergence choose representatives of primitive
pairs $(c,d)$ modulo $R^\times$ with $\min(v(c),v(d))$ bounded
at each $v\in S_f$. This is possible since the valuation image
of $R^\times$ has finite index in $\Z^{S_f}$ by finiteness of
the class group. Both entries then lie in a fixed fractional lattice.

For $c\ne0$, use ordinary units to balance the $|c_v|$ at infinity.
With $\sigma=\Re u>1$, each summand and its first right derivatives
are bounded by a constant times
\[
 H_{c,d}=Y^{1+\sigma}\prod_{v\mid\infty}
 (|c_vx_v+d_v|^2+|c_v y_v|^2)^{-1-\sigma}.
\]
The implied constant is locally uniform for $\Re u>1$.
Set $R_v=|c_v y_v|\gg1$. For $j_v\ge0$ the lattice bound is
\[
 \#\{d:|c_vx_v+d_v|\le2^{j_v}R_v\ \text{for all }v\mid\infty\}
       \ll\prod_{v\mid\infty}2^{2j_v}R_v^2 .
\]
Summing over the dyadic boxes gives, for fixed $c$,
\[
 \sum_d H_{c,d}\ll Y^{1+\sigma}\prod_{v\mid\infty}R_v^{-2\sigma}
      \sum_{\mathbf j\ge0}2^{-2\sigma\sum_vj_v}
 \ll Y^{1-\sigma}|N_{K/\mathbb Q}c|^{-\sigma}.
\]
Balanced representatives of $c$ modulo ordinary units have bounded
multiplicity by the unit lattice. Clearing the fixed fractional
denominator gives $O_{u,f,g_f}(Y^{1-\sigma}\zeta_K(\sigma))$ for
the sum over $c\ne0$. This proves absolute convergence on compacta
and the asserted decay in every cusp.

Let $\mathcal D=-\sum_{X\in\mathcal B}X^2$ act by right
differentiation at infinity. Here $\mathcal B$ is a
Cartan-orthonormal basis for the invariant form
$2\Re\operatorname{tr}(XY)$ at each complex place. This nonnegative
elliptic operator is minus the real Casimir plus twice the positive
compact Casimir. Its eigenvalue on our sections is
\begin{equation}\label{eq:rreigen}
              \lambda_0(u)=c_0-\sum_{v\mid\infty}z_v^2,
                 \qquad c_0\in\mathbb R.
\end{equation}
Indeed with $H=\operatorname{diag}(1,-1)$ and $X,Y_1$
the upper and lower elementary matrices in the Lie algebra,
the real Casimir at one place is
\[
 \tfrac14(H^2-(\ii H)^2)
 +\tfrac12\big(XY_1+Y_1X-(\ii X)(\ii Y_1)-(\ii Y_1)(\ii X)\big).
\]
At the identity $H,\ii H$ act by $2(1+z_v),\ii k_v$ on the
inducing character. Commuting $X,\ii X$ to the left and using
invariance under $n(x)$ gives the scalar
\[
 (1+z_v)^2+k_v^2/4-2(1+z_v)=z_v^2+k_v^2/4-1 .
\]
Centrality gives this scalar everywhere. The compact Casimir is
constant on the chosen type, proving \eqref{eq:rreigen}. Replacing
$(z_v,k_v)$ by $(-z_v,-k_v)$ leaves the eigenvalue unchanged.

Fix $T$ sufficiently large in every cusp. In the $L^2$ space of
the chosen compact types let $\mathcal H_T$ be the closed subspace
of functions with zero translation average above $T$, and let
$\Pi_T$ be its orthogonal projection. The nonnegative energy form
on $\mathcal V_T=\mathcal H_T\cap H^1$ is closed.

For density in $\mathcal H_T$, first truncate in height. Approximate
the constant part below $T$ by smooth functions supported below $T$.
In the cusp charts subtract the translation average from smooth
approximations to the nonconstant part. Height cutoffs and translation
averages commute with the right compact action.

For $U>T$ the Poincar\'e inequality on the translation tori gives
\[
 \int_{Y>U}|F|^2\ll U^{-2/r_2}\|F\|_{H^1}^2 .
\]
Indeed the right derivatives control $y_v$ times both real translation
derivatives at $v$, up to compact rotations, and the lattice is fixed
in balanced coordinates. Together with local Rellich compactness
\cite[\S5.7, Theorem~1]{Evans}, this proves that
$\mathcal V_T\hookrightarrow\mathcal H_T$ is compact.

To construct the associated operator $\mathcal D_T$, write
\[
 Q(F,G)=\sum_{X\in\mathcal B}\langle XF,XG\rangle,\qquad
 \|F\|_{\mathcal V_T}^2=\|F\|_2^2+Q(F,F).
\]
By Riesz representation, for each $g\in\mathcal H_T$ there is
a unique $Jg\in\mathcal V_T$ such that
\[
 \langle Jg,F\rangle+Q(Jg,F)=\langle g,F\rangle
                 \qquad(F\in\mathcal V_T).
\]
On $\mathcal H_T$, $J$ is compact, positive, self-adjoint and
injective by density. Thus $\mathcal D_T=J^{-1}-1$ on
$\operatorname{im}J$ is self-adjoint with compact resolvent.

In each cusp multiply the constant term \eqref{eq:rrct} by a smooth
function of height equal to one above $T$ and zero below a slightly
smaller height. Let $C(u)$ be the sum over the cusps. By the cusp
estimate,
\[
 R(u)=\mathcal E_\nu(u,f)-C(u)\in\mathcal V_T\qquad(\Re u>1).
\]
Both terms of \eqref{eq:rrct} satisfy the eigenvalue equation.
Hence $(\mathcal D-\lambda_0(u))C(u)$ has compact support where
the cutoffs vary.

Cutoffs in $\log Y$ with uniformly bounded first derivatives
preserve the average condition and approximate each member of
$\mathcal V_T$ in its form norm. By smooth approximation, the
original weak equation holds for compactly supported $H^1$ test
functions without any condition on their averages. Testing the
equation for $R$ on $\mathcal V_T$ therefore gives, off the spectrum,
\begin{equation}\label{eq:rrresolvent}
 R(u)=-(\mathcal D_T-\lambda_0(u))^{-1}
                  \Pi_T(\mathcal D-\lambda_0(u))C(u).
\end{equation}
The spectral theorem continues $R$ meromorphically with values
in $\mathcal V_T$. Thus $R+C$ has the prescribed constant terms.
Its weak eigenvalue equation against each smooth compactly supported
function continues meromorphically, including across $Y=T$.

In a chart at fixed level take relatively compact $U\Subset U'$.
For $F=R+C$ at a regular parameter, iterate the interior elliptic
estimate \cite[\S6.3.1, Theorem~2]{Evans} on nested charts to get
\[
 \|F\|_{H^{2m}(U)}
 \ll_{m,U,U'} (1+|\lambda_0(u)|)^m\|F\|_{L^2(U')}.
\]
At each step we use $\mathcal DF=\lambda_0(u)F$ on a slightly larger
chart. This proves smoothness, with the same estimates after local
multiplication by a scalar cancelling the poles. For
$2m>1+\dim_{\mathbb R}(U)/2$, Sobolev embedding
\cite[\S5.6.3, Theorem~6]{Evans} gives uniform local $C^1$ bounds
on compact parameter sets.

Averages against smooth approximate identities are holomorphic
after cancellation of the poles by the $L^2_{\rm loc}$ continuation.
They converge locally uniformly to point values. Thus evaluation
and integration over compact translation quotients preserve
meromorphy.

We claim that for any meromorphic scalar $b(u)$,
\[
 b(u)C(u)\text{ regular at }u_0
 \quad\Longrightarrow\quad
 b(u)\mathcal E_\nu(u,f)\text{ regular at }u_0 .
\]
Otherwise the leading polar coefficient $B_0\ne0$ of the latter
belongs to $\mathcal V_T$ and is a global $L^2$ eigenfunction.
Testing its weak equation against height cutoffs of $B_0$ and
passing to the form limit gives
\[
 \lambda_0(u_0)\|B_0\|_2^2=Q(B_0,B_0)\in\mathbb R .
\]
Green's identity now gives
\[
 (\lambda_0(u)-\lambda_0(u_0))
     \langle b(u)\mathcal E_\nu(u,f),B_0\rangle=0 .
\]

Above $T$ only the nonconstant part pairs with $B_0$. To justify
Green's identity take cutoffs in $\log Y$ tending to one. In the
commutator integrals the constant terms vanish by translation
averaging, also after radial differentiation. For a cutoff varying
on $U<Y<2U$ with bounded derivative in $\log Y$, the remaining
integrals are
\[
 \ll \|b(u)R(u)\|_{H^1(Y>U)}\|B_0\|_{H^1(Y>U)}=o(1)
\]
at each regular parameter as $U\to\infty$. Since $\lambda_0$ is
nonconstant, the pairing vanishes identically, contradicting
its leading coefficient $\|B_0\|_2^2$.

Finally put
\[
 D(u)=\mathcal E_\nu(g,u,f)-
       \mathcal E_{\bar\nu}(g,-u,\mathcal T_\nu(u)f).
\]
By \eqref{eq:rrct} its constant term is
$f_u-\mathcal T_{\bar\nu}(-u)\mathcal T_\nu(u)f$.
Only the exponent $u$ remains relative to the unitary normalization.
For $\Re u<0$ these terms and their first derivatives are square
integrable at infinity. Away from poles $D(u)$ is therefore an
$L^2$ eigenfunction.

Pair $D(u)$ with itself using the same cutoffs. The $H^1$ bound
at infinity, now including the constant terms, makes the boundary
integral tend to zero. Taking imaginary parts gives
\[
 \Im\lambda_0(u)\,\|D(u)\|_2^2=0 .
\]
By \eqref{eq:rreigen} the first factor is nonzero on an open set.
Thus $D(u)$ vanishes identically.

\subsection{Whittaker integrals}\label{ss:whit}

We unfold the nonconstant Fourier coefficients of the Eisenstein
series of Section~\ref{ss:constantterms}. By varying the section
in \eqref{eq:rrct} at the finite places we isolate the Dirichlet
series of each class in Theorem~\ref{thm:rankone}.

For $b\in K_S^\times$ set
\[
 F_f(b,x)=|b|_S^{1+u}\lambda(b)f_u(h(b^{-1})wn(x)),\qquad
 W_f^b(a)=\int_{K_S}F_f(b,x)e(-ax)\,dx .
\]
Since the cocycle on $h(d^{-1}),h(b^{-1})$ is $H_S(b,d)$,
\begin{equation}\label{eq:rrclass}
 F_f(db,x)=H_S(d,b)F_f(b,x),\qquad d\in\Omega.
\end{equation}
For $0\ne a\in R$, unfolding as in \eqref{eq:rrct} gives
\begin{equation}\label{eq:rrfourier}
 \int_{K_S/R}\mathcal E_\nu(n(x),u,f)e(-ax)\,dx
       =\sum_{\beta\in B} Z_{\nu,\beta}(a,u) W_f^\beta(a).
\end{equation}
Indeed, translation by $d/c$ contributes $e(ad/c)$, and the
quotient has volume one. Compare \cite[Theorem~7]{BB}.

At the finite places prescribe the locally constant, compactly
supported functions $F_f(\beta,\cdot)$ independently. Extend by
\eqref{eq:rrclass} and the inducing law on the open cell and by zero
elsewhere, as in \cite[Lemma~8]{BB}. To isolate a class $\beta_0$,
choose a compact open additive subgroup $J$ annihilated by $a$ and set
\[
 F_{f,\mathrm{fin}}(\beta,x)=
 \one_{\beta=\beta_0}\,\frac{\one_J(x)}{\operatorname{vol}(J)} .
\]
Its finite Fourier transform at $a$ is the $\beta_0$ coordinate
vector. The level may depend on $a$.

Choose representatives $b$ with archimedean components one.
At the finite places, right multiplication by
$\left(\begin{smallmatrix}A&B_1\\ C&D\end{smallmatrix}\right)$
in a sufficiently deep congruence subgroup changes the lower
entries $(b,bx)$ to $(b',b'x')$, where
\[
 b'=b(A+Cx),\qquad x'=(B_1+Dx)/(A+Cx).
\]
On the given compact support $A+Cx$ is a sixth power of norm
one in the kernel of $\lambda$, and $x'-x$ belongs to a subgroup
of local constancy. The first entry of the cocycle pairing is
$A+Cx$, so its value is one. Applying the same argument to
the inverse matrix proves invariance off the support as well.
This gives a common level for all $u$ at fixed $a$, with
only finitely many norm powers on compact sets.

At a complex place use the vector of \eqref{eq:rrarch}.
Set $z=z_v,\ \ell=\ell_v,\ R_v=|a_v|,\ w_v=z+\ell/2$.
The transform at $a_v$ of $(1+|x|^2)^{-1-w_v}$ is
\[
    2(2\pi)^{1+w_v}
           \frac{R_v^{w_v}K_{w_v}(4\pi R_v)}{\Gamma(1+w_v)} .
\]
Indeed the gamma integral and the Fourier transform of the Gaussian
give
\[
 \frac{2\pi}{\Gamma(1+w_v)}
 \int_0^\infty s^{w_v-1}e^{-s-4\pi^2R_v^2/s}\,ds .
\]
Now use \cite[(10.32.10), (10.27.3)]{DLMF}. Our measure
$2\,d\Re x\,d\Im x$ accounts for the factor two here and in
\eqref{eq:rrarch} relative to \cite[Propositions~8 and~9]{BB}.

Right translation by $h(\sqrt y)$ replaces $a_v$ by $ya_v$ and
multiplies the transform by $y^{1-z}$, by rescaling $x$.
In \eqref{eq:rrfourier} these translates evaluate the same Eisenstein
series at different arguments. For fixed $w$,
\[
 K_w(X)\sim \sqrt{\pi/(2X)}\,e^{-X}\qquad(X\to+\infty)
\]
by \cite[(10.40.2)]{DLMF}. Thus at any fixed parameter we can
choose the heights independently so that all Bessel factors are
nonzero. Meromorphic division in \eqref{eq:rrfourier} continues
each $Z_{\nu,\beta}$.

On $\Re u\ge0$ the reciprocal gamma factors are also nonzero.
Hence $L^S(1+6u,\nu^6)Z_{\nu,\beta}(a,u)$ can have only the poles
of the corresponding scaled constant term.

\subsection{The scattering matrix at the omitted places}

We compute the action of the intertwining operator on the
Whittaker integrals \eqref{eq:rrfourier} of Section~\ref{ss:whit}.
Fourier inversion on $V_S$ gives the matrix in \eqref{eq:rankone}
and its covariance under a change of class.

The lower entries of $wn(t)h(b^{-1})wn(x)$ are
$(tb,tbx-b^{-1})$, and the cocycle contributes $H_S(b,t)$.
With the reflected normalization on the left, we obtain
\[
 F_{I_\nu f}(b,x)=|b|_S^{-2u}\lambda(b)^{-2}
   \int_{K_S}|t|_S^{-1-u}\lambda(t)^{-1}H_S(b,t)
                 F_f(bt,x-(tb^2)^{-1})\,dt .
\]
Taking the Fourier transform and putting $v=a/(tb^2)$ gives
\begin{equation}\label{eq:rrkernel}
 W_{I_\nu f}^b(a)=q_a^{-u}\nu(a)
  \int_{K_S}|v|_S^{u-1}\lambda(v)e(-v)H_S(b,a/v)
                      W_f^{a/(bv)}(a)\,dv .
\end{equation}
At the finite places take $0<\Re u<1$ and the compactly supported
locally constant functions on the open cell chosen above.
After substitution the convolution kernels are locally integrable
and tempered. Expand the class indicators in characters. Each term
is the Fourier transform of a homogeneous distribution. At nonzero
frequency the integrals over sufficiently large shells vanish by
additive orthogonality. This proves the local identity, which then
continues meromorphically.

The same Bruhat decomposition and orthogonality give vanishing
on sufficiently large shells for every section of fixed level.
Thus for the reflected section the nonzero Fourier coefficient
agrees with the continuation of its unfolding from the half-plane
of convergence.

At infinity write $e_v(-x)=\exp(\delta_v 2\pi\ii
\operatorname{Tr}_{\C/\mathbb R}x)$ with $\delta_v=\pm1$.
For the reflected vector of \eqref{eq:rrarch} the integrand
apart from the scalar and the additive character is
\[
 \frac{P(x)}{(1+|x|^2)^{1-z+\ell/2}},\qquad
 P(x)=
 \begin{cases}\bar x^\ell,& k_v\le0,\\x^\ell,& k_v>0.\end{cases}
\]
Before multiplication by the intertwining scalar this is
$O(|x|^{-2+2\Re z})$ at infinity. Its transform therefore converges
absolutely for $\Re z<0$. Since the original transform and
\eqref{eq:rrarch} were computed for $\Re z>0$, we compare their
meromorphic continuations.

In the Gaussian integral with exponent $-s|x|^2$ the monomial
contributes $(\delta_v 2\pi\ii/s)^\ell P(\bar a_v)$.
The remaining integral is
\[
 \int_0^\infty s^{-1-w_v}\exp(-s-4\pi^2R_v^2/s)\,ds
 =2(2\pi R_v)^{-w_v}K_{-w_v}(4\pi R_v).
\]
The integral is entire in $w_v$ since $R_v>0$. By
$K_{-w_v}=K_{w_v}$ and \eqref{eq:rrarch}, the ratio of the
reflected transform to the original one is
\[
 |a_v|_v^{-u}\lambda_v(a_v)^{-1}
 (\delta_v\ii)^\ell(2\pi)^{1-2z}
           \frac{\Gamma(z+\ell/2)}{\Gamma(1-z+\ell/2)}.
\]
At height $y$ the reflected and original transforms acquire factors
$y^{1+z}$ and $y^{1-z}$, respectively, with $a_v$ replaced by $ya_v$.
The ratio is unchanged since $y^{2z}|y|_v^{-u}\lambda_v(y)^{-1}=1$.

The Gaussian formula identifies the ratio with
$|a_v|_v^{-u}\lambda_v(a_v)^{-1}\Gamma_v(u,\lambda_v)$, the complex
factor of \eqref{eq:rrkernel}, where
\[
 \Gamma_v(u,\mu)=\int_{K_v}|x|_v^{u-1}\mu(x)e_v(-x)\,dx
\]
is the Fourier multiplier in the sense of
\cite[Theorem~2.4.1 and \S2.5]{TateThesis}, with our Fourier sign.
This verifies the identity directly for the archimedean vectors used
here.

For $[b]=\beta'\in B$ and $[v]=d[a]/(\beta\beta')$
with $d\in E$, the product of the two Hilbert factors in
\eqref{eq:rrkernel} and \eqref{eq:rrclass} is
\[
     H_S(b,a/v)H_S(d^{-1},\beta)=H_S(d,\beta'/\beta).
\]
Write $H_c(v)=H_S(c,v)$. By finite Fourier inversion the
coefficient of $W_f^\beta(a)$ in \eqref{eq:rrkernel},
apart from $q_a^{-u}\nu(a)$, is
\[
 \frac{1}{|E|}
 \sum_{c\in(\beta/\beta')E}
 H_S(c,[a]/(\beta\beta'))^{-1}
                   \prod_{v\in S}\Gamma_v(u,\lambda_v H_{c,v}).
\]
Indeed the class indicator contributes the inverse phase
$H_S(c,d[a]/(\beta\beta'))^{-1}$, and
\[
 \frac1{|V_S|}\sum_{d\in E} H_S(d,\beta'/\beta)H_S(c,d)^{-1}
 =\frac1{|E|}\one_{c\beta'/\beta\in E},
\]
since $E^\perp=E$ and $|V_S|=|E|^2$.

In this Fourier convention the Hecke functional equation
\cite[Theorem~4.4.1 and \S4.5]{TateThesis} reads
\[
 L^S(6u,\nu^6)=L^S(1-6u,\bar\nu^6)
                  \prod_{v\in S}\Gamma_v(6u,\lambda_v^6)^{-1}.
\]
To see this, set $s=6u$, $\xi=\nu^6$ and
\[
 \widehat\Phi(y)=\int\Phi(x)e_v(-xy)\,dx,\qquad
 Z_v(\Phi,s,\xi_v)=\int\Phi(x)\xi_v(x)|x|_v^s\,d^\times x .
\]
The homogeneous Fourier transform gives
\[
 Z_v(\widehat\Phi,s,\xi_v)
       =\Gamma_v(s,\xi_v)Z_v(\Phi,1-s,\bar\xi_v).
\]
Here $\xi_v(-1)=1$. Choose a pure tensor $\Phi$ whose factors
outside $S$ are self-dual, with
\[
 \Phi_v=\one_{\mathcal O_v},\qquad
 \operatorname{vol}^{\times}(\mathcal O_v^\times)=1\qquad(v\notin S).
\]
At $S$ choose local zeta integrals nonzero as meromorphic functions.
Factor the two global integrals in their respective half-planes of
absolute convergence and continue by
\cite[Theorem~4.4.1 and \S4.5]{TateThesis}. Cancelling the local
integrals gives the displayed product. At a complex place the gamma
recurrence yields
\[
 \frac{\Gamma_v(u,\lambda_v)}{\Gamma_v(6u,\lambda_v^6)}
   =6(\delta_v\ii)^{-5\ell_v}
                 \frac{G_{\ell_v}(-z_v)}{G_{\ell_v}(z_v)} .
\]

Take the Fourier coefficient of index $a$ in the functional
equation of the Eisenstein series. Integration over the compact
additive quotient preserves meromorphy by the local estimates above.
Unfold the two sides for $\Re u>1$ and $\Re u<-1$, respectively,
and continue \eqref{eq:rrfourier} from each half-plane. The common
Bessel factors cancel as nonzero meromorphic functions. This proves
\eqref{eq:rankone} with
\begin{equation}\label{eq:rrmatrix}
 M_{\nu;\beta,\beta'}([a],u)=
 \frac{\prod_{v\mid\infty}6(\delta_v\ii)^{-5\ell_v}}{|E|}
 \sum_{c\in(\beta/\beta')E}H_S(c,[a]/(\beta\beta'))^{-1}
 \prod_{v\in S_f}
   \frac{\Gamma_v(u,\lambda_v H_{c,v})}{\Gamma_v(6u,\lambda_v^6)} .
\end{equation}
Both $\beta/\beta'$ and $[a]/(\beta\beta')$ are invariant under
$(\beta,\beta',[a])\mapsto(h\beta,h\beta',h^2[a])$, proving
\eqref{eq:oldcov}.

At a finite place write $\pi^{-d}\mathcal O_v$ for the
annihilator of $\mathcal O_v$, $q=q_v$,
$\mu=\lambda_v H_{c,v}$, $t_v=\mu(\pi)q^{-u}$ and $f$ for
the conductor exponent of $\mu$. Summing over shells gives
\[
 \Gamma_v(u,\mu)=
 \begin{cases}
 q^{-d/2}t_v^{-d}(1-q^{-1}t_v^{-1})/(1-t_v),& f=0,\\
 q^{-(d+f)/2}t_v^{-d-f}\epsilon_v(\mu),& f>0 ,
 \end{cases}
 \qquad |\epsilon_v(\mu)|=1 .
\]
For $f>0$ only the shell of valuation $-d-f$ contributes the
primitive Gauss sum. Since $\mu^6=\lambda_v^6$, the quotient in
\eqref{eq:rrmatrix} is a monomial if $\lambda_v^6$ is ramified.
Otherwise its denominator divides $1-q^{-1}t_v^{-6}$ in Laurent
polynomials, since $1-t_v$ divides $1-t_v^6$. On $\Re u\le a<1/6$,
\[
 |1-q^{-1}t_v^{-6}|\ge1-q^{6a-1}>0 .
\]
This gives the required bounds on closed vertical strips, also
after differentiation.

\subsection{Poles and vertical bounds}

We finish the proof of Theorem~\ref{thm:rankone} by evaluating
\eqref{eq:rrmatrix} at the central point for $\nu=1$ and estimating
the Fourier coefficients on vertical strips. The dependence on $q_a$
in \eqref{eq:rrgrowth} determines the initial domain of continuation
in Section~\ref{sec:atwo}.

Gamma multiplication gives
\[
 G_\ell(z)=c_\ell(6^6(2\pi)^{-5})^z
                    \prod_{j=1}^5\Gamma(z+\ell/2+j/6),
 \qquad c_\ell\ne0 .
\]
Hence $G_\ell$ is holomorphic and nonvanishing for $\Re z\ge0$.
For $\nu=1$ it remains to exclude a simple pole at $u=0$.
Each finite $\Gamma_v(6u,1)$ has a simple pole there.
For ramified $H_{c,v}$ the numerator is a monomial, while for
nontrivial unramified $H_{c,v}$ we have $H_{c,v}(\pi_v)\ne1$.
Thus
\[
 \lim_{u\to0}\frac{\Gamma_v(u,H_{c,v})}{\Gamma_v(6u,1)}
 =\one_{H_{c,v}=1}\lim_{u\to0}\frac{1-q^{-6u}}{1-q^{-u}}
 =6\one_{H_{c,v}=1}.
\]
By nondegeneracy of the Hilbert pairing only $c=1$ contributes.
Consequently
\[
 M_{1;\beta,\beta'}([a],0)
       =\one_{\beta=\beta'}\,6^{|S|}/|E|=\one_{\beta=\beta'}
\]
by the $S$-unit theorem. For the vector $R_a$ of residues at
$u=0$, reflection $u\mapsto-u$ in \eqref{eq:rankone} gives
\[
 R_a=-M_1([a],0)R_a=-R_a,\qquad R_a=0 .
\]
On $\Re u<0$ the functional equation and holomorphy of the
matrix give the remaining assertion on poles.

Fix $a$ and let $\sigma\in J\cap(0,\infty)$ for a compact interval $J$.
By \eqref{eq:rreigen} and self-adjointness, for large $|t|$,
\[
 \|(\mathcal D_T-\lambda_0(\sigma+\ii t))^{-1}\|_{2\to2}
 \le\frac{1}{|\Im\lambda_0(\sigma+\ii t)|}
 =\frac{1}{2\sigma|r_2t+\sum_{v\mid\infty}\tau_v|}
 \ll\frac1{\sigma|t|}.
\]
On compact height intervals the scaled constant terms and their
derivatives grow at most polynomially by the shell calculation,
\eqref{eq:rrarch} and the bounds for Hecke $L$-functions on
vertical strips. For the latter use the functional equation,
Stirling's formula and strip interpolation as in Section~\ref{sec:not}.
Indeed the truncated integrals in \cite[\S4.4]{TateThesis} are
bounded on fixed strips and the reciprocal gamma factors grow at
most exponentially. Combining \eqref{eq:rrresolvent} with the local
elliptic estimates gives, on compact sets of $g$,
\[
 L^S(1+6u,\nu^6)\mathcal E_\nu(g,u,f)
    \ll_{a,f,J}(1+\sigma^{-1})(1+|t|)^{O(1)}
 \qquad (\sigma>0,\ |t|\gg1).
\]

For a lower bound on the archimedean Fourier factors, integrate
their squared moduli over independent compact height intervals with
smooth weights positive in the interior. For bounded $\Re w$ and
large $|\Im w|$, the series for $I_{\pm w}$ and the connection
formula \cite[(10.25.2), (10.27.4)]{DLMF} give, uniformly on
compact $x$-intervals in $(0,\infty)$,
\[
 2K_w(x)=\Gamma(w)(x/2)^{-w}(1+O(|w|^{-1}))
       +\Gamma(-w)(x/2)^w(1+O(|w|^{-1})).
\]
Integration by parts in $\log x$ makes the main cross term
negligible relative to the sum of the squares. For each such weight
$\psi$ the first square thus gives
\[
 \int_0^\infty \psi(x)
 \left|\frac{K_w(x)}{\Gamma(1+w)}\right|^2\,dx
 \gg_\psi \frac{|\Gamma(w)|^2}{|\Gamma(1+w)|^2}=|w|^{-2}.
\]
Taking $w=z_v+\ell_v/2$ gives
\[
 L^S(1+6u,\nu^6)Z_{\nu,\beta}(a,u)
       \ll_{a,\nu,J}(1+\sigma^{-1})(1+|t|)^{O(1)}
 \qquad (\sigma>0,\ |t|\gg1).
\]

The factors $G_{\ell_v}$ give the exponential decay in
\eqref{eq:rrgrowth}. For $\sigma<0$ use \eqref{eq:rankone}.
For $|\sigma|\le1/8$ apply the sub-mean inequality to the
logarithm of the modulus on the circle of radius $1/4$ centered
at $\sigma+\ii t$. The zeros of $\sigma+\tfrac14\cos\theta$
are simple, with derivative of modulus at least $\sqrt3/8$. Hence
\[
 \sup_{|\sigma|\le1/8}\int_0^{2\pi}
 \log\big(1+|\sigma+\tfrac14\cos\theta|^{-1}\big)\,d\theta<\infty .
\]
Since the imaginary part changes by at most $1/4$ on the circle,
the estimate for fixed $a$ extends across the imaginary axis
with the same exponential decay.

For uniformity in $a$ take $\sigma\ge1/2+\delta$. The prime
Gauss sum bound and the trivial estimate for higher powers give
\[
 \sum_{j\ge1}\frac{|g(a,p^j)|}{q_p^{j(1+\sigma)}}
 \le q_p^{-1/2-\sigma}+\frac{q_p^{-2\sigma}}{1-q_p^{-\sigma}} .
\]
The Chinese remainder theorem gives a convergent product majorant.
On $\sigma=-1/2-\delta$ use \eqref{eq:rankone}.

For each sign apply the three-lines theorem between these two lines
to
\[
 (u^2-1/36)C_{\nu,\beta}(a,u)
          \frac{\exp(\pm5\pi r_2\ii u/2+\eta u^2)}{(u+R)^M},
 \qquad R>1/2+\delta,\quad \eta>0 .
\]
Choose $M$ to dominate the polynomial growth on the boundary.
The fixed-$a$ estimate just proved suffices in the interior.
Letting $\eta\downarrow0$ gives the exponent
$1/4+\delta/2-\sigma/2$ of $q_a$. Taking $0<\delta<\ep$ proves
\eqref{eq:rrgrowth}.
\end{proof}

\section{The sextic residue and its local relations}\label{sec:reslocal}

We specialize Theorem~\ref{thm:rankone} to $\nu=1$ and express
the residue of every unit translate as a sum of two smoothed
series. We then compute the effect of omitting primes from the
modulus. These local identities enter the two-variable functional
equation of Section~\ref{sec:atwo}.

\subsection{Two smoothed sums for the residue}

We apply Mellin inversion to the functional equation
\eqref{eq:rankone} of Section~\ref{sec:rankone}. Character
orthogonality recovers the residue in each class from its unit
translates, and the covariance
\eqref{eq:oldcov} determines the twists in the reflected sum.

For $0\ne a\in R$ put
\[
 F_a(u)=\sum_{\beta\in B}Z_{1,\beta}(a,u),\qquad
 \rho_\beta(a)=\operatorname*{Res}_{u=1/6} Z_{1,\beta}(a,u),
 \qquad \rho(a)=\sum_{\beta\in B}\rho_\beta(a).
\]
The residues here are taken before multiplication by $A_1$.

\begin{corollary}\label{cor:rrsector}
There are fixed smooth functions $V_+,V_\alpha$ for
$\alpha\in\widehat V_S$ such that for every $0\ne a\in R$,
\begin{equation}\label{eq:rrpulse}
 \begin{aligned}
 q_a^{1/12}\rho(a)
    &=\sum_m \frac{g(a,m)}{q_m} V_+(q_m/\sqrt{q_a})\\
    &\quad+\sum_{\alpha\in\widehat V_S}\alpha(a)
           \sum_m\bar\alpha(m)^2\frac{g(a,m)}{q_m}
                                      V_\alpha(q_m/\sqrt{q_a}).
 \end{aligned}
\end{equation}
With $\widehat V(t)=\int_0^\infty V(x)x^t\,dx/x$ they satisfy
\begin{equation}\label{eq:rrmoment}
              \widehat V_+(1/6)=1,\qquad
              \widehat V_\alpha(1/6)=0 .
\end{equation}

The functions and all their Euler derivatives satisfy, for
$j\ge0$ and $A,\eta>0$,
\[
 (x\,d/dx)^j V(x)\ll_{j,A,\eta}
 \begin{cases}
 x^{1/6-\eta},&0<x\le1,\\
 x^{-A},&x\ge1 .
 \end{cases}
\]
For each $\beta\in B$ the corresponding expansion follows from
\[
 \rho_\beta(a)=\frac1{|E|}\sum_{\upsilon\in R^\times/\Gamma}
                H_S(\upsilon,\beta)^{-1}\rho(\upsilon a).
\]
\end{corollary}
\begin{proof}
The last identity follows from \eqref{eq:rrshift} and character
orthogonality. Write $a=\upsilon a_0$ with $[a_0]\in B$.
Multiply \eqref{eq:rankone} at $a_0$ by $H_S(\upsilon,\beta)$
and sum over $\beta$. On expressing the reflected series in
terms of $a$, the multiplier at $b=\beta'$ becomes
\[
        \sum_{\beta\in B}H_S(\upsilon,\beta/b)
                      M_{1;\beta,b}([a_0],u).
\]
This depends only on $[a]/b^2$. Indeed, for $\beta=bd$ and
$c\in dE$ the phase in \eqref{eq:rrmatrix} becomes
\[
 H_S(\upsilon,d)H_S(c,[a_0]/(b^2d))^{-1}
             =H_S(c,[a]/(b^2d))^{-1}
\]
since $H_S(\upsilon,d)=H_S(c,\upsilon)^{-1}$. Finite Fourier
inversion gives
\begin{equation}\label{eq:rrunit}
 A_1(u) F_a(u)=q_a^{-u}A_1(-u)
 \sum_{\alpha\in\widehat V_S}P_\alpha(u)\alpha(a)
      \sum_m\bar\alpha(m)^2\frac{g(a,m)}{q_m^{1-u}},
\end{equation}
where $P_\alpha$ is holomorphic and bounded on closed vertical
strips in $\Re u<1/6$. In its half-plane of absolute convergence
the inner sum equals $\sum_{b\in B}\bar\alpha(b)^2 Z_{1,b}(a,-u)$.
We use this finite linear combination for its continuation.

Put $t_0=1/6$ and
\[
 H_0(t)=e^{t^2-t_0^2}\frac{t(t+t_0)}{2t_0^2},
 \qquad H_0(t_0)=1,\quad H_0(-t_0)=H_0(0)=0.
\]
Shift the integral
\[
 \int_{(2)}H_0(t)q_a^{t/2}
           \frac{A_1(t) F_a(t)}{A_1(t_0)}\frac{dt}{2\pi\ii}
\]
to $\Re t=-2$. By Theorem~\ref{thm:rankone} and $H_0(-t_0)=0$,
the only residue is $q_a^{1/12}\rho(a)$. On the new line apply
\eqref{eq:rrunit} and substitute $t\mapsto-t$. The difference of
the two integrals gives \eqref{eq:rrpulse} with
\[
 \widehat V_+(t)=H_0(t)\frac{A_1(t)}{A_1(t_0)},\qquad
 \widehat V_\alpha(t)=-H_0(-t)P_\alpha(-t)
                                      \frac{A_1(t)}{A_1(t_0)}.
\]
This proves \eqref{eq:rrmoment}, including the trivial character
in the second sum. The zero of $H_0$ at the origin cancels the zeta
pole. In Mellin inversion we may therefore shift to
$\Re t=-1/6+\eta$ or arbitrarily far to the right, even after
multiplication by a fixed polynomial in $t$. This gives the stated
bounds for the weights and their derivatives.
\end{proof}

\subsection{Omitting primes and enlarging the set of places}\label{ss:omit}

Adjoining a prime $p$ to $S$ allows us to apply
Theorem~\ref{thm:rankone} to the series with $p$ omitted.
We derive a relation among its residues and use it to compute
the local factors needed in Section~\ref{sec:atwo}.

For a finite set $\mathcal P$ of exterior primes let
$\rho_\beta^{\mathcal P}$ denote the residue of $Z_{1,\beta}$
with $(m,\prod_{p\in\mathcal P}p)=1$. Put $\phi_p(x)=\bar\chi_p(x)$.
\begin{proposition}\label{prop:rrlocal}
For every $0\ne a\in R$ and exterior prime $p$,
\begin{equation}\label{eq:rrperiod}
                         \rho_\beta(a p^6)=\rho_\beta(a).
\end{equation}
If $p\nmid a$ and $q=q_p$, then $\rho_\beta(ap^5)=0$, and
for $0\le j\le4$,
\begin{equation}\label{eq:rrlocal}
 \rho_\beta(ap^j)=
 q^{(2-j)/6}\gamma_{j+1}(p)\phi_p(a)^{j+1}
             \rho_{[p]^{-j-1}\beta}(ap^{4-j}).
\end{equation}
For arbitrary $a$,
\begin{equation}\label{eq:rromit}
       \rho_\beta^{\mathcal P}(a)=
                  \rho_\beta(a)\prod_{p\in\mathcal P}(1+q_p^{-1})^{-1}.
\end{equation}
\end{proposition}
\begin{proof}
Fix $p\nmid a$, put $P=[p]\in B$ and write
\[
 U_{j,\beta}=\operatorname*{Res}_{u=1/6}
   \sum_{\substack{[m]=\beta\\(m,p)=1}}
       \frac{\phi_p(m)^j g(a,m)}{q_m^{1+u}}.
\]
Reciprocity gives $U_{j,\beta}=\rho_\beta^{\{p\}}(ap^j)$.
We first prove \eqref{eq:rrlocal} for $U$ and the vanishing
$U_{5,\beta}=0$ by constructing sections in the kernel of the
local intertwining operator at $p$.

\paragraph{Adding one place.}
Put $S'=S\cup\{p\}$ and $B'=B\times[\mathcal O_p^\times]$.
The $S'$-units are generated by $R^\times$ and $p$. Their image
meets $B'$ trivially, first by the $p$-valuation modulo six and
then by the class at $S$. Since
\[
 |K_p^\times/K_p^{\times6}|=36,\qquad
 |\mathcal O_p^\times/\mathcal O_p^{\times6}|=6,
\]
the isotropic subgroup $B'$ is complementary to the unit image.

The prescribed generators prime to $p$ remain prescribed for $S'$.
Taking representatives in $R$ for $x\bmod m$ when $(m,p)=1$
gives $e_p(ax/m)=1$, so the Gauss sum is unchanged.

Apply Theorem~\ref{thm:rankone} over $S'$ and sum over the additional
unit classes to obtain the residues $U_{j,\beta}$. Indeed, write
$a=\epsilon a_0$ with $\epsilon\in\mathcal O_{K,S'}^\times$ and
$[a_0]\in B'$. In class $\beta'\in B'$, \eqref{eq:rrshift}
contributes $H_{S'}(\epsilon,\beta')$, and the factor $A_1(1/6)$
for $S'$ is finite and nonzero.

Use \eqref{eq:rrclass} over $S'$ with trivial inducing character.
At $S$ choose the same function in every class, with nonzero
Whittaker transform at $a$ and $u=1/6$, as in \eqref{eq:rrfourier}.
At $p$ choose a locally constant, compactly supported function $\Phi_p$
with
\[
 \widehat\Phi_p(r)=\int_{K_p}\Phi_p(x)e_p(-rx)\,dx
     =\one_{a+\p}(r),\qquad
 \widehat\Phi_p(0)=0,\qquad \p=p\mathcal O_p ,
\]
using $p\nmid a$. In the coordinates $F_f(c,x)$ multiply the
product on representatives of $B'$ by
\[
                   \one_{[c_S]=\beta}\,\phi_p(c_p)^j
\]
in the coordinates $F_f(c,x)$. The Fourier coefficient at $a$ in
\eqref{eq:rrfourier} is the series defining $U_{j,\beta}$ times a
common scalar holomorphic and nonzero at $1/6$.

Write $\chi=\chi_p$ on local units. At $[c_S]=b\in B$,
$c_p=p^k t$ with $t$ a unit, the partial Fourier transform
in the $p$ coordinate at $r\in a+\p$ has class factor
\begin{equation}\label{eq:rrpartial}
                     \one_{b=P^k\beta}\chi(t)^{-j-k}.
\end{equation}
We read the indices modulo six. The shift by the $S'$-unit $p^k$
contributes no factor at $S$ since $P\in B$, whereas
$(p^k,t)_{6,p}=\chi(t)^{-k}$. For a class $db$ at $S$, with
$d\in E$ represented by an $S$-unit, multiply \eqref{eq:rrpartial} by
\begin{equation}\label{eq:rroldphase}
                    H_S(d,b)\chi(d)^{j+2k}.
\end{equation}
Indeed, translation by $d$ contributes $H_S(d,b)\chi(d)^k$
and replaces $t$ by $d^{-1}t$ in \eqref{eq:rrpartial}.

\subsection{The local intertwining integral}

We compute the image of \eqref{eq:rrpartial} from
Section~\ref{ss:omit} under the local intertwining operator at
$u=1/6$. Pairing the indices $j$ and $4-j$ gives the involution
in Proposition~\ref{prop:rrlocal} for the residues with $p$ omitted.

Fix the arguments away from $p$. Let $w$ denote the partial Fourier
transform at $r\in a+\p$ before intertwining. For $b_p=p^lB_0$
with $B_0$ a unit, \eqref{eq:rrkernel} gives the normalized
transform after intertwining as
\[
 \int_{K_p}|v|_p^{u-1}e_p(-v)
           (b_p,r/v)_{6,p}\,w(r/(b_pv))\,dv .
\]
We have suppressed only the local torus powers. On each class the
convolution kernel is a multiple of $|x|_p^{u-1}$, locally integrable
at zero for $\Re u>0$. For large $|x|_p$ the kernel is constant
on $x-\operatorname{supp}\Phi_p$. Since $\widehat\Phi_p(0)=0$,
the image has compact support. Its Fourier transform vanishes at
nonzero frequencies outside $a+\p$, hence also at zero by local
constancy.

Fix $k$ in \eqref{eq:rrpartial} and set $\eta=-j-k$.
For $v=p^n V$ with $V$ a unit the angular factor is
\[
   \chi(B_0)^{-n-\eta}\chi(r)^{\eta-l}\chi(V)^{l-\eta},
                 \qquad n\equiv-l-k\pmod6.
\]
Additive orthogonality eliminates $n<-1$. For $n\ge0$ the angular
integral vanishes unless $l\equiv\eta\pmod6$, hence
$n\equiv j\pmod6$. At $u=1/6$ the sum over these shells is
\[
 \chi(B_0)^k(1-q^{-1})\sum_{i\ge0}q^{-j/6-i}
                    =\chi(B_0)^k q^{-j/6}.
\]
For $n=-1$ we have $l\equiv1-k\pmod6$. If $0\le j\le4$ the contribution is
\[
       \chi(B_0)^{1-\eta} q^{-1/3}
                      \gamma_{j+1}(p)\phi_p(r)^{j+1}.
\]
Indeed $l-\eta\equiv1+j\pmod6$ and the shell has weight $q^{1/6}$.
For representatives $V\in R$ the additive product formula gives
$e_p(-V/p)=e(V/p)$ in the unit integral. For $j=5$ the Ramanujan
sum contributes $-q^{-5/6}\chi(B_0)^k$ at
$l\equiv1-k\equiv\eta\pmod6$, cancelling the nonnegative shells.

For $j\le4$ pair $(j,k,\eta,\beta)$ with
\[
 j'=4-j,\quad k'=1+j+k,\quad \eta'=-j'-k'\equiv1-k,\qquad
                   \beta'=P^{-j-1}\beta .
\]
The indicators and the phases \eqref{eq:rroldphase} agree since
\[
 P^{k'}\beta'=P^k\beta,\qquad j'+2k'=j+2k+6 .
\]
The two valuation classes after intertwining are interchanged.
In each class the ratio of the first transformed value to the
second is
\[
                q^{(2-j)/6}\gamma_{j+1}(p)\phi_p(a)^{j+1}.
\]
Indeed $\chi(r)=\chi(a)$ and
$\gamma_{j+1}(p)\gamma_{5-j}(p)=1$. This includes $j=2$,
when the class changes by $P^3$.

Subtract the second section multiplied by this ratio from the
first and sum over $k$. The $p$-intertwining operator at $u=1/6$
annihilates this difference on the open cell, hence everywhere by
continuity. Absolute convergence and Fubini's theorem at $1/6$
give the same vanishing for the full intertwining operator.

In \eqref{eq:rrct} over $S'$ the vanishing just proved cancels
the possible simple pole of $\zeta_K^{S'}(6u)$ at $1/6$.
By the argument following \eqref{eq:rrresolvent}, the Eisenstein
series is regular there on the difference of sections and on the
section for $j=5$. Taking the Fourier coefficient at $a$ gives
\[
 U_{j,\beta}=q^{(2-j)/6}\gamma_{j+1}(p)\phi_p(a)^{j+1}
                    U_{4-j,P^{-j-1}\beta},\qquad U_{5,\beta}=0 .
\]

\subsection{Restoring the Euler factor}

We restore the powers of $p$ in the modulus and deduce
\eqref{eq:rrperiod}--\eqref{eq:rromit} from the relations for $U$.
The calculation also determines the factors between distinct
primes in Section~\ref{sec:atwo}.

Write $R_{j,\beta}=\rho_\beta(ap^j)$. For $s\ge1$ summing over
lifts of units gives
\[
 g(ap^j,p^s)=
 \begin{cases}
 q^s(1-q^{-1}),&s\le j,\ 6\mid s,\\
 q^{s-1/2}\gamma_s(p)\phi_p(a)^s,&s=j+1,\ 6\nmid s,\\
 -q^{s-1},&s=j+1,\ 6\mid s,\\
 0,&\text{otherwise}.
 \end{cases}
\]
The index of $\gamma$ is read modulo six. For $(m,p)=1$ the
Chinese remainder theorem supplies $\chi_p(m)^{2s}$, so the
factor on $m$ becomes $\chi_p(m)^{2s}\phi_p(m)^j=\phi_p(m)^{j-2s}$.
Thus for $0\le j\le4$,
\[
 R_{j,\beta}=U_{j,\beta}+
 q^{-1/2-(j+1)/6}\gamma_{j+1}(p)\phi_p(a)^{j+1}
 U_{4-j,P^{-j-1}\beta}
                      =(1+q^{-1})U_{j,\beta}.
\]
Also $R_{5,\beta}=(1-q^{-2})U_{5,\beta}=0$. All these
decompositions are finite and hold in the half-plane of absolute
convergence before we take residues. For $j\ge0$ we obtain
\[
 R_{j+6,\beta}=(1-q^{-2})U_{j\bmod6,\beta}+q^{-1}R_{j,\beta}.
\]
Indeed, the contribution for $s=0$ is unchanged. For $s=6$ it is
$q^{-1}(1-q^{-1})U_{j\bmod6,\beta}$. Each old term with $s>0$
reappears at $s+6$ with multiplier $q^{-1}$, the same cofactor
class and the same phase. Thus
\[
 R_{j,\beta}=(1+q^{-1})U_{j\bmod6,\beta}\qquad(j\ge0)
\]
by induction. This proves \eqref{eq:rrperiod}--\eqref{eq:rromit}
for one prime.

For several primes enlarge $S$ successively. The prescribed
generators and Gauss sums of ideals prime to the added places
are unchanged. At each step summing over the additional unit classes
recovers the class for the smaller set of places. The multiplier
is independent of the class, so induction gives \eqref{eq:rromit}.
\end{proof}

In particular, summing \eqref{eq:rrlocal} over $\beta$ at
$j=2$ shows that for $p\nmid a$,
\[
      \rho(ap^2)\ne0\quad\Longrightarrow\quad
                           \chi_p(a)^3=\gamma_3(p).
\]
For the individual components the change $\beta\mapsto
[p]^3\beta$ must be retained.

\section{The two-variable series of type \texorpdfstring{$A_2$}{A2}}\label{sec:atwo}

In this section we apply the functional equation of
Section~\ref{sec:rankone} in each variable and take the residue
studied in Section~\ref{sec:reslocal}. For the coefficients we use
the stable type \(A_2\) formula of Brubaker, Bump, Friedberg and
Hoffstein~\cite[Table~1, p.~297]{BBFHIII} with both twisting
exponents zero.

We derive both reflections for the individual classes at \(S\),
including the factors between distinct omitted primes. We keep
the full archimedean components of the two characters in the
functional equations and in the residue needed in
Section~\ref{sec:localmatrix}.

\subsection{The finite coefficients}\label{ss:finitecoeff}

We express the coefficient at \(d=af^2\) in terms of the Gauss
sums of Section~\ref{sec:rankone}. This factorization allows us
to apply \eqref{eq:rankone} to the series in the second variable.

For the prescribed generators, reciprocity gives
\(\chi_p(l)=\chi_l(p)\). Write \(\phi_p(a)=\bar\chi_p(a)\),
\(Q_a(b)=\chi_a(b)^3\). With \(G_p=g(1,p)\) and \(J_p=g(p,p^2)\),
define the nonzero local coefficients by
\[
\begin{array}{c|rrrrrr}
 (i,j)&(0,0)&(1,0)&(0,1)&(2,1)&(1,2)&(2,2)\\\hline
 H(p^i,p^j)&1&G_p&G_p&G_pJ_p&G_pJ_p&G_p^2J_p .
\end{array}
\]
All other local coefficients vanish. By twisted multiplicativity
\cite[(2)]{BBFHIII} and reciprocity, each unordered pair \(p,l\)
with exponents \((i,j),(i',j')\) contributes the factor
\[
                 \chi_p(l)^{2ii'+2jj'-ij'-i'j}.
\]
The resulting coefficient \(H(d,m)\) is symmetric. If \(a,f\)
are coprime and squarefree, then \(H(af^2,m)=0\) unless
\(f\mid m\), and
\begin{equation}\label{eq:atwo2}
 H(af^2,fj)=H(f^2,f)\,Q_a(f)\,g(1,a)g(a,j),
 \qquad |H(f^2,f)|=q_f^2 .
\end{equation}
For squarefree \(a\), the prime values and the Chinese remainder
theorem give \(H(a,j)=g(1,a)g(a,j)\). Adding \((2,1)\) at a prime
of \(f\) changes the exponent against \((i',j')\) by
\(4i'+2j'-2j'-i'=3i'\), and the exponent between two added
pairs is six. At \(p\mid f\),
\[
 \frac{H(p^2,p^2)}{H(p^2,p)}=G_p
\]
accounts for \(\ord_p j=1\). If \(p^2\mid j\) both sides vanish.

\subsection{The rank-one equation with common omissions}\label{ss:commonomit}

We extend \eqref{eq:rankone} to a series omitting a fixed finite
set of primes. We carry out the local calculation of
Section~\ref{sec:reslocal} for general \(u\), retaining the twists
at every omitted prime.

Let \(\mathcal P\) be a finite set of primes outside \(S\), and
put \(P_0=\prod_{p\in\mathcal P}p\). For \(k\in(\Z/6)^{\mathcal P}\)
write \(b_k=\prod_{p\in\mathcal P}p^{k_p}\), taking
\(0\le k_p\le5\). We multiply the classes \([b_k]\) modulo sixth
powers. Fix a prescribed generator $a$ with $(a,P_0)=1$ and
\(\nu=1,\omega\) or \(\bar\omega\) as in
Section~\ref{sec:rankone}, with \(\omega\) of infinite order
modulo norm powers. Set
\begin{align*}
 U_{k,\beta}
 &=\sum_{\substack{[m]=\beta\\(m,P_0)=1}}
 \frac{\nu(m)g(a,m)}{q_m^{1+u}}\prod_{p\in\mathcal P}\phi_p(m)^{k_p},
 &V_{k,\beta}&=Z_{\nu,\beta}(a b_k,u),\\
 t_p&=\nu(p)q_p^{-u},&
 d_{0,p}&=1-q_p^{-1}t_p^6,\qquad d_{1,p}=1-q_p^{-1}t_p^{-6}.
\end{align*}

For \(k_p\le4\) put \(s_p=k_p+1\) and let \(F_pk\) agree with
\(k\) off \(p\), with \((F_pk)_p=4-k_p\). Put
\[
 (L_p U)_{k,\beta}
 =q_p^{-1/2}t_p^{s_p}\gamma_{s_p}(p)
 \phi_p(a)^{s_p}
 \prod_{\substack{l\in\mathcal P\\l\ne p}}\phi_p(l)^{s_p k_l}
 U_{F_p k,[p]^{-s_p}\beta}.
\]
On \(k_p=5\) put \(1+L_p=d_{0,p}\). Then
\begin{equation}\label{eq:atwo3}
                      V=\prod_{p\in\mathcal P}(1+L_p)U .
\end{equation}
The only possible positive exponent of \(p\) in the modulus is
\(s_p=k_p+1\). For \(k_p=5\) the Ramanujan sum is \(-q_p^5\).
Otherwise the sum over lifts gives the factor in \(L_p\).
Set \(s_p=0\) at primes absent from the modulus.

For \(p\ne l\), the exponent of \(\chi_p(l)\) is
\[
 2s_ps_l-s_pk_l-s_lk_p=-s_pk_l-s_l(k_p-2s_p).
\]
The identity operator leaves \(k_p\) fixed when \(s_p=0\).
For \(s_p>0\) and \(k_p\le4\),
\((F_pk)_p=4-k_p\equiv k_p-2s_p\bmod6\).
For \(k_p=5\) the positive exponent is \(s_p=6\), and \(L_p\)
acts by a scalar. Thus either order gives the same exponent,
and the operators commute.

For \(k_p\ne5\) we have \(L_p^2=q_p^{-1}t_p^6\). Indeed,
the shifts add to six, and the two normalized Gauss sums multiply
to one since \(-1\) is a sixth power. Thus
\[
 U^*=A_\nu(u)\prod_{p\in\mathcal P}d_{0,p}\,U
    =\prod_{p\in\mathcal P}B_p\, A_\nu(u)V,\qquad
 B_p=\begin{cases}1-L_p&k_p\ne5,\\1&k_p=5.\end{cases}
\]
At a single prime write \(q=q_p,\ t=t_p,\ b=1-q^{-1}\),
\(d_i=d_{i,p}\) and put
\begin{equation}\label{eq:atwo4}
 W_p(k,s;t)=
 \begin{cases}
 b t^k/d_1 &s=0,\ k\le4,\\
 q^{-1/2}t^{-1}(1-t^6)\gamma_{k+1}(p)/d_1&s=k+1,\ k\le4,\\
 t^5&s=0,\ k=5,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
For vectors of exponents define
\[
 E_{pl}(v,w)=v_p w_l+v_l w_p-2v_p v_l,
 \qquad
 \mathfrak e(v,w)=\prod_{p<l}\phi_p(l)^{E_{pl}(v,w)} ,
\]
using any order on \(\mathcal P\).
With a prime denoting \((\bar\nu,-u)\), we obtain
\begin{align}
 U^*_{k,\beta}
 &=q_a^{-u}\nu(a)
 \sum_{\beta',s} M_{\nu;\beta,\beta'}([a b_k],u)
      \mathfrak e(s,k)
      (U^*)'_{k-2s,[b_s]^{-1}\beta'}
 \notag\\[-2pt]
 &\hspace{32mm}\times
       \prod_{p\in\mathcal P} W_p(k_p,s_p;t_p)\phi_p(a)^{s_p}.
                                                               \label{eq:atwo5}
\end{align}
Here and below the shifts are precisely those of
\eqref{eq:atwo4}.

To prove \eqref{eq:atwo5}, apply \eqref{eq:rankone} to \(V\)
and expand the reflected series by \eqref{eq:atwo3}. The first
shift \(e\) changes the class of the Fourier index to
\([ab_k][b_e]^{-2}\) and the initial index to
\([b_e]^{-1}\beta\). Translate the intermediate class by
\([b_e]^{-1}\) and use \eqref{eq:oldcov}. For a second shift \(f\)
the pair factors satisfy
\[
          \mathfrak e(e,k)\mathfrak e(f,k-2e)
               =\mathfrak e(e+f,k).
\]
For \(k_p\le4\), the terms with neither shift and with both shifts
have total shift zero modulo six. Before division by \(d_1\)
their sum is
\[
 t^{k_p}-q^{-1}t^{k_p}=b t^{k_p}.
\]
The two single shifts have the same unit factors and contribute
\(q^{-1/2}(t^{-1}-t^5)\gamma_{k_p+1}(p)\).
For \(k_p=5\) the reflected Ramanujan factor cancels \(d_1\).

\subsection{The two functional equations}

In this subsection we combine \eqref{eq:atwo2} and
\eqref{eq:atwo5} from Sections~\ref{ss:finitecoeff}
and~\ref{ss:commonomit} to obtain the two simple reflections of
type \(A_2\). Only finitely many pairs of characters occur.

The orbit of \((\omega,1)\) and \((\bar\omega,1)\) under
interchange and \((\lambda,\nu)\mapsto(\lambda\nu,\bar\nu)\)
consists of the six pairs
\[
 (\omega^{\pm1},1),\qquad(1,\omega^{\pm1}),\qquad
 (\omega^{\pm1},\omega^{\mp1}).
\]
Exactly one of \(\lambda,\nu,\lambda\nu\) is trivial. The other
two have infinite order modulo norm powers. For \(v\mid\infty\)
write
\[
 \xi_v(z)=|z|_v^{\ii\tau_v(\xi)}(z/|z|)^{k_v(\xi)},\qquad
 \mathbf a_v(\xi)=(k_v(\xi),\tau_v(\xi)).
\]
Here \(k_v(\xi)=-m_v(\xi)\) with the convention of
Section~\ref{sec:sum}. We have \(\mathbf a_v(\xi\xi')=\mathbf a_v(\xi)+\mathbf a_v(\xi')\)
and \(\mathbf a_v(\bar\xi)=-\mathbf a_v(\xi)\).
The three factors at \(v\) in the completion below are given by
\eqref{eq:rrweight} for
\[
 (x,\mathbf a_v(\lambda)),\qquad (y,\mathbf a_v(\nu)),\qquad
 (x+y,\mathbf a_v(\lambda)+\mathbf a_v(\nu)).
\]
For the middle factor \eqref{eq:rankone} replaces
\[
 (y+\ii\tau_v(\nu),k_v(\nu))
 \quad\text{by}\quad
 (-y-\ii\tau_v(\nu),-k_v(\nu)).
\]
The other two factors interchange. By Theorem~\ref{thm:rankone}
only the root with trivial Hecke character can contribute poles.
Put
\[
 A_\nu^{\mathcal P}(u)
   =A_\nu(u)\prod_{p\in\mathcal P}(1-\nu(p)^6q_p^{-1-6u}).
\]
For \(\Re x,\Re y\) sufficiently large define
\begin{align}
 \mathcal C_{k,h;\alpha,\beta}^{\lambda,\nu}(x,y)
  &=A_\lambda^{\mathcal P}(x) A_\nu^{\mathcal P}(y)
       A_{\lambda\nu}^{\mathcal P}(x+y)
       \notag\\
  &\quad{}\times
   \sum_{\substack{[d]=\alpha,\ [m]=\beta\\(dm,P_0)=1}}
       \frac{\lambda(d)\nu(m)H(d,m)}
        {q_d^{1+x}q_m^{1+y}}
       \prod_{p\in\mathcal P}\phi_p(d)^{k_p}\phi_p(m)^{h_p}.
                                                          \label{eq:atwo6}
\end{align}

\begin{proposition}\label{prop:atwo}
After multiplication by
\[
 \prod_{\substack{(r,\xi)\in\{(x,\lambda),(y,\nu),(x+y,\lambda\nu)\}\\
                           \xi=1}}(r^2-1/36),
\]
the function in \eqref{eq:atwo6} extends holomorphically to
\(\C^2\). For \((\Re x,\Re y)\) in a compact set the absolute
value of the resulting function is
\[
 \ll \big(q_{P_0}(1+|\Im x|+|\Im y|)\big)^{O(1)}
       \exp\!\big(-c(|\Im x|+|\Im y|+|\Im(x+y)|)\big),
\]
with \(c\) as in Section~\ref{sec:rankone}. The meromorphic
functions satisfy
\begin{align}
 \mathcal C_{k,h;\alpha,\beta}^{\lambda,\nu}(x,y)
 &=\sum_{\beta',s} M_{\nu;\beta,\beta'}(\alpha[b_h],y)
       \mathfrak e(s,h)
       \prod_{p\in\mathcal P}W_p(h_p,s_p;\nu(p)q_p^{-y})\notag\\
 &\hspace{17mm}\times
 \mathcal C_{k+s,h-2s;\alpha,[b_s]^{-1}\beta'}^{\lambda\nu,\bar\nu}
                                  (x+y,-y),\label{eq:atwo7}
\end{align}
and the equation obtained by interchanging the variables
and their indices.
\end{proposition}

\begin{proof}
Fix \(d=af^2\) with \(a,f\) squarefree and coprime,
\([d]=\alpha\) and \((d,P_0)=1\). By \eqref{eq:atwo2} only
\(m=fj\) occurs. Write \(U^*_{h,\gamma}(a;\nu,y)\) for the
completed series of Section~\ref{ss:commonomit} with source \(a\),
character \(\nu\) and parameter \(y\). The contribution of \(d\)
to \eqref{eq:atwo6} is
\[
 \begin{aligned}
 &A_\lambda^{\mathcal P}(x)A_{\lambda\nu}^{\mathcal P}(x+y)
 \frac{\lambda(d)H(f^2,f)Q_a(f)g(1,a)}{q_d^{1+x}}\,
 \frac{\nu(f)}{q_f^{1+y}}\\
 &\qquad{}\times
 \prod_{p\in\mathcal P}\bigl(\phi_p(d)^{k_p}\phi_p(f)^{h_p}\bigr)\,
 U^*_{h,[f]^{-1}\beta}(a;\nu,y).
 \end{aligned}
\]
Apply \eqref{eq:atwo5} to the last series. Since
\(\alpha=[a][f]^2\), covariance \eqref{eq:oldcov} gives
\[
 M_{\nu;[f]^{-1}\beta,[f]^{-1}\beta'}([a b_h],y)
      =M_{\nu;\beta,\beta'}(\alpha[b_h],y).
\]
The quotient of the two outer \(f\)-factors is
\(\nu(f)^2q_f^{-2y}\), so
\[
 \nu(a)q_a^{-y}\nu(f)^2q_f^{-2y}=\nu(d)q_d^{-y}.
\]
The shifts of the two indices follow prime by prime from
\[
 \phi_p(d)^{k_p}\phi_p(f)^{h_p}\phi_p(a)^{s_p}
 =\phi_p(d)^{k_p+s_p}\phi_p(f)^{h_p-2s_p},
 \qquad d=af^2 .
\]
The new character on \(d\) is \(\lambda\nu\), and the character
on \(m\) is \(\bar\nu\). Since \((\lambda\nu)\bar\nu=\lambda\),
the three completing factors are
\[
 A_{\lambda\nu}^{\mathcal P}(x+y),\qquad
 A_{\bar\nu}^{\mathcal P}(-y),\qquad A_\lambda^{\mathcal P}(x).
\]
This proves \eqref{eq:atwo7} for each fixed \(d\). The symmetry
\(H(d,m)=H(m,d)\) gives the other reflection. Thus
\[
 \begin{aligned}
 s_1(x,y;\lambda,\nu)&=(-x,x+y;\bar\lambda,\lambda\nu),\\
 s_2(x,y;\lambda,\nu)&=(x+y,-y;\lambda\nu,\bar\nu).
 \end{aligned}
\]
If \(P_{\lambda,\nu}(x,y)\) denotes the product cancelling the
possible poles in the proposition, then
\[
 P_{\bar\lambda,\lambda\nu}(-x,x+y)
 =P_{\lambda,\nu}(x,y)
 =P_{\lambda\nu,\bar\nu}(x+y,-y).
\]
Indeed the reflected root changes sign and the other two
roots are interchanged.

\subsection{Continuation in two variables}

To complete the proof of Proposition~\ref{prop:atwo}, we use
the growth bound \eqref{eq:rrgrowth} of Section~\ref{sec:rankone}
to prove normal convergence in two tubes. Reflection gives two
more tubes. Fourier inversion gives the continuation and bounds
on \(\C^2\).

Write \(u=\Re x,\ v=\Re y\) and put
\[
 g_0(v)=\tfrac12+\max(0,1/4-v/2,-v),\qquad
 D_2=\{u>g_0(v)\},\quad D_1=\{v>g_0(u)\}.
\]
After cancellation of the possible poles in \(y\), the series
in \(d\) converges normally on compact subsets of \(D_2\).
Indeed, inverting \eqref{eq:atwo3} as above expresses the inner
series through unrestricted completed series of indices \(ab_k\).
Theorem~\ref{thm:rankone} contributes \(q_a^{g_0(v)-1/2+\ep}\)
and a fixed power of \(q_{P_0}\). For \(\nu\ne1\) the maximum
principle on small circles about \(y=\pm1/6\) removes the factor
\(y^2-1/36\) in \eqref{eq:rrgrowth}, after decreasing the initial
\(\ep\) if necessary. Thus the absolute majorants for \(a,f\) are
\[
      q_a^{-1-u+g_0(v)+\ep},\qquad q_f^{-1-2u-v}.
\]
On \(D_2\), \(u,u+v>1/2\). Hence \(2u+v>1\) and the two outer
factors of the completion are regular.

Since \(g_0(-v)=g_0(v)+v\), the reflection
\(s_2(x,y)=(x+y,-y)\) preserves \(D_2\). Continuation of the inner
series therefore proves \eqref{eq:atwo7} there. Interchanging
variables gives the first equation on \(D_1\), with
\(s_1(x,y)=(-x,x+y)\).

The two expansions agree on the convex intersection of their tubes
by absolute convergence in the right quadrant. For $u,v>1/2$ the
five nonconstant local terms of the uncompleted series have
absolute values
\[
 q^{-1/2-u},\quad q^{-1/2-v},\quad q^{-1-2u-v},\quad
 q^{-1-u-2v},\quad q^{-3/2-2u-2v}.
\]
The factors between distinct primes have modulus one, so the
product of the local absolute majorants converges there.

Extend the system to \(s_1D_2\) by the first equation and to
\(s_2D_1\) by \eqref{eq:atwo7}. On \(s_1D_2\) we have
\(\Re x<-1/2\), so the additional matrices are regular by
\eqref{eq:atwo4} and Theorem~\ref{thm:rankone}. If
\((x,y)\in D_2\) and \(s_1(x,y)\in D_1\), then
\[
 u+v>g_0(-u)=1/2+u,\qquad v>1/2 .
\]
The preimage lies in the quadrant of absolute convergence, where
the equation on \(D_1\) gives agreement. Interchanging variables
settles the other overlap. The two reflected tubes are disjoint,
as are \(D_i\) and \(s_{3-i}D_i\).

The four tubes have connected union. For fixed \(c_0>1/2\) its
real base contains \((\pm L,c_0),(c_0,\pm L)\) for all sufficiently
large \(L\). Thus its convex hull is \(\mathbb R^2\).
We prove this case of Bochner's tube theorem
\cite[Theorem~1]{Noguchi} to retain the bound on vertical strips.

On compact subsets of the real bases of the four tubes, the
estimate follows from \eqref{eq:atwo3}--\eqref{eq:atwo7},
Stirling's formula and invariance under the two reflections of
\[
                   L(a,b)=c(|a|+|b|+|a+b|).
\]
The local expansions have at most \(q_{P_0}^{O(1)}\) terms.
Fix the imaginary parts \((a,b)\) and choose
\(\ell(X,Y)=c(\pm X\pm Y\pm(X+Y))\) with
\(\ell(a,b)=L(a,b)\). Multiply the holomorphic
function on the connected union by
\[
          \exp\big(-\ii\ell(x,y)+(x-\ii a)^2+(y-\ii b)^2\big).
\]

Write $F$ for the product. Here $u$ denotes a vector in the real
base. Uniformly on compact subsets of this base, $\ell\le L$ gives
\[
 |F(u+\ii t)|\ll\big(q_{P_0}(1+|t|)\big)^{O(1)}
                           e^{-|t-(a,b)|^2}.
\]
Cauchy's estimates give rapid decay for the derivatives as well.
By the Cauchy--Riemann equations and integration by parts,
\[
 H(\xi)=e^{-u\cdot\xi}\int_{\mathbb R^2} F(u+\ii t)e^{-\ii t\cdot\xi}\,dt
\]
is independent of $u$.

For a compact set of real parts choose finitely many points $u_j$
of the base whose convex hull contains its closed
$\delta$-neighborhood for some $\delta>0$. It suffices to enclose
the neighborhood in a box and express its vertices as convex
combinations of points of the base. For $\Re z$ in the compact set,
\[
 \max_j u_j\cdot\xi\ge\Re z\cdot\xi+\delta|\xi| .
\]
Estimating $H$ at a maximizing $u_j$ gives
\[
 |e^{z\cdot\xi}H(\xi)|
  \ll \big(q_{P_0}(1+|a|+|b|)\big)^{O(1)}e^{-\delta|\xi|}
\]
uniformly on this set. The same $H$ works for all compact sets.
Hence
\[
 (2\pi)^{-2}\int_{\mathbb R^2}e^{z\cdot\xi}H(\xi)\,d\xi
\]
is entire and equals $F$ on each original tube by Fourier inversion.
Division by the exponential multiplier gives the unique entire
extension, independent of $(a,b)$. Setting $\Im z=(a,b)$ proves
the asserted bound. Both equations persist by meromorphic continuation.
\end{proof}

\subsection{Reflection of the residue}

We take the residue at \(y=1/6\) in the composition of the two
functional equations of Proposition~\ref{prop:atwo}. The resulting
one-variable equation contains the local factors separated in
Section~\ref{sec:localmatrix}.

For \((\lambda,\nu)=(\omega,1)\) write
\[
 \mathcal R_{k,h;\alpha,\beta}(x)=
       \operatorname*{Res}_{y=1/6}
                 \mathcal C_{k,h;\alpha,\beta}^{\omega,1}(x,y).
\]
The only factor needed to cancel poles is $y^2-1/36$. Hence
\[
 \mathcal R_{k,h;\alpha,\beta}(x)
 =3\left[(y^2-1/36)\mathcal C_{k,h;\alpha,\beta}^{\omega,1}(x,y)
                                                    \right]_{y=1/6}
\]
is entire in $x$ and satisfies the corresponding bound. A prime
will denote the residue for \(\bar\omega\) at \(x'=-x-1/6\).
Apply \(s_1\), then \(s_2\), and finally interchange the
variables. The characters and parameters change as follows.
\[
 \begin{aligned}
 (x,y;\omega,1)&\longmapsto(-x,x+y;\bar\omega,\omega)\\
               &\longmapsto(y,-x-y;1,\bar\omega)
                \longmapsto(-x-y,y;\bar\omega,1).
 \end{aligned}
\]
The parameter of the trivial character is \(y\) at both ends,
so the factor \(y-1/6\) used to take the residue is unchanged.
For \(\omega\) in \eqref{eq:bgomega} we have
\(\mathbf m(\omega)=2\mathbf m(\vartheta)\ne0\) by
Section~\ref{sec:sum}. Hence both \(\omega\) and \(\bar\omega\)
have infinite order modulo norm powers, as required here.

First take $\Re x$ sufficiently negative. Both matrices are regular
on and inside a small circle about $y=1/6$. After multiplication
by $y-1/6$ the reflected expansion in the first variable converges
normally there. The pole is at most simple, so in the residue we
substitute $-x-1/6$ for $-x-y$. The identity then continues
meromorphically in $x$.

Set \(t_p=\omega(p)q_p^{-x}\). Write \(s,r\) for the two shifts,
first at \(k\), then at \(h+s\), and put
\[
                  K=h+s-2r,\qquad J=k-2s+r.
\]

If any \(J_p=5\), the term vanishes by Section~\ref{sec:reslocal}.
Choose any subset of the primes with \(J_p\in\{2,3,4\}\), and put
\(l_p=J_p+1\) on this subset and \(l_p=0\) elsewhere. With one
such choice for each term, we obtain
\begin{align}
 \mathcal R_{k,h;\alpha,\beta}(x)
 &=\sum_{s,r,\alpha',\beta'}
   M_{\omega;\alpha,\alpha'}(\beta[b_k],x)
   M_{\omega;\beta,\beta'}(\alpha'[b_h],x+1/6)
     \notag\\
 &\quad{}\times\prod_{p\in\mathcal P}
     W_p(k_p,s_p;t_p)W_p(h_p+s_p,r_p;t_p q_p^{-1/6})
     \prod_{p:l_p\ne0}q_p^{(2-J_p)/6}\gamma_{l_p}(p)
     \notag\\
 &\quad{}\times
     \mathfrak e(s,k)\mathfrak e(r,h+s)\mathfrak e(l,J)
     \mathcal R'_{K+l,J-2l;\,[b_r]^{-1}\beta',[b_s b_l]^{-1}\alpha'}(x').
                                                       \label{eq:atwo10}
\end{align}
Here \(J_p\) denotes the representative of the new index, distinct
from the Gauss sum in the definition of \(H\). The second matrix at
\(S\) is independent of \(s\) since
\([b_s]^{-1}\alpha'[b_{h+s}]=\alpha'[b_h]\).
For the last change of indices use \eqref{eq:atwo2} and
\eqref{eq:rromit}. At a selected prime \(p\) write the current
Fourier index as \(a b_J=\widetilde a p^{J_p}\), with \(p\nmid \widetilde a\).
Apply \eqref{eq:rrlocal} to \(\widetilde a\) with \(j=J_p\). The factor is
\[
 \phi_p(\widetilde a)^{l_p}=\phi_p(a)^{l_p}
       \prod_{\substack{i\in\mathcal P\\ i\ne p}}\phi_p(i)^{l_p J_i}.
\]
At each subsequent prime the exponent of \(p\) has already changed
by \(-2l_p\) modulo six. This gives the pair factor
\(\mathfrak e(l,J)\). The exponent on the square divisor \(f\)
is unchanged since \(2(K+l)+(J-2l)=2K+J\).

\section{Local matrices and completion of the reflected sum}
\label{sec:localmatrix}

In this section we separate the matrices at the omitted primes
from the matrix on classes at \(S\) in \eqref{eq:atwo10}. We then
derive the polynomial identities used in Section~\ref{sec:dual}
to extend the ordinary character sum to all ideals.

\subsection{Simultaneous change of basis}

We absorb the pair factors in \eqref{eq:atwo10} into the choice of
basis. The covariance \eqref{eq:oldcov} of Section~\ref{sec:rankone}
allows us to change the class indices at \(S\) so that the matrix
there is independent of the local shifts.

We need only \(k_p\equiv h_p\bmod3\) at each prime. Each shift
in \eqref{eq:atwo10} preserves this congruence. For integral
representatives put
\[
 a_p=-(2k_p+h_p)/3,\qquad b_p=-(k_p+2h_p)/3,\qquad
 B_{ij}(k,h)=a_i k_j+b_i h_j .
\]
Here \(b_p\) is a local index and \(b_v\) is the ideal attached
to an exponent vector \(v\). We have
\[
 3B_{ij}=-(2k_i k_j+h_i k_j+k_i h_j+2h_i h_j),
\]
so \(B_{ij}\) is symmetric. Changing the lifts translates
\((a_p,b_p)\) by \((e,-e)\) modulo six with \(3e\equiv0\bmod6\).
Since \(k_j-h_j\equiv0\bmod3\), the exponent \(B_{ij}\) is well
defined modulo six.

Under \((k,h)\mapsto(k-2s,h+s)\) the unreduced pair \((a,b)\)
becomes \((a+s,b)\), and
\[
 B_{ij}(k-2s,h+s)-B_{ij}(k,h)=E_{ij}(s,k).
\]
Similarly the second-variable shift \((k,h)\mapsto(k+r,h-2r)\)
adds \(E_{ij}(r,h)\), and interchange fixes \(B_{ij}\).
Consequently, with
\[
 \mathfrak b(k,h)=\prod_{i<j}\phi_i(j)^{B_{ij}(k,h)},
\]
the pair factors of \eqref{eq:atwo10} satisfy
\[
 \mathfrak e(s,k)\mathfrak e(r,h+s)\mathfrak e(l,J)
      =\frac{\mathfrak b(K+l,J-2l)}{\mathfrak b(k,h)}.
\]

We use the four local components \(A,B,D,E\) given by
\[
 \begin{array}{c|rr|rr}
 &k&h&a&b\\\hline
 A&0&0&0&0\\
 B&3&0&2&1\\
 D&4&1&1&0\\
 E&2&2&-2&-2
 \end{array}\qquad
 2a+k=b,\quad 2b+h=a\pmod6 .
\]
For the pairs $(a,b)$ in $B,D$ we have used the lifts
$(k,h)=(-3,0),(-2,1)$, respectively. Put
\[
  \alpha^\circ=\alpha[b_a],\quad \beta^\circ=\beta[b_b],\qquad
  \widehat{\mathcal R}_{k,h;\alpha^\circ,\beta^\circ}
       =\mathfrak b(k,h)\mathcal R_{k,h;\alpha,\beta}.
\]
By \eqref{eq:oldcov} the product of matrices in
\eqref{eq:atwo10} is
\[
 M_{\omega;\alpha^\circ,\alpha'[b_a]}(\beta^\circ,x)
 M_{\omega;\beta^\circ,\beta'[b_b]}(\alpha'[b_a],x+1/6).
\]
Thus the transformed indices are
\((\beta'[b_b],\alpha'[b_a])\) provided
\[
  a_{\rm out}=b_{\rm in}+r,\qquad
  b_{\rm out}=a_{\rm in}+s+l\pmod6 .
\]
Substitution gives the following triples \((s,r,l)\) and resulting
components. Each satisfies the two congruences. Terms with \(J=5\)
vanish.
\[
 \begin{array}{c|llll}
 A&(0,0,0)A&(0,1,0)D&(1,0,5)A&(1,2,0)B\\
 B&(0,0,4)D&(0,1,5)B&(4,0,0)D&(4,5,0)A\\
 D&(0,0,5)A&(0,2,0)B&(5,0,0)A&(5,1,0)D\\
 E&(0,0,0)E&(3,0,3)E
 \end{array}
\]
Consequently the transformation of \(\widehat{\mathcal R}\)
is the tensor product of a matrix on the classes at \(S\) and one
matrix at each omitted prime. The only condition on \([p]\) is
membership in the prescribed subgroup.

\subsection{Completion of the local matrices}

At each omitted prime we normalize the projected residues by
\eqref{eq:rromit} of Section~\ref{ss:omit}. This restores that
prime to the sum and clears the denominators in the local part
of \eqref{eq:atwo10}.

At a single omitted prime put
\[
 \begin{gathered}
 q=q_p,\qquad b=1-q^{-1},\qquad
 t=\omega(p)q^{-x},\qquad t'=q^{1/6}/t,\\
 d_0=1-q^{-1}t^6,\quad d_1=1-q^{-1}t^{-6},\quad
 d_2=1-t^{-6},\quad d_3=1-q^{-2}t^6 .
 \end{gathered}
\]
At each such prime divide \(\widehat{\mathcal R}\) by \(b d_0d_3\).
We write \(A,B,D,E\) for the normalized components and use
\(P_{k_p,h_p}\) when specifying the indices. Let \(F\) denote the
residue with \(p\) restored and the other choices unchanged. Then
\begin{equation}\label{eq:atwo11}
       F=A+q^{-1/2}t\gamma_1(p)D
                 +q^{-7/6}t^2\gamma_1(p)\gamma_2(p) B.
\end{equation}
The omitted factors of the completion have product
\((1-q^{-2})d_0d_3=(1+q^{-1})b d_0d_3\).
The factor \(1+q^{-1}\) restores the full residue by
\eqref{eq:rromit}. In \eqref{eq:atwo2} split the
first variable according to the
exponent \(0,1,2\) of \(p\). At exponent one the factor
\(\chi_p(a)^2\) on the remaining squarefree part and multiplication
of the Fourier index by \(p\) in the second series give \((4,1)\).
At exponent two the additional \(p\) in the second variable and
\(Q_a(p)\) give \((3,0)\), with scalar
\[
 q^{-2-2x-7/6}G_pJ_p\omega(p)^2
      =q^{-7/6}t^2\gamma_1(p)\gamma_2(p).
\]

In both cases the exponent of \(\phi_p\) on the square divisor
\(f\) is \(2k+h\). The three shifts of the indices at \(S\) are
\((0,0),(1,0),(2,1)\), respectively. For any other omitted prime
\(i\), its unit factor changes by \(\phi_i(p)^{a_p k_i+b_p h_i}\),
the additional pair factor in \(\mathfrak b\). This proves
\eqref{eq:atwo11} for every choice of the other components.

\begin{lemma}\label{lem:atwomat}
Suppress the common matrix at \(S\). In the normalized components,
with \(\gamma_i=\gamma_i(p)\), the equations are
\begin{align}
 d_3 B&=d_1(q^{-2/3}t^2 B'+q^{-1/6}t^3\gamma_4D')
     +q^{-5/6}(t^{-2}-t^4)\gamma_5\gamma_4 F',\notag\\
 d_3 D&=d_1(b q^{-1/3}t^3\gamma_2 B'-q^{-5/6}t^4D')
                 +b q^{-1/2}t^{-1}\gamma_5 F',\notag\\
 d_3 E&=d_1 q^{-1/3}t^4 E',\qquad F=F'.
                                                     \label{eq:atwomat}
\end{align}
In particular, multiplication by \(d_3\) makes the transformed
coefficients of \(A,B,D,E\) Laurent polynomials. For \(A\) use
\[
 d_3 A=d_3 F-q^{-1/2}t\gamma_1(d_3 D)
                  -q^{-7/6}t^2\gamma_1\gamma_2(d_3 B).
\]
\end{lemma}
\begin{proof}
The equation for \(F\) is \eqref{eq:atwo10} with \(p\) restored.
We compute the other three equations at generic \(x\) and then
continue meromorphically. Before division by \(b d_0d_3\),
remove the common factor \(d_0/(d_1d_2)\) from the matrix mapping
\(A',B',D'\) to \(B,D\). The remaining coefficients are
\[
\begin{array}{c|ccc}
 &A'&B'&D'\\\hline
 B&q^{-5/6}t^{-2}(1-t^6)\gamma_5\gamma_4&
    bq^{-2/3}t^2&bq^{-1/6}t^3\gamma_4\\
 D&bq^{-1/2}t^{-1}\gamma_5&
    bq^{-1/3}t^3\gamma_2&q^{-5/6}t^{-2}(1-t^6)
\end{array}
\]
by \eqref{eq:atwo4} and the table of shifts. The two contributions
to the coefficient of \(D'\) in \(B\), and those to the coefficient
of \(A'\) in \(D\), combine by
\[
 b+q^{-1}(1-t^6)=d_0,\qquad bt^6+1-t^6=d_0 ,
\]
respectively.

For \(E\), the term \((3,0,3)\) has exponent five in the second
step. Since \(\gamma_3^2=1\), its sum with the unshifted term is
\[
 \frac{q^{-1/3}t^4}{d_1d_2}
    \big(b^2+q^{-1}(1-t^6)(1-t^{-6})\big)
       =q^{-1/3}t^4 d_0/d_2.
\]

Since \(d'_0=d_2,\ d'_3=d_1\), the change of normalization gives
\[
 \frac{d_0}{d_1d_2}\frac{b d'_0d'_3}{b d_0d_3}=\frac1{d_3}.
\]
Substitute
\[
 A'=F'-q^{-1/3}t^{-1}\gamma_1D'
           -q^{-5/6}t^{-2}\gamma_1\gamma_2 B'
\]
from \eqref{eq:atwo11}. Using
\(\gamma_1\gamma_5=\gamma_2\gamma_4=1\) and
\(b+q^{-1}(1-t^{-6})=d_1\) gives \eqref{eq:atwomat}.
\end{proof}

The products of these \(d_3\)-multiples continue from the initial
right half-plane to \(\Re x<-1/6\). In fact
\[
 \Re x>-1/6\ \Longrightarrow\ d_0\ne0,\qquad
 \Re x<0\ \Longrightarrow\ \Re x'>-1/6 .
\]
In the first region multiplication by \(d_3\) removes any poles
introduced by the normalization. In the second use \eqref{eq:atwomat}.
Both matrices at \(S\) are regular by Section~\ref{sec:rankone}
since their arguments have real parts \(<1/6\). The regions overlap.

Throughout the continuation we retain the full finite factors
\(L^S(1+6x,\omega^6)L^S(2+6x,\omega^6)\) of the residue and the
corresponding factors at \(\bar\omega,x'\) on the reflected side.
We expand them as Dirichlet series in their respective half-planes
of absolute convergence. This avoids division by a finite Hecke
\(L\)-function in the intervening strip.

\subsection{The ordinary character sum}

For the ordinary character sum of Section~\ref{sec:dual}, the
local exponents of an ideal determine both a twist and a change
of class at \(S\). We use \eqref{eq:rrlocal} to express the
resulting terms in the four normalized components.

For a nonzero integral exterior ideal \(c\) let \(\mathcal P\)
be its support. Write \(e_p=\ord_p c\) and put
\begin{equation}\label{eq:atwo12}
       \mathfrak c(c)=\prod_{i<j}\chi_i(j)^{-2e_i e_j}.
\end{equation}
At each \(p\mid c\) choose the lift
$(k_p,h_p)=(-2e_p,e_p)$ of $(4e_p,e_p)$ modulo six. Then
$(a_p,b_p)=(e_p,0)$ satisfies the congruences for the indices
at \(S\), and \(\mathfrak b(k,h)\mathfrak c(c)=1\).
For the reflected classes \([n],[j]\) we therefore evaluate the
normalized component at \([nc],[j]\) and multiply by \(\mathfrak c(c)\).

For \(n=s g^2\), \((s,g)=1\), \(s,g\) squarefree, write
\(j=g m\) as in \eqref{eq:atwo2}. The extra factors in the
second series are
\[
  \prod_{p\mid c}\phi_p(sg^2)^{4e_p}\phi_p(gm)^{e_p}
           =\chi_s(c)^2 Q_g(c)\bar\chi_m(c).
\]
The first two factors impose \((c,n)=1\), and the last imposes
\((m,c)=1\). Under the latter condition
\[
 \bar\chi_m(c)g(s,m)=g(sc,m)
\]
by multiplication by \(c\bmod m\). By \eqref{eq:rrperiod} and
\eqref{eq:rromit} the normalization at \(p\mid c\) restores the full
residue at \(sc\). Thus, apart from the full factors of the
completion, the coefficient for this \(n\) and fixed class
\(\beta=[j]\) is
\[
 \frac{\bar\omega(n) H(g^2,g) Q_s(g)\,g(1,s)}
                 {q_n^{1+x'} q_g^{7/6}}
     \chi_s(c)^2 Q_g(c)\,\rho_{[g]^{-1}\beta}(sc).
\]
Here \(g\) is the square divisor parameter and \(g(1,s)\) is the
Gauss sum. The restored residue includes all moduli \(m\), also
those divisible by primes of \(c\).

For \(P=[p]\) define the commuting translations
\[
 (T_p f)(\alpha^\circ,\beta^\circ)
      =f(\alpha^\circ P^2,\beta^\circ P^{-2}).
\]
Translate the intermediate indices in both matrices at \(S\) by
$(P^2,P^{-2})$. Since $P^4=P^{-2}$, \eqref{eq:oldcov} preserves
the entries. Thus \(T_p\) commutes with the matrix product before
interchange. Interchange replaces \(T_p\) by \(T_p^{-1}\), since
it exchanges \(P^2\) and \(P^{-2}\). For \(e=e_p>0\) we obtain
\begin{equation}\label{eq:atwo13}
\begin{array}{c|c|c|c}
 e\bmod 6&(k,h)&l&\text{reflected component}\\\hline
 0&(0,0)&0&A'\\
 1&(4,1)&0&D'\\
 2&(2,2)&0&T_p E'\\
 3&(0,3)&4&q^{-1/6}\gamma_4 T_p^{-1}D'\\
 4&(4,4)&5&q^{-1/3}\gamma_5 T_p^{-1}B'\\
 5&(2,5)&0&0
\end{array}
\end{equation}

Indeed \eqref{eq:rrlocal} decreases the second class index by
\(l\), changing the pair \((e,0)\) to \((e,l)\). Subtracting this
pair from \((a,b)\) gives the translations in \eqref{eq:atwo13}.
The pair factors are those of \eqref{eq:atwo10}, leaving the
exterior multiplier \(\mathfrak c(c)\). In particular \(e=0\)
gives \(F'\), while \(e>0\) divisible by six gives \(A'\).

\subsection{The local generating series}

We sum the contributions of all powers of \(p\) in
\eqref{eq:atwo13}. The local functional equation
\eqref{eq:atwomat} then gives the correction terms used in
Section~\ref{sec:dual}.

For unit representatives \(\upsilon,\epsilon\) take
\[
 \delta_p=\chi_p(\upsilon),\quad \kappa_p=\chi_p(\epsilon),\quad
 L(p)=\vartheta(p)\delta_p,\qquad
 \omega(p)=L(p)^2\gamma_3(p)\kappa_p^{-3}.
\]
By Section~\ref{sec:sum} the quadratic Gauss factor extends to
the character $G\xi_4$ of order dividing two. Reciprocity gives
\[
 \delta_p=H_S(\upsilon,[p])^{-1},\qquad
 \kappa_p=H_S(\epsilon,[p])^{-1}.
\]
These are values of characters on the classes at \(S\), which
extend to finite-order Hecke characters by
\cite[Proposition~3.1(iii)]{Hu}. Thus \(\omega\) has the angular
type of \(\vartheta^2\).

At a single prime we now use \(h\) for the scalar defined by
\[
  x=z-1/12,\qquad h=\bar\vartheta(p)\kappa_p^4 q^{-w},
        \qquad Y=h q^{-2/3}t^3 .
\]
Thus \(Y=q^{-5/12-3z-w}\omega(p)^3
\bar\vartheta(p)\kappa_p^4\).
Summing \eqref{eq:atwo13} with weight \(Y^e\) gives
\begin{equation}\label{eq:atwo14}
 \mathcal J_p=F'+
 \frac{Y D'+Y^2 T_p E'+Y^3 q^{-1/6}\gamma_4 T_p^{-1}D'
       +Y^4 q^{-1/3}\gamma_5 T_p^{-1} B'+Y^6 A'}
             {1-Y^6}.
\end{equation}
The identity holds formally and converges for \(|Y|<1\).
For prescribed exponents at several primes take the corresponding
coefficients in the powers of \(h\) and multiply their product by
the single factor \(\mathfrak c(c)\) of \eqref{eq:atwo12}.

\begin{proposition}\label{prop:atwoidentity}
Let \(\longmapsto\) denote the local part of
\eqref{eq:atwo10}, including inversion of \(T_p\).
For the first two positive powers of \(h\) we have
\begin{align}
 \mathcal I_{p,12}
   &=d_3\big(h q^{-1/2}\gamma_2 B
                  +h^2q^{-1}t^2 T_p^{-1}E\big)
       +h q^{-4/3}t^4\gamma_5 F,\notag\\
 \mathcal I_{p,12}
   &\longmapsto d_1(YD'+Y^2T_p E')
  +d_1 h q^{-7/6}t^2\gamma_2 B'
  +h q^{-4/3}t^{-2}\gamma_5 F'.                             \label{eq:atwo15}
\end{align}

Write \(P_{12}=\mathcal I_{p,12}\). For the higher powers define
\begin{align}
 D_-&=d_3(b q^{1/6}t^{-3}\gamma_2 B
                    -q^{-1/6}t^{-4}D)
           +b q^{-2/3}t\,\gamma_5 F,\notag\\
 B_-&=d_3(q^{-1/3}t^{-2} B+q^{1/3}t^{-3}\gamma_4 D)
           +q^{-5/6}(q^{-1/3}t^2-q^{2/3}t^{-4})
                   \gamma_5\gamma_4 F,\notag\\
 A_-&=d_1 F-q^{-1/3}t^{-1}\gamma_1 D_-
           -q^{-5/6}t^{-2}\gamma_1\gamma_2 B_-,\notag\\
 E_-&=d_3 q^{1/3}t^{-4}E.                               \label{eq:atwo16}
\end{align}
Here \(b=1-q^{-1}\). Put
\begin{align}
 \mathcal I_{p,\ge3}
 &=\frac{ Y^3 q^{-1/6}\gamma_4 T_p D_-
       +Y^4 q^{-1/3}\gamma_5 T_p B_-+Y^6 A_-
       +Y^7 D_-+Y^8T_p^{-1} E_-}
       {1-Y^6}.                                             \label{eq:atwo17}
\end{align}

With \(P_{\ge3}=\mathcal I_{p,\ge3}\) we have
\begin{align}
 F+\mathcal I_{p,12}+\mathcal I_{p,\ge3}
    &\longmapsto \mathcal J_p+\mathcal D_p,\notag\\
 \mathcal D_p
    &=(d_1-1)(\mathcal J_p-F')
       +d_1 h q^{-7/6}t^2\gamma_2 B'
       +h q^{-4/3}t^{-2}\gamma_5 F'.                         \label{eq:atwo18}
\end{align}
On the initial side of \eqref{eq:atwo15}--\eqref{eq:atwo17},
each occurrence of \(B,D,E\) has a factor \(d_3\) when \(F\)
is left unexpanded.
\end{proposition}
\begin{proof}
Substitute \eqref{eq:atwomat} into \(\mathcal I_{p,12}\).
Since \(\gamma_2\gamma_4=1\), the coefficient of \(F'\) is
\[
 hq^{-4/3}\gamma_5\big((t^{-2}-t^4)+t^4\big)
      =h q^{-4/3}t^{-2}\gamma_5 .
\]
This proves \eqref{eq:atwo15}. Substitution into
\eqref{eq:atwo16} and \(\gamma_1\gamma_5=\gamma_2\gamma_4=1\)
give
\[
 D_-\longmapsto d_1D',\quad B_-\longmapsto d_1B',
 \quad E_-\longmapsto d_1 E'.
\]
In the first two identities the coefficient of the indicated
component simplifies by \(b+q^{-1}=1\), and the other coefficients
vanish. By \eqref{eq:atwo11} we also have
\(A_-\longmapsto d_1 A'\). Hence
\[
 \mathcal I_{p,\ge3}\longmapsto
 d_1\big(\mathcal J_p-F'-YD'-Y^2T_pE'\big).
\]
Adding \eqref{eq:atwo15} proves \eqref{eq:atwo18}.
\end{proof}

Since \(Y=hq^{-2/3}t^3\), the initial terms in
\eqref{eq:atwo17} have the following lower bounds on the powers of \(t\).
\[
 \begin{array}{c|rrrrr}
 \text{degree in }h &3&4&6&7&8\\ \hline
 \text{lower bound}&5&8&12&17&20
 \end{array}.
\]
Each further increase in degree by six adds eighteen to the power
of \(t\). On the reflected side \(d_1-1=-q^{-1}t^{-6}\), and
the last two terms of \eqref{eq:atwo18} have powers at most
\(2,-2\), respectively, at degree one. We use these changes of
length in Section~\ref{sec:dual}.

\part{The common sum and its evaluation by orbital summation}\label{part:orbital}
\section{The sum over orbits before reflection}\label{sec:physical}

In this section we construct the common sum of Section~\ref{sec:twoest}.
In Hu's cubic transformation \cite[Theorem~3.5]{Hu} we impose
coprimality on the full numerator of the reflected frequency.
The two local terms at each prime of \(f\) account for the square
in the first coordinate \(af^2\) of \eqref{eq:atwo2}.

We use the conventions of Section~\ref{sec:not} and the residue
identities of Sections~\ref{sec:reslocal} and~\ref{sec:atwo}.
The two angular Euler products and the factors \(d_3\) of
Section~\ref{sec:localmatrix} complete the sum away from the
primes treated in Section~\ref{sec:primelocal}.

In positive scalar expressions we often write an ideal for its norm.
For $W,I\in C_c^\infty(0,\infty)$ take
\[
 D=Z^{r_0},\qquad M_0=\sqrt D,\qquad U_0=Z/M_0,\qquad C=D^2/Z.
\]
Write \(r=\upsilon a\) with \(a\) the prescribed generator and
\(\upsilon\in R^\times/\Gamma\). Let \(\epsilon\) represent the
unit class of the reflected frequency. Put
\[
 Q_n(m)=\chi_n(m)^3,\qquad
 \phi(n)=\prod_{p\mid n}(1-q_p^{-1}),\qquad
 \mathcal L(n)=\mathcal L_\upsilon(n)=\vartheta(n)\chi_n(\upsilon).
\]
Define
\[
 \mathcal U_e(r;Y)=
 \sum_{\substack{A=c h_0^3,\ c\ {\rm squarefree}\\
                  \ord_p A=1\ (p\mid e)}}
 \frac{\gamma_2(c)\vartheta(A)\chi_A(r)}{\sqrt{q_c}\,q_{h_0}}
                  I(q_A/Y),\qquad \mathcal U=\mathcal U_1.
\]

Apply \cite[Theorem~3.5]{Hu} to \(\mathcal U\). In Hu's notation
take \(m=r,\ h=(r),\ d=1,\ r_{\rm Hu}=1\) and impose no additional
divisibility conditions. The choice of orientation in
Section~\ref{sec:sum} gives \(\vartheta\) a nonzero angular exponent,
as required. With \(\mathcal D=f_{\rm Hu}\), the product of the
primes with a nonzero residue in the local additive expansion,
the frequency
and the argument of the transformed weight in
\cite[(3.21), (3.27)]{Hu} are
\[
 \frac{\epsilon\mathcal J}{\mathcal D^2},\qquad
 \frac{Yq_{\mathcal J}}{q_{\mathcal D}^2},\qquad
 \mathcal J=a'c'(n')^3,\quad (c'n',\mathcal D)=1.
\]
Here \(\mathcal J\) includes the powers at primes dividing \(a\),
and \(c',n'\) may have common prime factors. For \(p\nmid\mathcal D\)
we have \(\ord_p\mathcal J\equiv0,1\pmod3\). Write
\(\mathcal U^{[f]}(r;Y)\) for the absolutely convergent reflected
series subject to \((f,\mathcal J)=1\).

\subsection{Local classes and deletion of numerator primes}
We determine how the cubic transform varies with the local class.
This will allow us to impose \((f,\mathcal J)=1\) in the reflected
sum of Section~\ref{sec:twoest}.

Fix representatives of \(R^\times/\Gamma\). The symbol \([v]\)
denotes the class in \(V_S\), except in sums over \(\Gamma\)-orbits
in \(R\). Following \cite[(3.7) and \S3.3]{Hu}, put
\[
 \mathcal L_\upsilon(y)=\mathcal L_1(y)H_S(\upsilon,y)^{-1},
 \qquad \mathcal L_1=\vartheta_S^{-1}.
\]
By \cite[(3.4)]{Hu}, \(\mathcal L_\upsilon(d)=\vartheta(d)\chi_d(\upsilon)\)
on prescribed generators. Multiplication of \(r\) by such a
generator preserves \(\upsilon\bmod\Gamma\), so the period
character, finite test function and archimedean parameters are
unchanged.

For \(\kappa\in[\epsilon]B\), a prescribed generator \(d\) and
\(j\in\Z\), we have
\begin{equation}\label{eq:phsheet}
 \Phi_{\upsilon,\kappa[d]^j,I}
   =\chi_d(\epsilon)^{2j}\Phi_{\upsilon,\kappa,I}.
\end{equation}
Indeed, by \cite[(3.29)]{Hu}, before the Mellin transform the
dependence on $\kappa$ is
\[
 H_{\upsilon,\kappa}(x)=
 \int_{X_x}\one_B(\kappa[v]^{-1})H_S(\kappa,[v])^2
          \mathcal L_\upsilon(v) f_{w,\upsilon}(v)\,d_x^\times v .
\]
Translation by \([d]^j\) fixes the indicator. On its support,
\[
 [v]\in[\epsilon]B,\qquad
 H_S(d,[v])=H_S(d,\epsilon)=\chi_d(\epsilon)
\]
by isotropy and \cite[(3.4)]{Hu}. Thus the integral acquires the
factor \(\chi_d(\epsilon)^{2j}\). Since the denominator
\(\widehat V_0(-s)\) in \cite[(3.15)--(3.16)]{Hu} is independent
of \(\kappa\), linearity gives \eqref{eq:phsheet} even when the
integral vanishes.

\begin{lemma}\label{lem:phdelete}
Let \(f\) be squarefree with \((f,r)=1\), and allow arbitrary
exponents in \(a\). Then
\begin{equation}\label{eq:phdelete}
 \mathcal U^{[f]}(r;Y)=
   \sum_{eg=f}\phi(g)\mu(e) Q_e(r)\vartheta(e)^{-3}
                   \mathcal U_e(r;Yq_e^3).
\end{equation}

\end{lemma}
\begin{proof}
In the term indexed by $e$ write $c=e c_0$. Then
\[
 \mathcal U_e(r;Yq_e^3)
     =\frac{\gamma_2(e)\vartheta(e)\chi_e(r)}{\sqrt{q_e}}\,
                 \mathcal U(re^4;Yq_e^2).
\]
Indeed \(\gamma_2(ec_0)=\chi_e(c_0)^4\gamma_2(e)\gamma_2(c_0)\)
by \cite[(3.5)]{Hu}, and \(\chi_{c_0h_0^3}(re^4)\) imposes
\((e,c_0h_0)=1\). Including \(Q_e(r)\vartheta(e)^{-3}\), the
multiplier becomes
\[
         \frac{\gamma_2(e)}{\sqrt{q_e}}\mathcal L(e)^{-2}
                              \chi_e(a)^4 .
\]

Apply \cite[Theorem~3.5]{Hu} to \(m_{\rm Hu}=r,re^4\), in each
case with \(d=1,\ h=(m_{\rm Hu}),\ r_{\rm Hu}=1\). For \(p\mid e\)
put \(k=\ord_p\mathcal J=3m+j\), \(m\ge0,\ j=0,1\).
In \cite[(3.21)]{Hu} the correspondence on the \(p\)-parts is
\[
 (a',c',n')_p=(1,p^j,p^m)\longleftrightarrow(p^k,1,1).
\]
This is bijective also for \(j=1,\ m>0\). Since \(\ord_p(re^4)=4\),
the second expansion uses a nonzero residue in the additive
expansion at \(p\). All other summation conditions agree. The frequency
changes by the factor \(e^{-2}\) modulo \(\Gamma\) and the scale
by \(q_e^2\), leaving the argument of the transformed weight unchanged.

By \cite[(3.6) and Lemma~3.4]{Hu}, the frequency valuation and the
exponent of the character on its unit part change by
\[
 (k,2k)\longmapsto(k-2,4+2k)\qquad
 \text{(second entry modulo six)}.
\]
The ratio \(\mathcal L(p)^2\) of period factors cancels the
corresponding factor in the multiplier above. The additional
\(\chi_p(\epsilon)^4\) cancels by \eqref{eq:phsheet} with \(j=-2\).

Fix \(p\mid e,\ p'\nmid e\). Put \(J'=\ord_{p'}a\),
\(k'=\ord_{p'}\mathcal J\), and let \(n',B'\) be the frequency
valuation and unit exponent at \(p'\). Including \(\chi_e(a)^4\),
the change in the exponent of \(\chi_p(p')\) is
\[
 4n'-2B'+4J'\equiv0\pmod6.
\]
Indeed \cite[(3.6), (3.19)]{Hu} gives
\[
\begin{array}{c|cc}
 & n' & B'\bmod6\\ \hline
 \text{spherical term},\ 6\mid J' & k' & 2k'\\
 \text{nontrivial additive twist},\ k'=0 & -2 & 8-J'\\
 \text{nontrivial additive twist},\ k'>0,\ J'\equiv4\bmod6 & k'-2 & 4+2k'
\end{array}
\]
For distinct \(p,p'\mid e\) the new exponent before multiplication
by \(\gamma_2(e)\) is
\[
 (4+2k)(k'-2)+(4+2k')(k-2)\equiv4kk'+2\pmod6.
\]
The original exponent is \(4kk'\), and \(\gamma_2(e)\) contributes
another \(4\), as required.

Write \(W_{p,k}\) for the normalized spherical value of
\cite[(3.6)]{Hu} at \(p^k\). For \(1\le j\le5\) the local
coefficients in \cite[p.~9, definition of \(\tau_{p,j}\)]{Hu} satisfy
\[
 \tau_{p,j}=\sum_{v\bmod p}^{\times}\chi_p(v)^{-j}e_p(v/p)
            =\sqrt{q_p}\,\gamma_{6-j}(p).
\]
Indeed the product formula gives \(e_p(v/p)=e(-v/p)\) for \(v\in R\),
and \(\chi_p(-1)=1\). Thus \(\tau_{p,4}^{-1}=\gamma_4(p)/\sqrt{q_p}\).
For \(k=0\) the remaining additive character sum over the units
is \(-1\). By \cite[(3.19)]{Hu},
\[
 \frac{s_{p,4,k}}{W_{p,k}}
      =\frac{\gamma_4(p)}{\sqrt{q_p}}
            \begin{cases}
               -1,&k=0,\\ q_p-1,&k>0 .
            \end{cases}
\]
Only \(k\equiv0,1\bmod3\) occur. The two choices \(p\mid g\)
and \(p\mid e\) give
\[
 (1-q_p^{-1})+
 \frac{\mu(p)\gamma_2(p)}{\sqrt{q_p}}\frac{s_{p,4,k}}{W_{p,k}}
 =1-q_p^{-1}+q_p^{-1}-\one_{k>0}=\one_{k=0}.
\]
Multiplication over \(p\mid f\) proves \eqref{eq:phdelete}.
\end{proof}

\subsection{The auxiliary square}
The residue identity of Section~\ref{sec:atwo} determines the
coefficient of $f^2$ in the first coordinate. We combine this
coefficient with Lemma~\ref{lem:phdelete} before summing over $f$.

For $\xi=\bar\xi_\upsilon$ put
\[
 \omega(n)=\mathcal L(n)^2\gamma_3^{\rm mult}(n)\chi_n(\epsilon)^{-3},
 \qquad \Omega=\omega^6=\vartheta^{12},
\]
where the superscript denotes complete multiplicative extension
from primes, so $\gamma_3^{\rm mult}=G\xi_4$ by
Section~\ref{sec:sum}.

For squarefree \(a\), the primes of \(a\) contribute
\(\gamma_1(a)\omega(a)\) to the reflection of \(\mathcal U\).
Indeed, by \cite[(3.19)]{Hu} and \eqref{eq:phsheet},
\[
 s_{p,1,0}=\gamma_1(p)\gamma_3(p),\qquad
 -2-2\equiv2\pmod6,\qquad 1-4=-3.
\]
The first exponent is that of the symbol between two primes of
\(a\), as in \(\gamma_1(a)\). The second combines the unit
exponents of the local factor and of \([a]^{-2}\). The remaining
numerator primes give the quadratic symbol of \cite[(3.27)]{Hu}.

Let $H(d,m)$ be the coefficients of \eqref{eq:atwo2}. For coprime
squarefree $a,f$ put $d=af^2$. That equation gives
\begin{align*}
 &q_d^{1/12-1/2}
 \operatorname*{Res}_{u=1/6}
      \sum_m\frac{\xi(m)H(d,m)}{q_m^{1+u}}\\
 &\hspace{9mm}=
 \xi(f)\gamma_1(f)\gamma_2(f)Q_a(f)
               q_a^{1/12}\gamma_1(a)\rho(\upsilon a).
\end{align*}
Indeed, on writing \(m=fm_0\), we have
\[
 H(f^2,f)=q_f^2\gamma_1(f)\gamma_2(f),\qquad
 q_f^{-5/6}q_f^2q_f^{-7/6}=1,\qquad
 \frac{\omega(d)}{\omega(a)}=\mathcal L(f)^4.
\]
Thus the scalar multiplying the original sum is
\begin{align*}
 \xi(f)\gamma_1(f)\gamma_2(f)Q_a(f)\mathcal L(f)^4
       &=\mu(f)(\Lambda G)(f)\vartheta(f)^4 Q_f(r),
\end{align*}
by \cite[(3.3), (3.5)]{Hu} and reciprocity. We use this scalar
for every \(a\) coprime to \(f\), treating the higher powers in
\(a\) by the projections in \eqref{eq:prenative}.

Before inserting the Euler products we therefore consider
\begin{equation}\label{eq:phinitial}
 \sum_f^*\mu(f)(\Lambda G)(f)\vartheta(f)^4
 \sum_{\substack{[r]\\(r,f)=1}}
 W(q_r q_f^2/D)q_r^{1/12}\rho(r)Q_f(r)
                       \mathcal U^{[f]}(r;Z/q_f^4).
\end{equation}
By \eqref{eq:phdelete} this is
\begin{align}
 &\sum_{\substack{e,g\\eg\ {\rm squarefree}}}
      \psi(e)\mu(g)(\Lambda G)(g)\vartheta(g)^4\phi(g)
 \notag\\
 &\quad{}\times
 \sum_{[r]}W(q_r q_{eg}^2/D)q_r^{1/12}\rho(r)Q_g(r)
                   \mathcal U_e(r;Z/(q_e q_g^4)).
 \label{eq:phbare}
\end{align}
Here \(\mu(e)^2(\Lambda G)(e)\vartheta(e)=\psi(e)\).
Since \(\ord_p A=1\) for \(p\mid e\), the product
\(Q_g(r)\chi_A(r)\) imposes \((eg,r)=1\). The exponents of \(A\)
at primes of \(g\) remain unrestricted by this substitution.

\subsection{Insertion of the Euler products}
We insert the Euler factors of Section~\ref{sec:localmatrix}
by dilating the two test functions.

In the centered Mellin variable \(z=x+1/12\) the outer
factor is \(\sqrt D\,D^z\), the second scale is \(C=D^2/Z\),
and the two global factors are
\begin{equation}\label{eq:phcomplete}
 L^S(1/2+6z,\Omega)L^S(3/2+6z,\Omega).
\end{equation}
For each reflected numerator $\mathcal J$ in \eqref{eq:phinitial}
we also insert the local factors
\begin{equation}\label{eq:phdthree}
 d_{3,p}=1-\Omega(p)q_p^{-3/2-6z}
 \quad\text{if}\quad
 p^2\mid a\quad\text{or}\quad (p\nmid af,\ p\mid\mathcal J).
\end{equation}
These primes are exactly the complement of the three cases for
\(F\) in \eqref{eq:atwo11}. Indeed
\[
 p\mid f\ \text{or}\ \ord_p a=1
      \quad\Longrightarrow\quad \ord_p\mathcal J=0
\]
by \eqref{eq:phdelete} and \cite[(3.19)]{Hu}, respectively.
For \(p\nmid af\) the unrestricted local term requires
\(p\nmid\mathcal J\).

Write $b$ for the index of \eqref{eq:phcomplete}, and $\ell$
for the squarefree product of the nonconstant choices in
\eqref{eq:phdthree}. Put
\begin{equation}\label{eq:phdilation}
 K(b,\ell)=q_b^{5/2}\sigma_{-1}(b)\Omega(b)
              q_\ell^{3/2}\mu(\ell)\Omega(\ell),\qquad
 \sigma_{-1}(b)=\sum_{w\mid b}q_w^{-1}.
\end{equation}
The corresponding substitutions in the original sum are
\[
  (D,Z)\longmapsto
   \left(D/q_{b\ell}^6,\ Z/q_{b\ell}^{12}\right)
     \quad\text{with multiplier }K(b,\ell).
\]
Indeed the substitution leaves \(C\) fixed and multiplies
\(\sqrt D\,D^z\) by \(q_{b\ell}^{-3-6z}\). In particular,
\[
 K(b,\ell)q_{b\ell}^{-3-6z}
 =\frac{\sigma_{-1}(b)\Omega(b)}{q_b^{1/2+6z}}
  \frac{\mu(\ell)\Omega(\ell)}{q_\ell^{3/2+6z}} .
\]
The index \(b\) is unrestricted, including at the primes of \(\ell\)
and the prescribed primes below.

For Mellin inversion, first choose the line for the reflected index
in the half-plane of absolute convergence of
\cite[Theorem~3.5 and (3.26)]{Hu}, then take \(\Re z\) sufficiently
large. At the primes of \(h\) in Hu's factorization the local
coefficients are bounded by fixed powers of the prime norms,
and \eqref{eq:rrpulse} gives polynomial growth of \(\rho\).
Equivalently, expand the products and dilate the weights for each
reflected index before summing. For fixed \(D\) the support of
\(W\) leaves only finitely many \(b,\ell,f,[r]\).

Write \(\ell=yjtv\). The primes of \(y\) impose \(y^2\mid a\).
At the remaining primes of \(\ell\) we require divisibility of
\(\mathcal J\). For \(p\nmid af\), \eqref{eq:phdelete} gives
\[
 \mathcal U(r;Y)-\mathcal U^{[p]}(r;Y)
 =q_p^{-1}\mathcal U(r;Y)
  +Q_p(r)\vartheta(p)^{-3}\mathcal U_p(r;Yq_p^3).
\]
For several primes we use inclusion and exclusion in
\eqref{eq:phdelete}, retaining $(f,\mathcal J)=1$. Let $j$ be
the product of the primes contributing the second term and $tv$
the product of those contributing the first. In the expansion
\[
 \one_{(tv,a)=1}=\sum_{t'\mid(tv,a)}\mu(t')
\]
write \(t=t'\), so \(L=y^2t\mid a\) and the outer multiplier
is \(\mu(t)/q_{tv}\). The expression before reflection is defined
for all \(a\). The M\"obius sum restores \((tv,a)=1\), so the
complementary identity is applied only at primes not dividing \(a\).

\subsection{The complete sum before reflection}
For each \(X\) and each choice in
\eqref{eq:preword}--\eqref{eq:prelengths}, we include the
local factors of Section~\ref{sec:primelocal} at the prescribed
primes. We retain the notation
\(P_H,P_J,P_R,\mathcal C_X,D_X,Z_X,m_p(A)\) of that section.

For \(X=1\) the products are empty and \(D_X=D,\ Z_X=Z\). Put
\begin{equation}\label{eq:phscales}
 \begin{gathered}
 \ell=yjtv,\qquad L=y^2t,\qquad G=gj,\qquad A=c h_0^3,\\
 D'=\frac{D_X}{q_{b\ell}^6 q_{eg}^2},\qquad
 M'=\sqrt{D' q_{P_H}},\qquad Z'=\frac{Z_X q_j^3}{q_{b\ell}^{12}q_e q_g^4}.
 \end{gathered}
\end{equation}
In the Poisson calculation \(G=gj\) is an ideal. In \(\Lambda G\)
the letter \(G\) still denotes the character of Section~\ref{sec:sum}.
For each choice of the local terms at \(X\), put
\begin{align}
 \mathcal P_X={}&\mathcal C_X
 \sum_{\substack{b,e,g,y,j,t,v\\eg\ell X\ {\rm squarefree}}}
 K(b,\ell)\frac{\mu(t)}{q_{tv}}\vartheta(j)^{-3}
   \psi(e)\mu(g)(\Lambda G)(g)\vartheta(g)^4\phi(g)
 \notag\\
 &{}\times
 \sum_{\substack{[r]\\L\mid r,\ (r,X)=1}}
 W(q_r/D')q_{rP_H}^{1/12}\rho(rP_H)
 Q_{G}(rP_H)\prod_{p\mid X}\chi_p(r)^{R_p}
 \notag\\
 &{}\times
 \sum_{\substack{c,h_0,\ c\ {\rm squarefree}\\
                 \ord_p A=1\ (p\mid ej)}}
  \frac{\gamma_2(c)\vartheta(A)\chi_A(rP_J)}{\sqrt{q_c}\,q_{h_0}}
 I(q_A/Z')\prod_{p\mid X}m_p(A).
 \label{eq:physical}
\end{align}

Sum over \(X\) and the local terms. For \(X=1\) we have just
identified \eqref{eq:physical} with \eqref{eq:phinitial} completed
by \eqref{eq:phcomplete} and \eqref{eq:phdthree}.
Section~\ref{sec:primelocal} proves the formula for general \(X\),
including \(Q_G(r)\mapsto Q_G(rP_H)\). We retain \((r,X)=1\)
even when \(R_p=0\).

\subsection{Orbital summation and the local Fourier table}
We expand the residue in \eqref{eq:physical} by \eqref{eq:rrpulse}
and apply orbital summation as in Section~\ref{sec:not}. The
resulting local Fourier coefficients will distinguish the
principal and nonprincipal terms.

Fix \(V=V_+\) or \(V_\alpha\) in \eqref{eq:rrpulse}, with
\(\alpha=1\) for \(V_+\). Write \(r=Lr'\) and apply
\eqref{eq:orbitformula} to \(r'\) with
\[
 \chi=\alpha,\qquad J=1,\qquad
 \text{modulus }mAGX,\qquad \text{length }D'/q_L .
\]
The finite function is periodic modulo \(mAGX\) and invariant
under \(\Gamma\), by sixth-power invariance of the symbols and
a change of variable in the Gauss sum. Since \(-1\in\Gamma\),
either sign in the finite Fourier transform gives the same sum.

For fixed \(m,A\) let \(\widetilde W_{y,\alpha}\) denote the
orbital transform of the lift \(\varphi\) of \(W(x)V(y/\sqrt x)\),
where \(y=q_m/M'\). We have \(\varphi(0)=0\). Moreover
\[
 \ell_x\in(K_S^\times)^6,\qquad K_S^\times=T_0\{\ell_x:x>0\},
 \qquad \alpha|_{T_0}=1\ \Longleftrightarrow\ \alpha=1.
\]
Thus the zero frequency in \cite[(3.31)]{Hu} occurs only for
\(\alpha=1\). In this case the continuous factor is
\(\operatorname{vol}(T_0/\Gamma)\widehat\varphi(0)\) and the
finite transform is evaluated at zero.

At a nonzero frequency $\nu$ the $r$-sum and the arithmetic
coefficient of $A$ together give
\begin{equation}\label{eq:phorbit}
 \begin{split}
 &\frac{D'}{q_L\sqrt{q_{m A G}}}\,
 \alpha(P_H L)\bar\alpha(m)\alpha(A G X)\bar\alpha(\nu)
 \widetilde W_{q_m/M',\alpha}
       \left(\frac{q_\nu D'}{q_L q_{m A G X}}\right)
 I(q_A/Z')\\
 &\hspace{15mm}{}\times
 \left(\prod_{p\mid X}m_p(A)\right)
 \left(\prod_{p<p',\ p,p'\mid X}
       \chi_p(p')^{2R_pR_{p'}-R_pH_{p'}-R_{p'}H_p}\right)
 \prod_p \mathfrak F_p .
 \end{split}
\end{equation}
The outer factors in \eqref{eq:physical} remain unchanged. The
pair factors for \(p,p'\mid X\) cancel by \eqref{eq:prehighCRT}.
We retain \(\ord_p A=1\) for \(p\mid ej\). The character factor is
\[
 \alpha(P_H L)\bar\alpha(m)^2\alpha(mAGX)\bar\alpha(\nu)
 =\alpha(P_H L)\bar\alpha(m)\alpha(AGX)\bar\alpha(\nu).
\]
The following finite calculation also applies to $\nu=0$,
with the zero term of \cite[(3.31)]{Hu}.

At $p$ put $q=q_p$ and
\[
 \begin{gathered}
 i=\ord_p m,\quad j_0=\ord_p c,\quad v_0=\ord_p h_0,\quad
 a=j_0+3v_0,\quad \kappa=\ord_p L,\quad b_p=\ord_p G,\\
 C_p=b_p+\ord_p X,\quad B_p=3b_p+R_p,\quad
 n=i+a+C_p,\quad d=i-a-B_p,\quad E_p=B_p-C_p-\kappa-H_p .
 \end{gathered}
\]
Use $H_p=R_p=0$ off $X$. For $\nu\ne0$ define
\[
 \nu_p^\circ=\frac{\nu}{p^{\ord_p\nu}}\prod_{p'\ne p}(p')^{E_{p'}}.
\]
For $n>0$ set
\[
 \mathfrak T_p(n,d)=
 \begin{cases}
 q^{-1/2}\gamma_{-d}(p)\chi_p(\nu_p^\circ)^d
                  \one_{\ord_p\nu=n-1},&6\nmid d,\\
 \one_{\ord_p\nu\ge n}-q^{-1}\one_{\ord_p\nu\ge n-1},&6\mid d .
 \end{cases}
\]
We evaluate the symbol only on the support of the indicator
and take $\ord_p0=+\infty$. The local factors are
\begin{equation}\label{eq:physicalCRT}
\mathfrak F_p=
\begin{cases}
 1,& n=0,\\
 q^{(v_0+b_p)/2}\gamma_1(p)^i\gamma_2(p)^{j_0}\vartheta(p)^a
              \mathfrak T_p(n,d),
    &p\nmid LX,\ i\le1,\ n>0,\\
 q^{\kappa-i/2}\chi_p(\nu_p^\circ)^i\one_{\ord_p\nu=\kappa},
    &p\nmid X,\ a=C_p=0,\ i>\kappa,\ i\ge2,\\
 q^{v_0/2}\gamma_2(p)^{j_0}\vartheta(p)^a
                     \mathfrak T_p(n,d),
    &p\mid X,\ i=0,\\
 q^{(v_0+H_p)/2}\gamma_i(p)\gamma_2(p)^{j_0}\vartheta(p)^a
                     \mathfrak T_p(n,d),
    &p\mid X,\ i=H_p+1,\\
 0,&\text{otherwise}.
\end{cases}
\end{equation}

We also require $(LP_J,A)=1$. When $p\mid L$ and $n=0$,
the first case imposes no restriction on $\nu$.
At $p\mid G$, $i=j_0=0$ and $v_0=1$, we have
$n=4$, $d=-6$ and hence
\[
 \mathfrak F_p=q\vartheta(p)^3
   \big(\one_{\ord_p\nu\ge4}-q^{-1}\one_{\ord_p\nu\ge3}\big).
\]
In particular on $\ord_p\nu\ge4$ the factor $1-q^{-1}$
persists even in this first term of the odd $v_0$ sum.

To derive \eqref{eq:physicalCRT} we distinguish the absence of
a character from the principal character extended by zero. Put
\[
 U_p(v)=
 \begin{cases}
 1,&a+C_p=0,\\
 \chi_p(v)^{a+B_p},&a+C_p>0 .
 \end{cases}
\]
Before taking account of the unit parts from the other primes,
the local multiplier is
\begin{align*}
 &q^{(v_0+b_p-i)/2}\gamma_2(p)^{j_0}\vartheta(p)^a\\
 &\quad{}\times\sum_{x\bmod p^i}\chi_p(x)^i
 \frac1{q^n}\sum_{v\bmod p^n}
  U_p(v)
 e\left(\frac{v(p^{a+C_p+\kappa+H_p}x-\nu)}{p^n}\right).
\end{align*}
If $i=0$ the $x$-sum is a single constant term.
In particular $p\mid X$ forces $v$ to be a unit even if
$a+B_p\equiv0\bmod6$.

For \(p\nmid LX\) and \(i=1\) the \(x\)-sum is
\(\sqrt q\,\gamma_1(p)\bar\chi_p(v)\). Summing over lifts of
\(v\) gives \(\mathfrak T_p\) as in \eqref{eq:table}. If
\(p\nmid X\) and \(a+C_p>0\), the support conditions give
\(\kappa=0\) and \(p\nmid v\). For \(i\ge2\), summation over
the lifts of \(x\bmod p^{i-1}\) then gives zero.

For \(p\nmid X\) and \(a+C_p=0\), the average over \(v\) imposes
\(p^\kappa x\equiv\nu\bmod p^i\). If \(0<i\le\kappa\le2\),
the complete character sum vanishes. If \(i>\kappa\), then
\[
 \#\{x\bmod p^i:p\nmid x,\ p^\kappa x\equiv\nu\bmod p^i\}
     =q^\kappa\one_{\ord_p\nu=\kappa}.
\]
All these lifts have the same unit character. This gives the
third case of \eqref{eq:physicalCRT} and agrees with the second
for \(i=1,\kappa=0\).

For \(p\mid X\), we have \(H_p\in\{0,1,2\}\) and \(p\nmid v\).
If \(0<i\le H_p\) the full unit character sum vanishes, and for
\(i>H_p+1\) summation over lifts gives zero. At \(i=H_p+1\) the
\(x\)-sum equals \(q^{H_p+1/2}\gamma_i(p)\bar\chi_p(v)^i\),
which gives the fifth case.

\subsection{Interactions between distinct primes}
We compute the factors coupling two distinct primes in the
Chinese remainder theorem. This yields the arguments
$\nu_p^\circ$ above and the pair factor canceled in
Section~\ref{sec:primelocal}.

Put $S_p=\kappa+H_p$, $T_p=\kappa+\ord_p P_J$. Then
\[
        B_p+C_p+T_p\equiv-E_p\pmod6.
\]
Indeed, \(2R_p+\ord_pP_J-H_p\equiv0\pmod6\) by
\eqref{eq:pretable} and \(K_p\equiv H_p\bmod3\), including
\(u=0,\ J=4\).

A prime on a local index refers to \(p'\ne p\). Denote the
parts prime to \(p\) by \(m_*,A_*,G_*,X_*,(LP_H)_*\).
In the Chinese remainder decomposition at \(p\), the substitutions
\[
 v\longmapsto m_*A_*G_*X_*v,\qquad
 x\longmapsto x/(A_*G_*X_*(LP_H)_*)
\]
give the exponent of $\chi_p(p')$ as
\[
        (a+B)(i'+a'+C')-i(a'+C'+S')+aT'+B\kappa'+3b_p H'.
\]
The last three terms use
$\chi_A(LP_J)\prod_{p\mid X}\chi_p(L)^{R_p} Q_G(LP_H)$.
By reciprocity we add the contribution at $p'$ and the
exponent $4aa'$ from $\gamma_2(c)$. Modulo six we obtain
\begin{align*}
 &(i-a)E'+(i'-a')E+B(C'+\kappa')+B'(C+\kappa)
                              +3b_p H'+3b_{p'}H\\
 &\hspace{9mm}\equiv dE'+d'E+2R_p R_{p'}-R_pH_{p'}-R_{p'}H_p.
\end{align*}
The first two exponents give precisely the change of argument
to $\nu_p^\circ,\nu_{p'}^\circ$ in \eqref{eq:physicalCRT}.
The remaining three give the pair factor of \eqref{eq:phorbit}.
In particular no extra interaction remains between the prescribed
primes and $L,G$ or between $G$ and $L$.

\section{The inverse cubic reflection at prescribed primes}\label{sec:primelocal}

In this section we determine the terms whose cubic reflection gives
\eqref{eq:atwo15} and \eqref{eq:atwo17}. We combine the normalized
components of Section~\ref{sec:localmatrix} with the class identity
\eqref{eq:phsheet} of Section~\ref{sec:physical}. The argument of the
sextic residue is unrestricted, so all higher powers must be retained.

\subsection{Projected coefficients and unit characters}
We determine the unit characters in the local projections
of Section~\ref{sec:localmatrix}.

Fix a squarefree ideal \(X\). For \(p\mid X\), put \(q=q_p\)
and write each term of the expansion as
\begin{equation}\label{eq:preword}
 c_0 q^{-a_0} t^k h^l T_p^\tau P_{K,H},\qquad
 a_*=a_0-k/12,\quad x=z-1/12 .
\end{equation}
Here $c_0$ is independent of the units $\upsilon,\epsilon$, and we use
\[
 \delta=\chi_p(\upsilon),\quad \kappa=\chi_p(\epsilon),\quad
 t=\vartheta(p)^2\delta^2\gamma_3(p)\kappa^{-3}q^{-x},
 \qquad h=\vartheta(p)^{-1}\kappa^4q^{-w}.
\]
The local components and their two shifts are
\[
\begin{array}{c|rr|rr}
 P&K&H&a&b\\\hline
 A&0&0&0&0\\
 B&3&0&2&1\\
 D&4&1&1&0\\
 E&2&2&-2&-2
\end{array}
\qquad
 2a+K\equiv b,\quad 2b+H\equiv a\pmod6 .
\]

We sum over the two normalized classes with weights \(1\) and
\(\bar\xi_\upsilon(\beta^\circ)\), where
\(\xi_\upsilon(m)=\chi_m(\upsilon)\). Since \(T_p^\tau\) gives
\([m]=\beta^\circ[p]^{-b-2\tau}\), the unit factor relative to
\(\bar\xi_\upsilon(m)\) is
\[
 (\delta^2\kappa^{-3})^k\kappa^{4l}\delta^{-b-2\tau}
 =\kappa^{-3k+4l}\delta^{2k-b-2\tau}.
\]

On expanding $F$ by \eqref{eq:atwo11}, the triples $(k,l,\tau)$
modulo $(6,6,3)$ in $F,P_{12},P_{\ge3}$ are
\[
\begin{array}{c|l}
 A&(0,0,0),(2,4,1),(4,1,0),(4,3,1)\\
 B&(0,1,0),(0,3,1),(2,0,0),(4,4,1)\\
 D&(1,0,0),(3,4,1),(5,1,0),(5,3,1)\\
 E&(2,2,2).
\end{array}
\]
The factors \(d_1,d_3\) change \(k\) by multiples of six, and
multiplication by \((h q^{-2/3}t^3)^6\) adds \((18,6,0)\).
Consequently
\begin{equation}\label{eq:precong}
 k\equiv H\pmod2,\qquad 2k-b-2\tau\equiv -K+2l\pmod6 .
\end{equation}

For $p_i,p_j\mid X$, the required power on $\chi_{p_i}(p_j)$ is
\begin{equation}\label{eq:preW}
 W_{ij}=4l_i l_j-a_i K_j-b_i H_j\pmod6 .
\end{equation}
The term \(4l_i l_j\) comes from \eqref{eq:atwo12} and the other
two from normalization. The congruences for \(a,b\) give
\(W_{ij}\equiv W_{ji}\pmod6\).

\subsection{The sum before reflection}
In this subsection we determine the local factors of the sum
\eqref{eq:physical} in Section~\ref{sec:physical} that give the
preceding unit characters upon reflection.

Write \(r=\upsilon d\)
with \(d\) a prescribed generator prime to \(X\), and put
\[
 s=4l+3H,\qquad J\equiv4-s\pmod6,\quad 0\le J<6.
\]
For each \(p\mid X\) sum over the following pairs \((u,\sigma)\).
When \(J=0\) the divisibility condition concerns the entire index
\(A=c h_0^3\).
\begin{equation}\label{eq:pretable}
\begin{array}{c|c|c|c}
 J&u&\sigma&m_p(A)\\\hline
 1,2,3,5&1&s_{p,J,0}^{-1}&1\\
 0&1&q^{1/2}\gamma_4(p)&\one_{p\mid A}-q^{-1}\\
 4&1&-q^{-1/2}\gamma_2(p)&1\\
 4&0&1-q^{-1}&1
\end{array}
\end{equation}
In the first case \cite[Lemma~3.4, (3.19)]{Hu} gives
\[
 (s_{p,1,0},s_{p,2,0},s_{p,3,0},s_{p,5,0})
 =(\gamma_3(p)\gamma_1(p),1,\gamma_5(p)\gamma_3(p),1).
\]
Put
\[
 R_p=-K+2l-2u,\qquad B_p=s+4u,\qquad L_p=-2u,
 \quad P_H=\prod_{p\mid X}p^H,\quad P_J=\prod_{p\mid X}p^{uJ}.
\]
Write $P_R=\prod_{p\mid X}p^{R_p}$ with $R_p$ reduced to
$\{0,\ldots,5\}$ whenever ideal powers are needed. Define
\begin{align}
 \mathcal C_X={}&
 \prod_{p\mid X}\left(
 c_0 q^{k/2-a_*-H/12}\sigma\gamma_3(p)^k
              \vartheta(p)^{2k-l-2u}\right)
 \prod_{i<j}\chi_{p_i}(p_j)^{W_{ij}-B_i L_j-B_j L_i},
 \label{eq:prec}\\
 D_X={}&D\prod_{p\mid X}q^{-k},\qquad
 Z_X=Z\prod_{p\mid X}q^{l+2u-2k}.\label{eq:prelengths}
\end{align}

The exponent in \eqref{eq:prec} also satisfies
\begin{equation}\label{eq:prehighCRT}
 W_{ij}-B_i L_j-B_j L_i
       \equiv -2R_iR_j+R_iH_j+R_jH_i\pmod6.
\end{equation}
Indeed the left side reduces to
\(4(l_i-u_i)(l_j-u_j)-a_iK_j-b_iH_j\). Using
\(2K_i+H_i\equiv-3a_i,\ K_i-b_i\equiv-2a_i\pmod6\)
and \(3\mid2K_j+H_j\), we obtain
\[
 (2K_i+H_i-a_i)K_j+(K_i-b_i)H_j
 \equiv-2a_i(2K_j+H_j)\equiv0\pmod6 .
\]

For fixed choices the sum before reflection is
\begin{align}
 &\mathcal C_X
 \sum_{\substack{[r]\\(d,X)=1}}
 W(q_r/D_X) q_{rP_H}^{1/12}\rho(rP_H)
     \prod_{p\mid X}\chi_p(r)^{R_p}
 \notag\\[-2pt]
 &\hspace{12mm}\times
 \sum_{\substack{A=c h_0^3\\c\ {\rm squarefree}}}
 \frac{\gamma_2(c)\vartheta(A)\chi_A(rP_J)}
       {\sqrt{q_c}\,q_{h_0}}
 I(q_A/Z_X)\prod_{p\mid X}m_p(A).
 \label{eq:prephysical}
\end{align}
We retain \((d,X)=1\) even for \(R_p=0\). At fixed \(r\) we
reflect the cubic sum before summing over \eqref{eq:pretable}.
Linearity permits finite sums of these test functions.

\subsection{Cancellation at the prescribed primes}
The local sums in \eqref{eq:pretable} impose \((\mathcal J,X)=1\)
on the full reflected numerator of Section~\ref{sec:physical}.
We verify the cancellation, including the contribution of the
unit part of the frequency at each prime.

For \(p\nmid X\), write \(v=\ord_p d,\ n=\ord_p\mathcal J\).
Let \(u=1\) for a nonzero residue in the additive expansion of
\cite[Lemma~3.4]{Hu} and \(u=0\) for the spherical term. Then
\(v=0\Rightarrow u=0\Rightarrow6\mid v\). By
\cite[Theorem~3.5, (3.21)--(3.27)]{Hu}, the exponent of the
character on the unit part and the valuation of the frequency
are respectively
\begin{equation}\label{eq:prefreq}
 B=2u-v+2n,\qquad L=n-2u .
\end{equation}
For \(u=1\), \(n>0\) implies \(v\equiv4\pmod6\) by
\cite[(3.19)]{Hu}. For \(u=0\) the exponent is \(2n\bmod6\)
even if \(p\) divides both the squarefree factor and the cube
factor. Hence the two cofactors in \cite[(3.21)]{Hu} give the
exponent \(B_iL_j+B_jL_i\) at a pair of distinct primes.

Set \(\mathcal Q=\{p\mid X:J=0\}\). We expand
\[
 \prod_{p\in\mathcal Q}(\one_{p\mid A}-q_p^{-1})
  =\sum_{\mathcal T\subseteq\mathcal Q}
   \prod_{p\in\mathcal Q\setminus\mathcal T}(-q_p^{-1})
   \prod_{p\in\mathcal T}\one_{p\mid A}.
\]
Apply \cite[Theorem~3.5]{Hu} to each term with the divisibility
conditions at \(\mathcal T\). In Hu's notation take \(m=rP_J\),
\(h=(m)\), \(d=1\), \(r_{\rm Hu}=1\). Every \(p\in\mathcal Q\)
is prime to \(m\).

At each \(p\in\mathcal T\) the trivial additive twist contributes
\(q_p^{-1}\) times the spherical term without the divisibility
condition. Since the frequency and class in \cite[(3.21)]{Hu}
are unchanged, this cancels the term for
\(\mathcal T\setminus\{p\}\) before summation over the other primes.
The remaining contribution in \cite[(3.18)]{Hu} has \(n=0\)
and coefficient \(q^{-1/2}\gamma_2(p)\) before multiplication by
\(\sigma\).

For \(J=1,2,3,5\) only \(n=0\) occurs. For \(J=4\) let \(n\)
denote the valuation of the numerator in either summand.
In all these cases the analogues of \eqref{eq:prefreq} are
\[
               B_p+2n,\qquad L_p+n.
\]
By \eqref{eq:phsheet} the class of the reflected kernel contributes
$\kappa^{2(L_p+n)}$. Including $\chi_p(r)^{R_p}$, the exponents
of $\kappa,\delta$ are respectively
\[
 B_p+2L_p+4n=s+4n,\qquad R_p+2u-n=-K+2l-n.
\]
At \(n=0\) these agree with \eqref{eq:precong}. The period
and the change of scale give
\[
 \vartheta(p)^{2k-l-2u}\vartheta(p)^{2u-n}
       =\vartheta(p)^{2k-l-n},\qquad
 q^{l+2u-2k}q^{n-2u}=q^{l+n-2k}.
\]
After removing the common factor \(D^{1/2+z}(D^2/Z)^w\),
the Mellin weight is \(q^{-k(1/2+z)-(l+n)w}\). At \(n=0\)
the remaining powers of \(q\) satisfy
\[
 q^{k/2-a_*-H/12}q^{H/12}q^{-k(1/2+z)}
      =q^{-a_*-kz}=q^{-a_0-kx}.
\]

For \(J=4\) we have \(\ord_p(rP_J)=4u\), so \(u=1\)
forces a nontrivial additive twist. Write \(n=3m_0+j_0\) with
\(j_0=0,1\). By the coprimality conditions of
\cite[Theorem~3.5]{Hu} the only possibilities are
\[
 (a',c',n')_p=
 \begin{cases}
 (1,p^{j_0},p^{m_0}),&u=0,\\
 (p^n,1,1),&u=1 .
 \end{cases}
\]

For fixed \(n\) both terms give the same factors at all other
primes. Indeed, for \(p_i,p_j\mid X\) the total exponent of
the symbol, including \eqref{eq:prec}, is
\[
 W_{ij}+s_i n_j+s_j n_i+4n_i n_j .
\]
For \(p'\nmid X\) with parameters \((v',B',L')\), the change
from \(u=0\) to \(u=1\) is
\[
 4L'-2B'-2v'=-12u'\equiv0\pmod6
\]
by \eqref{eq:prefreq}.

For $n\equiv0,1\pmod3$ divide both coefficients by the spherical
value $W_{p,n}$. By \cite[Lemma~3.4]{Hu} their sum is
\[
 (1-q^{-1})-q^{-1/2}\gamma_2(p)
                   \frac{s_{p,4,n}}{W_{p,n}}
   =(1-q^{-1})+
    \begin{cases}q^{-1},&n=0,\\q^{-1}-1,&n>0\end{cases}
   =\one_{n=0}.
\]
Thus the sum over \eqref{eq:pretable} restricts \(\mathcal J\)
to \((\mathcal J,X)=1\), with local coefficient one after
extraction of the indicated powers.

\subsection{Unrestricted valuations}
We apply the residue relations of Section~\ref{sec:reslocal} at
\(p\nmid X\), first without the auxiliary square.

With \(v,u,n\)
as in \eqref{eq:prefreq}, take \(0\le j\le5,\ j\equiv v\pmod6\).
By \eqref{eq:rrperiod} and Proposition~\ref{prop:rrlocal} the
term with \(j=5\) vanishes. Put
\[
 (\lambda,C_j)=
 \begin{cases}
 (0,1),&j=0,1,2,\\
 (j+1,q^{(2-j)/6}\gamma_{j+1}(p)),&j=3,4,
 \end{cases}
 \quad
 S_{v,u,n}=
 \begin{cases}
 s_{p,j,n},&u=1,\\
 (1-q^{-1}\one_{v>0}) W_{p,n},&u=0 .
 \end{cases}
\]
By \cite[(3.6)]{Hu}, \(W_{p,3m}=q^{-m}\),
\(W_{p,3m+1}=q^{-m-1/2}\gamma_2(p)\) for \(m\ge0\), with
all other values zero. In the normalized components the local term is
\begin{equation}\label{eq:prenative}
 \begin{aligned}
 \mathcal N_p(v,u,n)
    & =q^{-v/2}\gamma_3(p)^{-v} C_j S_{v,u,n}\,
          t^v h^l T_p^\tau P_{K,H},\\
 l&=2v-2u+n,\qquad
 K\equiv-2v+3n+\lambda,\qquad H\equiv v-2\lambda\pmod6,\\
 2\tau&\equiv2v-b-2u+n+\lambda\pmod6 .
 \end{aligned}
\end{equation}
The ranges are as follows, with $n\ge0$, $n\equiv0,1\pmod3$,
and $v>0$ whenever $u=1$.
\[
\begin{array}{cccl}
 u&j&n&P_{K,H}\\\hline
 0&0&\text{all}& A\ (2\mid n),\ B\ (2\nmid n)\\
 1&0&0&A\\
 1&1&0&D\\
 1&2&0&E\\
 1&3&0&D\\
 1&4&\text{all}& B\ (2\mid n),\ A\ (2\nmid n).
\end{array}
\]
In particular the first case includes $v=0$ and $n\ge3$,
even when the prime occurs only in the reflected cube.

To prove \eqref{eq:prenative}, note that the reflected argument
contains \(q^{n-2u}\) and the first weight contains \(q^v\).
With the Fourier normalization the joint Mellin factor is
\(q^{-v(1/2+z)+v/12-lw}\). The period exponent and the exponent
of \(\kappa\) are respectively
\[
 2u-n=2v-l,\qquad
 B+2L=-2u-v+4n\equiv-3v+4l\pmod6.
\]

For \(j=3,4\) the reduction \eqref{eq:rrlocal} contributes
\(C_j\chi_p(\text{cofactor})^{-\lambda}\). Thus the exponent
of \(\delta\) satisfies
\[
 2v-b-2\tau\equiv2u-n-\lambda\pmod6.
\]
A solution exists since \(b\equiv K\equiv n+\lambda\pmod2\).
The second index is \(H\equiv v-2\lambda\pmod6\). For the first,
a prime of the free squarefree variable has \((B,L)=(1,-2)\),
so
\[
 K\equiv2B-L+\lambda\equiv-2v+3n+\lambda\pmod6 .
\]

The second component uses the full residue at the reduced argument.
Omitting \(p\) divides it by \(1+q^{-1}\) by \eqref{eq:rromit}.
The normalization in \eqref{eq:atwo11} restores this factor, also
for \(p\mid X\) with argument of valuation \(H\).

\subsection{Pair factors after residue reduction}
We verify that the factors for pairs of primes in
\eqref{eq:preW} agree with the residue reductions in
Section~\ref{sec:reslocal}, even when both valuations change.

Before the reductions by \(\lambda\), take the integral representatives
\[
 K=-2v+3n,\quad H=v,\qquad a=v-2n,\quad b=-n .
\]
They satisfy the shift congruences, and changing to any other
representatives with the same $(K,H)\bmod6$ leaves \eqref{eq:preW}
unchanged since $3\mid K-H$. For two primes outside $X$ direct
substitution gives
\[
 B_iL_j+B_jL_i\equiv4l_i l_j-a_iK_j-b_iH_j.
\]
For $p_i\mid X$, $p_j\nmid X$ one gets
\begin{align*}
 B_i L_j+B_j L_i+R_i v_j
 &\equiv s_i n_j-8l_i u_j+(2l_i-K_i)v_j\\
 &\equiv4l_i l_j-a_i K_j-b_i H_j.
\end{align*}
Here \(a_i\equiv H_i\pmod2\) and \(u_i=0\) implies
\(s_i\equiv0\pmod6\).

A reduction at \(p_j\) gives
\[
 (\Delta K_j,\Delta H_j)=(\lambda_j,-2\lambda_j),\qquad
 (-a_i+2b_i)\lambda_j\equiv-H_i\lambda_j\pmod6 ,
\]
precisely the symbol on the cofactor in \eqref{eq:rrlocal}.
When both primes are reduced, the second cofactor uses the new
valuation at the first prime. In either order the total change is
\[
 -H_i\lambda_j-(H_j-2\lambda_j)\lambda_i
 =-H_j\lambda_i-(H_i-2\lambda_i)\lambda_j .
\]
This proves \eqref{eq:preW} for simultaneous reductions. The only
pair factor outside the normalized components is
\(\prod_{i<j}\chi_{p_i}(p_j)^{4l_i l_j}\).

\subsection{The auxiliary square and the angular completion}
We now recover the auxiliary square and the two angular Euler
products of Section~\ref{sec:physical} for general \(X\).
In particular, we verify \eqref{eq:phdelete} with the additional
local factors.

For \(p\nmid X\) dividing the squarefree ideal \(f=eg\) take
\eqref{eq:preword} with
\[
 (k,l,\tau,P)=(2,0,0,B),\qquad
 a_0=7/6,\quad c_0=\gamma_1(p)\gamma_2(p).
\]
Here $J=4$. Assign $p$ to $e$ for $u=1$ and to $g$ for $u=0$.
The two twists are $\chi_p(r)$ and $Q_p(r)=\chi_p(r)^3$,
respectively. For $p\mid e$, replace the cubic ideal $A$ by
$pA$, so the new ideal has valuation one at $p$. The identity
\[
 \gamma_2(pc)=\gamma_2(p)\gamma_2(c)\chi_p(c)^4
\]
removes the original fourth-power twist. Division by the new
unit symbol contributes $\chi_p(rP_J)^{-1}$, with $P_J$ here
formed from $X$ only. For $p_i\mid X$ the additional pair exponent,
including the latter division when $u=1$, is
\[
 -3H_i+2uB_i-4u L_i-u u_i J_i
       \equiv3H_i(1-u)\pmod6.
\]
Indeed \(2B_i-4L_i-u_iJ_i\equiv3H_i\pmod6\) for \(u_i=1\)
and for \(u_i=0,\ J_i=4\). For two primes of \(e\) the exponent
\(4\) in \eqref{eq:prec} cancels the exponent \(-4\) from the
change in \(\gamma_2\). For a pair of primes of \(f\) with at
least one in \(g\) the exponent is zero. This leaves the quadratic
twist \(Q_g(rP_H)\). Including \(c_0\), the coefficients are
\[
 -\gamma_1(p)\gamma_2(p)\vartheta(p)\quad (p\mid e),\qquad
 (1-q^{-1})\gamma_1(p)\gamma_2(p)\vartheta(p)^4\quad(p\mid g).
\]
The two lengths become \(D_X/q_f^2\) and \(Z_X/(q_e q_g^4)\).

For \(p\nmid dfX\) we impose \(p\mid\mathcal J\) by subtracting
the terms with \(\ord_p\mathcal J=0\). For the latter take
\((k,l,\tau,P)=(0,0,0,A)\), \(a_0=0,\ c_0=1\). Again \(J=4\),
but the pair exponent lacks the summand \(-3H_i\).
Before reflection the difference is \(q^{-1}\) times the unchanged
sum plus the term with
\[
 \ord_p(A)=1,\qquad Z_X\longmapsto q^3 Z_X,\qquad
 \text{factor }\vartheta(p)^{-3}Q_p(rP_H).
\]
The calculation applies simultaneously at these primes and at
\(p\mid eg\). The only additional exponent, \(4\) for two primes
at which the cubic ideal changes, cancels as above. Denote by
\(j\) the product of the primes outside \(dfX\) at which we change
the cubic ideal. This gives \(Q_{gj}(rP_H)\) in \eqref{eq:physical}.

Finally, the factor \(q^{-2}t^6=\vartheta(p)^{12}q^{-3/2-6z}\)
is independent of the units and contributes no pair factor.
By \eqref{eq:phdilation} it multiplies the original coefficient
by \(q^{3/2}\vartheta(p)^{12}\) and replaces
\((D_X,Z_X)\) by \((D_X/q^6,Z_X/q^{12})\).

\subsection{The common arithmetic sum}
We combine the local identities with the sum of
Section~\ref{sec:physical}. This gives the arithmetic expression
used in both estimates of Section~\ref{sec:twoest}.

The two terms of \eqref{eq:prenative} for $(v,u,n)=(0,0,0),(1,1,0)$
together with the auxiliary square give exactly $F$ in
\eqref{eq:atwo11}. The terms for $(0,0,1),(2,1,0)$ are respectively
\[
 h q^{-1/2}\gamma_2(p) B,\qquad
 h^2 q^{-1}t^2 T_p^{-1} E .
\]
Here \(s_{p,2,0}=1\). Every remaining term of \eqref{eq:prenative}
has \(l\ge3\). As in Section~\ref{sec:physical}, multiply each term
outside \(F\) by \(d_3\) before inserting the additional terms.
At each \(p\mid X\) take exactly one term of
\[
             h q^{-4/3}t^4\gamma_5(p) F +P_{\ge3}.
\]
We sum over $X$ coprime to the auxiliary square and to the primes
at which the preceding $d_3$ factors were selected. After cubic
reflection and apart from the two full angular factors, the
local expression is therefore
\begin{equation}\label{eq:preretained}
 F+P_{12}+P_{\ge3}
       +d_3\sum_{\substack{v,u,n\\2v-2u+n\ge3}}\mathcal N_p(v,u,n).
\end{equation}
We form the product coefficient by coefficient, retaining the
exterior symbol product following \eqref{eq:preW}. The identity
holds for every finite choice of exponents and hence on lines of
absolute convergence. The exponents in \(d\) and in the reflected
cube are unrestricted.

We thus define
\begin{equation}\label{eq:fullP}
 \mathcal P(W,I)=\sum_X^*\ \sum_{\mathfrak a_X}\mathcal P_X .
\end{equation}
Here \(\mathfrak a_X\) runs over the indicated terms at \(p\mid X\),
including the choices in \eqref{eq:pretable}, and \(\mathcal P_X\)
is given by \eqref{eq:physical}. The choice \(X=1\) occurs once.
Its summand with \(b=\ell=e=g=1\) is \(\mathcal P_0(W,I)\) of
\eqref{eq:unmod}.

For fixed \(Z\) the sum is finite. Indeed, \(D'\gg1\) gives
\[
 q_{b\ell}^{6}q_{eg}^{2}\prod_{p\mid X}q_p^{k_p}\ll D.
\]
At fixed \(k_p\), \eqref{eq:atwo15} and \eqref{eq:atwo17} allow
only finitely many local terms.

\section{The nonprincipal characters away from the prescribed primes}
\label{sec:highnative}

In this section we bound the nonprincipal terms of
\eqref{eq:phorbit} for \(X=1\). We apply \eqref{eq:grh} to the
finite-order character and Theorem~\ref{thm:density} to the
inverse sum. Section~\ref{sec:highextra} extends the argument
to the prescribed primes of Section~\ref{sec:primelocal}.
Throughout, \(63/88\le r_0\le134/187\).

For \(\alpha\in\widehat V_S\), the duality in
\cite[Proposition~3.1 and (3.4)]{Hu} gives a unit class
\(\epsilon_\alpha\) with
\(\alpha(m)=\xi_{\epsilon_\alpha}(m)\) on prescribed generators.
Including \(\bar\alpha(m)\alpha(A)\) in \eqref{eq:physicalCRT},
the exponents \(E_p\) give the two inverse characters at the free
primes with common Kummer parameter
\begin{equation}\label{eq:phparameter}
     \frac{\nu G^2}{\epsilon_\alpha L}
                  \prod_{p\mid X}p^{R_p-1-H_p}
           \pmod{K^{\times6}} .
\end{equation}
A nonzero frequency \(\nu\) is nonprincipal precisely when
\eqref{eq:phparameter} is not a sixth power. We treat the principal
and zero frequencies in Section~\ref{sec:principal}.

\subsection{The nonprincipal estimate and the dual length}
We determine the dual length in \eqref{eq:phorbit} and separate
the sixth-power part of the parameter \eqref{eq:phparameter}.
The remaining factor indexes the family in Section~\ref{sec:density}.

\begin{proposition}\label{prop:phnonprincipal}
For $X=1$ the total contribution $\mathcal P_1^{\rm np}$ from
nonprincipal $\nu$ to \eqref{eq:physical} satisfies
\begin{equation}\label{eq:phnonprincipal}
           \mathcal P_1^{\rm np}\al\sqrt{D U_0}\,U_0^{s(R_0)},
   \qquad R_0=\log Z/\log U_0,
\end{equation}
where \(s(R_0)\) is defined in \eqref{eq:denlong}. The same bound
holds for any subset of the tuples \((b,\ell,e,g)\), in particular
for the single tuple \((1,1,1,1)\).
\end{proposition}

\begin{proof}
For $X=1$ we use the integral representative of
\eqref{eq:phparameter} given by
\[
               w=\nu G^2y^4 t^5/\epsilon_\alpha=w_0 f_0^6,
                    \qquad (w_0)\ \text{sixth-power-free}.
\]
We decompose the sums smoothly into dyadic intervals
\[
  q_m\asymp M'/B_0,\qquad q_{w_0}\asymp T,\qquad q_{f_0}\asymp F.
\]
In the length bounds we suppress factors $Z^\eta$ for arbitrarily
small $\eta>0$. By \eqref{eq:phorbit} and \eqref{eq:phscales},
\begin{equation}\label{eq:phu}
 \begin{split}
  Z^{-\eta}\ll B_0\ll M_0,\quad
  q_\nu &\ll \frac{U_0 L j^4}{B_0(b\ell)^9 g^2},\\
   T F^6 &\ll \frac{U_0}{B_0 b^9\ell^3 v^6}.
 \end{split}
\end{equation}
Indeed,
\[
 \frac{M' Z'GL}{B_0D'}=
 \frac{U_0 L j^4}{B_0(b\ell)^9g^2},\qquad
 \frac{Lj^4G^2y^4t^5}{g^2}=(yjt)^6 .
\]
The transform decreases rapidly in \(q_m/M'\) and
\(q_\nu D'/(LmAG)\). The remaining coefficients grow at most
polynomially by \eqref{eq:physicalCRT}, and the support of \(I\)
gives \(b^{12}\ell^9eg^4\ll Z\). Absolute summation therefore
justifies both truncations after Poisson summation, even if the
original sum over \(r\) is empty.

On the support of \(W\), the argument of \(V\) is
\(\asymp B_0^{-1}\). Corollary~\ref{cor:rrsector} gives a factor
\(B_0^{-1/6}\) up to subpowers for the lift in \eqref{eq:phorbit}
and its fixed Euler derivatives. By \cite[Lemma~3.6 and the
estimates following its proof, p.~15]{Hu}, the transform grows
at most as \(O((1+|\log x|)^A)\) at zero for fixed \(A\).
Including the outer factors of \eqref{eq:physical}, we obtain
\begin{align}
 \frac{|K(b,\ell)|}{tv}\,
   \frac{D'}{L\sqrt{(M'/B_0)Z' G}}\, B_0^{-1/6}
    &=\sqrt{\frac D{U_0}}\,
        \frac{B_0^{1/3}}e\,\sigma_{-1}(b)b^4\ell v .
 \label{eq:phscale}
\end{align}
Here $\ell^3/(tv L j^2)=\ell v$.

\subsection{Local bounds at primes dividing \texorpdfstring{\(\nu GeL\)}{nu GeL}}
We apply the local formulas of Section~\ref{sec:physical} at
\(p\mid\nu GeL\).

Fix the parts of \(m,A\) supported on these
primes, and write \(A_0=\prod_{p\mid\nu GeL}p^{\ord_p A}\).
We claim that
\begin{equation}\label{eq:phlocal}
             \prod_{p\mid\nu G e L}|\mathfrak F_p|
                  \le\min\big(f_0,(A_0G^3 y^3)^{1/6}\big).
\end{equation}
For $p\nmid GL$, \eqref{eq:table} and the estimate following it
bound the absolute value by
\[
 \min\{q^{\lfloor v_0/2\rfloor},q^{\lfloor\ord_p(\nu)/6\rfloor}\},
 \qquad a=j_0+3v_0 .
\]
For \(p\nmid GL\) and \(i\ge2\), \eqref{eq:physicalCRT} gives
the bound \(1\). At \(p\mid L\), every nonconstant term satisfies
\[
 i>\kappa,\qquad \ord_p\nu=\kappa,\qquad
 |\mathfrak F_p|=q^{\kappa-i/2}\le q^{(\kappa-1)/2},
 \qquad \ord_p w=6.
\]
At \(p\mid G\) only \(i=0,1\) occur. By \eqref{eq:physicalCRT},
\[
\begin{array}{c|c|c|c}
 v_0 & \text{condition}&\ord_p\nu&|\mathfrak F_p|\ \text{at most}\\\hline
 2d      &\text{all }i,j_0&i+j_0+6d&q^d\\
 2d+1    &i\ne j_0 &6d+4&q^{d+1/2}\\
 2d+1    &i=j_0&6d+3+2i&q^d\\
 2d+1    &i=j_0&\ge6d+4+2i&q^{d+1}
\end{array}
\]
For \(v_0=2d\), both \(\lfloor(\ord_p\nu+2)/6\rfloor\) and
\((a+3)/6\) are at least \(d\). For \(v_0=2d+1\),
\((a+3)/6=d+1+j_0/6\), and the first exponent is at least
\(d+1\) except when \(i=j_0=0,\ \ord_p\nu=6d+3\), where
\(|\mathfrak F_p|\le q^d\). This proves \eqref{eq:phlocal}.

There are \(\al1\) choices for the fixed parts. Indeed,
\(p\mid\nu Ge,\ p\nmid L\) implies \(i+a\le1+\ord_p\nu\)
on the support of the local factor. In particular, for
\(p\mid e,\ p\nmid\nu\) we have \(a=1,\ i=0\).
The divisor bound suffices away from \(L\). At \(L\) use
\[
 \#\{m\le Z^{C_1}:\operatorname{rad}m\mid L\}
 \le Z^{C_1\eta}\prod_{p\mid L}(1-q_p^{-\eta})^{-1}
          \le Z^{C_1\eta+o(1)}
\]
for every fixed $\eta>0$.

\subsection{Separation of the free character sums}
We separate the two character sums to apply \eqref{eq:grh}
and the estimates of Section~\ref{sec:density}.

For \(p\nmid\nu GeL\)
the only nonconstant terms have \((a,i)=(0,i)\), \(i\ge1\),
or \((a,i)=(1,0)\). Including \(\alpha\), the coefficients are
\[
 q^{-i/2}\xi_{w_0}(p)^i,\qquad
 -q^{-1/2}\psi(p)\bar\xi_{w_0}(p)
\]
respectively, by
\(\gamma_1(p)\gamma_2(p)\vartheta(p)=-\psi(p)\)
from Section~\ref{sec:sum}.

We impose coprimality of the two remaining indices by M\"obius
inversion. Extracting a common squarefree divisor $d$ at the
free primes contributes
\[
 \frac{\mu(d)^2\psi(d)\xi_{w_0}(d)\bar\xi_{w_0}(d)}{q_d}
 =\frac{\psi(d)}{q_d}\one_{(d,w_0)=1}.
\]
The two M\"obius factors come from inclusion and exclusion and
the inverse coefficient, respectively. Only the squarefree
variable left after extraction must be coprime to \(d\). We use
\(\sum_{q_d\le Z^{C_1}}q_d^{-1}\ll_{C_1}1+\log Z\).

On each dyadic rectangle apply Fourier inversion in the logarithms
of the scaled norms. The derivative estimates preceding
\eqref{eq:phscale} give rapid decay in both Fourier variables,
which absorbs the polynomial factors in the character estimates.

Let \(\mathcal B_{v,\tau}\) denote \(\mathcal B_v\) with the
annular weight \(I_0(x)\) replaced by \(I_0(x)x^{\ii\tau}\).
Here and in Section~\ref{sec:highextra} we estimate the sum at
fixed \(\tau\) before integrating. The partitions in
\eqref{eq:dens} and \eqref{eq:extradensity} are independent of
\(\tau\). For \(|\tau|\le T^{j\kappa}\) use \eqref{eq:stand},
where \(j\) indexes the height intervals in the proof of
Theorem~\ref{thm:density}. For \(|\tau|>T^{j\kappa}\) and
\(T\ge Z^{1/100}\),
\[
 N^{1/2}\le Z^{1/2}\le T^{50}\le(1+|\tau|)^{50/\kappa}.
\]
This gives polynomial dependence on \(\tau\) in the pointwise
estimates. The moment estimates have the same dependence, also
for small \(T\), by the bounds on the seminorms of the weights.

By \eqref{eq:phparameter} and Section~\ref{sec:not}, the primitive
character inducing \(\xi_{w_0}\) is nonprincipal and its exterior
conductor divides \(\operatorname{rad}(w_0)\). Thus for \(M\gg1\)
and Fourier parameter \(t\), \eqref{eq:grh} with weight
\(x^{-1/2+\ii t}I_0(x)\) gives
\[
 \sum_a^{\prime}\frac{\xi_{w_0}(a)}{\sqrt{q_a}}
      (q_a/M)^{\ii t}I_0(q_a/M)\al (1+|t|)^{O(1)},
\]
where the prime indicates the prescribed omissions. The factor
\(M^{-1/2}\) cancels the \(\sqrt M\) in \eqref{eq:grh}.

For the inverse sum we use $\mathcal B_{w_0,\tau}$ at length
\begin{equation}\label{eq:phinverselength}
 \frac{Z'}{A_0}
 =\frac{Z j^6 y^3}{(b\ell)^{12} e g}
                  \frac1{A_0 G^3 y^3}
 \le\frac{Z}{b^{12}\ell^6}\frac1{A_0 G^3 y^3}.
\end{equation}
For fixed \(w,b,\ell,y,j,t,v\) we have \(g^2\mid(w)\), so the
divisor bound controls the number of choices for \(g\).
Each choice determines \([\nu]\), and the sum over \(e\) in
\eqref{eq:phscale} is harmonic. Hence for fixed \(b,\ell\)
and a fixed factorization of \(\ell\), the contribution of the
dyadic intervals is bounded up to subpowers by
\begin{equation}\label{eq:phdyad}
 \begin{split}
 &\sqrt{\frac D{U_0}}\,B_0^{1/3} b^4\ell v
 \int_{\mathbb R}\sum_{f_0\sim F}\sum_{w_0\sim T}
    \sup_{1\le Y\ll Z_1}\min(F,Y^{1/6})\\
 &\hspace{34mm}{}\times\mathcal B_{w_0,\tau}(Z_1/Y)
 \frac{d\tau}{(1+|\tau|)^A},
 \qquad Z_1=\frac{Z}{b^{12}\ell^6}.
 \end{split}
\end{equation}
Here \(A\) is arbitrarily large and fixed. We henceforth suppress
\(\tau\), estimating before integration. Lengths comparable to one
may be replaced by one in the supremum by adjusting the fixed
support constants.

\subsection{Summation over the characters}
We apply the density estimates of Section~\ref{sec:density} to
\eqref{eq:phdyad}.

On each dyadic interval for \(Y\) take a
common upper bound \(N\) for \(Z_1/Y\). Lemma~\ref{lem:extradensity}
with \(X=1\) gives
\[
     \sum_{w_0\sim T}\mathcal B_{w_0}(N)^2
                   \al T+T^{1/6}N^{5/6}.
\]
Indeed, take \(H=\max(T,NZ^\eta)\) in the proof of \eqref{eq:denm}
with \(\eta>0\) arbitrarily small. The Sobolev inequality in
the logarithm of the length and the finite Euler products of
Section~\ref{sec:sum} give the bound for all \(T\ge1\).

For $T\ge Z^{1/100}$ use \eqref{eq:dens} directly for
$0\le\delta\le5/6$. Each class with $\delta>5/6$ has cardinality
$\al T^{1/6}$. By Cauchy's inequality the sum of
$\mathcal B_{w_0}(N)$ over such a class is
\[
       \al T^{1/12}(T+T^{1/6}N^{5/6})^{1/2}
                     \ll T+T^{1/6}N^{5/12}.
\]
For $T<Z^{1/100}$ the elementary count $O(T)$ gives
\[
 T+T^{7/12}N^{5/12}\le T+Z^{1/240}T^{1/6}N^{5/12}.
\]
Thus it suffices to consider $0\le\delta\le5/6$ in \eqref{eq:dens},
allowing the additional factor $Z^{1/240}$ only for $\delta=5/6$.

Write $\Delta=d(\delta)$. Since
\[
 \min(F,Y^{1/6})Y^{-\delta/2}\le F^{(1-3\delta)_+},\qquad
 1+(1-3\delta)_+\le6(1-\Delta),
\]
the double sum in \eqref{eq:phdyad} is bounded, apart from
this additional factor and subpowers, by
\[
 F^{1+(1-3\delta)_+}T^{1-\Delta} Z_1^{\delta/2}
 \le\left(\frac{U_0}{B_0 b^9\ell^3v^6}\right)^{1-\Delta}
                   Z_1^{\delta/2}.
\]
The combined factor from the auxiliary indices satisfies
\[
 b^{-5+9\Delta-6\delta}
   \ell^{-2+3\Delta-3\delta} v^{-5+6\Delta}
     \le b^{-5/2}\ell^{-2}
\]
since $\Delta\le\delta\le5/6$. This bound is summable over
$b,\ell$ and all factorizations $\ell=yjtv$.

For \(\Delta\le2/3\), \eqref{eq:phu} gives
\(B_0^{\Delta-2/3}\ll Z^{2\eta/3}\). Maximizing as in
Corollary~\ref{cor:density} proves \eqref{eq:phnonprincipal}
in this range. For \(\Delta>2/3\) we have
\[
 B_0^{\Delta-2/3}U_0^{1-\Delta}
 =U_0^{1/3}(U_0/B_0)^{2/3-\Delta}\ll U_0^{1/3}
\]
since \(U_0/B_0\gg1\). The contribution is therefore at most
\[
             \sqrt{D/U_0}\,U_0^{1/3} Z^{5/12+1/240}
                     \le \sqrt{D U_0}.
\]
This includes the extra factor at $\delta=5/6$ and proves
the proposition.
\end{proof}

\section{The nonprincipal terms at the prescribed primes}\label{sec:highextra}

In this section we bound the nonprincipal terms of
\eqref{eq:physical} arising from the additional monomials of
Section~\ref{sec:primelocal}. We extend Theorem~\ref{thm:density}
to the twist in \eqref{eq:physicalCRT} and then sum the local
factors over the primes of \(X\).

\subsection{Density estimates with a fixed twist}
We adapt the argument of Section~\ref{sec:density} to a fixed
sextic twist, keeping the primes of $X$ omitted even when the
local character is trivial.

Let $X$ be squarefree of polynomial norm, $B_X=\prod_{p\mid X}p^{b_p}$,
$0\le b_p<6$, and set
\[
 \lambda_{v,X}(a)=\psi(a)\bar\xi_{v B_X}(a)\one_{(a,X)=1}.
\]
Write $M_{v,X},L_{v,X},\mathcal B_{v,X}$ for the sums and the supremum
of Sections~\ref{sec:sum} and~\ref{sec:density} with this character.

\begin{lemma}\label{lem:extradensity}
Let \(T\ge Z^{1/100}\) be of polynomial size. For every
\(\ep>0\) the orbits \(v\sim T\) with \((v)\) sixth-power-free
admit a partition into \(O_\ep(1)\) sets \(\mathcal V_\delta\),
\(0\le\delta\le1\), such that
\begin{equation}\label{eq:extradensity}
 \#\mathcal V_\delta\ll_\ep Z^\ep q_X T^{1-d(\delta)},\qquad
 \mathcal B_{v,X}(N)\ll_\ep Z^\ep N^{\delta/2}
 \quad(v\in\mathcal V_\delta,\ 1\le N\le Z).
\end{equation}
For all \(T\ge1\) of polynomial size, the same family satisfies
\begin{equation}\label{eq:extrasob}
 \sum_{v\sim T}\mathcal B_{v,X}(N)^2
 \al T+T^{1/6}(N q_X)^{5/6}\qquad(1\le N\le Z).
\end{equation}
\end{lemma}

\begin{proof}
Put \(C_X=\prod_{p\mid X}p^{6-b_p}\). Then
\[
 \bar\xi_{B_X}(a)\one_{(a,X)=1}=\chi_a(C_X)
\]
even when some \(b_p=0\). Thus for every \(\nu>0\),
\[
 \sum_{0<q_v\le H}^{[\,]}|M_{v,X}(Y)|^2\al H,\qquad
 1\ll Y\le H q_X^{-1}Z^{-\nu}.
\]
This is Lemma~\ref{lem:twistedinv} with $g=C_X$ and $Q=q_X$.

For polynomial $Y\ge1$, take
$H=\max(T,Y q_X Z^{2\nu})$. Average the identity
\[
 M_{v,X}(Y)=\sum_{a\mid\operatorname{rad}b}
 \frac{\mu(a)\lambda_{v,X}(a)}{\sqrt{q_a}}\,
 M_{vb^6,X}(Y/q_a)
\]
over \(q_b\le(H/T)^{1/6}\). The injectivity argument in
Theorem~\ref{thm:density}, with \(\nu\) arbitrarily small, gives
the first bound below. Lemma~\ref{lem:cubordinary} gives the second.
\begin{align*}
 \sum_{v\sim T}|M_{v,X}(Y)|^2
 &\al T+T^{1/6}(Y q_X)^{5/6},\\
 \sum_{v\sim T}|L_{v,X}(Y)|^4&\al Tq_X
                         \qquad (T\ge Z^{1/100}).
\end{align*}
Applying the Sobolev inequality on each logarithmic interval
in the first estimate and inserting the finite Euler products of
Section~\ref{sec:sum} gives \eqref{eq:extrasob}. This includes
small \(T\) since \(H\ge Z^{2\nu}\) and the moment is applied
only on the enlarged ball.

In the second estimate the parameters of Lemma~\ref{lem:cubordinary}
are
\[
 j=-1,\qquad \theta=\psi\,\xi_{C_X}^{\rm prim},\qquad
 E=X,\qquad Q=q_X,
\]
with both inner lengths equal to \(Y\) and outer length \(O(T)\).
The primitive character
\(\xi_{C_X}^{\rm prim}\) induces \(a\mapsto\chi_a(C_X)\)
away from \(X\). Its exterior conductor divides \(X\), and it
does not change the archimedean type. Omitting the primes of
\(X\) also accounts for \(b_p=0\).

The resulting conductor is \(\ll Tq_X\), so its logarithm is
\(O(\log T)\) for \(T\ge Z^{1/100}\). Enlarge \(C_0\) in the proof
of Theorem~\ref{thm:density} accordingly. For a rectangle of
lengths \(T^r,T^m\) the two moments give
\[
 \#\mathcal V_\delta(r,m)\al
 q_X \min\{T^{e(r)-r\delta},T^{1-2m\delta}\}.
\]
The cutoff $b=\min\{5/(5-2\delta),3/2\}$ in the proof of
Theorem~\ref{thm:density} gives \eqref{eq:extradensity}.

Retain the height index \(j\) in every class. For \(T\ge Z^{1/100}\)
the count is unchanged on taking the supremum in the pointwise
bound over \(I(x)x^{\ii t}\), \(|t|\le T^{j\kappa}\). Indeed,
the classes depend only on the zeros and \eqref{eq:stand} is
uniform in these weights. We use \eqref{eq:extrasob} for each
fixed \(t\) before Fourier integration.
\end{proof}

\subsection{Local Gauss sums and the dual variable}
We determine the twist in the dual variable and extend the
estimate of Section~\ref{sec:highnative} to all squarefree $X$.
As there, $D=Z^{r_0}$, $M_0=\sqrt D$, $U_0=Z/M_0$ and
$63/88\le r_0\le134/187$.

\begin{proposition}\label{prop:highextra}
In \eqref{eq:physical}, at each $p\mid X$ take one term of
\[
 h q^{-4/3}t^4\gamma_5(p)F
 \qquad\text{or}\qquad P_{\ge3}
\]
in \eqref{eq:atwo15} and \eqref{eq:atwo17}, expanded as in
\eqref{eq:preword} including all powers of the geometric series.
The sum of the nonprincipal contributions over these choices and
all squarefree $X$ is
\begin{equation}\label{eq:highextra}
 \al\sqrt{D U_0}\,U_0^{s(\log_{U_0}Z)}.
\end{equation}
The bound holds with absolute values taken after fixing \(X\)
and the local terms at each of its primes.
\end{proposition}

\begin{proof}
Write $\iota$ for the integer $u$ in \eqref{eq:pretable}.
Fix the local data at $p\mid X$ and put
\[
 i=\ord_p m,\quad j_p=\ord_p c,\quad d_p=\ord_p h_0,\quad
 a=\ord_p A=j_p+3d_p,\qquad j_p\in\{0,1\},
\]
where \(A=c h_0^3\). We have \(a=0\) if \(\iota J\ne0\).
Since \((r,X)=1\) and \(0\le H\le2\), the local absolute value
in \(g(rP_H,m)/q_m\) is
\[
 \begin{cases}
 1,&i=0,\\
 q^H\sqrt q/q^{H+1}=q^{-1/2},&i=H+1,\\
 0,&\text{otherwise}.
 \end{cases}
\]
For \(1\le i\le H\) the additive character is trivial and the
multiplicative character nontrivial. For \(i>H+1\) the sum over
lifts vanishes. The cubic coefficient has modulus
\(q^{-j_p/2-d_p}\). By \eqref{eq:pretable},
\(|\sigma m_p(A)|\le q^{\tau_p}\) with
\[
 \tau_p=\begin{cases}
 -1/2,&J=0,\ a=0,\ \text{or } J=4,\ \iota=1,\\
  1/2,&J=0,\ a>0,\\
  0,&\text{otherwise}.
 \end{cases}
\]

\paragraph{The dual argument.}
Let \(m_0,A_\circ\) denote the parts of \(m,A\) prime to \(X\).
In the transform modulo \(mAGX\) the factor at \(p\mid X\) is
supported on units and depends only on the residue modulo \(p\),
with character exponent \(R_p-i+a\). Summation over lifts gives
\[
 \nu=\nu'\prod_{p\mid X}p^{i+a}.
\]
In \eqref{eq:phorbit} we transfer $q^{-1/2}$ at each $p\mid X$
from the local transform to the orbital prefactor. Indeed
\eqref{eq:physicalCRT} gives
\[
 q^{-(i+a)/2}|\mathfrak F_p|=
 q^{-(\one_{i>0}+j_p)/2-d_p-1/2}
       \big|\sqrt q\,\mathfrak T_p(i+a+1,i-a-R_p)\big|.
\]
The orbital factor becomes
\(D'/\big(q_L\sqrt{q_{m_0A_\circ GX}}\big)\). With
\(d=i-a-R_p\), the remaining local factor satisfies
\[
 \begin{cases}
 |\sqrt q\,\mathfrak T_p(i+a+1,d)|\le1,&6\nmid d,\\
 \sqrt q\,\mathfrak T_p(i+a+1,d)
   =\sqrt q\,\one_{p\mid\nu'}-q^{-1/2},&6\mid d.
 \end{cases}
\]
Let \(X_1\mid X\) be the product of the primes at which we select
\(\sqrt q\,\one_{p\mid\nu'}\). Write
\(\nu'=X_1\nu''\) and \(\eta_p=\one_{p\mid X_1}\).
The selected factor has modulus at most \(q^{\eta_p/2}\).

By \eqref{eq:phparameter}, define
\[
 w=\nu''G^2 y^4 t^5/\epsilon_\alpha=w_0 f_0^6,\qquad
 b_p\equiv R_p-1-H+i+a+\eta_p\pmod6,\quad 0\le b_p<6 .
\]
Here $(w_0)$ is sixth-power-free. The substitution for $\nu$
adds $i+a+\eta_p$ to the original exponent $R_p-1-H$ at $p$.

Since \(2R_p+\iota J-H\equiv0\pmod6\), the coefficients on the
two free indices are \(\xi_{w_0B_X}\) and \(\mu\lambda_{w_0,X}\).
The primitive character inducing the first is nonprincipal exactly
when \(w_0B_X\notin K^{\times6}\). This allows \((w_0,X)\ne1\).
Its exterior conductor divides \(\operatorname{rad}(w_0)X\),
so its norm is \(\ll Tq_X\) for \(q_{w_0}\sim T\). Both sums
omit every \(p\mid X\), even when the local twists cancel.

\subsection{Lengths and powers of the norms}
We compare the lengths of the transformed sums with those of
Section~\ref{sec:highnative}.

Before including the powers of the primes in \(X\), the three
lengths are
\[
 D'_0=\frac{D}{(b\ell)^6(eg)^2},\qquad
 M'_0=\sqrt{D'_0},\qquad
 Z'_0=Z j^3/((b\ell)^{12}eg^4).
\]
The lengths of the original variable $r$, of $m_0$, and of $A_\circ$ are
respectively
\[
 D'_0\prod_{p\mid X}q^{-k},\qquad
 \frac{M'_0}{B_0}\prod_{p\mid X}q^{\mu_p},\qquad
 Z'_0\prod_{p\mid X}q^{z_p},
\]
where $q_m\asymp B_0^{-1}\sqrt{D'_0\prod_{p\mid X}q^{H-k}}$.
Put
\begin{align}
 \mu_p&=(H-k)/2-i,\qquad z_p=l+2\iota-2k-a,\qquad
 \nu_p=k+\mu_p+z_p+1,\notag\\
 \pi_p&=k/2-a_*-H/12+\tau_p-k
 -(\mu_p+z_p+1)/2-(\one_{i>0}+j_p)/2-d_p .\label{eq:highexponents}
\end{align}
We check below that $\mu_p,z_p,\nu_p\le0$, $k\ge4$ and
$2k-l-2\iota\ge k$. In particular the support of $I$ gives
\[
 b^{12}\ell^9 e g^4 \prod_{p\mid X}q^k\ll Z .
\]
Thus all lengths and norms are polynomially bounded, even when
the initial sum in $r$ is empty. The rapid decay in \eqref{eq:phorbit}
justifies the truncations as in the proof of \eqref{eq:phu}. Take
$Z^{-\eta}\ll B_0\ll M_0$ for arbitrarily small $\eta>0$.

Take \(q_{w_0}\sim T,\ q_{f_0}\sim F_0\). As in
Section~\ref{sec:highnative}, put
\[
 A_{\rm fix}=\prod_{p\mid\nu''GeL}p^{\ord_p A_\circ},
 \qquad Y=q_{A_{\rm fix}G^3y^3}.
\]
For the dual length, the length \(N\) of the free inverse sum
and the modulus \(\mathcal P\) of the outer factor, we obtain
\begin{align}
 T F_0^6&\al
 \frac{U_0}{B_0 b^9\ell^3 v^6}
 \prod_{p\mid X}q^{\nu_p-\eta_p},\label{eq:highextralength}\\
 N&\ll\frac{Z}{Y b^{12}\ell^6}\prod_{p\mid X}q^{z_p},\notag\\
 \mathcal P&\al \frac{D B_0^{1/3}}{\sqrt{M_0 Z}}\,
 \frac{b^4\ell v}{e}\prod_{p\mid X}q^{\pi_p+\eta_p/2}.\notag
\end{align}
In scalar expressions ideal letters denote norms. In the first line
the dual length changes by the ratio of the new modulus to the new
length of the $r$ sum, divided by $q_{X_1}$. In the last line
$k/2-a_*-H/12+\tau_p$ comes from \eqref{eq:prec} and \eqref{eq:pretable},
$-k-(\mu_p+z_p+1)/2$ from the orbital factor, and the last two
terms of $\pi_p$ from the extracted coefficients at $p$.
The power $B_0^{1/3}$ includes $B_0^{-1/6}$ from the residue weights.

\subsection{Summation outside the prescribed primes}
Away from $X$ we use the local estimates of
Section~\ref{sec:highnative}. The parts of $m_0,A_\circ$ at
$p\mid\nu''GeL$, $p\nmid X$, contribute
$\ll\min(F_0,Y^{1/6})$.

For fixed \(w\) the relation \(g^2\mid(w)\) bounds the number
of choices of \(g\) by a divisor function. The sum over \(e\)
and the divisor sum from M\"obius inversion in the two free
indices are both harmonic.

We apply \eqref{eq:grh} to the ordinary character and
Lemma~\ref{lem:extradensity} to the inverse sum. On each dyadic
interval for $Y$ we take a common upper length $N$. For
$T\ge Z^{1/100}$ and $\delta\le5/6$ we apply
\eqref{eq:extradensity} directly. For $\delta>5/6$ it gives
$\#\mathcal V_\delta\al q_X T^{1/6}$. Cauchy's inequality and
\eqref{eq:extrasob} then give
\[
 \sum_{w_0\in\mathcal V_\delta}\mathcal B_{w_0,X}(N)
 \al (q_X T^{1/6})^{1/2}
      \big(T+T^{1/6}(Nq_X)^{5/6}\big)^{1/2}
 \ll q_X\big(T+T^{1/6}N^{5/12}\big).
\]
For $T<Z^{1/100}$ use the same second moment with the elementary
count $O(T)$. The last bound then becomes
\[
 q_X\big(T+T^{7/12}N^{5/12}\big)
 \le q_X\big(T+Z^{1/240}T^{1/6}N^{5/12}\big).
\]

The first summand in both bounds corresponds to \(\delta=0\).
It therefore suffices to use
\[
 q_X T^{1-\Delta}N^{\delta/2},\qquad
 0\le\delta\le5/6,\quad\Delta=d(\delta),
\]
with an additional factor \(Z^{1/240}\) only at \(\delta=5/6\).
Since
\[
 \min(F_0,Y^{1/6})Y^{-\delta/2}
 \le F_0^{(1-3\delta)_+},\qquad
 1+(1-3\delta)_+\le6(1-\Delta),
\]
the contribution for fixed $b,\ell$ and local data at $X$,
apart from the possible extra factor, is
\begin{align*}
 &\al \frac{D B_0^{1/3}}{\sqrt{M_0 Z}}
        (U_0/B_0)^{1-\Delta} Z^{\delta/2}
       b^{-5+9\Delta-6\delta}\ell^{-2+3\Delta-3\delta} v^{-5+6\Delta}\\
 &\hspace{9mm}\times
 \prod_{p\mid X}q^{1+\pi_p+\nu_p(1-\Delta)
                        +z_p\delta/2+\eta_p(\Delta-1/2)}.
\end{align*}

The \(1\) in the exponent comes from \(q_X\) in
\eqref{eq:extradensity}. As in Section~\ref{sec:highnative},
the factor in \(b,\ell,v\) is at most \(b^{-5/2}\ell^{-2}\).
This is summable even with the multiplicity of the factorizations
\(\ell=yjtv\).

For \(\Delta\le2/3\), use \(B_0^{\Delta-2/3}\ll Z^{2\eta/3}\)
and maximize as in \eqref{eq:denlong}, with \(R_0=\log_{U_0}Z\)
and \(\eta\) arbitrarily small. For \(\Delta>2/3\) the same bound
follows from
\[
 U_0/B_0\gg1,\qquad U_0^{-2/3}Z^{5/12+1/240}\le1 .
\]
This includes the additional factor at \(\delta=5/6\).

\subsection{Local exponents at the prescribed primes}
To finish the proof we check the local exponents for the terms
of Section~\ref{sec:primelocal}. The only nonlinear term in the
exponent of \(q\) is \((\eta_p-\nu_p)d(\delta)\). Since
\(\eta_p-\nu_p\ge0\) as verified below and
\(d''(\delta)=1800/(15-6\delta)^3>0\) on \([0,5/6)\),
convexity reduces the estimate to the endpoints.

At $\delta=0,5/6$ omit the $\eta_p$ term temporarily and add
$1$ to the exponent. The resulting exponents are
\[
 E_0=2+\pi_p+\nu_p,\qquad
 E_1=2+\pi_p+\tfrac16\nu_p+\tfrac5{12}z_p .
\]
We give all substitutions in \eqref{eq:highexponents}. Write
$(P,k,12a_0)$ for a triple with $P=P_{K,H}$. Let $[c,d]$ add
$(c,d)$ to the last two entries and put $\mathcal D S=S\cup[6,24]S$.
Expanding \eqref{eq:atwo11} and \eqref{eq:atwo16} gives
\begin{align*}
 \mathcal F&=\{(A,0,0),(D,1,6),(B,2,14)\},\\
 \mathcal D_-&=\mathcal D\{(B,-3,-2),(D,-4,2)\}\cup[1,8]\mathcal F,\\
 \mathcal B_-&=\mathcal D\{(B,-2,4),(D,-3,-4)\}
                 \cup[2,14]\mathcal F\cup[-4,2]\mathcal F,\\
 \mathcal A_-&=\mathcal F\cup[-6,12]\mathcal F
           \cup[-1,4]\mathcal D_-\cup[-2,10]\mathcal B_-,\\
 \mathcal E_-&=\mathcal D\{(E,-4,-4)\}.
\end{align*}
Take the following sets for $l=1,3,4,6,7,8$, respectively,
before the geometric series in \eqref{eq:atwo17}.
\[
 [4,16]\mathcal F,\quad [9,26]\mathcal D_-,\quad
 [12,36]\mathcal B_-,\quad [18,48]\mathcal A_-,\quad
 [21,56]\mathcal D_-,\quad [24,64]\mathcal E_- .
\]

Counting repetitions, the six sets have \(3,7,10,23,7,2\) triples.
For each distinct triple take
\[
 J\equiv4-4l-3H\pmod6,\qquad i\in\{0,H+1\},\qquad
 (j_p,d_p)\in
 \begin{cases}
 \{0,1\}^2,&\iota J=0,\\
 \{(0,0)\},&\iota J\ne0.
 \end{cases}
\]
With \(\iota\) as in \eqref{eq:pretable} this gives \(8\) choices
for \(J=0\), \(10\) for \(J=4\) and \(2\) otherwise. Substitution
gives \(k\ge4,\ 2k-l-2\iota\ge k,\ \mu_p,z_p,\nu_p\le0\) and
the following maxima.
\[
\begin{array}{c|rr|rr}
 l&\#\text{ triples}&\#\text{ choices}& E_0&E_1\\\hline
 1&3&18&-1/2&-1/2\\
 3&6&36&-1/2&-19/12\\
 4&8&46&-3&-17/6\\
 6&15&110&-13/2&-11/2\\
 7&6&30&-9&-20/3\\
 8&2&4&-21/2&-15/2
\end{array}
\]

For \((A,4,16)\) at \(l=1,\ i=j_p=d_p=0\), for instance,
\[
 \tau_p=-1/2,\qquad
 (\mu_p,z_p,\nu_p,\pi_p)=(-2,-5,-2,-1/2),\qquad E_0=-1/2.
\]
For \(d_p\ge1\) we may increase \(d_p\) by one. Each additional
power in the geometric series increases \((l,k,12a_0)\) by
\((6,18,48)\). The corresponding changes are
\[
 \begin{array}{c|c|cc}
  &\Delta(\mu_p,z_p,\nu_p,\pi_p)&\Delta E_0&\Delta E_1\\\hline
  d_p\mapsto d_p+1 &(0,-3,-3,1/2)&-5/2&-5/4\\
  l\mapsto l+6 &(-9,-30,-21,8)&-13&-8
 \end{array}
\]
Restoring \(\eta_p\) adds at most \(0\) and \(1/3\) at the two
endpoints. Thus the original exponent is at most
\(-1-1/2+1/3=-7/6\). Summing both geometric series, including
the bounded multiplicities of the polynomial expansions, gives
a factor \(O(q^{-7/6})\) at \(p\). Absolute convergence of
\(\prod_{p\notin S}(1+O(q_p^{-7/6}))\) proves \eqref{eq:highextra}.
\end{proof}

\section{The principal character and the zero frequencies}\label{sec:principal}
In this section we evaluate the principal terms of the Poisson
sum in Section~\ref{sec:physical}, including the local operators
of Section~\ref{sec:primelocal}. The nonzero principal frequencies
give an integral of \(1/L^S(s,\psi)\) against a nonvanishing Euler
product. We estimate the zero frequencies separately.

Let \(W,I\in C_c^\infty(0,\infty)\) and put
\[
 \frac{63}{88}\le r_0\le\frac{134}{187},\qquad
 D=Z^{r_0},\qquad M_0=\sqrt D,\qquad U_0=Z/M_0.
\]
Define
\begin{align*}
 C_W&=\frac16\left(\operatorname{Res}_{s=1}\zeta_K^S(s)\right)^2
                  c_S(1/6)\widehat W(11/12),\\
 \mathcal J_\psi(H)
   &= C_W D^{11/12}\int_{(2)}Z^{s-5/6}\widehat I(s-5/6)
              \frac{H(s)}{L^S(s,\psi)}\,\frac{ds}{2\pi\ii}.
\end{align*}
Here $c_S$ is as in Section~\ref{sec:not}. Thus $C_W\ne0$
if $\widehat W(11/12)\ne0$, in particular for the nonnegative
nonzero $W$ of Section~\ref{sec:sum}.
For $q=\N p$, $Y_p=-\psi(p)q^{-s}$ and
$U_p=\vartheta(p)^6 q^{4-6s}$, put
\[
 H_0(s)=\prod_{p\notin S}
 \frac{(1-q^{-2})\big(1+(1-q^{-1})Y_p-q^{-2}U_p\big)}
      {(1+Y_p)(1-q^{-1}U_p)} .
\]
The product converges absolutely and is bounded above and away from
zero for $\Re s\ge5/6$.

Write \(\mathcal P_{\rm pr}\) for the contribution to
\eqref{eq:fullP} of the nonzero principal frequencies
\eqref{eq:phprfrequency}, and \(\mathcal P_{\rm z}\) for that
of the zero frequencies.

\subsection{The principal frequencies}
We identify the principal frequencies by the Kummer criterion of
Section~\ref{sec:not}. The unit characters contribute a constant
to each term of \eqref{eq:rrpulse}, leaving the same Euler factors
for all terms.

\begin{proposition}\label{prop:phprincipal}
Assume \eqref{eq:rrpulse} and \eqref{eq:rrmoment}. Suppose
\(7/8\le\sigma_0\le1\) and \(L^S(s,\psi)\ne0\) for
\(\Re s>\sigma_0\). With
\(E(\sigma_0)=D^{11/12}Z^{\sigma_0-5/6}U_0^{-1/30}\), we have
\begin{align}
 \mathcal P_{\rm pr}
   &=\mathcal J_\psi(H_*)+O_\ep(Z^\ep E(\sigma_0)),\label{eq:phprincipal}\\
 \mathcal P_{\rm z}
   &\al D(M_0/Z)^{1/6} .\label{eq:phzero}
\end{align}
The function $H_*$ of \eqref{eq:phfinal} is an absolutely
convergent Euler product, bounded above and away from zero for
$\Re s\ge5/6$.
\end{proposition}

\begin{proof}
Apply \eqref{eq:phorbit} and \eqref{eq:physicalCRT} to the full
frequency \(\nu\), including its prime factors in \(X\).
For the character \(\alpha\) in \eqref{eq:rrpulse}, with
\(\alpha=1\) in the first term, choose \(\epsilon_\alpha\)
such that \(\alpha(m)=\xi_{\epsilon_\alpha}(m)\) on the
prescribed generators. Put
\[
 \lambda_p=R_p-1-H_p,\qquad
 r_p\in\{0,\ldots,5\},\quad r_p\equiv-\lambda_p\bmod 6
 \quad(p\mid X).
\]
By \eqref{eq:phparameter} and Section~\ref{sec:not}, the
character on the unrestricted
part of \(m\) is principal precisely when
\[
 \frac{\nu G^2}{L\epsilon_\alpha}\prod_{p\mid X}p^{\lambda_p}
 \in(K^\times)^6 .
\]
Thus the nonzero principal frequencies are
\begin{equation}\label{eq:phprfrequency}
 \nu=\epsilon_\alpha L G^4\prod_{p\mid X}p^{r_p} f_0^6 ,
\end{equation}
with one orbit for each integral ideal \(f_0\). Indeed, \(G=gj\)
and \(L,G,X\) are pairwise coprime. The least nonnegative valuations
of \(\nu\) in this class are
\[
 \ord_p L\ (p\mid L),\qquad 4\ (p\mid G),\qquad
 r_p\ (p\mid X),\qquad 0\ (p\nmid LGX).
\]
The quotient by \(\epsilon_\alpha L G^4\prod_{p\mid X}p^{r_p}\)
is a sixth power in \(K^\times\), integral outside \(S\). Its
sixth root generates \(f_0\) and is unique up to \(S\)-units
for fixed \(f_0\). An ideal denotes its prescribed generator in
multiplicative arguments and its norm in scalar powers.

At these frequencies the unit characters in the local transforms
contribute
\[
 \alpha(m)\bar\alpha(A)\bar\alpha(G)^3\bar\alpha(P_R).
\]
Indeed \eqref{eq:phprfrequency} gives
\[
 \ord_{p'}\nu+E_{p'}\equiv
 \begin{cases}
 \ord_{p'}L-\ord_{p'}L & (p'\mid L),\\
 4+2 & (p'\mid G),\\
 r_{p'}+R_{p'}-1-H_{p'} & (p'\mid X),\\
 0 & \text{otherwise}
 \end{cases}
 \equiv0\pmod6 .
\]
Hence \(\nu_p^\circ\) is \(\epsilon_\alpha\) times a sixth power
at \(p\). Its character exponent is
\(i-a-3\ord_pG-R_p\), where \(i=\ord_p m,\ a=\ord_p A\)
and \(R_p=0\) off \(X\). This includes \(p\mid L,\ i>\ord_p L\).
Multiplying by the character in \eqref{eq:phorbit} gives
\[
 \alpha(P_HLX)\bar\alpha(G)^2\bar\alpha(P_R\nu)
  =\bar\alpha(\epsilon_\alpha),
 \qquad 1+H_p-R_p-r_p\equiv0\pmod6\quad(p\mid X).
\]
The factors for pairs of primes of \(X\) cancel by
\eqref{eq:prehighCRT}. Thus the Euler factors are independent
of \(\alpha\).

\subsection{Mellin inversion in three variables}
We separate the three lengths in \eqref{eq:phorbit} by Mellin
inversion. For \(V=V_+\) or \(V_\alpha\) in \eqref{eq:rrpulse},
let \(\widetilde W_{y,\alpha}(v)\) denote the orbital transform of
\(W(x)V(y/\sqrt x)\) with character \(\alpha\), as in
Section~\ref{sec:not}.

For \(\Re t>-1/6\) and \(\Re w>0\) we have
\[
 \begin{split}
 \mathcal W_\alpha(t,w)
  &=\int_0^\infty\!\!\int_0^\infty
         \widetilde W_{y,\alpha}(v)y^t v^w\,\frac{dy}{y}\frac{dv}{v}\\
  &=\widehat V(t)\,
      \widehat{\widetilde{(W(x)x^{t/2})}}_\alpha(w).
 \end{split}
\]
For the second equality we fix the lift on the norm-one group
independently of \(y\) and integrate in \(y\) before applying the
orbital transform. By Corollary~\ref{cor:rrsector} and
\cite[Lemma~3.6 and the estimates following its proof, p.~15]{Hu},
for \(a,b\ge0\) integral, \(0<\epsilon<1/6\) and \(N>0\),
\[
 (y\partial_y)^a(v\partial_v)^b\widetilde W_{y,\alpha}(v)
 \ll_{a,b,\epsilon,N}
 \min(y^{1/6-\epsilon},y^{-N})
 \begin{cases}
 (1+|\log v|)^C,&0<v\le1,\\
 v^{-N},&v\ge1 .
 \end{cases}
\]
Integration by parts gives rapid decay in both imaginary parts
on closed substrips.

Put
\[
 w=z/6,\qquad t=\beta-1+w,\qquad [ds]=ds/(2\pi\ii).
\]
Initially \(\Re z=\Re\beta=\Re s=1+\eta\) for small \(\eta>0\).
Write \(\mathcal D_b\) for the two Euler products from \(b\)
and \(\mathcal F_p=\mathcal F_p(z,\beta,s)\) for the remaining
local series, including the changes of length at \(p\). One
term of \eqref{eq:rrpulse} contributes
\begin{equation}\label{eq:phtriple}
 \begin{split}
 \frac{\bar\alpha(\epsilon_\alpha)}6\iiint
 & D U_0^{z/6} M_0^{\beta-1} Z^{s-1}
   \mathcal W_\alpha(\beta-1+z/6,z/6)\widehat I(s-1+z/6)\\
 &\quad{}\times\mathcal D_b\prod_{p\notin S}\mathcal F_p\,
                         [dz][d\beta][ds].
 \end{split}
\end{equation}
Before the changes of length, the powers of \(m,A,\nu\) outside
the local Fourier coefficients are
\(m^{1/2-\beta}A^{1/2-s}q_\nu^{-z/6}\). The Jacobian is \(1/6\).

\subsection{Unrestricted factors and auxiliary divisors}
We compute the factors of \eqref{eq:phtriple} away from \(X\).
At unrestricted primes the Euler factors of Section~\ref{sec:sum}
acquire the terms with \(i\ge2\).

At \(p\) set \(\rho_0=q^{-z},\ x_0=q^{-\beta},\ Y=Y_p\). With
\(U_p\) as in \(H_0\), put
\begin{align*}
 N_p&=1-U_p\rho_0/q+(x_0+Y)(1-\rho_0)
                              +(q-1)x_0Y\rho_0,\\
 F_p^{(1)}&=\frac{N_p}{(1-\rho_0)(1-U_p\rho_0)},\qquad
 F_p=F_p^{(1)}+\frac{x_0^2}{1-x_0}.
\end{align*}
After separating \(b\) we have \(\mathcal F_p=F_p\) at
\(p\nmid eg\ell X\) for fixed divisibility conditions. The
terms \(i=0,1\) give \(F_p^{(1)}\) as in
Section~\ref{sec:sum}. By \eqref{eq:physicalCRT},
\[
 i\ge2\quad\Longrightarrow\quad a=\ord_p f_0=0,\qquad
 \sum_{i\ge2}q^{i(1/2-\beta)}q^{-i/2}=\frac{x_0^2}{1-x_0}.
\]
Thus at \(z=\beta=1\),
\[
 \frac{(1-x_0)(1-\rho_0) F_p}{1+Y}
 =\frac{(1-q^{-2})\big(1+(1-q^{-1})Y-q^{-2}U_p\big)}
         {(1+Y)(1-q^{-1}U_p)} .
\]
For $\Re s\ge5/6$ this is $1+O(q^{-11/6})$ with no zero,
since $q\ge13$, $|Y|\le q^{-5/6}$ and $|U_p|\le q^{-1}$.
These bounds and the displayed formulas also give
\begin{equation}\label{eq:phFb}
 |1/F_p|<2,\qquad |F_p^{(1)}/F_p|<2
 \qquad(z=\beta=1,\ \Re s\ge5/6).
\end{equation}

\paragraph{The factors at $eg$.}
For \(p\mid e\), \(a=1\), and \(i=0,1\) give the terms of
\(F_p^{(1)}\) with \(\ord_p c=1,\ \ord_p h_0=0\). The ratios
\[
  (D'/D,M'/M_0,Z'/Z)=(q^{-2},q^{-1},q^{-1})
\]
leave the dual length unchanged. The additional term is
\[
 \mathfrak A_{p,e}=\psi(p)q^{-\beta-s}Y
        \left(1+(q-1)x_0\rho_0/(1-\rho_0)\right).
\]

For \(p\mid G\) put \(i=\ord_p m,\ j_0=\ord_p c,\ v_0=\ord_p h_0\)
and \(n=\ord_p f_0\). By \eqref{eq:physicalCRT}, \(i,j_0\in\{0,1\}\).
If \(v_0\) were even, the nontrivial local character would require
\[
 4+6n=\ord_p\nu=i+j_0+3v_0,
 \qquad i+j_0+3v_0\equiv0,1,2\pmod6,
\]
contrary to \eqref{eq:phprfrequency}. Thus \(v_0=2d+1\).
This excludes \(p\mid j\), which requires \(a=1\). For \(p\mid g\),
\[
\begin{array}{c|ccc}
 (i,j_0)&(0,0)&(1,0),(0,1)&(1,1)\\\hline
 &n\ge d&n=d&n\ge d+1 .
\end{array}
\]
Compared with \(v_0=2d\) in the absence of \(g\), the modulus
exponent increases by four and the character exponent decreases
by six. At \(i=j_0=d=0\) the modulus becomes nontrivial, replacing
the finite average \(1\) by \(1-q^{-1}\).

The lengths in \eqref{eq:phtriple}, the change in \(A,\nu\)
and the finite multiplier including \(G^{-1/2}\) give, respectively,
\[
 q^{3-\beta-4s-z/3}\cdot
 q^{3/2-3s-2z/3}\vartheta(p)^3\cdot q^{1/2}
  =q^{5-\beta-7s-z}\vartheta(p)^3.
\]
Thus the additional term is
\[
 \mathfrak A_{p,g}=-\phi(p)(\Lambda G)(p)\vartheta(p)^7
       q^{5-\beta-7s-z}
       \left(F_p^{(1)}-\frac{1}{q(1-\rho_0)}\right).
\]
Here $(\Lambda G)(p)$ uses the fixed character of
Section~\ref{sec:sum}. For $z=\beta=1$, $\Re s\ge5/6$,
\begin{equation}\label{eq:phE}
 c_p(s)=\frac{\mathfrak A_{p,e}+\mathfrak A_{p,g}}{F_p},\qquad
 |c_p(s)|\le2(1+q^{-1})q^{-8/3}+3q^{-17/6}
\end{equation}
by \eqref{eq:phFb}.

\paragraph{The two Euler products and the primes of $\ell$.}
Write
\[
 A_0=23/2-3\beta-12s-3z/2,\qquad
 \mathcal D_b=L^S(-A_0,\Omega)L^S(1-A_0,\Omega),
 \qquad \Omega=\vartheta^{12}.
\]
Indeed \(b\) is unrestricted, and its coefficient and lengths give
\[
 \sigma_{-1}(b)\Omega(b)b^{5/2}
 b^{-6-3(\beta-1)-12(s-1)-3z/2}
       =\sigma_{-1}(b)\Omega(b)b^{A_0}.
\]
Since \(j=1\), \(\ell=ytv,\ L=y^2t\) with \(t\) as in
\eqref{eq:physical} and \((\ell,egX)=1\). The powers \(L^{z/6}\)
from the dual length and \(L^{-z/6}\) from \eqref{eq:phprfrequency}
cancel, leaving \(1/L\).

For \(p\mid L\) we have \(a=0\). With \(\kappa=\ord_p L\),
\eqref{eq:physicalCRT} allows \(i=0\) for all \(n\), or \(i>\kappa\)
for \(n=0\) with contribution \(q^\kappa x_0^i\). Put
\[
 F_{p,\kappa}=\frac1{1-\rho_0}
                     +\frac{q^\kappa x_0^{\kappa+1}}{1-x_0}.
\]
The three choices $p\mid v,y,t$ give in total
\begin{equation}\label{eq:phL}
 \mathfrak A_{p,\ell}=-\Omega(p)q^{A_0-1}
           \left(\frac{F_p}q+\frac{F_{p,2}-F_{p,1}}{q^2}\right).
\end{equation}
Indeed the power from \(\ell\) is \(q^{-1}\) times that from
\(b\), and \(1/(Ltv)\) contributes \(q^{-1},q^{-2},q^{-2}\),
respectively. At \(\beta=z=1\),
\[
 A_0=7-12s,\qquad F_{p,2}=F_{p,1},\qquad
 \mathfrak A_{p,\ell}/F_p=-\Omega(p)q^{5-12s}.
\]

\subsection{Factors at the prescribed primes}
At \(p\mid X\) we apply \eqref{eq:preword}--\eqref{eq:prelengths}
of Section~\ref{sec:primelocal} to
\(h q^{-4/3}t^4\gamma_5(p)F\) in \eqref{eq:atwo15} and to
\eqref{eq:atwo17}. The factors \(d_3\) from the other terms of
\eqref{eq:atwo15} already occur in \eqref{eq:phL}.

For each coefficient of \eqref{eq:preword} and each pair
$(u,\sigma)$ of \eqref{eq:pretable}, put
\[
 d_Z=l+2u-2k,\qquad d_M=(H-k)/2,\qquad
 d_U=1+k+d_Z+d_M .
\]
These are the exponents of $q$ in the lengths of $A,m,\nu$,
respectively, since $p$ divides the modulus even for $i=a=0$.
With the normalization $D'/(L\sqrt{mAG})$, the local Fourier
sum is an average over all $q^{i+a+1}$ residues. Write
$\mathfrak B_p(i,j_0,v_0,n)$ for the local factor in
\eqref{eq:physicalCRT} with its unit character removed, where
\[
 i=0,H+1,\quad j_0=0,1,\quad v_0\ge0,\quad a=j_0+3v_0,\qquad
 n=\ord_p\nu=r_p+6d,\quad d\ge0 .
\]
We include \(m_p(A)\) from \eqref{eq:pretable} once in
\(\mathfrak B_p\), and impose \(uJ\ne0\Rightarrow a=0\)
by the support of \(\chi_A(P_J)\). Then
\[
 |\mathfrak B_p(i,j_0,v_0,n)|\le
 q^{(v_0+H\one_{i>0})/2}\one_{n\ge i+a}.
\]
By \eqref{eq:prec}, after cancellation of the pair factors,
the entire addition at $p\mid X$ is
\begin{equation}\label{eq:phX}
 \begin{split}
 \mathfrak A_{p,X}
 =\sum& c_0\sigma\gamma_3(p)^k\vartheta(p)^{2k-l-2u}
   q^{-k/2-a_*-H/12+d_U z/6+d_M(\beta-1)+d_Z(s-1)}\\
  &\quad{}\times\sum_{i,j_0,v_0,d}
       \mathfrak B_p(i,j_0,v_0,n)\,
       q^{i(1/2-\beta)+a(1/2-s)-nz/6}.
 \end{split}
\end{equation}
The outer sum includes both choices for \(J=4\) and runs over
the prescribed monomials.

We show that \(\mathfrak A_{p,X}\ll q^{-7/6}\) for
\(\Re z,\Re\beta\ge4/5,\ \Re s\ge5/6\). Before expansion
of the geometric denominator, the selected terms of
\eqref{eq:atwo15} and \eqref{eq:atwo17} satisfy
\[
\begin{array}{c|c|c}
 l&k\text{ at least}&a_*\text{ at least}\\\hline
 1&4&1\\
 3&5&3/2\\
 4&8&23/12\\
 6&12&5/2\\
 7,8&3l-4&5l/12
\end{array}
\]
Indeed, set \(|t|=q^{1/12},\ |h|=1\) in each term of
\eqref{eq:atwo16}. Expanding \(F\) can only increase \(k,a_*\).
Each further power of \(Y^6\) adds \((6,18,5/2)\) to
\((l,k,a_*)\). In particular, \(d_Z,d_M,d_U\le0\).

For the inner sum of \eqref{eq:phX}, the weaker inequality
$\Re\beta\ge3/4$ gives
\[
 \ll q^{\max(0,H-1)/4}
   \sum_{d,j_0,v_0}q^{-4d/5-j_0/3-v_0/2}
 \ll q^{\max(0,H-1)/4}.
\]
We have \(|\sigma|\ll q^\xi\) with \(\xi=\one_{J=0}/2\). Since
\[
 -\frac{k}{2}-a_*-\frac{H}{12}-\frac{d_M}{4}-\frac{d_Z}{6}
 =-a_*-\frac{k}{24}-\frac l6-\frac u3-\frac{5H}{24},
\]
the total exponent in \eqref{eq:phX} is at most
\[
 -a_*-k/24-l/6-u/3-5H/24+\xi+\max(0,H-1)/4
 \le -7/6 .
\]
Here \(\xi=1/2\) implies \(u=1\). Each further power of
\(Y^6\) decreases this upper bound by \(5/2+18/24+6/6=17/4\).

At $z=\beta=1$ the inner sum in \eqref{eq:phX} is bounded by
\[
 \frac{(1+q^{-1/2})(1+q^{-1/3})}
      {(1-q^{-1/2})(1-q^{-1})}<3\qquad(q\ge13).
\]
The exterior exponent of $q$ is
\[
 -a_0-k/3+1/6+d_Z(\Re s-5/6)\le -a_0-k/3+1/6 .
\]
By \eqref{eq:pretable}, \(\sum_u|\sigma|\le q^{1/2}\).
Write \(\|\cdot\|\) for the sum of the absolute values of the
monomials in \eqref{eq:atwo15}--\eqref{eq:atwo17}, evaluated at
\(|t|=q^{-1/3},\ |h|=1\) and assigning norm one to \(A,B,D,E,T_p\).
Then
\[
\begin{aligned}
 \|F\|&\le 1+q^{-5/6}+q^{-11/6}\le7/6,\\
 \|D_-\|&\le 2(1+q^{-4})q^{7/6}+q^{-1}\|F\|\le3q^{7/6},\\
 \|B_-\|&\le(1+q^{-4})(q^{1/3}+q^{4/3})
                  +q^{-5/6}(q^{-1}+q^2)\|F\|\le3q^{4/3},\\
 \|A_-\|&\le(1+q)\|F\|+\|D_-\|+q^{-1/6}\|B_-\|\le8q^{7/6},\\
 \|E_-\|&\le (1+q^{-4})q^{5/3}\le2q^{5/3}.
\end{aligned}
\]
Since \(|Y|=|h q^{-2/3}t^3|=q^{-5/3}\), the five terms of
\eqref{eq:atwo17} give, in order,
\[
 q^4(1-q^{-10})\|P_{\ge3}\|
 \le 3+3q^{-5/3}+8q^{-29/6}+3q^{-13/2}+2q^{-23/3}
 <4(1-q^{-10}).
\]
Consequently
\begin{equation}\label{eq:phXb}
 x_p(s)=\left.\frac{\mathfrak A_{p,X}}{F_p}\right|_{z=\beta=1},\qquad
 |x_p(s)|\le6q^{2/3}\left(\frac76 q^{-8/3}+4q^{-4}\right)<8q^{-2}
 \qquad(\Re s\ge5/6).
\end{equation}

\subsection{The lines of integration and the two residues}
We extract the poles of the two zeta factors in \eqref{eq:phtriple}.
The successive residues give the integral of Section~\ref{sec:twoest}.

Since \(eg\ell X\) is squarefree, at most one of its four factors
is divisible by \(p\). Summing over all choices gives
\[
 \mathcal F_p=F_p+\mathfrak A_{p,e}+\mathfrak A_{p,g}+\mathfrak A_{p,\ell}+\mathfrak A_{p,X}
\]
with absolute convergence on the initial lines even before
combining terms, by \(|x_0|,|\rho_0|,|Y|\le q^{-1-\eta}\)
and \eqref{eq:phX}.

We justify Poisson summation also for dilations with empty
original support. Put \(Q_X=\prod_{p\mid X}q_p^{k_p}\) and
\(B_0=b\ell eg Q_X\). Since \(H_p\le k_p/2\),
\[
 M'=\frac{M_0}{(b\ell)^3eg}
           \prod_{p\mid X}q_p^{(H_p-k_p)/2}
       \le M_0 B_0^{-1/4}.
\]
We have \(A\ll Z\). By \eqref{eq:prelengths} and the table
following \eqref{eq:phX}, the modulus, the reciprocal length
of the \(r\)-sum, the coefficients and the number of choices
on a dyadic interval of \(B_0\) are bounded by a fixed power
of \(Z B_0 m\). The ideal count and rapid decay in the dual
argument give another such bound for the sum over \(\nu\).

For \(B_0>Z^4\) we have
\[
  m/M'\ge mB_0^{1/4}/M_0\ge mB_0^{1/8}.
\]
Rapid decay in \(m/M'\) therefore gives absolute convergence.
On bounded ranges of \(B_0\) we can likewise separate the
principal and zero terms before summing. This justifies the
unrestricted products even for empty original annuli.

The Euler product \(\prod_{p\notin S}\mathcal F_p\) in
\eqref{eq:phtriple} is the product of
\[
 \frac{\zeta_K^S(z)\zeta_K^S(\beta)}{L^S(s,\psi)},\qquad
 \prod_{p\notin S}\frac{(1-\rho_0)(1-x_0)\mathcal F_p}{1+Y_p}
\]
The second expression converges absolutely and is bounded for
\(\Re z,\Re\beta\ge4/5,\ \Re s\ge7/8\). Indeed, the normalized
factor from \(F_p\) differs from \(1\) by
\[
 O\big(|x_0|^2+|\rho_0|(|x_0|+|Y_p|+|U_p|)
                   +q|x_0Y_p\rho_0|+|x_0Y_p|\big)=O(q^{-59/40}).
\]
Moreover,
\[
 |\mathfrak A_{p,e}|+|\mathfrak A_{p,g}|
 \ll q^{-\Re\beta-2\Re s}+q^{5-\Re\beta-7\Re s-\Re z},
 \qquad \Re A_0\le-13/5.
\]
Thus the products from \eqref{eq:phL} and \(\mathcal D_b\)
converge absolutely, as does the product of the local factors
\(1+\mathfrak A_{p,X}\) by \eqref{eq:phX}.

First move the \(s\)-line to \(\Re s=\sigma_0+\eta\).
For \(\sigma_0=1\) absolute convergence suffices.
Section~\ref{sec:prescribed} reaches \(\sigma_0=7/8\) by iteration.

We recall the logarithm estimate of Section~\ref{ss:finiteorder}.
At \(s_T=2+\ii T\) the Euler logarithm of \(L^S(s,\psi)\) is
bounded. The zero-free hypothesis allows this branch to extend
to the disc of radius \(R=2-\sigma_0-\eta/2\) about \(s_T\).
Polynomial growth and Borel--Carath\'eodory give
\[
 \sup_{|s-s_T|\le 2-\sigma_0-\eta}|\log L^S(s,\psi)|
 \ll_\eta 1+\sup_{|s-s_T|\le R}\log^+|L^S(s,\psi)|
 \ll_\eta \log(2+|T|).
\]
Together with absolute convergence to the right of \(2\),
this gives polynomial growth of \(1/L^S(s,\psi)\) on
\(\Re s\ge\sigma_0+\eta\).

Next move the $\beta$-line to $\Re\beta=4/5$. In the residue at
$\beta=1$ move the $z$-line to $\Re z=4/5$. Throughout these shifts,
\[
 \Re w=\Re z/6\ge2/15,\qquad
 \Re t=\Re(\beta-1+z/6)\ge-1/15>-1/6.
\]
Thus \(\mathcal W_\alpha\) stays in its domain. The change
\((z,\beta,s)\mapsto(w,t,s-1+w)\) has Jacobian \(1/6\), so
the two Mellin transforms give rapid decay in all three heights.

Relative to \(U_0^{1/6}\), the factor
\(M_0^{\beta-1} U_0^{z/6}\) has modulus
\[
 \begin{cases}
 M_0^{-1/5}U_0^{\eta/6},& \Re\beta=4/5,\quad \Re z=1+\eta,\\
 U_0^{-1/30},&\beta=1,\quad \Re z=4/5 .
 \end{cases}
\]
Since \(M_0^{-1/5}\le U_0^{-1/30}\iff 7r_0\ge2\), the sum of
the two integrals is
\[
 \ll_\eta Z^{O(\eta)}D^{11/12} Z^{\sigma_0-5/6}
             (M_0^{-1/5}+U_0^{-1/30}) \al E(\sigma_0).
\]
In particular $E(7/8)/\sqrt{D U_0}=Z^{41r_0/60-59/120}\le1$
for $r_0\le134/187$.

At \(z=\beta=1\) we have \(w=t=1/6\). By \eqref{eq:rrmoment},
\(\widehat V_\alpha(1/6)=0\) for every \(\alpha\), including
\(\alpha=1\). For the remaining term, \(\widehat V_+(1/6)=1\) and
\[
 \widehat{\widetilde{(W(x)x^{1/12})}}(1/6)
       =c_S(1/6)\widehat W(11/12).
\]
Since \(DU_0^{1/6}Z^{s-1}=D^{11/12}Z^{s-5/6}\), moving the
\(s\)-line back to \(\Re s=2\) gives \(\mathcal J_\psi(H_*)\)
in \eqref{eq:fullP}, with
\begin{equation}\label{eq:phfinal}
 \begin{split}
 H_*(s)={}&H_0(s)L^S(12s-7,\Omega)L^S(12s-6,\Omega)\\
   &{}\times\prod_{p\notin S}
    \big(1+c_p(s)-\Omega(p)q_p^{5-12s}+x_p(s)\big).
 \end{split}
\end{equation}
For \(\Re s\ge5/6\), \eqref{eq:phE} and \eqref{eq:phXb} give
\[
 |c_p(s)|+q^{-5}+|x_p(s)|\le15q^{-2}<1/2\qquad(q\ge13).
\]
The local logarithms converge absolutely and uniformly since
\(\sum_p q_p^{-2}<\infty\). The two \(L\)-factors and their
reciprocals are bounded by absolute convergence, as
\(\Re(12s-7)\ge3,\ \Re(12s-6)\ge4\). Together with the bounds
for \(H_0\), this proves the assertions on \(H_*\).

\subsection{The zero frequencies}
We estimate the zero terms in the orbital formula of
Section~\ref{sec:not}.

For the lift \(\varphi\) of
Section~\ref{sec:physical}, the support of \(W\) and decay of
\(V\) give, for every \(B>0\),
\[
 \varphi(0)=0,\qquad
 |\widehat\varphi(0)|\le\|\varphi\|_1\ll_B(1+m/M')^{-B}.
\]
Thus only the dual zero term remains, with outer factor \(D'/L\).

At \(p\mid L\), \eqref{eq:physicalCRT} requires \(i=0\).
For \(p\nmid X\) it gives \(i,j_0\in\{0,1\}\) and
\[
 i-j_0-3v_0-3\ord_p G\equiv0\pmod6
 \quad\Longrightarrow\quad
 i=j_0,\quad v_0\equiv\ord_p G\pmod2.
\]
This excludes \(p\mid j\), which would require \(a=1\) and
\(\ord_p G=1\). Thus \(j=1\) and, away from \(X\),
\[
  m=c,\qquad e\mid m,\qquad h_0=g h_1^2 .
\]
On a dyadic interval \(m\sim N\) away from \(X\), let \(Z_1\)
denote the length of the part of \(A\) prime to \(X\). Including
the denominators, the sum of the absolute finite factors is at most
\[
 \sum_{\substack{m\sim N\\ e\mid m}}\frac1m
       \sum_{\substack{h_0\asymp(Z_1/N)^{1/3}\\ h_0=g h_1^2}}\frac1{h_0}
     \ll \frac1{e\sqrt g}(N/Z_1)^{1/6}.
\]
For $X=1$, summing over the dyadic intervals and including
the outer factors of \eqref{eq:physical} gives the bound
\[
 \ll \frac{|K(b,\ell)|}{tvL}\frac{D'}{e\sqrt g}
                 (M'/Z')^{1/6}
 \le D(M_0/Z)^{1/6}\sigma_{-1}(b)b^{-2}\ell^{-3}e^{-3}g^{-2}.
\]
Here $K(b,\ell)=b^{5/2}\sigma_{-1}(b)\Omega(b)
                   \ell^{3/2}\mu(\ell)\Omega(\ell)$
and $tvL\ge\ell$.

At \(p\mid X\), removing the \(p\)-parts of \(m,A\) from their
lengths contributes \(q^{(a-i)/6}\). Including the denominators
we obtain the bound
\[
 q^{(a-i)/6-(a+i)/2+(v_0+H\one_{i>0})/2}
       =q^{-2i/3-j_0/3-v_0/2+H\one_{i>0}/2}.
\]
Summing over \(i=0,H+1,\ j_0=0,1,\ v_0\ge0\) gives
\(O(\sum_{v_0\ge0}q^{-v_0/2})=O(1)\). The scalar in
\eqref{eq:prec}, the factor \(D'\) and the change in
\((M'/Z')^{1/6}\) contribute
\[
 |c_0\sigma| q^{-k/2-a_*-H/12+(d_M-d_Z)/6}
       =|c_0\sigma|q^{-a_*-k/4-l/6-u/3}.
\]
By the table following \eqref{eq:phX},
\(a_*\ge1,\ k\ge4,\ l\ge1\) and \(\xi-u/3\le1/6\).
Thus this contribution is \(O(q^{-2})\), and each further
power of \(Y^6\) contributes a factor \(q^{-8}\). The product
of \(1+O(q^{-2})\) over \(p\notin S\) converges absolutely.
Summation over the remaining variables proves \eqref{eq:phzero}.
\end{proof}

\part{The reflected estimate and the explicit zero-free half-plane}\label{part:reflection}
\section{A cubic inverse sum and a sextic ordinary sum}\label{sec:cubmix}

In this section we prove the mixed first moment estimate used in
Section~\ref{sec:dual} after finite Fourier inversion. The sum with
coefficient $\mu(a)$ carries a cubic twist and the ordinary Hecke
sum a sextic twist.

We use the conventions of Section~\ref{sec:not} and put $P=Z^{1/187}$.
An ideal in a bound, a length or a positive numerical factor may
stand for its norm. In residue symbols and additive characters we
use the chosen generators. The lengths, conductors and norms of
omitted ideals are bounded by fixed powers of $Z$. All weights in
norm variables are smooth and supported on fixed compact annuli.

\subsection{The mixed first moment}
In this subsection we state the estimate with independent lengths
$P^n,P^m$ and a common bound $P^\tau$ for the exterior conductors,
as required in Section~\ref{sec:dual}.

\begin{theorem}\label{thm:cubmix}
Let $u,n,m,\tau\ge0$ be bounded and put
\[
 v=u+\tau,\qquad T=\max\{v,9n/8,n+(v-m)_+/2\}.
\]
For $\ell=1,2$, let $\theta_\ell$ be the product of a fixed
unitary Hecke character of infinite order modulo norm powers,
unramified outside $S$, and a character of order dividing six
whose exterior conductor has norm at most $P^\tau$. We allow
further omissions at the primes dividing $E_\ell$.
For $i=\pm2$ and $j=\pm1$ we have
\begin{equation}\label{eq:cubmix}
 \sum_{0<q_r\ll P^u}^{[\,]}
 \left|\sum_{\substack{(a,b)=1\\(a,E_1)=(b,E_2)=1}}
 \frac{\mu(a)\theta_1(a)\chi_a(r)^i}{\sqrt{q_a}}
 \frac{\theta_2(b)\chi_b(r)^j}{\sqrt{q_b}}
 W\left(\frac{q_a}{P^n},\frac{q_b}{P^m}\right)\right|
 \al P^{(v+T)/2}.
\end{equation}
The outer sum is over nonzero integral orbits modulo $\Gamma$.
We retain the zeros of all characters. The same estimate holds
if we omit the condition $(a,b)=1$.
\end{theorem}

We use Hu's orbital summation formula
\cite[Lemma~3.6, (3.31)]{Hu} with trivial continuous character.
For a $\Gamma$-invariant factor $F$ modulo $c$ in a sum of length
$Y$, the term of frequency $k\ne0$ has the form
\[
 \frac{Y}{\sqrt{q_c}}\,
 W^\vee\!\left(\frac{Yq_k}{q_c}\right)
 \left(\frac{1}{\sqrt{q_c}}\sum_{x\bmod c}F(x)e(kx/c)\right),
\]
up to fixed normalizations. The sign of $k$ is immaterial.

To majorize the range $0<q_r\ll Y$, choose a nonnegative
Schwartz function on $K_S$ which vanishes at zero and whose
orbital integral is at least one throughout the required interval
of positive normalized norms. For this, take a compact neighborhood
of the identity of positive measure in the norm-one group and
dilate a single complex coordinate. For bounded positive norms
the union of these dilates has compact closure disjoint from
the origin, since $K$ has a second complex place. A smooth
function sufficiently large on this closure gives the majorant.

For the orbital test functions $V$, Hu's estimates
\cite[p.~15, after (3.31)]{Hu} give, for fixed $b=b(K,S)$,
\[
 (t\partial_t)^j V(t)\ll_{A,j}
 (1+|\log t|)^b(1+t)^{-A}\qquad (A>0,\ j\ge0).
\]
On each dyadic interval choose $K_{\max}\asymp q_c/Y$ with
$K_{\max}\ge q_c/Y$ throughout. For fixed $\eta>0$ truncate at
$q_k\le Z^\eta K_{\max}$ before Fourier inversion in the logarithms
of the variables. The cutoff is independent of these variables.
Choosing $A$ after $\eta$ requires only finitely many seminorms
of the weights. We absorb $Z^{O(\eta)}$ in $\al$.

\subsection{Ordinary fourth moments}
In this subsection we adapt Hu's fourth moment argument
\cite[\S4.8]{Hu} to cubic and sextic symbols with a further
finite-order twist. We apply the orbital summation formula of
Section~\ref{sec:not} twice.

For $j=\pm1,\pm2$ put $d=6/(6,j)$ and
$\kappa_a(r)=\chi_a(r)^j$. Let $\theta$ satisfy the hypotheses
of Theorem~\ref{thm:cubmix} with exterior conductor bound $Q$.
Write
\[
 L_r(X)=\sum_{(a,E)=1}\frac{\theta(a)\kappa_a(r)}{\sqrt{q_a}}
 W_1(q_a/X),
\]
and let $L'_r$ denote the same sum with a second weight.
\begin{lemma}\label{lem:cubordinary}
For $Y,Q\ge1$ and lengths $X,X'$ bounded by fixed powers of $Z$,
\begin{equation}\label{eq:cubordinary}
 \sum_{0<q_r\ll Y}^{[\,]}|L_r(X)L'_r(X')|^2\al YQ .
\end{equation}
\end{lemma}
\begin{proof}
Put $H=YQ$. Let $\xi_r$ be the primitive character inducing the
twist in $L_r$ and $\theta_{\rm fix}$ the fixed character in
Theorem~\ref{thm:cubmix}. Outside $S$ the conductor of $\xi_r$
divides $\mathfrak f_\theta\operatorname{rad}(r)$, where
$\mathfrak f_\theta$ is the conductor of $\theta$. At $v\in S_f$
the finite-order twists are trivial on the open subgroup
$(K_v^\times)^6$ of finite index. Hence the conductor norm
$\mathcal C_r$ satisfies, up to fixed normalizations,
\[
 \mathcal C_r\ll H,\qquad
 \xi_r^6=\theta_{\rm fix}^6.
\]
A pole would give $\theta_{\rm fix}^6$ equal to a norm power, contrary
to hypothesis.

To pass between the displayed and primitive characters in either
direction, we use Euler products whose absolute coefficient sums
at $1/2$ are bounded by
\[
 \prod_{\p\mid E(r)\mathfrak f_\theta}
       (1-q_\p^{-1/2})^{-1}\al1
\]
up to fixed factors. The resulting convolutions only shorten
the sums.

For a primitive sum of length $X$, Tate's functional equation
\cite[Theorem~4.4.1 and \S4.5]{TateThesis} gives a conjugate sum
of length $\mathcal C_r/X$ times a scalar of modulus one. With
$W_0(t)=t^{-1/2}W_1(t)$, the transformed weight in the same
normalization is
\[
 t^{-1/2}\int_{(-A)}\widehat W_0(s)
 \frac{G_{\bar\theta}(1-s)}{G_\theta(s)}t^s\frac{ds}{2\pi\ii}.
\]
Here $G$ is the archimedean factor and fixed scale constants
are included in $\mathcal C_r$. The twists at finite primes
leave the archimedean parameters fixed. The numerator poles
have $\Re s\ge1$, the reciprocal denominator is entire, and
Stirling's formula gives polynomial growth in the strip.
Moving to $\Re s=3/4$ for $t\le1$ and using $\Re s=-A$ for
$t\ge1$ bounds the $j$th Euler derivative by
$\ll_{A,j}\min(t^{1/4},t^{-A-1/2})$. Conjugation inside the
absolute value restores the original character.

For uniformity in $r$, let $D_r$ be the product of the omitted
primes at which the primitive character is unramified.
Expand the Euler polynomial, apply the functional equation to
the primitive sums of length $X/q_d$ when $X/q_d>\sqrt H$, and
restore the omitted primes by the reciprocal Euler product.
For $d\mid D_r$ and $l\mid D_r^\infty$ the resulting lengths are
\[
 \begin{cases}
 X/(q_dq_l),& X/q_d\le\sqrt H,\\
 \mathcal C_r q_d/(Xq_l),& X/q_d>\sqrt H.
 \end{cases}
\]
The sum of the absolute multipliers is bounded by
\[
 \prod_{\p\mid D_r}\frac{1+q_\p^{-1/2}}{1-q_\p^{-1/2}}\al1.
\]

Now suppose that the only omissions come from zeros of $\theta$
and $\kappa_a(r)$. Let a superscript $S$ denote the exterior
part of an ideal, and let $\mathfrak f_r$ be the primitive
conductor of the product. Both twists are tame at exterior primes,
so the conductor exponents are at most one. Exterior primes where
ramification cancels belong to $D_r^S$, coprime to $\mathfrak f_r^S$.
Thus
\[
 \mathfrak f_r^S D_r^S\mid
   \operatorname{rad}\big(\mathfrak f_\theta^S\cdot (r)\big),\qquad
 \mathcal C_r q_{D_r}\ll Qq_r\ll H .
\]
In this case we may reflect every term, even for $X/q_d\le\sqrt H$,
since $\mathcal C_r q_d/(Xq_l)\ll H/X$ as in
\cite[(4.37)]{Hu}. The weight estimates above are the ordinary
Hecke case of \cite[Lemma~3.3]{Hu}.

After taking absolute values and summing the absolute multipliers,
we take the supremum over the remaining scale $B$ on each dyadic
interval. Before summing in $r$, apply the one-dimensional Sobolev
inequality in $\log B$, using the weight and its Euler derivative.
The sum over $l\mid D_r^\infty$ allows arbitrarily small reflected
scales. On $q_a\asymp L$, $L\ge1$, each required seminorm is
\[
 \ll_A\min\{(L/B)^{1/4},(B/L)^A\}.
\]
This holds also after a derivative in $\log B$. For $B<1$
write $B\asymp2^{-j}$ and $L\asymp2^k$ with $j,k\ge0$.
The bound $O_A(2^{-A(j+k)})$ is summable in both
indices, even after taking the supremum on each dyadic interval.
For direct sums at scales below one, compact annular support
leaves only boundedly many nonempty intervals.

Above one there are only logarithmically many dyadic scales $B$.
Indeed, the direct scales satisfy $B\le X/q_d\le\sqrt H$.
For $X/q_d>\sqrt H$ we have
$B=\mathcal C_r q_d/(Xq_l)\ll\sqrt H$. In the absence of
extra omissions and for $X>\sqrt H$, the bound $B\ll H/X$
also applies to terms reflected with $X/q_d\le\sqrt H$.
Choosing $A$ large after $\eta$, the trivial coefficient bound
and rapid decay give an arbitrary power saving for
$L>\sqrt H Z^\eta$. We are thus reduced to $X,X'\ll H^{1/2} Z^\eta$.

We induct on intervals of width $\sigma/2$ for $\log_Z H$,
where $0<\eta\ll\sigma$. For $H\le Z^\sigma$ the absolute
bound $\ll YXX'\ll H Z^{\sigma+2\eta}$ suffices. For the
induction step put $A=XX'\ll H Z^{2\eta}$.

Expand the square and write $n=xy$, $n'=x'y'$ for the products
of the two indices on either side. The zero frequency in $r$
requires $n=l a^d$, $n'=l b^d$ with $l$ $d$th-power-free. Up to
divisor bounds its contribution is
\[
 \ll Y\sum_{l\ll A}\frac1l\sum_{a,b\ge1}(ab)^{-d/2}\al Y
 \qquad(d=3,6).
\]

For nonzero frequencies write
\[
 n=C a,\quad n'=D b,\quad
 \operatorname{rad} C=\operatorname{rad} D=R_*,\quad
 (a,b)=(ab,R_*)=1 .
\]
Factor $R_*=R_1R_0$, where $R_1$ consists of the primes
at which the valuations of $C,D$ differ modulo $d$.
Use M\"obius inversion for $(r,R_0)=1$, writing $r=e r'$
with $e\mid R_0$. The resulting modulus in $r'$ is $abR_1$.
This expansion preserves the zero frequency. Indeed, if $F$
is the remaining periodic factor of modulus
$L=abR_1$, we have $(e,L)=1$ and
\[
 \sum_{e\mid R_0}\frac{\mu(e)}{q_e q_L}
 \sum_{x\bmod L}F(ex)
 =\prod_{p\mid R_0}(1-q_p^{-1})\frac1{q_L}\sum_{x\bmod L}F(x).
\]
This is the original mean by the Chinese remainder theorem.
Set
\[
 B=R_1e,\quad U=A/C,\quad V=A/D,\quad K_0=UVB/Y,\qquad
 G_a(k)=q_a^{-1/2}\sum_{x\bmod a}\kappa_a(x)e(kx/a).
\]
Fix the factorizations of $C,D$ between the two indices on
each side. The Chinese remainder theorem gives the two Gauss
factors $G_a(k),\overline{G_b(k)}$. By reciprocity,
$\kappa_a(b)\overline{\kappa_b(a)}=1$.

Let $\rho$ denote the primitive character on the common primes
of modulus $R_1$. Its transform contributes $\rho(ab)$ times
a scalar of modulus at most one. The remaining factors from
$R_1$ and $e$ are characters in $a$ and $b$ separately, with
ramification supported on $B$. For instance the factor in $a$
is $\rho(a)\kappa_a(eR_1)$ up to fixed classes.
Apart from $C^{-1/2}$ and a bounded scalar, the coefficient is
\[
 c_a=\frac{\theta_0(a)\one_{(a,E_0)=1}}{\sqrt{q_a}}
      \sum_{xy=a} W_2(q_x/X_2) W_3(q_y/X_3),
 \qquad X_2 X_3=U ,
\]
where $\theta_0$ has exterior conductor norm $\le QB$ and
$R_*\mid E_0$. The weights include the factors from Fourier
inversion in the logarithmic variables. The expression for
$b$ is analogous.

After separating the two Gauss factors, impose $(a,b)=1$ by
M\"obius inversion over squarefree common divisors $t$.
For fixed data, Cauchy's inequality in $k$ gives, up to $Z^{o(1)}$,
\begin{equation}\label{eq:cubfirst}
 \frac{Y}{e\sqrt{R_1}\,A}
     \sum_t \mathcal G_t(U)^{1/2}\mathcal G_t(V)^{1/2},
 \qquad
 \mathcal G_t(U)=
 \sum_{0<q_k\ll K_0 Z^\eta}^{[\,]}
       \left|\sum_{t\mid a} c_a G_a(k)\right|^2 .
\end{equation}
Indeed, the scalar preceding the normalized sums is
$Y/(e\sqrt{R_1CDUV})=Y/(e\sqrt{R_1}\,A)$. After rescaling to fixed
annuli, the Fourier weights have a common integrable majorant.
We apply Cauchy's inequality to each pair of separated sums before
integration. We claim that, up to $Z^{O(\eta)+o(1)}$,
\begin{equation}\label{eq:cubsecond}
 \mathcal G_t(U)\ll\frac{UQB}{t}
 ( Z^\sigma+\mathcal C_{\rm prev} ),
\end{equation}
where $\mathcal C_{\rm prev}$ is an upper bound for the left
side of \eqref{eq:cubordinary} divided by $H$ on the preceding
intervals, for the weights required in the induction.

By positivity we may enlarge the length in $k$ to
$K_1=Z^\sigma\max(K_0,U^2B/Y)$. For a nonempty sum $K_1\gg1$.
Apply orbital summation a second time. The zero frequency
requires equality of two reduced fractions modulo the ring of
$S$-integers, hence equality of their denominator ideals.
It contributes
\[
 \ll K_1\sum_{a\asymp U,\ t\mid a}|c_a|^2
 \al K_1/t\ll UQB Z^{\sigma+2\eta}/t ,
\]
since $U,V\le A$. For a nonzero frequency $h$ and denominator
ideals $a,b$ both of length $U$, the multiplier is
$K_1/\sqrt{q_a q_b}$ times
\[
 \mathcal R_{a,b}(h)=
 \sum_{\substack{x\bmod a,\ y\bmod b\\bx-ay\equiv h\bmod ab}}
       \kappa_a(x)\overline{\kappa_b(y)} .
\]
This follows by expanding the two Gauss sums and summing the
additive character modulo $ab$. Write
\[
 a=C'a_1,\quad b=D'b_1,\quad
 \operatorname{rad} C'=\operatorname{rad} D'=R',\quad
 (a_1,b_1)=(a_1b_1,R')=1,\qquad g=(C',D').
\]
Then $t\mid R'$ and $h=g h_0$. The primes of $a_1b_1$
give the factor
\[
 \kappa_{a_1}(h_0)\overline{\kappa_{b_1}(h_0)}
 \overline{\kappa_{a_1}(D'/g)}\kappa_{b_1}(C'/g)
\]
by reciprocity.

At $\p\mid R'$ write $i=\ord_\p C'$, $l=\ord_\p D'$,
$q=q_\p$. For $i>l$ the congruence
$(b/g)x-(a/g)y\equiv h_0\bmod\p^i$ forces $\p\nmid h_0$.
The residue of $x$ modulo $\p$ is independent of $y$,
so the sum vanishes unless $d\mid l$.
Its absolute value is at most $q^l$ and the factor
$\kappa_\p(b_1)^{-i}$ cancels
$\kappa_{b_1}(\p)^{i-l}$. The case $l>i$ is symmetric.

For $i=l$ the phase is $\kappa_\p(a_1/b_1)^i$ up to a fixed
factor. If $d\nmid i$, the remaining factor is
\[
 \begin{cases}
 q^i(1-1/q),&\p\mid h_0,\\
 -q^{i-1},&\p\nmid h_0 .
 \end{cases}
\]
In the second case the sum modulo $\p$ is the sum of
$\kappa_\p^i(1+c/y)$ over nonzero $y$, where $c$ is a unit.
If $d\mid i$, the bound $q^i$ suffices and there is no phase.

Among the primes with $i=l$ and $d\nmid i$, let $L$ be the
product of those dividing $h_0$ and $J$ the product of the
others. Write $h_0=Lh'$. The remaining scalar has modulus
at most $g/J$. The only new twists in the two free indices
are supported on $LJ$, since replacing $h_0$ by $Lh'$ adds
only primes of $L$ to the equal-depth phase. If ramification
cancels at a previously omitted prime, we still omit that
prime from both sums on the corresponding side.

Let $Y'$ be a dyadic length for $h'$ and put $Q'=QBLJ$.
The modulus $ab$ gives $q_h\ll U^2Z^\eta/K_1$. Since $h=gLh'$,
$K_1\ge Z^\sigma U^2B/Y$ and $J\mid g$, we obtain
\[
 Y'Q'\ll\frac{U^2Z^\eta}{K_1gL}\,QBLJ
 \le HZ^{-\sigma+\eta}\frac{J}{g}
 \le HZ^{-\sigma+\eta}.
\]
For $\eta<\sigma/4$ and $Z$ sufficiently large this lies in an
earlier interval, even with the fixed annular constants.

Fix the divisors of $C',D'$ assigned to the two factors on
each side. Impose $(a_1,b_1)=1$ by M\"obius inversion over
squarefree common divisors $s$. For each $\p\mid s$ use
$\one_{\p\mid xy}=\one_{\p\mid x}+\one_{\p\mid y}
 -\one_{\p\mid x}\one_{\p\mid y}$.
The two normalizations together contribute at most $1/s$,
and the characters on the extracted divisors have modulus at
most one. On each side the two shortened sums are ordinary
sums with the same character and the same omitted primes,
including those dividing $R'$.

Apply Cauchy's inequality in $h'$ and then the induction
hypothesis, dropping restrictions on $h'$ after squaring.
The sum over $s$ is harmonic up to divisor bounds. For each
$C',D'$ we obtain, up to $Z^{O(\eta)+o(1)}$,
\[
 \frac {K_1} U\frac{g}{J\sqrt{C'D'}}Y'Q'\mathcal C_{\rm prev}
 \ll \frac{UQB}{\sqrt{C'D'}} Z^\eta\mathcal C_{\rm prev}.
\]
For $C',D'$ with the same radical divisible by $t$, the local sum
at a prime in the radical is
\[
 \sum_{i,l\ge1}q^{-(i+l)/2}=(\sqrt q-1)^{-2}\ll q^{-1}.
\]
Thus $\sum_{C',D'}(C'D')^{-1/2}\al1/t$, including the divisor
bounds for the factorizations. This proves \eqref{eq:cubsecond}.

The sum over $t$ in \eqref{eq:cubfirst} is harmonic. After division
by $YQ$, the remaining factor is $\sqrt{R_1/(CD)}$. Its sum over
$C,D,e$ is $\al1$, since the local sum over positive valuations is
\[
 \sum_{i,l\ge1}q^{(\one_{d\nmid i-l}-i-l)/2}
 \le q^{-1}+\sum_{k\ge3}(k-1)q^{(1-k)/2}\ll q^{-1}.
\]
Thus each induction step gives the normalized bound
$Z^{O(\eta)+o(1)}(Z^\sigma+\mathcal C_{\rm prev})$.

Choose $\sigma$ small in terms of $\ep$, then $\eta$ small
in terms of the number of intervals. The conductor norms and
the norms of the omitted ideals remain polynomially bounded,
since each step introduces only divisors of products of the
previous indices. Starting with the last step, we fix the
required test seminorms successively. This proves
\eqref{eq:cubordinary}.
\end{proof}

\subsection{Products of two shorter polynomials}
In this subsection we combine reciprocity
(Section~\ref{sec:sum}) with the large sieves of
Theorems~\ref{thm:exterior-higher} and~\ref{thm:exterior-quadratic}.
We estimate the second moment of two cubic sums and that of a
cubic sum times a sextic sum.

For divisor-bounded coefficients write
\[
 F_j(r;A)=\sum_{a\sim A}\frac{\alpha_a\chi_a(r)^j}{\sqrt{q_a}}.
\]
The two factors may have different coefficients. We use the
large sieve inequalities
\begin{align}
 \sum_{a\ll A}^{(3)}
 \left|\sum_{b\ll B}^{(3)} z_b\chi_a(b)^2\right|^2
 &\al \Lambda_3(A,B)\sum_b|z_b|^2,\qquad
 \Lambda_3(A,B)=A+B+(AB)^{2/3}, \label{eq:cubsieve}\\
 \sum_{a\ll A}^{*}
 \left|\sum_{b\ll B}^{*}z_b\chi_a(b)^3\right|^2
 &\al(A+B)\sum_b|z_b|^2. \label{eq:cubquadsieve}
\end{align}
The superscript $(3)$ restricts both variables to cube-free ideals.
For the chosen generators the inequalities follow from
Theorem~\ref{thm:exterior-higher} with $n=3$ and
Theorem~\ref{thm:exterior-quadratic}, respectively. The bounds
agree with those of de Faveri \cite[Theorem~1.1]{dF} and
Goldmakher and Louvel \cite[Theorem~1.1]{GL}. The proofs in the
appendices require no identification of the character families.
Conjugating the coefficients gives the inequalities for the
inverse symbols.

\begin{lemma}\label{lem:cubpair}
For $Y,A,B\ge1$, $i=\pm2$, $j=\pm1$,
\begin{align}
 \sum_{0<q_r\ll Y}^{[\,]}
 |F_i(r;A)F_i(r;B)|^2
 &\al Y
 \quad(A,B\le\sqrt Y,\ AB\le Y^{2/3}),\label{eq:cubpair}\\
 \sum_{0<q_r\ll Y}^{[\,]}
 |F_i(r;A)F_j(r;B)|^2
 &\al Y+A^2 B+AB^2 .\label{eq:cubmixed}
\end{align}
\end{lemma}
\begin{proof}
For either product let $g$ be the full powerful part of $ab$.
For each factorization $g=g_1g_2$ write $a=g_1a'$, $b=g_2b'$.
Then $a',b'$ are coprime squarefree ideals, both prime to $g$.
The factors at $g$ have modulus at most one. The triangle
inequality in $\ell^2$ and the divisor bound suffice to sum
over $g_1,g_2$, since the square-root bound for the number of
powerful ideals gives
\[
 \sum_{\substack{g\ll AB\\g\ {\rm powerful}}}g^{-1/2}\al1 .
\]
The lengths only decrease. We again write $a,b,A,B$ for the
remaining indices and their lengths.

Independently assign each prime to $\mathcal P_1$ or $\mathcal P_2$
with probability $1/2$. For squarefree $a,b$ and
$\nu(a)=\#\{\p:\p\mid a\}$ we have
\[
 \one_{(a,b)=1}
 =2^{\nu(a)+\nu(b)}
 \mathbb P\bigl(\operatorname{supp} a\subset\mathcal P_1,\
                 \operatorname{supp} b\subset\mathcal P_2\bigr).
\]
Cauchy's inequality reduces the proof to a fixed partition.
The factors $2^{\nu(a)},2^{\nu(b)}$ preserve the divisor bounds.

In the square write $a_l=z p_l$, $b_l=w q_l$ for $l=1,2$,
with $z=(a_1,a_2)$ and $w=(b_1,b_2)$. Hence
\[
 (p_1,p_2)=(q_1,q_2)=1,\qquad
 P_1=A/z,\quad Q_1=B/w,\quad R_1=P_1Q_1.
\]
The diagonal $p_1=p_2=q_1=q_2=1$ contributes $\al Y$.
We distinguish unit and nonunit indices before removing
any coprimality condition. Off the diagonal, impose $(r,zw)=1$
by M\"obius inversion, with $e\mid zw$ and $r=e r'$.
The character in $r'$ is primitive modulo $p_1p_2q_1q_2$,
so the zero frequency vanishes. Before the two normalizations,
orbital summation gives the multiplier bound and dual length
\[
 \ll Y/(e R_1),\qquad K_1=eR_1^2/Y
\]
up to the separated weights. We suppress factors of arbitrarily
small positive powers of $Z$ in the upper bound for $K_1$.
If the enlarged length is below one, the contribution is negligible.

For \eqref{eq:cubpair} interchange the factors if needed to
have $P_1\ge Q_1$. Write $\kappa_a=\chi_a^i$.
The cross terms between the two sides of the square cancel
by reciprocity. On each side, up to conjugation and separate
phases at $e$, the finite factor is
\[
 \gamma_i(p_l q_l)\bar\kappa_{p_l q_l}(k)
 =\gamma_i(p_l)\gamma_i(q_l)
     \bar\kappa_{p_l}(q_l k)\bar\kappa_{q_l}(k).
\]
We use the same formula for the normalized Gauss sum
$\gamma_i$ when $i<0$. The identity follows from
$2i\equiv-i\bmod 6$. At this point impose $(p_1,p_2)=1$
and $(q_1,q_2)=1$ by M\"obius inversion over common divisors
$h,h'$, respectively. Extracting these divisors by the Gauss
product formula on each side gives a factor $1/(zwhh')$.
We can impose all remaining restrictions at their primes in
the two coefficients separately. Factors depending only on
$k$ have modulus at most one.

Cauchy's inequality in $k$ reduces the estimate on either
side to
\begin{equation}\label{eq:cubmerge}
 \sum_{0<q_k\ll K_1}^{[\,]}
 \left|\sum_{\substack{p\sim P_1/h,\ q\sim Q_1/h'}}^*
 \frac{a_p b_q}{\sqrt{pq}}
 \bar\kappa_p(q k)\bar\kappa_q(k)\right|^2
 \al eR_1 .
\end{equation}
The normalized Gauss sums of $p,q$ are included in
the coefficients.

Write $k=k_0 f^3$ up to a fixed unit class, with $k_0$
cube-free and $f\sim F$. Absorb the unit phases and the
exclusions at $f$ into the coefficients. For fixed $f$ use
duality in $k_0$ with a unit vector $(z_{k_0})$, then
Cauchy's inequality in $p$ with $\sum |a_p|^2/p\al1$.
Since $\bar\kappa_q(k_0)$ forces $(q,k_0)=1$, the product
$q k_0$ is cube-free. The coefficients indexed by this product
have squared norm $\al1$ by the divisor bound and
$\sum |z_{k_0}|^2=1$. Applying \eqref{eq:cubsieve} and
summing over $f$ gives
\[
 F\Lambda_3(P_1,Q_1K_1/F^3)
 \ll F P_1+Q_1 K_1/F^2+(R_1 K_1)^{2/3}/F\ll eR_1 .
\]
Indeed $F^3\ll K_1\le eQ_1^2$ since $P_1\le\sqrt Y$, and
\[
 \frac{Q_1K_1}{eR_1}=\frac{Q_1R_1}{Y}\le1,\qquad
 \frac{(R_1K_1)^{2/3}}{eR_1}=\frac{R_1}{e^{1/3}Y^{2/3}}\le1
\]
by $Q_1\le\sqrt{R_1}$ and $R_1\le Y^{2/3}$. This proves
\eqref{eq:cubmerge}. Summing $Y/(zwhh')$ with $e\mid zw$
proves \eqref{eq:cubpair}.

For \eqref{eq:cubmixed} we may conjugate the second polynomial
inside the absolute value to arrange $i-j=\pm3$. By the Chinese
remainder theorem, the factors involving $p_1$ are, up to
separate phases at $e$,
\[
 \gamma_i(p_1)\chi_{p_1}(q_1)^{i+j}
     \chi_{p_1}(q_2)^{i-j}\bar\chi_{p_1}(k)^i.
\]
The factors involving $p_2$ are the conjugates with the roles
of $1,2$ reversed. The factors coupling $p_1$ and $p_2$ cancel.
For $(p_1,p_2)=1$ apply M\"obius inversion and extract a common
divisor $h$ from both indices. The normalizations give
$1/(zwh)$ before the shortened sums. Retain $(q_1,q_2)=1$
until applying Cauchy's inequality in $q_1,q_2,k$.

The two normalized $q$ coefficients together are $\al 1/Q_1$.
In the first sum fix $q_1,k$ and absorb their factors into
the coefficient $a_p$ of $p=p_1/h$. Only the quadratic
character of $q_2$ remains. By \eqref{eq:cubquadsieve},
\[
 \sum_{q_2\sim Q_1}^*
 \left|\sum_{p\sim P_1/h}^*
 \frac{a_p}{\sqrt p}\chi_p(q_2)^3\right|^2
 \al P_1/h+Q_1 .
\]
The second side gives the same estimate after fixing $q_2,k$.
The $Q_1$ choices of the fixed index cancel the factor
$1/Q_1$. Including $k$, the contribution at $z,w,h,e$ is
\[
 \al\frac{Y}{eR_1zwh}K_1(P_1+Q_1)
 \ll\frac{A^2B+AB^2}{zwh}.
\]
Summation with $e\mid zw$ and addition of the diagonal
prove \eqref{eq:cubmixed}.
\end{proof}

\subsection{Factorization of the inverse polynomial}
In this subsection we prove Theorem~\ref{thm:cubmix} by the
convolution identities of Section~\ref{sec:sum}. The relative
lengths determine which factors to combine in Lemma~\ref{lem:cubpair}
and when to reflect the ordinary sextic sum.

\begin{proof}[Proof of Theorem~\ref{thm:cubmix}]
Apply M\"obius inversion to $(a,b)=1$. A squarefree common
divisor $h$ contributes a multiplier of modulus at most $1/h$
and divides both lengths by $h$. The new index $a$ is again
squarefree and prime to $h$. With $\lambda=\log_P h$ the exponents
become $n'=n-\lambda$, $m'=m-\lambda$. Indeed,
\[
 n'+\tfrac12(v-m')_+
 \le n+\tfrac12(v-m)_+-\tfrac12\lambda .
\]
Thus $T$ does not increase, and the sum over $h$ is harmonic.
Bounded factors in the lengths allow us to replace any negative
exponent of a nonempty sum by zero at a loss $O(1/\log P)$.
Separating the weights reduces the proof to the absolute first
moment of a cubic inverse sum times an ordinary sextic sum,
with the additional fixed omissions allowed in the theorem.

We measure exponents to base $P$ and leave the sum over $r$
unnormalized. By Lemma~\ref{lem:cubordinary}, the fourth
moment of an ordinary cubic or sextic sum has exponent $v$.
For arbitrary coefficients, positivity allows us to enlarge
the range from $P^u$ to $P^v$.

For a product of cubic polynomials with total length exponent
$t$ and largest individual exponent $p$, a bound for the
second moment exponent is
\[
 C(t,p)=\max(v,3t/2,2p).
\]
Write $C=C(t,p)$. For $t\le C/2$ take all factors in one group.
For $t>C/2$ take a single factor of exponent $\ge t-C/2$ if
possible, or add smaller exponents until their sum first reaches
$t-C/2$. In the latter case the sum is
at most $2(t-C/2)\le C/3$. Thus in all cases the factors split
into two groups with
\[
 t_1,t_2\le C/2,\qquad t_1+t_2=t\le2C/3 .
\]
Allowing an empty group, apply \eqref{eq:cubpair} at $Y=P^C$
to the two products, whose coefficients satisfy the divisor bound.
In particular the
fourth moment of a cubic polynomial of exponent $a$ has
exponent at most $\max(v,3a)$.

For a single cubic polynomial of exponent $t$ we also have
the second moment exponent
\[
 D(t)=\max(v,v/3+t,2(v+t)/3).
\]
To see this write $r=r_0 f^3$ up to a unit class and split
the summation index as $a=a_0 g^3$ with $r_0,a_0$ cube-free.
Apart from a fixed unit class, the exact identity is
\[
 \chi_{a_0g^3}(r_0f^3)^i
 =\chi_{a_0}(r_0)^i\,
   \one_{(g,r_0f)=1}\one_{(a_0,f)=1}.
\]
Sum over $g$ by the triangle inequality in $\ell^2$, with
summable weights $q_g^{-3/2}$. For fixed $f,g$ drop the first
indicator by positivity and retain the second in the coefficients.
For $f\sim P^w$, $0\le w\le v/3$, \eqref{eq:cubsieve} gives
\[
 P^w\Lambda_3(P^{v-3w},P^t)
 =P^{v-2w}+P^{t+w}+P^{2(v+t)/3-w}\ll P^{D(t)}.
\]

\paragraph{The range $v<3n-2T$.}
Since $T\ge9n/8$, we have $v<3n-2T\le3n/4$. Apply the identity
$\mu=2\mu_1-\mu_1*\mu_1*\one$ of Section~\ref{sec:sum}
with a smooth truncation through a sufficiently large
constant times $P^{n/2}$. Use a dyadic partition and separate
the product weight by Mellin inversion. If necessary, shorten
the ordinary cubic factor to exponent at most $v/2$ as in
Lemma~\ref{lem:cubordinary}, conjugating inside the absolute value.

If the shortened scale depends on $r$, take its supremum on each
dyadic interval before applying H\"older's inequality. For a
product $F_r(B)$ of this weighted sum with any fixed factors, and
for $p=2,4$, use the following inequality on $0<q_r\ll P^u$.
\[
 \sum_{[r]}\sup_{B\sim B_0}|F_r(B)|^p
 \ll_p\int_{B\sim B_0}\sum_{[r]}
 \bigl(|F_r(B)|^p+|B\partial_B F_r(B)|^p\bigr)\,\frac{dB}{B}.
\]
Here $B$ is the scale of the weight on a fixed summation annulus.
In both terms the coefficients are independent of $r$ apart
from the symbols, with the summable bounds of
Lemma~\ref{lem:cubordinary}.

The three cubic factors have total exponent at most $n$ and
individual exponents at most $n/2$. In the linear term we
allow constant factors. Let $x$ be the largest exponent
and $t$ the sum of the other two. Apply H\"older's inequality
with exponents $4,2,4$ to the largest factor, the product
of the other two and the ordinary sextic sum. It suffices
to show that
\[
 D(t)+D(2x)/2-v/2\le13n/12\le T.
\]
Increase $t$ to $\min(2x,n-x)$. By convexity on each linear
piece, it suffices to consider $x=0,n/3,n/2$ and $v=0,3n/4$.
Here $n>0$, and the values of $(D(t)+D(2x)/2-v/2)/n$ are
\[
 \begin{array}{c|ccc}
 v/n\ \backslash\ x/n&0&1/3&1/2\\ \hline
 0&0&1&1\\
 3/4&3/4&25/24&13/12
 \end{array}
\]

\paragraph{The range $v\ge3n-2T$.}
Put $L=n-2T/3$. This time truncate $\mu_1$ smoothly through
a sufficiently large constant times $P^{n/6}$. On the support
of the weight,
\[
 0=(\mu-\mu_1)^{*6}*\one^{*5}
  =\mu+\sum_{l=1}^6(-1)^l\binom6l\mu_1^{*l}*\one^{*(l-1)} .
\]
After separation, the cubic factors have total exponent $n$.
Each is ordinary or has exponent $\le n/6$. Throughout the
argument, bounded factors in the dyadic lengths change exponents
by $O(1/\log P)$.

If an ordinary factor has exponent $\ge L$, choose the largest
such exponent $x$. For the remaining factors,
\[
 t=n-x\le 2T/3,\qquad p\le n/2\le T/2,
 \qquad C(t,p)\le T.
\]
H\"older's inequality with exponents $4,2,4$ for the chosen factor,
the remaining product and the sextic sum gives
$v/4+T/2+v/4=(v+T)/2$.

Suppose next that a subset of the factors has total exponent
$a\in[L,T/3]$. For $L\le0$ take the empty subset. The remaining
factors have maximum exponent $p\le\max(n/6,L)\le2T/9$,
with $p=0$ if none remain. Applying the fourth moment bounds
to the chosen product and the sextic sum reduces the proof to
\begin{equation}\label{eq:cubholder}
 2C(n-a,p)+\max(v,3a)\le 2T+v .
\end{equation}
For $C=v$ or $2p$ this follows from $3a\le T$,
$4p\le8T/9$ and $v\le T$. For $C=3(n-a)/2$ use
$n-a\le2T/3$ or $3n\le2T+v$ according as $v\ge3a$ or
$v<3a$.

If no such subset exists, combine pairs of factors whose
exponents sum to at most $T/3$ until every pair has sum
greater than $T/3$. Each group has exponent $<L$. At most
four groups would give $n<4L=4n-8T/3\le n$. Six or more
would contain three disjoint pairs, giving $n>3(T/3)=T$.
Thus exactly five exponents $y_1\le\cdots\le y_5$ remain. Put
\[
 a=y_1+y_2>T/3,\qquad a\le2n/5,\qquad
 \Delta=6n/5-T>0 .
\]
Apply \eqref{eq:cubholder} with $p=y_5<L\le2T/9$.
If $C=2p$ then $4p+3a\le8T/9+16T/15<2T$.
If $C=3(n-a)/2$ use $3n\le2T+v$.
It remains to treat
\[
 C(n-a,p)=v,\qquad v+3a>2T .
\]

Expand the extra fixed omissions in the ordinary sextic
polynomial by M\"obius inversion. A divisor of norm $P^e$
contributes a multiplier of modulus at most $P^{-e/2}$.
The number of choices is bounded by a divisor function.
For $e\ge\Delta$ the same fourth moments suffice, since
\[
 3a+v-2e\le6n/5+T-2\Delta=2T-\Delta<2T.
\]

For $e\le\Delta$ apply the Hecke functional equation to the
ordinary polynomial. The more precise length bound of
Lemma~\ref{lem:cubordinary} gives a reflected scale
$\ll P^{v-m+e}$. For any fixed $\eta>0$ rapid decay allows
us to discard annuli above $P^{v-m+e+\eta}$. If $v-m+e<-\eta$,
the entire sum is negligible. Otherwise the retained exponents satisfy
\[
 0\le b\le(v-m+e)_++\eta\le 2(T-n)+e+\eta .
\]
Apply the same Sobolev inequality with $p=2$ to the product
of the reflected sum and the chosen cubic factors. Before
reflection only the zeros at $r$ and those of the finite
character remain. By Lemma~\ref{lem:cubordinary}, the absolute
sum of the multipliers restoring these zeros is $Z^{o(1)}$.
Since $a\le2n/5$,
\[
 \begin{aligned}
 2a+b&\le T-\Delta+e+\eta\le T+\eta,\\
 a+2b&\le T-3\Delta+2e+2\eta\le T+2\eta .
 \end{aligned}
\]
By \eqref{eq:cubmixed} the product of the two chosen cubic
factors and the reflected sextic polynomial has second moment
exponent at most $T+2\eta$. The other three cubic factors
have second moment exponent $v$. Cauchy's inequality gives
$(v+T)/2+\eta$. Since $\eta>0$ is arbitrary, this proves
\eqref{eq:cubmix}.
\end{proof}

\section{Mellin inversion and the order of the reflections}\label{sec:contour}
In this section we write the sum over $[r]$ in
Sections~\ref{sec:physical} and~\ref{sec:primelocal} as a double
Mellin integral. Both finite Hecke $L$-functions remain in the
completion during the shift. Section~\ref{sec:dual} estimates
the resulting reflected series.

Fix the two unit classes $\upsilon,\epsilon$. Put
\begin{equation}\label{eq:bgomega}
 \begin{split}
 \omega(p)&=\vartheta(p)^2\gamma_3(p)\chi_p(\upsilon)^2
                       \chi_p(\epsilon)^{-3},\\
 H(p)&=\vartheta(p)^{-1}\chi_p(\epsilon)^4,\qquad
 \Omega=\omega^6=\vartheta^{12}.
 \end{split}
\end{equation}
These functions extend multiplicatively to unitary Hecke
characters unramified outside $S$. For the quadratic Gauss
factor we use $G\xi_4$ as in Section~\ref{sec:sum}.
By our choice of orientation, the angular vector of $\omega$,
twice that of $\vartheta$, is nonzero. For $\beta\in B$ put
$\xi_\upsilon(\beta)=H_S(\upsilon,\beta)^{-1}$, so that
$\xi_\upsilon([m])=\chi_m(\upsilon)$ for each prescribed
generator $m$.

For the theta transform at $\upsilon,\epsilon$ write
\[
 \widehat\Phi_{\upsilon,\epsilon,I}(w)
        =\widehat I(-w)\mathfrak R_{\upsilon,\epsilon}(w)
\]
after extracting the powers in \eqref{eq:phsheet}.
By Hu's transform formulas and gamma quotient estimate
\cite[(3.15)--(3.17), Lemma~3.3]{Hu},
$\mathfrak R_{\upsilon,\epsilon}$ is holomorphic and polynomially
bounded on closed vertical strips in $\Re w\ge0$. Indeed, the
bounds at zero for the fixed finite Whittaker functions give
holomorphy of the finite numerator for $\Re w>-1/3$, and the
finite denominator is a nonzero volume. At each complex place
the gamma shifts are $(|m_v|+1)/2\pm1/6\ge1/3$, where $m_v$ is
the angular weight. Stirling's formula gives the growth bound.

Insert the reflected series on $\Re w>1/2$. We move each
transform integral to $\Re w=0$ only after expanding the series.
For $x=z-1/12$ and $x'=-z-1/12$, let $\mathfrak G_\omega(x)$
denote the archimedean product in \eqref{eq:rrweight}. Thus,
also at zeros of the finite factor,
\[
 \begin{aligned}
 A_\omega(x)&=L^S(1+6x,\Omega)\mathfrak G_\omega(x),\\
 \mathfrak A_\omega(x)&=A_1(1/6)
       \mathfrak G_\omega(x)\mathfrak G_\omega(x+1/6).
 \end{aligned}
\]

Let $\mathcal D_{\alpha,\beta}(x,w)$ denote the expansion
\eqref{eq:preretained} for the normalized classes $(\alpha,\beta)$.
For each ideal $J=\prod p^{\ell_p}$ multiply the prescribed
linear combination of projected residues by $\mathfrak c(J)$
from \eqref{eq:atwo12}, then sum over $J$. Take $F$ for
$\ell_p=0$. A component $F$ for $\ell_p>0$ also imposes no
omission at $p$, but retains its scalar and its contribution
to $\mathfrak c(J)$. Together the local conditions specify one
residue, so each completing factor occurs once.

\subsection{The common Mellin integral}
In this subsection we combine the two weights in one Mellin
integral. The choice $s=1/2+z$ allows us to apply the functional
equation of Section~\ref{sec:atwo} to the first coordinate of
the residue.

\begin{proposition}\label{prop:ordermellin}
With $[dz]=dz/(2\pi\ii)$ and $B_0$ sufficiently large the contribution
of $\upsilon,\epsilon$ to $\mathcal P(W,I)$ is
\begin{align}
 \sqrt D\iint_{(3),(B_0)}
 &D^z C^w\widehat W(1/2+z+2w)
     \widehat I(-w)\mathfrak R_{\upsilon,\epsilon}(w)
     \notag\\[-2pt]
 &\quad{}\times
 \frac{\sum_{\alpha,\beta\in B}
         \overline{\xi_\upsilon(\beta)}\mathcal D_{\alpha,\beta}(x,w)}
      {\mathfrak A_\omega(x)}\,[dz][dw].
 \label{eq:physicalmellin}
\end{align}
We may move $z$ to $-3+\ii\mathbb R$, apply \eqref{eq:atwo10}
and expand the reflected residues in their first coordinate.
Write $n$ for that coordinate and $c$ for the unrestricted
ordinary ideal in \eqref{eq:atwo14}. At each remaining
prescribed prime let $q_p^{-k_p z-\ell_p w}$ be the factor
in the local monomial depending on $z,w$. Apart from $\sqrt D$,
the resulting weight belongs to a fixed finite family of
functions $\mathcal V$ satisfying
\begin{equation}\label{eq:kernelbound}
 \begin{aligned}
 X&=\frac{D q_n}{q_c^3}\prod_p q_p^{-k_p},
 &Y&=\frac C{q_c}\prod_p q_p^{-\ell_p},\\
 \big|(X\partial_X)^i(Y\partial_Y)^j
       \mathcal V(X,Y)\big|
   &\ll_{A,B',i,j} \min(1,X^{-A})\min(1,Y^{B'})
     &&(A,B'>0).
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
The substitution $y=b^2t$ gives
\[
 \iint_{(0,\infty)^2} W(b)\Phi_{\upsilon,\epsilon,I}(y/b^2)
 b^s y^w\,\frac{db}{b}\frac{dy}{y}
 =\widehat W(s+2w)\widehat\Phi_{\upsilon,\epsilon,I}(w).
\]
For $s=1/2+z$ and squarefree $a$, the normalization in
\eqref{eq:unmod} gives
\[
 \gamma_1(a)q_a^{1/12-s}
 =\gamma_1(a)q_a^{-1/2-x}
 =g(1,a)q_a^{-1-x}.
\]
The same substitution on the auxiliary square and at the
prescribed primes gives \eqref{eq:atwo11} and \eqref{eq:prenative},
with the extra terms of \eqref{eq:preword}.

The multiplier on the second class is
$\overline{\xi_\upsilon(\beta)}$, since
$g(\upsilon a,m)=\overline{\chi_m(\upsilon)}g(a,m)$ and the
local expressions already include the changes of normalized
class. The sum over the first class is unrestricted.

Restoring the two finite factors leaves the divisor
$\mathfrak A_\omega(x)$ and gives \eqref{eq:physicalmellin}.
Indeed, at each omitted prime the ratio of the three incomplete
factors to the full ones, including the normalization of the
projected component, is
\[
 \frac{(1-q^{-2})d_0d_3}{(1-q^{-1})d_0d_3}=1+q^{-1}.
\]
This cancels the factor in \eqref{eq:rromit}, including at primes
dividing the source. Thus $A_1(1/6)$ occurs once and both finite
factors of \eqref{eq:phcomplete} are retained.

\subsection{Absolute convergence before reflection}
In this subsection we use Section~\ref{sec:atwo} to justify the
sum over prescribed primes. We also verify absolute convergence
of the original sum of Section~\ref{sec:physical} before grouping
its terms.

Fix the ideal $J=\prod p^{\ell_p}$ of positive exponents.
At each prime the number of choices in \eqref{eq:preretained}
is polynomial in $1+\ell_p$, and the powers of $t_p$ have
exponents $O(1+\ell_p)$. For $\Re z$ in a compact interval,
the scalar factors after removal of $q_J^{-w}$ are therefore
bounded by $q_J^{O(1)}$, including multiplicities. This bound
includes the geometric denominators of \eqref{eq:atwo17}
expanded in powers of $h$.

Proposition~\ref{prop:atwo} introduces at most another fixed
power of $q_J$. The reciprocal archimedean factor cancels
the exponential decay in $|\Im x|$. On the initial and final
lines the expansion of the first coordinate converges absolutely
with a bound of the same form, by \eqref{eq:atwo2} and
Theorem~\ref{thm:rankone}. For example the full unnormalized residue
at source $a b$ is $\ll_\ep(q_a q_b)^{1/6+\ep}$ by the latter
theorem, and the weight of a square divisor $f$ in the first
coordinate is $q_f^{-7/6-2\Re x}$ on the initial line.
The extra sources have norm at most $q_J^{O(1)}$.

On $\Re z=3$, $\Re w=B_0$, we can also estimate the sum
absolutely before grouping. In \eqref{eq:physical} remove
the condition of valuation one at $ej$ as in the proof of
Lemma~\ref{lem:phdelete}. This gives a factor of modulus
$q_{ej}^{-1/2}$, the argument $rP_J(ej)^4$ and the scale
$Z'/q_{ej}$. Indeed the original symbol
forces $(r,ej)=1$, and $(X,ej)=1$ leaves $m_p$ unchanged at
$p\mid X$. By \eqref{eq:prelengths},
\[
 \frac{Z'/q_{ej}}{Z}\left(\frac D{D'}\right)^2
       =q_{ej}^{2}\prod_{p\mid X}q_p^{l_p+2u_p}.
\]
After expanding the conditions at $X$, let $n_p$ be the
valuation of the reflected numerator and $u'_p$ the indicator
of a nonzero digit. The exponent of $q_p^{-w}$ is
\[
 \begin{cases}
  2\ord_p(r)+n_p-2u'_p,&p\nmid Xej,\\
  n_p,&p\mid ej,\\
  l_p+2u_p+n_p-2u'_p,&p\mid X .
 \end{cases}
\]
In the first case $u'_p=1$ requires $p\mid r$. In the second
it is forced, and in the third $u'_p\le u_p$. Each exponent
is at least $n_p+l_p$, with $l_p=0$ off $X$.

By Hu's local formulas \cite[(3.6), (3.18)--(3.19), (3.26)]{Hu}
the local majorants are at most one. In particular, the ordinary
terms have bounds
\[
 \begin{cases}
 q^{1/2-k},&n_p=3k,\quad k\ge1,\\
 q^{-k},&n_p=3k+1,\quad k\ge0 .
 \end{cases}
\]
Outside the prescribed primes $n_p=3k+j$, $j\in\{0,1\}$,
determines $k,j$. Thus the sum over reflected numerators is
bounded by $\zeta_K^S(B_0)$ up to divisor factors.

After removing $\sqrt D\,D^z C^w$ and the rapidly decreasing
weights, \eqref{eq:rrgrowth}, \eqref{eq:phdilation} and
\eqref{eq:prec} now give the absolute majorant
\[
 q_r^{-13/4+\ep} q_b^{-37/2}\sigma_{-1}(b)
 q_\ell^{-39/2}q_{eg}^{-7}q_{ej}^{-1/2}
 \prod_{p\mid X}q_p^{(C_0-B_0)l_p}
\]
up to divisor factors. Here $1/12+1/6-7/2=-13/4$, and at $p\mid X$
we have $k_p=O(l_p)$ and $H_p\le2$. Since $\ell=yjtv$ by
\eqref{eq:phscales}, the decompositions of $\ell$ contribute
only a divisor bound. Taking $B_0>C_0+2$ gives absolute convergence.

\subsection{Shifting the lines of integration and estimating the kernel}
In this subsection we use the overlapping strips of regularity
in Section~\ref{sec:localmatrix} to shift the $z$-line, then
expand the reflected series and prove \eqref{eq:kernelbound}.

Keep $d_3$ with each projected term until applying
Lemma~\ref{lem:atwomat}. Before moving the line, recombine
the three terms of \eqref{eq:atwo11} into $F$ and group the
terms as in \eqref{eq:atwo16}.
For $\Re z\ge-1/24$ we have $\Re x\ge-1/8$, hence
$|q^{-1}t^6|\le q^{-1/4}$. For $\Re z\le1/24$ use the
reflected expressions. Then $\Re x'\ge-1/8$ and
\[
 |q^{-1}(t')^6|\le q^{-1/4},\qquad
 |q^{-2}(t')^6|\le q^{-5/4},\qquad
 \Re x<\Re(x+1/6)\le1/8<1/6 .
\]
Thus $d_0$ on the first strip and $d'_0,d'_3$ on the
second are uniformly bounded away from zero. The matrices at
the original places on the second strip are regular by
Theorem~\ref{thm:rankone}. The two expressions give the
required holomorphy and uniform bounds on their union.
In particular a zero of $d_0$ there cannot be a pole of the
integrand.

Choose $B_0$ larger than the preceding polynomial exponents
plus two. Rapid decay in the two independent variables
$\Im(z+2w)$ and $\Im w$ justifies summation over $J$ and the
shift of the line of integration.

After the shift apply Proposition~\ref{prop:atwoidentity}
and expand the first coordinate, keeping the two reflected
finite $L$-functions in the weight. Since the factors in $n,c$
are $q_n^z,q_c^{-3z-w}$, each scalar Mellin integral contains
$X^zY^w$.
In place of $1/\mathfrak A_\omega(x)$ the integrand contains
\[
 \frac{\mathfrak A_{\bar\omega}(x')}{\mathfrak A_\omega(x)}
 L^S(1/2-6z,\bar\Omega)L^S(3/2-6z,\bar\Omega)
\]
times entries of the two matrices at $S$ in \eqref{eq:atwo10}.
These factors grow at most polynomially on closed strips in
$\Re z\le0$. Indeed, $\Omega$ has nonzero angular type.
The two arguments in the archimedean numerator have real
parts at least $-1/12$, and the first possible pole of an
archimedean factor has real part at most $-1/6$.
The reciprocal archimedean factors in the denominator are
entire. By Stirling's formula the exponential factors in the
quotient cancel. The remaining dependence on classes at $S$
takes only finitely many values.

For each coefficient choose
\[
 \Re z=-A\one_{X>1},\qquad \Re w=B'\one_{Y<1}.
\]
The local transforms define $\mathfrak R_{\upsilon,\epsilon}$
also at zeros of $\widehat I(-w)$. Since
$|\Im z|\le|\Im(z+2w)|+2|\Im w|$, the two Mellin transforms
absorb every polynomial factor, including the powers $z^iw^j$
from Euler differentiation. This proves \eqref{eq:kernelbound}.
\end{proof}

\section{The estimate after the two-variable functional equation}\label{sec:dual}

In this section we apply Theorem~\ref{thm:cubmix} to the
reflected series of Proposition~\ref{prop:ordermellin}. For
the local terms of Section~\ref{sec:localmatrix}, finite Fourier
inversion in the second coordinate and summation over the
reflected ideal give an ordinary Hecke sum.

Put
\[
 D=Z^r,\quad C=D^2/Z,\quad N=C^3/D,\quad
 M=(NC)^{1/2},\quad U=NM/C,\qquad 5/7\le r<1.
\]
Then
\begin{equation}\label{eq:dualrel}
 N=Z^{5r-3},\qquad M=Z^{(7r-4)/2},\qquad
 U=Z^{(13r-8)/2},\qquad N^{9/8}\le U,\quad N^2=UM.
\end{equation}
Indeed, $U/N^{9/8}=Z^{(7r-5)/8}$ and $U/M=Z^{3r-2}\ge1$.
For \(r=134/187\) and \(P=Z^{1/187}\),
\[
 (D,C,N,M,U)=(P^{134},P^{81},P^{109},P^{95},P^{123}).
\]

\subsection{The reflected series and its higher degrees}
In this subsection we determine the local terms in the
reflection of Section~\ref{sec:contour}. For the higher degrees
we record both the powers of $q_p$ and the twists of the
unrestricted ideals.

Write \(x=z-1/12,\ x'=-z-1/12\) and
\[
 t_p=\omega(p)q_p^{1/12-z},\qquad
 h_p=\bar\vartheta(p)\kappa_p^4 q_p^{-w},\qquad
 Y_p=h_p q_p^{-2/3}t_p^3.
\]
Put
\[
 \eta(p)=\omega(p)^3\bar\vartheta(p)\kappa_p^4.
\]
Throughout, we allow fixed finite-order factors at \(S\).
We require \(\eta\) and \(\Lambda G\bar\omega\eta\) to have
nonzero angular type. In our application,
\[
 \mathbf m(\eta)=5\mathbf m(\vartheta),\qquad
 \mathbf m(\Lambda G\bar\omega\eta)
   =\mathbf m(\Lambda)+3\mathbf m(\vartheta).
\]
The first vector is nonzero by Section~\ref{sec:sum}. The
second has every entry congruent to \(\pm1\bmod3\).

At each prime take the sum of \eqref{eq:atwo14} and
\eqref{eq:atwo18}. In the product over primes include
\eqref{eq:atwo12} once for each unordered pair.
In \eqref{eq:atwo14} take \(F'\) at degree zero and
the unreduced normalized component \(Y_p^jP'_{4j,j}\) at
degree \(j>0\). Here \(P'_{r,h}\) denotes the normalized
projected component of Section~\ref{sec:localmatrix} with
indices \((r,h)\).

We may also include at each \(p\) the reflections of terms
of the following form, with \(q=q_p\).
\begin{equation}\label{eq:dualextra}
 d_3 q^{-a_0-k_0z-\ell w}\mathcal P,\qquad
 \mathcal P\in\{A,B,D,E\},\quad
 a_0\ge1,\qquad \ell\ge3.
\end{equation}
The allowed ranges are
\[
 \begin{cases}
 k_0+4\le2\ell-2,&\mathcal P=B,D,E,\\
 k_0+6\le2\ell-2,&\mathcal P=A,
 \end{cases}
 \qquad\text{or}\qquad
 (\mathcal P,k_0,\ell)=(D,3,4).
\]
In a list of local components, \(D,E\) have the meaning
of Section~\ref{sec:localmatrix}. Assume that the number of
summands of each degree in \eqref{eq:dualextra} and the moduli
of their remaining coefficients are bounded by a fixed polynomial
in \(\ell\). These coefficients depend only on the fixed
primes, their local choices and the finite class data.
All dependence on the free ideals is through the displayed
characters and weights.

We allow factors of modulus one between fixed primes and
translations of the original classes. Between a fixed prime
\(p\) and an ordinary prime \(l\) of degree \(j\), we also
allow a factor
\(\chi_p(l)^{\zeta_p j}\) outside the normalized operators, for an
integer \(\zeta_p\) independent of \(l,j\).

The higher powers in the unmarked reflection satisfy these
conditions. Let \(J\ge3\) denote the valuation before reflection
and set \(j=J\bmod6\). We may omit \(j=5\) by
Section~\ref{sec:reslocal}. For the nonzero additive term
of \cite[(3.6), (3.19), (3.21), (3.23)--(3.27)]{Hu},
write \(e\) for the reflected valuation. Then
\[
 k_0=J,\qquad \ell=2J-2+e,\qquad
 q^{-a_0}=q^{-5J/12-(j-2)_+/6}|s_{p,j,e}|.
\]
The normalization of the residue contributes \(q^{J/12}\)
and the original weight contributes \(q^{-J/2}\). For \(j=3,4\)
the additional factor comes from \eqref{eq:rrlocal}.
The reflected denominator contains \(p^2\). We have
\(|s_{p,j,e}|\le1\), including \(j=4,\ e>0\) by the spherical
values in \cite[p.~12, proof of (3.19)]{Hu}. For \(J=3\) the
component is \(D\) and \(e=0\). For \(J\ge4\),
\(J+6\le4J-6\le2\ell-2\).

For the zero additive term \(6\mid J\). We include \(J=0\)
at primes of the reflected cube. With \(i\in\{0,1\}\) the
squarefree exponent and \(v\) the exponent in the cube root,
we obtain
\[
 k_0=J,\qquad \ell=2J+i+3v,\qquad
 a_0=5J/12+i/2+v
\]
up to a factor of modulus at most one. For \(J=0\) retain
only \(v\ge1\). The component is \(B\) for \(i+v\) odd and
\(A\) otherwise. In particular \(\ell=3\) gives \(B\).

A single formula describes the interaction between two primes.
In the zero additive term put \(e=i+3v\). Let \(\nu=1\) for
a nonzero additive term and \(\nu=0\) otherwise. Put
\[
 d=e-2\nu,\qquad \beta=2d-J,\qquad
 l_0=\begin{cases}4&j=3,\\5&j=4,\\0&j\le2.\end{cases}
\]
The initial indices and a choice of center modulo six are
\[
 K=3d-2J+l_0,\quad H_0=J-2l_0,\qquad
 a=J-2d,\quad b=l_0-d .
\]
Indeed \(\beta\) is the unit exponent in the local Weyl
formula for a nonzero additive term, and
\(\beta\equiv2i\bmod6\) otherwise. The cofactor and the
reduction of the residue give \(K=-d+2\beta+l_0\).
The exponent on the auxiliary square is
\(-(2K+H_0)\equiv3J\bmod6\).

For two such primes, including \((J,e)=(0,1),(2,0)\),
the exponent of \(\chi\) after division by the normalized
pair factor is
\[
 \begin{aligned}
 &\beta d'+\beta' d-l_0J'-l_0'J+2l_0l_0'+aK'+bH_0'\\
 &\qquad=-2dd'+2Jd'+2dJ'-2JJ'
             \equiv 4\ell\ell'\pmod6 .
 \end{aligned}
\]
The first two terms on the left are the unit powers of the
unmarked reflection, including \(4ii'\) if both are zero
additive terms. The next three follow by applying
\eqref{eq:rrlocal} in either order. The center used above gives
the same pair factor as the canonical center. In particular one
can use \(\zeta_p=4\ell\).

\begin{proposition}\label{prop:dualestimate}
Assume the functional equations of
Sections~\ref{sec:rankone}--\ref{sec:localmatrix} and
Theorem~\ref{thm:cubmix}. For the fixed finite family of
scalar weights of Section~\ref{sec:contour}, indexed by the
finite classes and satisfying \eqref{eq:kernelbound}, the
preceding reflected sum, including the factor \(\sqrt D\), is
\[
                         \al \sqrt{DU}.
\]
\end{proposition}

\begin{proof}
We start with the reflected expansions on \(\Re z=-3\) and
\(\Re w\) sufficiently large, as in Section~\ref{sec:contour}.
All estimates below also hold with fixed Euler derivatives of the
weights.

\subsection{Ordinary degrees and omitted primes}
In this subsection we collect the ordinary terms of
\eqref{eq:atwo14} into the ideal \(c\). The omission formula
of Section~\ref{sec:reslocal} will then restore the full
residue, with a modified source.

Write the first coordinate of the residue as \(s g^2\),
where \(s,g\) are coprime and squarefree. The factors in
\eqref{eq:atwo2} give
\[
 \frac{\bar\omega(s)\gamma_1(s)}{\sqrt{q_s}}\,
 \frac{\eta(c)}{\sqrt{q_c}}\,
 \frac{\lambda(g)}{q_g}\,Q_g(s c)\chi_s(c)^2,
 \qquad |\lambda(g)|=1,
\]
times the normalized residue with source \(s c\), before
the local insertions below. For example, apart from the
original class factors, the two-variable coefficient in
\eqref{eq:atwo2} gives
\(\lambda(g)=\bar\omega(g)^2 H(g^2,g)/q_g^2\).
The powers at the free primes of \(c\) contribute
\[
 \prod_{p^j\parallel c}
          \big(q_p^{-2/3+3/12-1/12}\big)^j=q_c^{-1/2}.
\]
The original symbols impose \((s,c)=(g,c)=1\).
There is no squarefree restriction on \(c\). We may include
degrees at which the full residue vanishes before expanding
it into the two sums of Section~\ref{sec:reslocal}.

Fix the primes from \eqref{eq:atwo18}, \eqref{eq:dualextra}
and \(g\). At each such \(p\) write the local term, up to
phases, as \(q^{-a_0'-kz-\ell w}P'_{r_p,h}\).
The indices \(r_p,h\) specify \(\bar\chi_p(s)^{r_p}\) and the twist of
the residue modulus by \(\bar\chi_p^h\). Put
\[
       a=a_0'+h/12,\qquad d=\zeta_p-r_p\pmod6 .
\]
Use \(\zeta_p=4\ell\) in \eqref{eq:atwo18} and
\(\zeta_p=0\) for \(p\mid g\). Indeed a free prime of
degree \(j\) has center \((j,0)\) before reduction.
After reflection the normalized pair factor adds \(-r_pj\)
to the exponent of \(\chi\), leaving \(\chi_p(c)^d\).
For \(p\mid g\) the rule follows directly from \(Q_g(sc)\).
The primes dividing \(g\) are disjoint from the other fixed primes.

By the omission formula of Section~\ref{sec:reslocal}, the
factor \(1+q^{-1}\) already present at each omitted prime
restores the full residue at \(s c\prod p^h\). Periodicity
applies to the unnormalized residue. In the normalization
and in \eqref{eq:rrpulse} we retain the full exponent \(h\),
even when \(h\ge6\). This accounts for \(h/12\) in the
definition of \(a\).

For \eqref{eq:atwo18} and \(g\) the scalar data are
\begin{equation}\label{eq:dualtable}
\begin{array}{c|rr|rr|c|r}
 &\ell&k&r_p&h&a&d\\\hline
 B'&1&2&3&0&1&1\\
 (d_1-1)B'&1&-4&3&0&5/2&1\\
 F'\text{ at }A'&1&-2&0&0&3/2&4\\
 F'\text{ at }D'&1&-3&4&1&2&0\\
 F'\text{ at }B'&1&-4&3&0&5/2&1\\
 (d_1-1)Y_p^\ell P'_{4\ell,\ell}
       &\ell&3\ell-6&4\ell&\ell&(\ell+3)/2&0\\
 p\mid g&0&-2&3&0&1&3
\end{array}
\end{equation}
In the penultimate line \(\ell\ge1\), and we may omit
\(\ell\equiv5\bmod6\). We used \eqref{eq:atwo11} for
\(F'\) and \(d_1-1=-q^{-1}t_p^{-6}\). The last line
includes \(g^{-1}\) and the corresponding factors of \(Q_g\).
The two arguments of \eqref{eq:kernelbound} are
\[
 X=\frac{Dq_s}{q_c^3}\prod_p q_p^{-k},
 \qquad Y=\frac C{q_c}\prod_p q_p^{-\ell}.
\]

For \eqref{eq:dualextra}, apply \eqref{eq:atwomat}. In
\(d_3B,d_3D,d_3E\) the increments of \(k\) are at most four.
The increments of \(a\) over \(a_0\), before the optional
factor \(d_1-1\) and before expanding \(F'\), are
\[
 \begin{array}{c|cccc}
         &B'&D'&E'&F'\\\hline
 d_3 B&1/2&0&-&1,\ 1/2\\
 d_3 D&1/12&7/12&-&7/12\\
 d_3 E&-&-&1/6&-
 \end{array}
\]
Expanding \(F'\) adds \(0,1/2,1\) to \(a\) and
\(0,-1,-2\) to \(k\), respectively.

For \(d_3 A\) first apply \eqref{eq:atwo11} on the original side.
The \(d_3 F\) term increases \(k\) by at most six, with
nonnegative increment of \(a\). The other terms first add
\(1,2\) to \(k\) and \(5/12,1\) to the scalar exponent,
respectively, before the \(d_3D,d_3B\) calculations. Consequently
\begin{equation}\label{eq:dualshort}
 a\ge1,\qquad h\le2,\qquad k\le 2\ell-1 .
\end{equation}

\subsection{Expansion of the residue}
In this subsection we apply the two sums of Section~\ref{sec:reslocal}
at the modified source. We retain the class of the modulus until
we separate the restrictions on the free ideals.

For a fixed original class \(\beta\), Corollary~\ref{cor:rrsector} gives
\[
 \rho_\beta(A)=|E|^{-1}\sum_{\upsilon\in E}
                         \chi_\beta(\upsilon)\rho(\upsilon A),
\]
where \(\chi_\beta(\upsilon)=H_S(\upsilon,\beta)^{-1}
=\chi_b(\upsilon)\) for any prescribed generator \(b\)
of class \(\beta\). Indeed,
\(g(\upsilon A,m)=\bar\chi_m(\upsilon)g(A,m)\), and the
pairing of the two isotropic subgroups is perfect.
Applying \eqref{eq:rrpulse} at each \(\upsilon A\) expresses
both sums as finite linear combinations of terms of the form
\begin{equation}\label{eq:dualbb}
 \alpha(A)\sum_m
   \frac{\bar\alpha(m)^2\bar\chi_m(\upsilon)g(A,m)}{q_m}
       V\left(\frac{q_m}{\sqrt{q_A}}\right),
       \qquad A=s c\prod p^h ,
\end{equation}
up to a constant depending on \(\alpha,\upsilon\).
In the first sum \(\alpha=1\). In the second, changing the
sign of the spectral parameter changes the weight and finite
characters, preserving \(g(A,m)\) and the argument of \(V\).
Each weight and its Euler derivatives are bounded near zero
and decrease rapidly at infinity.

Fourier expansion on the fixed finite group separates all
class restrictions in \(s,c,m\), including those in the
matrix entries of \eqref{eq:kernelbound}. Indeed, the
unreduced centers \((j,0)\) at the ordinary primes have
product depending only on \([c]\). Henceforth we suppress
only fixed finite-order characters at \(S\), constants of
modulus at most one and phases depending solely on the fixed
primes.

At a fixed prime put \(i=\ord_p m\), so \(\ord_p A=h\).
Summing over lifts in \(g(A,p^i)\) gives
\(q^{-i}|g(A,p^i)|\le q^{-\delta_i}\) in the following cases,
and zero otherwise.
\begin{equation}\label{eq:dualdepth}
 \begin{array}{c|c}
 i&\delta_i\\\hline
 0\le i\le h,\ 6\mid i&0\\
 i=h+1,\ 6\nmid i&1/2\\
 i=h+1,\ 6\mid i&1
 \end{array}
\end{equation}
Indeed, with \(A_0=A/p^h\) we have
\[
 q^{-i}g(A,p^i)=
 \begin{cases}
 (1-q^{-1})\one_{6\mid i},&1\le i\le h,\\
 q^{-1}\displaystyle\sum_{v\bmod p}^{\times}
        \chi_p(v)^i e(A_0v/p),&i=h+1.
 \end{cases}
\]
The last sum is \(-1\) for \(6\mid i\) and has modulus \(\sqrt q\)
otherwise. Writing \(b\) for the remaining modulus, the Chinese
remainder theorem gives \(\chi_p(sc)^{-i}\chi_p(b)^{2i}\), including
the cofactor in the local additive character.

Suppose now that \(p\mid(s,m)\). Since \(s\) is squarefree
and \((s,c)=1\), the only possible positive depth is \(i=2\).
Fix all such primes, removing \(p\) from \(s\) and \(p^2\)
from \(m\). The resulting coefficient has modulus \(q^{-1}\).
Writing \(s=ps'\), the factors from \(\gamma_1(ps')\), the
Gauss sum and the change of source combine to give
\[
 \chi_p(s')^2\chi_p(s')^{-2}\,
 \chi_p(c)^2\chi_p(c)^{-2}\,
 \chi_p(b)^4\chi_p(b)^{-1}
 =\chi_p(b)^3\one_{p\nmid c}.
\]
Renaming the free indices \(s,b\), we now have \((s,b)=1\).

\subsection{The finite Fourier transform}
In this subsection we compute the finite Fourier transform in
\(c\) before applying orbital summation as in Section~\ref{sec:not}.
Keeping every prime power in the modulus \(b\) gives the two
twists of Theorem~\ref{thm:cubmix}.

At the primes of \eqref{eq:dualtable} and \eqref{eq:dualextra} set
\[
 \Delta_p=d-i\bmod6,\qquad j_p=\one_{\Delta_p\ne0}.
\]
At the common primes just removed put \(\Delta_p=j_p=0\).
For \(j_p=0\) expand \(\one_{p\nmid c}\) by writing \(c=p^e c'\)
with \(e=0,1\) and sign \((-1)^e\). For \(j_p=1\) take \(e=0\).
The additional scalar and characters are
\[
                  q^{-e/2}\chi_p(s)^{2e}\chi_p(b)^{-e}.
\]
We include the last character in the source below.

Write \(c\) again for the remaining variable and put
\[
 J=\prod_{j_p=1}p,\quad \mathcal D(c)=\prod_{p\mid J}\chi_p(c)^{\Delta_p},
 \quad A_1=\prod_p p^{h+e},\quad R_1=s b J ,
\]
using \(h=0\) at the removed common primes. On the residue ring
modulo \(R_1\), set
\[
 f(c)=\chi_s(c)^2\mathcal D(c)\frac{g(s c A_1,b)}{\sqrt{q_b}}.
\]
For \(u\in R\) its normalized finite transform is
\begin{equation}\label{eq:dualfourier}
\begin{aligned}
 \frac1{\sqrt{q_{R_1}}}\sum_{c\bmod R_1} f(c)e(cu/R_1)
  ={}&\gamma_2(s)\bar\chi_s(u)^2\chi_b(u)\bar\chi_b(A_1)\\
   &{}\cdot\prod_{p\mid J}
       \chi_p(s)^{\Delta_p+2}\chi_p(b)^{\Delta_p-1}
       \bar\chi_p(u)^{\Delta_p}\,\varkappa_p,\\
 \varkappa_p={}&\gamma_{\Delta_p}(p)\chi_p(J/p)^{\Delta_p}.
\end{aligned}
\end{equation}
The transform at \(s\) contributes
\(\gamma_2(s)\bar\chi_s(u)^2\chi_s(bJ)^2\).
At \(b\), expand \(g\) and use additive orthogonality. As
\((sJA_1,b)=1\), the congruence for \(v\in(R/bR)^\times\) is
\[
 sA_1v+\frac{u}{sJ}\equiv0\bmod b
 \quad\Longleftrightarrow\quad
 v\equiv-u(s^2JA_1)^{-1}\bmod b .
\]
The contribution is \(\chi_b(u)\bar\chi_b(s)^2\bar\chi_b(JA_1)\)
since \(-1\in K^{\times6}\). It vanishes for \((b,u)>1\).
Reciprocity cancels $\bar\chi_b(s)^2$ against $\chi_s(b)^2$.
The factors at \(p\mid J\) are ordinary Gauss transforms.
This proves \eqref{eq:dualfourier} for every prime-power
factorization of \(b\), including primes common to \(b,c\).

For orbital summation the character on $K_S^\times$ is
$\eta_S^{-1}$ times a character of $V_S$. Indeed,
$\eta_S^{-1}(c)=\eta(cR)$ for $c\in K^\times$, and
$\eta_S^{-1}$ is trivial on $\Gamma$. Every finite projection
preserves its nonzero angular weight at infinity.
To sum over prescribed generators, project onto their classes
among all \(\Gamma\)-orbits as in Section~\ref{sec:not}.
Substitution in \(g\) shows that \(f\) is \(\Gamma\)-invariant.

Apply Hu's orbital summation formula \cite[Lemma~3.6, (3.31)]{Hu}
on a smooth annulus \(q_c\asymp C_1\), including the inverse
square root in the weight. For the character $\chi$ above take
\[
 \varphi(y)=\chi(y)\varphi_0(y/\ell_{|y|_S})W_c(|y|_S)
\]
where $\ell_t$ is the fixed multiplicative section of the
norm, $\varphi_0$ is smooth and compactly supported with
integral one on the norm-one group, and $W_c$ is the annular
weight. The lift vanishes at the origin.

The unit circle at a complex place with nonzero angular
weight lies in $T_0$, and every character of $V_S$ is trivial
on that circle. Thus $\chi|_{T_0}\ne1$ for every projection,
so the zero term of \eqref{eq:orbitformula} vanishes.
With the normalization of \eqref{eq:dualfourier}, the scalar,
continuous character and transformed argument are
\[
 \sqrt{\frac{C_1}{q_{R_1}}},\qquad
 \eta(R_1)\bar\eta(u),\qquad \frac{C_1 q_u}{q_{R_1}},
\]
again up to fixed finite characters.
For squarefree \(s\), Section~\ref{sec:sum} and
\cite[Proposition~3.1, (3.3), (3.5)]{Hu} give
\[
 \gamma_1(s)\gamma_2(s)=\prod_{p\mid s}(-\Lambda(p)G(p))
 =\mu(s)\Lambda(s)G(s).
\]
Consequently the characters on \(s,b\), apart from the
fixed primes, are
\[
       (\Lambda G\bar\omega\eta)(s)\bar\xi_u(s)^2,\qquad
                           \eta(b)\xi_u(b).
\]
At each of the fixed primes the additional powers of \(\chi_p\)
on \(s,b\) are, respectively,
\begin{equation}\label{eq:dualtwists}
 x_p=-r_p-i+j_p(\Delta_p+2)+2e,\qquad
 y_p=-h+2i+j_p(\Delta_p-1)-e .
\end{equation}
At a removed common prime use \(x_p=2e,\ y_p=3-e\) instead.
For example, on the first line of \eqref{eq:dualtable} with
\(i=0\), we have \(\Delta_p=1,\ x_p=y_p=0\). The remaining
factor in \(u\) is \(\bar\chi_p(u)\). We continue to omit
\(p\) from \(s,b\) even if the resulting character is
unramified there.

\subsection{Lengths after extraction of the fixed primes}
In this subsection we deduce the lengths of \(c,s,b\) from
\eqref{eq:kernelbound} and the two sums of Section~\ref{sec:reslocal}.
We also record the change in the dual length at each fixed prime.

For each prime in \eqref{eq:dualtable} or \eqref{eq:dualextra} put
\begin{equation}\label{eq:dualsizes}
 \begin{aligned}
 A_p&=3\ell-k,& B_p&=(4\ell-h-k)/2+i,\\
 U_p&=-A_p-B_p+\ell+j_p+e,& a_i&=a+\delta_i+e/2.
 \end{aligned}
\end{equation}
At a removed common prime put
\[
 A_p=1,\quad B_p=2,\quad U_p=-3+e,\quad a_i=1+e/2,
                      \qquad \ell=0 .
\]
We measure exponents to base \(P=Z^{1/187}\). On a smooth
dyadic partition, write \(C_1,N_1,M_1\) for the lengths
of \(c,s,b\), respectively, after removing all fixed factors.
The scales in \eqref{eq:kernelbound}, \eqref{eq:dualbb}
and \eqref{eq:dualfourier} give
\begin{equation}\label{eq:dualannuli}
 \begin{aligned}
 C_1&=C P^{-\sigma}\prod_p q_p^{-\ell-e},\\
 N_1&=N P^{-3\sigma-\tau}\prod_p q_p^{-A_p},\\
 M_1&=M P^{-2\sigma-\tau/2-\kappa}\prod_p q_p^{-B_p},\\
 U_1&=\frac{N_1 M_1 q_J}{C_1}
       =U P^{-4\sigma-3\tau/2-\kappa}\prod_p q_p^{U_p}.
 \end{aligned}
\end{equation}
Here \(\sigma,\tau,\kappa\ge0\) up to arbitrarily small
errors from truncation. Indeed,
\[
 P^\sigma\asymp Y,\qquad P^{-\tau}\asymp X,\qquad
 P^{-\kappa}\asymp q_m/\sqrt{q_A}
\]
in \eqref{eq:kernelbound} and \eqref{eq:dualbb}.
At a removed common prime we restore the factor \(p\) from
\(s\) in the source. Only the removal of \(p^2\) from the
modulus affects its length. We also restore the factor
\(p^e\) extracted from \(c\) in the source.

Before extracting factors from the modulus, put
\[
 J_+=\prod_{\ell>0}p^\ell,\quad T_1=\max(1,Y^{-1}),\quad
 T_2=\max(1,X),\quad T_3=\max(1,q_m/\sqrt{q_A}).
\]
Since $k\le3\ell$ and $h\le\ell$ at the positive degrees,
\[
 \begin{aligned}
 q_c q_{J_+}&\le CT_1,& q_s q_g^2&\le NT_1^3T_2,\\
 q_A&\le NCT_1^4T_2,& q_m&\le MT_1^2T_2^{1/2}T_3 .
 \end{aligned}
\]
The local multiplicity bounds and $|g(A,m)|\le q_m$ show
that on each dyadic interval the sum of absolute coefficients
is polynomially bounded in $Z,T_1,T_2,T_3$. For any fixed
$\delta>0$, rapid decay permits truncation at $T_i\le Z^\delta$
with an arbitrary power saving.

After the finite Fourier transform restrict \(q_u\le Z^\delta U_1\).
For \(U_1<Z^{-\delta}\) no nonzero orbit remains. Replacing lengths
below one by one and enlarging \(U_1\) by \(Z^\delta\) changes the
mixed moment bound by at most \(Z^{O(\delta)}\).

In this range Hu's estimates \cite[p.~15, after (3.31)]{Hu}
give at most powers of logarithms at zero, also for fixed Euler
derivatives. The compactly supported lift on the norm-one group
in Section~\ref{sec:not} gives the same bounds after differentiation
in the other scales. Fourier inversion in their logarithms on each
annulus gives coefficients satisfying, uniformly in \(u\),
\[
 |a_u(t_s,t_b)|\ll_A(\log Z)^{O_A(1)}(1+|t_s|+|t_b|)^{-A}.
\]
For each pair of frequencies, apply Theorem~\ref{thm:cubmix}
to the sum of absolute values over $u$. Then integrate the
majorant, taking $A$ large enough to absorb the polynomial
dependence on the frequencies. The logarithms and the factors
\(Z^{O(\delta)}\) are absorbed in \(\al\).

\subsection{Application of the mixed moment}
In this subsection we apply Theorem~\ref{thm:cubmix} of
Section~\ref{sec:cubmix} to the coprime indices \(s,b\). At each fixed prime we combine the
changes in \eqref{eq:dualannuli} with the conductors of the
twists in \eqref{eq:dualtwists}.

Put
\[
 \begin{aligned}
 t_p^*&=\one_{(x_p,y_p)\not\equiv(0,0)\bmod6},&
 V_p&=U_p+t_p^*,\\
 L_p&=\max\left\{V_p,-\frac98 A_p,
                    -A_p+\frac12(V_p+B_p)_+\right\},&
 \lambda_p&=\log_P q_p .
 \end{aligned}
\]
Both additional conductors have norm at most
\(P^\theta=\prod_p q_p^{t_p^*}\). Write
\[
 n=\log_P N_1,\qquad m_1=\log_P M_1,\qquad
 u_1=\log_P U_1,\qquad v_1=u_1+\theta .
\]
Let $E_*$ be the product of all fixed primes, including the
common primes removed from $s$ and $m$. In
Theorem~\ref{thm:cubmix} take $(a,b,r)=(s,b,u)$,
$(i,j)=(-2,1)$ and $E_1=E_2=E_*$. Up to fixed finite
characters at $S$, the two characters on the coprime indices are
\[
  (\Lambda G\bar\omega\eta)\prod_{p\mid E_*}\xi_p^{x_p},
  \qquad \eta\prod_{p\mid E_*}\xi_p^{y_p}.
\]
Here $\xi_p(a)=\chi_a(p)=\chi_p(a)$ for $(a,p)=1$.
Each varying twist has order dividing six. By tameness its
exterior conductor divides $\prod_{t_p^*=1}p$. The remaining
factors depending only on $u$ have modulus at most one.
The index $b$ need not be squarefree, and coprimality is the
only joint restriction on $s,b$.

Fourier decay absorbs the polynomial dependence on the
frequencies. Theorem~\ref{thm:cubmix} bounds the sum over \(u\)
of the absolute values of the coprime double sums by
\(P^{(v_1+T)/2}\) up to the allowed loss, where
\[
 T=\max\left\{v_1,\frac{9n}{8},
                   n+\frac12(v_1-m_1)_+\right\}
       \le\log_P U+\sum_p L_p\lambda_p+O(\delta+1/\log P).
\]
Indeed, by \eqref{eq:dualannuli} the exponent \(\kappa\)
cancels in
\[
 v_1-m_1=\log_P(U/M)-2\sigma-\tau+
                         \sum_p(V_p+B_p)\lambda_p .
\]
By \eqref{eq:dualrel}, \(U\ge M\), \(N^2=UM\) and \(N^{9/8}\le U\).
Up to \(O(\delta+1/\log P)\), we therefore have
\[
 \begin{aligned}
 v_1&\le\log_P U+\sum_p V_p\lambda_p,\\
 9n/8&\le\log_P U-\tfrac98\sum_p A_p\lambda_p,\\
 n+\tfrac12(v_1-m_1)_+
 &\le\log_P U+\sum_p\bigl(-A_p+\tfrac12(V_p+B_p)_+\bigr)\lambda_p .
 \end{aligned}
\]

The scalar from summation in \(c\) is \(U_1^{-1/2}\) up to
a bounded smooth factor. Thus each fixed choice contributes
\begin{equation}\label{eq:dualbound}
 \al \sqrt{DU}\prod_p
                q_p^{-a_i+(t_p^*+L_p)/2}.
\end{equation}

\subsection{Summation over the fixed primes}
In this subsection we sum \eqref{eq:dualbound} over the fixed
primes. The mixed moment of Section~\ref{sec:cubmix} leaves a
harmonic sum over the radical, since for every local choice
\begin{equation}\label{eq:dualharmonic}
              a_i-\tfrac12(t_p^*+L_p)\ge1 .
\end{equation}
For the first five lines and the last line of
\eqref{eq:dualtable}, and for the removed common primes,
substitution of \eqref{eq:dualdepth} and \eqref{eq:dualtwists}
gives the following minima over \(e\) for each possible \(i\).
\[
 \begin{array}{c|ccc}
   &i=0&i=1&i=2\\\hline
 B'&1&5/4&-\\
 (d_1-1)B'&6&6&-\\
 F'\text{ at }A'&7/2&4&-\\
 F'\text{ at }D'&9/2&-&11/2\\
 F'\text{ at }B'&6&6&-\\
 p\mid g&1&2&-\\
 p\mid(s,m)&-&-&1
 \end{array}
\]
For example, at \(p\mid g,\ i=0\) one has
\(A_p=2,\ B_p=1,\ U_p=-2,\ t_p^*=1,\ L_p=-1\).
At a removed common prime with \(e=0\) one has
\(U_p=-3,\ t_p^*=1,\ L_p=-1\).
In both cases equality holds in \eqref{eq:dualharmonic}
because the first variable has been shortened.

For the penultimate line of \eqref{eq:dualtable} we have
\[
 A_p=6,\quad B_p=3+i,\quad
 V_p=-9-i+\ell+j_p+e+t_p^*\le\ell-7-i.
\]
Thus \(L_p\le \ell\), which gives \eqref{eq:dualharmonic}
since \(a_i\ge(\ell+3)/2\).
For \eqref{eq:dualextra}, use \eqref{eq:dualshort} and
\(j_p+e\le1\) to get
\[
 \begin{split}
 A_p&\ge\ell+1,\qquad
 V_p\le-4\ell+3k/2+3\le3/2-\ell,\\
 L_p&\le\max\left\{V_p,-A_p,-3A_p/2+(\ell+2)/2\right\}
         \le3/2-\ell .
 \end{split}
\]
This proves \eqref{eq:dualharmonic} also in this case.

The truncations above bound the norm of the product of all
fixed primes by a fixed power of \(Z\). For a given radical
\(\mathfrak a\), the product of the positive powers \(p^\ell\)
also has norm at most \(Z^{O(1)}\). Including the polynomial
multiplicities and coefficients allowed in \eqref{eq:dualextra},
the sum of the remaining absolute weights is at most
\[
 Z^{O(\delta)}
     \prod_{p\mid\mathfrak a}\left(C_0
         \sum_{\ell\ge0}(1+\ell)^{C_0}q_p^{-\delta\ell}\right)
      \ll_\delta Z^{O(\delta)+o(1)}
\]
for a sufficiently large fixed \(C_0\). Indeed the local
factors are bounded in terms of \(\delta,C_0\), and
\(\mathfrak a\) has \(O(\log Z/\log\log Z)\) prime divisors.
Applying \eqref{eq:dualharmonic} in \eqref{eq:dualbound} leaves
\[
 \sum_{q_{\mathfrak a}\le Z^{O(1)}}q_{\mathfrak a}^{-1}\ll\log Z .
\]
Since \(\delta>0\) is arbitrary, the proposition follows.
\end{proof}

\section{The explicit zero-free half-plane}\label{sec:prescribed}
In this section we compare the principal term of
Section~\ref{sec:principal} with the reflected estimate of
Section~\ref{sec:dual}. Starting from absolute convergence, we
iterate the Mellin criterion until Proposition~\ref{prop:twocompare}
applies with the optimal choice \(r=r_*\) of \eqref{eq:contact}.

\subsection{The reflected estimate}
In this subsection we state the nonvanishing theorem for the
prescribed character and its chosen orientation. We first prove
\eqref{eq:lowgoal} of Section~\ref{sec:twoest} without assuming
a zero-free region for either character.

\begin{theorem}\label{thm:prescribed}
Let $K,S$ be as in Section~\ref{sec:not}. Let $\psi_0$ be
a unitary Hecke character of infinite order modulo norm powers,
unramified outside $S$, and choose $\psi$ as in
Section~\ref{sec:sum}. Assume the finite-order Hecke assertion
of Section~\ref{sec:not} and use Hu's marked cubic transformation
and orbital summation \cite[Theorem~3.5 and Lemma~3.6]{Hu}.
With $r_*,b_*$ as in \eqref{eq:contact}, we have
\begin{equation}\label{eq:prescribed}
 L^S(s,\psi_0)L^S(s,\psi)\ne0\qquad(\Re s>b_*).
\end{equation}
\end{theorem}

\begin{proof}
The unmarked moments enter through Lemmas~\ref{lem:twistedinv}
and~\ref{lem:cubordinary}. The first uses \eqref{eq:onemark},
and the second uses two applications of orbital summation and induction.
Appendices~\ref{app:exterior-quadratic} and~\ref{app:exterior-higher}
prove the required large sieve estimates. These arguments require
no zero-free region for $\psi$.

Take $63/88\le r\le134/187$ in \eqref{eq:twoscale}.
This is the exponent denoted by $r_0$ in
Sections~\ref{sec:physical}--\ref{sec:principal}.
Use the same $W,I$ in both evaluations, with $W$ nonnegative
and nonzero. We begin with the reflected sum.
By \eqref{eq:preretained} and Proposition~\ref{prop:ordermellin},
the terms after the two reflections are exactly those in
Section~\ref{sec:dual}. Indeed, the first three terms of
\eqref{eq:preretained} give \eqref{eq:atwo14} and
\eqref{eq:atwo18}. The last term has $\ell\ge3$ and the form
\eqref{eq:dualextra}, with the local powers computed there.

With $\mathbf m$ denoting the vector of integral angular weights,
\eqref{eq:bgomega} and Section~\ref{sec:dual} give
\[
 \begin{aligned}
 \mathbf m(\omega)&=2\mathbf m(\vartheta),\qquad
 \mathbf m(\eta)=5\mathbf m(\vartheta),\\
 \mathbf m(\Lambda G\bar\omega\eta)
   &=\mathbf m(\Lambda)+3\mathbf m(\vartheta).
 \end{aligned}
\]
The first two vectors are nonzero by orientation. The last has
no zero entry since $m_v(\Lambda)=\pm1$. Thus
Proposition~\ref{prop:dualestimate} gives \eqref{eq:lowgoal}.

\subsection{Iteration from absolute convergence}
In this subsection we iterate the Mellin criterion of
Section~\ref{sec:twoest} from absolute convergence until
the error in the principal term is bounded by
\(\sqrt{DU_0}\). The two estimates then give the common
exponent \(b_*\).

Suppose that $7/8\le\sigma_0\le1$ and that
$L^S(s,\psi)\ne0$ for $\Re s>\sigma_0$.
Propositions~\ref{prop:phnonprincipal}, \ref{prop:highextra}
and~\ref{prop:phprincipal} give
\begin{align*}
 \mathcal P(W,I)-\mathcal J_\psi(H_*)
 &\al \sqrt{D U_0}\,U_0^{s(1/h_0)}
        +D(M_0/Z)^{1/6}+E(\sigma_0)\\
 &\al D^{11/12}
 \left(Z^{b_+(r)-5/6}+Z^{\sigma_0-h_0/30-5/6}\right).
\end{align*}
Indeed $D(M_0/Z)^{1/6}/\sqrt{D U_0}=Z^{(5r-4)/6}\le1$.
By Proposition~\ref{prop:phprincipal}, $H_*$ in \eqref{eq:phfinal}
is independent of $Z,I$, holomorphic for $\Re s>5/6$ and
satisfies $|H_*(s)|\asymp1$ for $\Re s\ge5/6$. The choice of
$W$ gives $C_W\ne0$.

Since both evaluations use the same $W,I$, subtract the
reflected evaluation and divide by $C_W D^{11/12}$. Applying
\eqref{eq:mellincriterion} with
$B=\max\{b(r),\sigma_0-h_0/30\}$ gives
\[
 \Re s>\max\{b(r),\sigma_0-h_0/30\}
       \quad\Longrightarrow\quad L^S(s,\psi)\ne0 .
\]

The Euler product gives the initial value $\sigma_0=1$. Since
$r\le134/187$, we have
\[
 \frac{h_0}{30}=\frac{2-r}{60}\ge\frac4{187},
 \qquad 1-\frac{24}{187}=\frac{163}{187}<\frac78 .
\]
By monotonicity in Section~\ref{sec:twoest},
$b(r)\le\max\{b_+(63/88),19/22\}<7/8$.
Set $\sigma_j=\max(7/8,1-4j/187)$. Then
\[
 \max\{b(r),\sigma_{j-1}-h_0/30\}\le\sigma_j
 \quad(1\le j\le6),\qquad \sigma_6=7/8.
\]
Induction gives nonvanishing for $\Re s>7/8$.

With $\sigma_0=7/8$ the remaining error satisfies
\[
 E(7/8)/\sqrt{D U_0}=Z^{(82r-59)/120}<1 ,
\]
so \eqref{eq:highgoal} holds with $c_W=C_W$ and
$\mathcal H_*=H_*$. The iteration starts from the Euler
product and uses no earlier zero-free half-plane for an
infinite-order character.

In Proposition~\ref{prop:twocompare} take \(r=134/187\) and then
\(r=r_*\). The resulting bounds are \(19/22\) and \(b_*\),
respectively. Since
\(L^S(s,\bar\psi)=\overline{L^S(\bar s,\psi)}\),
the latter bound gives \eqref{eq:prescribed}.
\end{proof}

\part{Mixed moments, the improved exponent and descent}\label{part:strict}
\section{The improved exponent and its optimality}\label{sec:strictintro}
In this section we determine the improvement in the nonprincipal
estimate of Sections~\ref{sec:highnative} and~\ref{sec:highextra}
needed to reach $b_\dagger$. We keep the reflected estimate of
Section~\ref{sec:prescribed} fixed. Sections~\ref{sec:compositemark}--\ref{sec:strictproof}
prove the improved estimate for the prescribed character.

\begin{theorem}\label{thm:strict}
Under the hypotheses of Theorem~\ref{thm:prescribed},
\[
 L^S(s,\psi_0)L^S(s,\psi)\ne0\qquad(\Re s>b_\dagger).
\]
\end{theorem}

\subsection{The choice of scale}\label{ss:scale}
In this subsection we balance the improved first estimate with
the second estimate of Section~\ref{sec:twoest}. We write
$D=Z^\theta$. In Section~\ref{loc:norm}, $r$ denotes the real
shift. Put
\[
 \Theta=[63/88,134/187],\quad h(\theta)=1-\theta/2,\quad
 R_\theta=1/h(\theta),\quad U_0=Z^{h(\theta)} .
\]
For $0\le\delta\le5/6$, Theorem~\ref{thm:density} and
Corollary~\ref{cor:density} give the first two formulas below.
We denote the exponent in the first evaluation by $A_\theta(\delta)$.
\begin{align}
 d(\delta)&=\frac{10\delta}{15-6\delta},&
 s(R)&=\frac54\left(\sqrt R-\frac2{\sqrt3}\right)^2,\notag\\[-1mm]
 A_\theta(\delta)&=\frac43-\frac{2\theta}3+\frac\delta2
                    -h(\theta)d(\delta).
 \label{eq:unrefined}
\end{align}
Indeed, in the range $0\le\delta\le5/7$ we obtain
\[
 Z^{5/6}D^{-11/12}\sqrt{DU_0}\,
 Z^{\delta/2}U_0^{-d(\delta)}=Z^{A_\theta(\delta)}.
\]
Section~\ref{loc:red} treats $d(\delta)>2/3$ separately.

With $q_c,\eta_0$ as in Theorem~\ref{thm:main}, set
\begin{equation}\label{eq:newconstants}
 \begin{gathered}
 R=3q_c^2,\qquad \theta_c=2-2/R,\qquad h_0=1/R,\qquad
 g=(7\theta_c-5)R/2,\\
 \delta_c=\frac{15-\sqrt{300/R}}6,\qquad
 f(\delta)=R\delta/2-d(\delta)-g .
 \end{gathered}
\end{equation}
Substitution gives
\begin{align}
 117q_c^2+60q_c&=104-12\eta_0,\qquad
 s(R)-\eta_0=9R/2-7=g,\notag\\
 f(\delta)&=\eta_0-\frac{3R}{15-6\delta}(\delta-\delta_c)^2
     \qquad(0\le\delta\le5/6),\label{eq:peakidentity}\\
 b_\dagger&=b_-(\theta_c)
   =\frac43-\frac{2\theta_c}3+h_0g
   =b_+(\theta_c)-h_0\eta_0 \notag
\end{align}
and $b_\dagger\notin\mathbb Q$. Indeed,
\[
 19052^2<10^6(363-39\eta_0)=362988300<19053^2
 \quad\Longrightarrow\quad q_c\notin\mathbb Q .
\]
The quadratic equation then gives $q_c^2\notin\mathbb Q$, hence
$b_\dagger=9/2-17/(9q_c^2)\notin\mathbb Q$.

For later use put
\[
 R_-=\frac{176}{113},\quad R_+=1.557954,\quad
 \mathcal D=[.154,.220],\quad J_c=[.187188,.187209].
\]
The quadratic polynomial changes sign between $.72062829$
and $.72062830$. Thus $.72062829<q_c<.72062830$, whence
\begin{equation}\label{eq:contactbracket}
 \theta_c\in\Theta,\quad R_-<R<R_+,\quad
 .010<g<.011,\quad \delta_c\in J_c,\quad
 f(\delta)>0\ \Longrightarrow\ \delta\in\mathcal D .
\end{equation}
For the last implication use \eqref{eq:peakidentity} at the two
endpoints of $\mathcal D$ and
\[
 f'(\delta)=
 \begin{cases}
 R/2-150/(15-6\delta)^2,&0<\delta<5/6,\\
 R/2-1,&5/6<\delta<1,
 \end{cases}
\]
since $d(\delta)=\delta$ for $\delta\ge5/6$.

\subsection{Optimality for the moment and counting estimates}
In this subsection we maximize the first moment subject to the
estimates of Sections~\ref{sec:twoest} and~\ref{sec:compositemark}
and the counts of Section~\ref{sec:strictproof}. We allow the two
exponents in the counting inequality to vary independently.

Keep the functions $A_i,B_i$, their bounds and every cutoff
in the zero detector of Proposition~\ref{prop:optimal}.
We impose also the mixed moments of Proposition~\ref{prop:shared}.
Fix an integer \(k\ge1\) and \(x,y_1,\ldots,y_k\ge0\).
Put \(y=\sum_{j=1}^k y_j\). For all choices
\(C_{ij}\in\{A_i,B_i\}\) we require
\begin{equation}\label{eq:numericalmixed}
 \sum_i A_i(x)^2\prod_j C_{ij}(y_j)^2
 \le T^{1+\frac56\max\{0,x+2y-1,(2x+8y)/3-1\}} .
\end{equation}
The choices of \(C_{ij}\) partition the indices \(i\) into at
most \(2^k\) sets on which the choices are fixed.
For fixed \(k\) and bounded length exponents, the factor
\(2^k\) is absorbed in the \(T^{o(1)}\) of the arithmetic estimate.

In the numerical inequalities we also allow the supremum over
shorter lengths in each factor. In particular
\[
 M_i(L)=\sup_{0\le x\le L} A_i(x),\qquad
 \sum_i M_i(L)^2\le T^{1+5(L-1)_+/6}.
\]

For $I=[a_-,a_+]\subset\mathcal D$ write
\begin{equation}\label{eq:cap}
 F_I=\max\left\{0,\left\lceil
 \eta_0-\frac{3R_-\,\operatorname{dist}(I,J_c)^2}{15-6a_-}
                     \right\rceil_8\right\}.
\end{equation}
Here $\lceil\cdot\rceil_j$ and $\lfloor\cdot\rfloor_j$ mean
rounding up and down to multiples of $10^{-j}$. Thus
$f(\delta)\le F_I\le\eta_0$ for $\delta\in I$.
Let \(\mathcal P\) be the finite covering of $\mathcal D\times[0,1]$ by rectangles
$P=I\times[z_0,z_1]$ in Section~\ref{loc:certificate}, including
those with $F_I=0$. Put
\[
 p_P=z_1 F_I,\qquad q_P=(1-z_0)F_I.
\]
The additional numerical inequalities, with subpowers suppressed
as in Section~\ref{sec:twoest}, are
\begin{equation}\label{eq:rectanglecount}
 \#\{i:M_i(R_\theta)>T^{R_\theta\delta/2-q_P}\}
       \le T^{1-d(\delta)-p_P}\qquad(\delta\in I).
\end{equation}
Section~\ref{sec:strictproof} explains how these counts arise
at $\theta_c$. Other scales in the following proposition concern
the numerical comparison alone.

Fix \(\theta\) and \(0\le c_1,c_2\le1\). In
\eqref{eq:rectanglecount} replace \((p_P,q_P)\) by
\((c_1p_P,c_2q_P)\), keeping \(\mathcal P\) and all other
inequalities fixed. Write
\[
 \rho=\min\{c_1,c_2\},\qquad
 q(v)=\frac{2\sqrt{363-39v}-10}{39},\qquad
 B(v)=\frac92-\frac{17}{9q(v)^2}\quad(0\le v\le\eta_0).
\]
For \(v=\rho\eta_0\) define
\[
 R'=3q(v)^2,\qquad
 \theta'=2-2/R',\qquad
 \delta'=5/2-5/(3q(v)),\qquad g'=9R'/2-7 .
\]

For fixed \(\delta\) arrange the \(M_i(R_\theta)\) in nonincreasing
order. Define
\begin{equation}\label{eq:rankloss}
 \begin{aligned}
 \mathcal P_\delta&=\{P=I\times[z_0,z_1]\in\mathcal P:\delta\in I\},\\
 Q_\delta(a)&=\max\bigl(\{0\}\cup
       \{c_2 q_P:P\in\mathcal P_\delta,\ c_1 p_P>a\}\bigr),\\
 \lambda_\delta&=\min_{a\ge0}\{a+Q_\delta(a)\}.
 \end{aligned}
\end{equation}
The step function \(Q_\delta\) is nonincreasing and right continuous.
Thus the minimum occurs at \(0\) or at some \(c_1p_P\), and
\(\lambda_\delta=0\) for \(\delta\notin\mathcal D\).
\begin{proposition}\label{prop:fixedopt}
For \(1/2\le\theta\le4/5\) put
\[
 \Gamma_\theta=\sup_{0\le\delta\le5/6}
       \left(\frac{R_\theta\delta}2-d(\delta)-\lambda_\delta\right).
\]
For the suprema over \(0\le\delta\le1\) and all admissible
functions we have
\[
 \sup\sum_i A_i(R_\theta)\asymp
 \sup\sum_i M_i(R_\theta)\asymp T^{1+\Gamma_\theta}.
\]
More precisely, for \(0\le\delta\le5/6\) write
\[
 m=\frac5{15-6\delta},\qquad
 N_\delta=\lfloor T^{1-d(\delta)}\rfloor,\qquad
 a_i=1-d(\delta)-\log_T i .
\]
At this density the two sums have the same exact maximum
\begin{equation}\label{eq:optranks}
 \min\left\{T^{R_\theta\delta/2}
           \sum_{i=1}^{N_\delta}T^{-Q_\delta(a_i)},\
        \sqrt{N_\delta T^{1+5(R_\theta-1)/6}}\right\}.
\end{equation}
The first entry gives the maximum whenever \(3m\le R_\theta\),
in particular for \(R_\theta\ge3/2\).
Moreover \(\Gamma_{\theta'}=g'\) with unique maximizing density
\(\delta'\), and
\begin{equation}\label{eq:optstrict}
 \min_{1/2\le\theta\le4/5}
 \max\left\{b_-(\theta),\
       \frac43-\frac{2\theta}3+h(\theta)\Gamma_\theta\right\}
     =B(\rho\eta_0).
\end{equation}
The minimum occurs only at \(\theta'\).
For \(c_1=c_2=1\) it is \(b_\dagger\) at \(\theta_c\).
For \(c_1c_2=0\) it is \(b_*\).
\end{proposition}
\begin{proof}
\emph{Upper bounds.}
For \(0\le\delta\le5/6\) the detector in
Proposition~\ref{prop:optimal} gives \(\#\mathcal V\le N_\delta\).
The pointwise bound and \eqref{eq:rectanglecount} yield
\begin{equation}\label{eq:eachrank}
 a_i\ge0,\qquad
 M_i(R_\theta)\le T^{R_\theta\delta/2-Q_\delta(a_i)} .
\end{equation}
Indeed
\[
 c_1p_P>a_i\ \Longrightarrow\
 T^{1-d(\delta)-c_1p_P}<i\ \Longrightarrow\
 M_i(R_\theta)\le T^{R_\theta\delta/2-c_2q_P}.
\]
For a fixed value of \(Q_\delta(a_i)\), let \(j\) be the
largest corresponding index. Then
\[
 \sum_{i:\,Q_\delta(a_i)=Q_\delta(a_j)}M_i(R_\theta)
 \le jT^{R_\theta\delta/2-Q_\delta(a_j)}
 \le T^{1+R_\theta\delta/2-d(\delta)-\lambda_\delta}.
\]
Summing over the at most \(1+\#\mathcal P_\delta\) values of
\(Q_\delta\) gives the asserted upper bound for the exponent.
For \eqref{eq:optranks} sum \eqref{eq:eachrank} directly and use
\[
 \left(\sum_i M_i(R_\theta)\right)^2
 \le N_\delta\sum_i M_i(R_\theta)^2
 \le N_\delta T^{1+5(R_\theta-1)/6}.
\]

For \(\delta>5/6\) a nonempty index set would require
\[
 x\le\frac{1/6}{\delta-5/6},\qquad y\le\frac1{2\delta},\qquad
 b\le x+y
\]
at every cutoff \(b>0\), a contradiction as \(b\to\infty\).

\emph{Attainment at fixed density.}
Let \(0\le\delta\le5/6\) and \(1\le i\le N_\delta\).
Put \(\beta_i=Q_\delta(a_i)\) and
\(J=(R_\theta-m/2,R_\theta]\). Start with
\begin{align*}
 A_i(x)&=T^{x\delta/2-\beta_i\one_J(x)}
           \one_{\{x/m\in\{0,1,2\}\cup[3,\infty)\}},\\
 B_i(y)&=T^{y\delta/2}\one_{\{y/m\in\{0,1\}\}} .
\end{align*}
As in Proposition~\ref{prop:optimal}, the separate moments follow
on the respective supports from
\[
 x\delta-\tfrac56(x-1)_+\le d(\delta)=2m\delta,\qquad
 2y\delta\le d(\delta).
\]
On the support in \eqref{eq:numericalmixed} we have
\(a=x/m,\ t=\sum_j y_j/m\in\{0,1,2\}\cup[3,\infty)\).
By the same proposition,
\[
 \delta m(a+t)-d(\delta)
 =\tfrac56(3m-1)(a+t-2)
 \le\tfrac56\max\{0,m(a+2t)-1\}.
\]
For the suprema over shorter lengths, majorize each factor by
the corresponding function with \(\beta_i=0\). These majorants
satisfy \(B_i\le A_i\). Take the largest permitted support length
in each variable and use monotonicity of the right sides.

Outside \(\mathcal D\) we have \(\beta_i=0\). At every cutoff \(b\)
we may therefore take \(x=m\lfloor b/m\rfloor,\ y=m\).

For \(\delta\in\mathcal D\),
\[
 \frac72m<\frac43\le R_\theta,\qquad
 \beta_i\le\eta_0<m\delta/4 .
\]
Keep \(y=m\) and take
\[
 x=\begin{cases}
 m\lfloor b/m\rfloor& b<3m,\\
 R_\theta-m/2& b\in J,\\
 b& b\ge3m,\ b\notin J .
 \end{cases}
\]
In each case \(x\notin J\), \(x\le b\le x+y\), and the two
pointwise bounds are equalities. Thus for \(3m\le R_\theta\)
\[
 M_i(R_\theta)=A_i(R_\theta)=T^{R_\theta\delta/2-\beta_i}.
\]
These values are nonincreasing in \(i\). Every count in
\eqref{eq:rectanglecount} follows from \eqref{eq:eachrank}, since
\[
 M_i(R_\theta)>T^{R_\theta\delta/2-c_2q_P}
 \ \Longrightarrow\ a_i\ge c_1p_P
 \ \Longrightarrow\ i\le T^{1-d(\delta)-c_1p_P}.
\]

Suppose \(3m>R_\theta\). Then \(\delta>5/8\), so all
\(\beta_i=0\). Change only the value at \(x=R_\theta\), putting
\[
 A_i(R_\theta)=\min\left\{T^{R_\theta\delta/2},
          N_\delta^{-1/2}T^{(1+5(R_\theta-1)/6)/2}\right\}.
\]
The detector still uses \(x/m\in\mathbb Z\), whereas
\(2<R_\theta/m<3\). The second moment holds by construction, and
\[
 N_\delta T^{2m\delta}\le T
 \quad\Longrightarrow\quad
 A_i(R_\theta)\ge T^{m\delta}
 \quad\Longrightarrow\quad M_i(R_\theta)=A_i(R_\theta).
\]
For \(t=0\) use the separate moment bound. For \(t>0\)
the mixed inequality \eqref{eq:numericalmixed} is immediate
if \(a+t\le2\). Otherwise the difference
\(m(a+2t)-1-(3m-1)(a+t-2)\) satisfies
\[
 (1-2m)(a-3)+(1-m)t\ge
 \begin{cases}
  3m-1 & a\ge1,\ t\ge1,\\
  4m-1 & a=0,\ t>2 ,
 \end{cases}
\]
since \(R_\theta/m>2\). The functions are independent of \(i\),
so taking the suprema over shorter lengths preserves the bounds.
This proves \eqref{eq:optranks}.

\emph{Order of the first moment.}
For \(3m\le R_\theta\) choose \(a\) attaining the minimum in
\eqref{eq:rankloss}. Then \(a\le\eta_0\) and \(d(\delta)+a<1\).
Since \(a_i\ge a\) implies \(\beta_i\le Q_\delta(a)\),
\[
 \sum_{i\le T^{1-d(\delta)-a}} A_i(R_\theta)
 \ge \tfrac12 T^{1-d(\delta)-a+R_\theta\delta/2-Q_\delta(a)}
 =\tfrac12 T^{1+R_\theta\delta/2-d(\delta)-\lambda_\delta}.
\]
When \(3m>R_\theta\),
\[
 R_\theta\delta/2-d(\delta)-\lambda_\delta
 \le\delta(R_\theta/2-2m)<0 .
\]
At \(\delta=0\) the expression on the left is zero. Thus
\(3m\le R_\theta\) suffices in the supremum defining \(\Gamma_\theta\).

\emph{The maximizing density.}
We claim
\begin{equation}\label{eq:lossparabola}
 \lambda_\delta\ge
 \rho\eta_0-\frac{3R_-(\delta-\delta')^2}{15-6\delta}
 \qquad (0\le\delta\le5/6),
 \qquad \lambda_{\delta'}=\rho\eta_0 .
\end{equation}
For \(\delta\in\mathcal D\) put
\(F_{\min}=\min_{P\in\mathcal P_\delta}F_I\).
Taking \(a=0\) and \(a=c_1\eta_0\) in \eqref{eq:rankloss}
gives the upper bound in
\[
 \rho F_{\min}\le\lambda_\delta\le
 \min\{c_1\eta_0,c_2\eta_0\}=\rho\eta_0.
\]
For the lower bound, if \(a+Q_\delta(a)<\rho F_{\min}\), choose
\[
 \frac{a}{\rho F_{\min}}<z<1-\frac{Q_\delta(a)}{\rho F_{\min}}
\]
and \(P\in\mathcal P\) containing \((\delta,z)\). Then
\[
 c_1p_P\ge\rho zF_{\min}>a,\qquad
 c_2q_P\ge\rho(1-z)F_{\min}>Q_\delta(a),
\]
contrary to \eqref{eq:rankloss}.
Since \(\delta_c\in J_c\), \eqref{eq:cap} gives
\[
 \lambda_\delta\ge\rho\left(
  \eta_0-\frac{3R_-(\delta-\delta_c)^2}{15-6\delta}\right).
\]
This also holds outside \(\mathcal D\) since the expression in
parentheses is negative there by evaluation at the endpoints
and monotonicity on each side of \(\delta_c\).

For \(0\le v\le\eta_0\),
\[
 \left|\frac{d}{dv}\left(\frac52-\frac5{3q(v)}\right)\right|
 =\frac5{3q(v)^2\sqrt{363-39v}}<.18,\qquad
 0\le\delta'-\delta_c\le .000055(1-\rho).
\]
If \(|\delta-\delta_c|\le.00011\), every rectangle at
\(\delta\) has \(F_I=\eta_0\) by upward rounding in
\eqref{eq:cap}, since
\[
 \frac{3R_-}{15-6\delta}(.00011)^2
   <.47(.00011)^2<10^{-8},\qquad 10^8\eta_0\in\mathbb Z .
\]
Hence \(\lambda_\delta=\rho\eta_0\)
on this interval, which contains \(\delta'\).
Otherwise
\[
 |\delta-\delta'|\ge\tfrac{1+\rho}{2}|\delta-\delta_c|
                  \ge\sqrt\rho\,|\delta-\delta_c|.
\]
This proves \eqref{eq:lossparabola}.

Using \eqref{eq:peakidentity} with \(\rho\eta_0\) in place of
\(\eta_0\), we obtain
\[
 g'-\left(\frac{R'\delta}2-d(\delta)-\lambda_\delta\right)
 \ge\frac{3(R'-R_-)}{15-6\delta}(\delta-\delta')^2 ,
\]
with equality at \(\delta'\). Since \(R'\ge R>R_-\),
\(\Gamma_{\theta'}=g'\) and \(\delta'\) is the unique maximizer.

\emph{The minimizing scale.}
Evaluating the second term of \eqref{eq:optstrict} at this
density, we obtain
\begin{align*}
 \frac43-\frac{2\theta}3+h(\theta)\Gamma_\theta
 &\ge B(\rho\eta_0)+
  \left(\frac23-\frac{d(\delta')+\rho\eta_0}{2}\right)(\theta'-\theta),\\
 b_-(\theta)&=B(\rho\eta_0)+\frac{17}6(\theta-\theta').
\end{align*}
The two entries coincide at \(\theta'\) and both coefficients
of the differences are positive. This proves \eqref{eq:optstrict}.
\end{proof}

The same exponents hold for the normalized first moment
\(Q^{-1}\sum_i A_i(R_\theta)\) and its analogue with \(M_i\)
after taking the supremum over \(1\le Q\le T^A\), \(A>0\) fixed.
As in Section~\ref{sec:compositemark}, multiply the separate
moment bounds and \eqref{eq:rectanglecount} by \(Q\), and
\eqref{eq:numericalmixed} by \(Q^{5/6}\). The upper bound uses
\(a_i=1-d(\delta)-\log_T(i/Q)\), and \(Q=1\) gives the lower bound.

\subsection{The nonprincipal estimate}
In this subsection we state the arithmetic estimate needed
at the minimizing scale of Proposition~\ref{prop:fixedopt}.
Let $\mathcal P_{\rm np}$ be the nonprincipal part of
\eqref{eq:fullP}, including $X=1$. Throughout
Sections~\ref{sec:compositemark}--\ref{sec:strictproof} we take
$\theta=\theta_c$, $D=Z^\theta$ and $U_0=Z^{h_0}$.

\begin{proposition}\label{prop:strictnp}
Fix the parameters and test functions of Section~\ref{sec:prescribed}.
For every $\ep>0$ we have
\begin{equation}\label{eq:strictnp}
 |\mathcal P_{\rm np}|\ll_\ep Z^\ep\sqrt{D U_0}\,U_0^g
            =Z^\ep D^{11/12} Z^{b_\dagger-5/6}.
\end{equation}
\end{proposition}
By \eqref{eq:peakidentity} the improvement is needed only for
\(f(\delta)>0\). The extremizers in Proposition~\ref{prop:fixedopt}
need not arise from Hecke characters.

\section{A mixed second moment with a squarefree factor}
\label{sec:compositemark}

In this section we adapt the inverse moment argument of OpenAI
\cite[Lemmas~17.1--17.2]{Q} and Hu
\cite[Theorem~4.1 and Proposition~4.10]{Hu}. We replace a fixed
number of prime factors by a squarefree ideal with a multiplicative
coefficient. Amplification by sixth powers, as in
Section~\ref{sec:density}, gives the mixed moment at independent
lengths and heights used in Section~\ref{loc:red}.

As in Section~\ref{sec:sum}, put $\lambda_u=\psi\bar\xi_u$.
For $W,J\in C_c^\infty(0,\infty)$ set
$W_t(y)=W(y)y^{-\ii t}$ and $J_s(y)=J(y)y^{-\ii s}$.
On squarefree ideals let $c(P)=\prod_{p\mid P}c(p)$, where
$|c(p)|\le1$ and $c(p)$ is independent of $u$. Write
\begin{align*}
 Q_u(X;t)&=\sum_n\frac{\mu(n)\lambda_u(n)}{\sqrt{q_n}}W_t(q_n/X),&
 P_u(Y;s)&=\sum_n\frac{\lambda_u(n)}{\sqrt{q_n}}J_s(q_n/Y),\\
 P_{c,u}(Y;s)&=\sum_P^*\frac{c(P)\lambda_u(P)}{\sqrt{q_P}}J_s(q_P/Y),&
 P_u^\flat(Y;s)&=P_{1,u}(Y;s).
\end{align*}
Thus \(Q_u\) is \(M_u\) with weight \(W_t\) in place of \(J_0\).
Two inverse sums in a product may have different weights.

The exponents \(C,C_k\) in the height bounds may depend on \(\ep\),
the fixed length ranges and the fixed positive margins. We choose
them before the height exponent \(\kappa\) of Section~\ref{loc:red}.

\begin{lemma}\label{lem:sfmarked}
Let $m,x,z\ge0$ range over bounded intervals. If
\[
 x+2z\le m-c_1,\qquad 2x+8z\le3m-c_2
\]
for fixed $c_1,c_2>0$, then
\begin{equation}\label{eq:sfmarked}
 \sum_{[u]:\,0<q_u\ll T^m}
 |Q_u(T^x;t)P_{c,u}(T^z;s)|^2
 \ll_\ep T^{m+\ep}(1+|t|+|s|)^C.
\end{equation}
The constant is uniform in $c$ and depends on $W,J$
through finitely many Euler derivatives on fixed compact intervals.
\end{lemma}
\begin{proof}
We induct on the length of the inverse sum. The two main inputs
are orbital summation \eqref{eq:orbitformula}
\cite[Lemma~3.6, (3.31)]{Hu} and Lemma~\ref{lem:onemark},
uniform in the number of primes dividing the squarefree divisor.
Following Section~\ref{sec:not}, we write ideals for their norms
in estimates. Throughout the proof
\(A\al B\) means \(|A|\ll_\ep T^\ep B\) for every \(\ep>0\).

\subsection{Reduction to a squarefree divisor sum}\label{ss:sf-reduction}
In this subsection we separate the common divisor of the two
indices in $Q_uP_{c,u}$. This reduces Lemma~\ref{lem:sfmarked}
to a second moment of the inverse polynomial of
Section~\ref{sec:sum} with a divisor weight.

For $a(P)=\prod_{p\mid P}a(p)$ on squarefree ideals, $|a(p)|\le1$,
and a smooth annular weight $V$, write
\[
 d(n;L)=\sum_{P\mid n}^* a(P)V(q_P/L).
\]
For arbitrary fixed $\Delta>0$ and polynomial lengths
$R,X,L\ge1$ we claim
\begin{equation}\label{eq:sfdivisor}
 \begin{gathered}
 XL\le R T^{-\Delta},\qquad X^2L^6\le R^3T^{-\Delta}
 \\ \Longrightarrow\qquad
 \sum_{[u]:\,0<q_u\ll R}
  \left|\sum_n\frac{\mu(n)\lambda_u(n)}{\sqrt{q_n}}\,
                  d(n;L)W(q_n/X)\right|^2\al R.
 \end{gathered}
\end{equation}
To deduce \eqref{eq:sfmarked}, separate the common divisor
as in the proof of \cite[Theorem~4.1, p.~31]{Hu}. Write
\[
 j=(n,P),\quad n=jn_0,\quad P=jP_0,\quad C=n_0P_0 .
\]
Then \(C\) is squarefree, \((j,C)=1\), \(P_0\mid C\), and
\[
 \frac{\mu(n)c(P)\lambda_u(nP)}{\sqrt{q_n q_P}}
 =\frac{\mu(j)c(j)\lambda_u(j)^2}{q_j}
   \frac{\mu(C)\lambda_u(C)}{\sqrt{q_C}}\,
     \mu(P_0)c(P_0).
\]
For fixed \(j\) separate the weights by Fourier inversion in the
logarithms of \(q_C,q_{P_0}\), using \(q_n=q_jq_C/q_{P_0}\).
Apply \eqref{eq:sfdivisor} with
\[
 R=T^m,\quad X=T^{x+z}/q_j^2,\quad L=T^z/q_j,\quad
 a(p)=-c(p)
\]
and the restriction \((C,j)=1\). Indeed,
\[
 \frac{XL}{R}=\frac{T^{x+2z-m}}{q_j^3},\qquad
 \frac{X^2L^6}{R^3}=\frac{T^{2x+8z-3m}}{q_j^{10}} .
\]
Minkowski's inequality leaves \(\sum_j q_j^{-1}\ll\log(2T)\)
outside the \(\ell^2\) norm. On nonempty annuli we may replace
lengths below one by one, dilating the weights by bounded factors
and reducing the initial margins by a fixed fraction.

We justify the uniformity in lengths and omitted primes. Wherever
\eqref{eq:sfdivisor} holds, we may take inside the sum over \([u]\)
the supremum over shorter \(X,L\) and over \((n,E)=1\) with
\(q_E\) of polynomial size. For the lengths apply Sobolev's inequality
on unit intervals of \(\log X,\log L\), taking the last interval
to end at the upper bound. This uses the first Euler derivative
in each weight, including their product. Bounded dilations cover
lengths below one.

To impose $(n,E)=1$, convolve with the coefficients of
\[
 \prod_{p\mid E}\left(1-\frac{\lambda_u(p)}{\sqrt{q_p}}\,
                      y_p(1+a(p)z_p)\right)^{-1},
\]
where \(y_p,z_p\) record multiplication by \(p\) in \(n,P\),
respectively. The product cancels the Euler factors at \(p\mid E\)
before absolute values are taken. Each term shortens or preserves
both lengths. Since \(q_p\ge13\), the absolute coefficient sum is
at most
\[
 \prod_{p\mid E}(1-2q_p^{-1/2})^{-1}\al1.
\]

For parameter-dependent weights insert fixed smooth cutoffs on
slightly larger annuli and separate the height factors. Integration
by parts in the logarithmic norm variables gives a common Fourier
majorant, by the Euler derivative bounds at polynomial arguments,
\[
 \ll_N T^{o(1)}(1+|\xi|)^{-N}\qquad(N>0).
\]
Apply the majorant before summing the squares and integrate
afterwards. At fixed \(\xi\) the inner weights are independent
of the outer frequency.

Fix \(0<\sigma<\min(\Delta/200,\ep/10)\). We induct on
\(\log_T X\) in intervals of length \(\sigma/2\), uniformly in \(R,L\).
For \(X\le T^\sigma\) the trivial bound is \(RX T^{o(1)}\).
We suppress factors \(T^{O(\eta)+o(1)}\) from truncation, dyadic
subdivision and divisor bounds, choosing \(\eta>0\) after
\(\sigma\) and the number of steps.

\subsection{First orbital summation}\label{ss:sf-first}
In this subsection we apply the orbital formula of
Section~\ref{sec:not} to the square in \eqref{eq:sfdivisor}.
The nonzero frequencies give a second moment of cubic Gauss sums.

In both applications of \cite[Lemma~3.6]{Hu} the continuous
character is trivial. As in Section~\ref{sec:cubmix}, majorize
the indicator of the ball on nonzero orbits by the orbital sum
of a nonnegative Schwartz function vanishing at zero. Write
\[
 n_i=Cy_i,\qquad (y_1,y_2)=(C,y_1y_2)=1.
\]
M\"obius inversion of \((u,C)=1\) gives \(u=e u_0,\ e\mid C\).
The zero frequency requires \(y_1=y_2=1\) and contributes \(\al R\).

At a nonzero frequency the primitive modulus is \(y_1y_2\) and
the multiplier is \(R/(e\sqrt{y_1y_2})\), also for \(y_1y_2=1\).
The two factors from the Chinese remainder theorem cancel by
reciprocity. As in Section~\ref{sec:sfr}, we use
\[
       \mu(y_1)\psi(y_1)\gamma_{-1}(y_1)
                       =\gamma_2(y_1)\vartheta(y_1).
\]
First truncate to \(0<q_k\ll KT^\eta\), \(K=eX^2/(C^2R)\).
Then expand \(\one_{(y_1,y_2)=1}\) by M\"obius inversion.
For \(y_i=t_1x_i,\ U=X/(Ct_1)\), put
\[
 \Theta_k(x)=\gamma_2(x)\vartheta(x)\chi_x(k)
        \bar\chi_x(e)\chi_x(t_1)^4\one_{(x,C)=1}.
\]
Here \(\gamma_2(t_1x)=\gamma_2(t_1)\gamma_2(x)\chi_x(t_1)^4\).
For either divisor weight,
\[
 d(Ct_1x;L)=\sum_{P_0\mid Ct_1}^*a(P_0)d(x;L/P_0),
\]
since \((Ct_1,x)=1\). Fourier inversion on the annuli confines
the dependence of the kernel on \(k\) to the Fourier coefficient.

By Cauchy's inequality in \(P_0\) and
\(2|S_1S_2|\le|S_1|^2+|S_2|^2\), it suffices to bound,
for \(L_1=L/P_0\le L\),
\begin{equation}\label{eq:sffirst}
 \sum_{C,t_1}\sum_{e\mid C}\frac{R}{eXt_1}
 \sum_{[k]:\,0<q_k\ll K T^\eta}
   \left|\sum_x^*\frac{\Theta_k(x)}{\sqrt x}
      d(x;L_1) W_1(x/U)\right|^2 .
\end{equation}
The common factor is
\[
 \frac{1}{Ct_1}\frac{RC}{eX}=\frac{R}{eXt_1}.
\]
Only after forming the squares do we use \(|\chi_{t_1}(k)|^2\le1\).

\subsection{Completion and the shorter cube variables}\label{ss:sf-cube}
In this subsection we complete the sum over $x$ in
\eqref{eq:sffirst} by inserting cube factors. The short divisors
are then in the range of Lemma~\ref{lem:onemark} in
Section~\ref{sec:projection}.

Suppose $Ct_1<T^\sigma$. Put
\[
 \rho_k(b)=\vartheta(b)^3\chi_b(k)^3\bar\chi_b(e)^3
                    \chi_b(t_1)^{12}\one_{(b,C)=1}.
\]
Complete multiplicativity and M\"obius inversion give the
following expression for the inner sum in \eqref{eq:sffirst},
\[
 \sum_{h,b}\frac{\mu(h)\rho_k(hb)}{hb}
 \sum_x^*\frac{\Theta_k(x)}{\sqrt x}
        d(x(hb)^3;L_1)W_1(x(hb)^3/U).
\]
Indeed, for \(H=hb\) we have \(\sum_{h\mid H}\mu(h)=\one_{H=1}\),
without a coprimality condition on \(x,H\).

For \(h\le T^\sigma\) apply Cauchy's inequality with weight \(1/h\)
and use \(|\rho_k(h)|\le1\). For fixed \(h\),
\[
 d(h^3x b^3;L_1)=\sum_{P_0\mid h}^* a(P_0)d_h(x b^3;L_1/P_0),
\]
where \(d_h\) is defined by \(a_h(p)=a(p)\one_{p\nmid h}\).
For fixed \(h,P_0\) apply Lemma~\ref{lem:onemark} with \(Z=T\),
\[
 J_0=e^5t_1^4 C^6,\quad T^M=\max(1,K T^\eta),\quad
 T^N=\max(1,U/h^3),\quad T^{z_0}=L,
\]
and coefficients \(a_h(P)V(q_Pq_{P_0}/L_1)\). Indeed,
\[
 \chi_x(J_0)=\bar\chi_x(e)\chi_x(t_1)^4\one_{(x,C)=1},\qquad
 T^{W_0}=q_{\operatorname{rad}(J_0)}\le Ct_1
\]
since \(e\mid C\). The factors at \(b\) are the cubes of the
corresponding factors at \(x\), including their zeros, and both
variables carry \(\vartheta\).

On nonempty annuli the two roundings change the lengths by bounded
factors, as in Section~\ref{sec:sfr}. After division by \(X/C\)
the three terms in \eqref{eq:onemark} are bounded, up to
\(T^{O(\eta)}\), by
\[
 \frac{XL}{R},\qquad
 \left(\frac{XL}{R}\right)^2 e^2 t_1^3 h^3,\qquad
 \left(\frac{X^2L^6}{R^3}\right)^{1/3}
 X^{-1/6}e\sqrt C\,t_1^{3/2}h^{3/2}.
\]
Since \(K=eX^2/(C^2R)\), \(U=X/(Ct_1)\) and \(Ct_1,h\le T^\sigma\),
\[
 e^2t_1^3h^3\le T^{6\sigma},\qquad
 X^{-1/6}e\sqrt C\,t_1^{3/2}h^{3/2}\le T^{3\sigma}.
\]
Thus margins \(\ge\Delta/2\) in \eqref{eq:sfdivisor} suffice.
Summing over \(P_0\) and then over \(h\) with weight \(1/h\)
bounds the contribution to \eqref{eq:sffirst}, up to \(T^\ep\), by
\[
  R\sum_{Ct_1\le T^\sigma}\sum_{e\mid C}
         \frac{1}{Cet_1}\al R.
\]

\subsection{Second orbital summation}\label{ss:sf-second}
In this subsection we apply \eqref{eq:orbitformula} of
Section~\ref{sec:not} to the \(k\)-sum in \eqref{eq:sffirst}.
This gives two shorter inverse sums with the same sextic twist.

For $h>T^\sigma$ put $H=hb\sim B$. Keeping the factor
$\chi_H(k)^3$, we obtain
\[
 \sum_{H\sim B}\frac{c_H}H\chi_H(k)^3
 \sum_x^*\frac{\Theta_k(x)}{\sqrt x}
             d(xH^3;L_1) W_1(xH^3/U),\qquad x\asymp Y=U/B^3 .
\]
Here \((H,Ct_1)=1\) and \(c_H\) is divisor bounded and independent
of \(k,x\). For \(Ct_1\ge T^\sigma\) take \(H=B=1\) directly in
\eqref{eq:sffirst}. In both cases \(Ct_1 B^3\gg T^\sigma\).

Majorize the sum of squares over \(k\) at scale \(K'=KT^{2\eta}\).
At zero frequency the local exponents satisfy
\[
 \ord_p x_1-\ord_p x_2+3\ord_p(H_1H_2)\equiv0\pmod6
 \qquad\text{for all }p.
\]
Reduction modulo three gives \(x_1=x_2\) by squarefreeness.
It follows that \(H_1H_2\) is a square. Hence
\[
 x_1=x_2,\qquad H_i=g b_i^2\quad(i=1,2),\qquad g\ \text{squarefree}.
\]
The number of pairs is \(\ll\sum_{g\ll B}B/g\ll B\log(2B)\).
Thus the zero frequency contributes \(O_\ep(T^\ep K'/B)\)
to the inner moment. In \eqref{eq:sffirst} this gives
\[
 \sum_{C,t_1}\sum_{e\mid C}\frac{R}{eXt_1}\frac{K'}B
 =T^{2\eta}\sum_{C,t_1}\sum_{e\mid C}\frac{X}{C^2 t_1 B}
 \al T^{2\eta}X .
\]

For all nonzero frequencies, including modulus one, put
\[
 \mathcal H=\operatorname{rad}(H_1 H_2),\quad
 x_i=A_i D z_i,\quad A_i=(x_i,\mathcal H),\quad
 D=(x_1/A_1,x_2/A_2).
\]
The $z_i$ are coprime to one another and to $Ct_1 D\mathcal H$.
At $p\mid\mathcal H$ set
\[
 n=\ord_p(H_1 H_2),\quad a_i=\ord_p A_i,\quad
 \tau=a_1-a_2+3n\bmod6,\quad r=\one_{\tau\ne0}.
\]
Put \(R_1=\prod_{p\mid\mathcal H}p^r\). The primitive modulus is
\(R_1z_1z_2\). Expand the coprimality condition at
\(D\mathcal H/R_1\) over \(e'\mid D,\ d_0\mid\mathcal H/R_1\)
and set \(d=\ord_p d_0\) for \(p\mid\mathcal H\).
The Poisson multiplier and dual length are
\begin{equation}\label{eq:sfsecond}
 \frac{K'}{e'd_0\sqrt{R_1 z_1 z_2}},\qquad
 q_l\ll T^\eta\frac{R_1 Y^2 e'd_0}{A_1 A_2 D^2 K'} .
\end{equation}
Again truncate before removing coprimality.

At \(p\mid\mathcal H\) the exponent on \(\chi_{z_1}(p)\) is
\[
 -2a_1+r+\tau+d\equiv -a_1-a_2+r+3n+d\pmod6 .
\]
The terms \(-2a_1,r+\tau,d\) come respectively from
\(\gamma_2(A_1Dz_1)\), the Chinese remainder theorem at \(z_1,R_1\)
and the divisor \(d_0\). On \(\chi_{z_2}(p)\) the exponent is
\[
 2a_2-r+\tau-d\equiv a_1+a_2-r-3n-d\pmod6 .
\]
The two exponents are opposite. Thus both sums have the same argument
\begin{equation}\label{eq:sfrow}
 \begin{gathered}
 \kappa_p\equiv a_1+a_2-r-3n-d\pmod6,\quad 0\le\kappa_p<6,\\
 u'=l e e'(t_1 D/e')^2\prod_{p\mid\mathcal H}p^{\kappa_p}.
 \end{gathered}
\end{equation}
Indeed the remaining character on \(z_1\) and its Gauss coefficient
are respectively
\[
 \bar\chi_{z_1}(l)\bar\chi_{z_1}(e)\bar\chi_{z_1}(t_1D)^2
 \chi_{z_1}(e'),\qquad
 \gamma_2(z_1)\vartheta(z_1)\gamma_1(z_1)=\mu(z_1)\psi(z_1).
\]
The reciprocal factors at \(z_1,z_2\) cancel.

M\"obius inversion of $(z_1,z_2)=1$ gives $z_i=s_1 w_i$.
The M\"obius coefficients introduce no further reciprocity
factor. Since $(w_i,Ct_1 D\mathcal Hs_1)=1$,
\[
 d(A_i D s_1 H_i^3 w_i;L_1)
   =\sum_{P_i\mid A_i D s_1 H_i}^*a(P_i)d(w_i;L_1/P_i).
\]
The number of choices for \(P_i\) is divisor bounded, and the
remaining prime coefficients are fixed. Separate the weights
using the Fourier majorant of Section~\ref{ss:sf-reduction},
now independent of \(l\), and apply Cauchy's inequality to the
two inverse sums. The lengths and common factor are
\begin{equation}\label{eq:sfprice}
 \begin{aligned}
 X_i'&=\frac{X}{Ct_1 B^3 A_i D s_1},\\
 \frac{R}{eXt_1}
 \frac{K'}{e'd_0Y\sqrt{R_1}}\frac{1}{s_1 B^2}
 &=T^{2\eta}\frac{B}{Ce'd_0s_1\sqrt{R_1}}.
 \end{aligned}
\end{equation}
Indeed, by \eqref{eq:sfsecond} and \(A_iDz_i\asymp Y\),
\[
 \frac{1}{D\sqrt{A_1 A_2 z_1 z_2}}\,
 \frac{1}{\sqrt{R_1 z_1 z_2}}
 \asymp\frac{1}{Y\sqrt{R_1}}\frac{1}{s_1\sqrt{w_1 w_2}} .
\]
We absorb the smooth ratio of the two sides into the weights.

\subsection{Counting the transformed arguments}\label{ss:sf-count}
In this subsection we bound the multiplicity of \(u'\) in
\eqref{eq:sfrow} and verify the induction hypotheses of
Section~\ref{ss:sf-reduction} for the shorter inverse sums.

Define $J_0=\prod_{p\mid\mathcal H,\ \kappa_p=0}p$ and put
\[
 b_p=3n-r-d-\kappa_p+a_1+a_2,\qquad
 c_p=n/2-r/2-d+\one_{\kappa_p=0},\qquad
 \mathcal B=\prod_{p\mid\mathcal H}q_p^{c_p}.
\]
By \eqref{eq:sfrow} the possibilities are
\[
\begin{array}{c|c|c|c|c|c|c}
 n&a_1+a_2&r&d&\kappa_p&b_p&c_p\\\hline
 {\rm odd}&j&1&0&2+j&3n-3&(n-1)/2\\
 {\rm even}&0&0&0&0&3n&n/2+1\\
 {\rm even}&0&0&1&5&3n-6&n/2-1\\
 {\rm even}&1&1&0&0&3n&n/2+1/2\\
 {\rm even}&2&0&0&2&3n&n/2\\
 {\rm even}&2&0&1&1&3n&n/2-1
\end{array}
\]
In particular $0\le c_p\le\min(n,b_p)$, whence
\[
 \mathcal B\asymp BJ_0/(d_0\sqrt{R_1})\ll B^2 .
\]
Substituting \eqref{eq:sfsecond} into \eqref{eq:sfrow}, we get
\[
 q_{u'}\ll R\frac{R_1 d_0}{A_1 A_2 B^6}
              \prod_{p\mid\mathcal H}q_p^{\kappa_p}
        \ll R\prod_{p\mid\mathcal H}q_p^{-b_p}\le R/\mathcal B
\]
up to \(T^{O(\eta)}\). Indeed the norm multiplier from
\(ee'(t_1D/e')^2\) is \(et_1^2D^2/e'\), so
\[
 \frac{Y^2 e'd_0}{D^2 K'}\frac{e t_1^2D^2}{e'}
 =\frac{R d_0}{B^6 T^{2\eta}} .
\]

Fix \(C,s_1,J_0\) and a dyadic interval for \(\mathcal B\).
For fixed \([u']\), \eqref{eq:sfrow} gives divisor bounds for the
number of choices of \(e,t_1,D,e'\). Since
\(\operatorname{rad}(H_1H_2)\mid J_0(u')\), the number of products
\(H_1H_2\) of norm \(\le T^{A_0}\) is bounded, for every \(\xi>0\), by
\[
 T^{A_0\xi}\prod_{p\mid J_0(u')}(1-q_p^{-\xi})^{-1}
                      =T^{A_0\xi+o(1)}.
\]
Letting \(\xi\downarrow0\) gives \(T^{o(1)}\) possibilities.
Each product admits only \(T^{o(1)}\) choices of \(H_i,A_i,R_1,d_0\),
after which \eqref{eq:sfrow} determines \([l]\). The suprema of
Section~\ref{ss:sf-reduction} cover the resulting coprimality
conditions and weights.

Enlarge \(R'\asymp R/\mathcal B\) by \(T^{O(\eta)}\) if necessary.
Since \(Ct_1B^3\gg T^\sigma\), \eqref{eq:sfprice} gives
\[
 X'_i\le X'_0\asymp X\min(B^{-3},T^{-\sigma}).
\]
For this common upper length the induction hypotheses follow from
\[
 \frac{X'_0 L}{R'}\ll\frac{XL}{R}\frac{\mathcal B}{B^3},
 \qquad
 \frac{(X'_0)^2L^6}{(R')^3}
    \ll\frac{X^2 L^6}{R^3}\frac{\mathcal B^3}{B^6},
 \qquad \mathcal B\ll B^2.
\]
By induction the shorter moment is \(\al R/\mathcal B\), up to
\(T^{O(\eta)}\). Dropping \(1/e'\le1\) in \eqref{eq:sfprice}
bounds the contribution of the interval by
\[
 \frac{\mathcal B}{C s_1 J_0}\frac{R}{\mathcal B}
 =\frac{R}{C s_1 J_0}.
\]
up to the same factors. All three sums are harmonic in polynomial
ranges. For \(B=1,\ Ct_1\ge T^\sigma\) we have \(\mathcal H=1\)
and \(\mathcal B=J_0=1\).

For the successive intervals of \(\log_T X\) take
\[
 \Delta_j=\Delta/2+C_2 j\eta,\qquad
 j\ll1+\frac{\log_T X}{\sigma},
\]
with \(C_2\) sufficiently large. Choose \(\eta\) so that
\(\Delta_j\le\Delta\), the enlarged lengths satisfy the two
inequalities with margin \(\Delta_{j-1}\), and the accumulated
\(O(\eta)\) in the exponent is below \(\ep/4\).
The factor \(T^\sigma\) occurs only at the initial step.
The sieve, divisor and dyadic factors together contribute
at most \(T^{\ep/2}\).

The total mass of the coefficients is polynomial independently
of the orders of differentiation. We choose these orders after
\(\eta\). Each Fourier inversion has a bounded number of norm
variables. Working backwards from the last interval, we need only
finitely many seminorms of the weights, hence only polynomial
dependence on the heights. This proves \eqref{eq:sfdivisor} and
the lemma.
\end{proof}

\subsection{Amplification at independent heights}
In this subsection we pass from \eqref{eq:sfdivisor} to the
orbits of Section~\ref{sec:density} by the sixth-power
amplification of OpenAI \cite[Lemma~17.6]{Q} and
Hu \cite[Lemma~5.1]{Hu}. We allow a different modulation in
each factor.
\begin{corollary}\label{cor:sfmarked}
For $x,z\ge0$ in bounded intervals let
\[
 X=T^x,\qquad Y=T^z,\qquad
 h=\max\{1,x+2z,(2x+8z)/3\}.
\]
Let \(v\) range over the orbits of Section~\ref{sec:density}
with \((v)\) sixth-power-free and \(q_v\sim T\). For \(H\ge1\)
and \(J_v\in\{P_{c,v},P_v,Q_v\}\),
\begin{equation}\label{eq:sfmarkedamp}
 \sum_{v\sim T}\sup_{\substack{0<X'\le X,\ 0<Y'\le Y\\
                             |t|,|s|\le H}}
  |Q_v(X';t)J_v(Y';s)|^2
 \ll_\ep H^C T^{1+5(h-1)/6+\ep}.
\end{equation}
\end{corollary}
\begin{proof}
Fix a small \(\eta>0\) and put \(B=T^{(h-1+\eta)/6}\).
For \(q_b\le B\) use the prescribed generator of \(b\) to set
\[
 u=vb^6,\qquad \lambda_u(n)=\lambda_v(n)\one_{(n,b)=1}.
\]
Writing \(P=dP'\) with \(d=(P,\operatorname{rad}b)\) gives
\[
 P_{c,v}(Y';s)=\sum_{d\mid\operatorname{rad} b}
   \frac{c(d)\lambda_v(d)}{\sqrt{q_d}}P_{c,u}(Y'/q_d;s).
\]
The same identity holds for \(Q\) with \(c=\mu\). The two extracted
divisors need not be coprime. The modulations are unchanged since
\(q_{dP'}/Y'=q_{P'}/(Y'/q_d)\), and likewise for \(Q\). For fixed \(b\),
\[
 \sum_{d_1,d_2\mid\operatorname{rad} b}
       \frac1{\sqrt{q_{d_1}q_{d_2}}}
 =\prod_{p\mid b}(1+q_p^{-1/2})^2=T^{o(1)}.
\]
We may therefore take a joint supremum over shorter lengths.

There are \(\gg B\) choices of \(b\). Let \(\mathfrak s\) be
the product of the finite primes in \(S\). Choose a bounded open
box \(\Omega\subset K_\infty\) of absolute norm at most one
whose closure avoids the coordinate hyperplanes.
For \(d_K=[K:\mathbb Q]\),
\[
 \#\bigl((1+\mathfrak s)\cap B^{1/d_K}\Omega\bigr)\gg B
\]
by lattice point counting. The principal ideals are prime to \(S\).
Unit ratios of generators of the same ideal lie in a fixed compact
set, so multiplicities are bounded. Uniqueness of the sixth-power-free
part makes \(([v],b)\mapsto[u]\) injective.

For \(J_v=P_{c,v}\) averaging gives the upper bound
\[
 \frac{T^{o(1)}}{B}
 \sum_{[u]:\,0<q_u\ll T^{h+\eta}}
  \sup_{\substack{0<X'\le X,\ 0<Y'\le Y\\|t|,|s|\le H}}
  |Q_u(X';t)P_{c,u}(Y';s)|^2
 \ll_\ep B^{-1}H^C T^{h+\eta+\ep}.
\]
Indeed, at each shorter length Lemma~\ref{lem:sfmarked} applies
with \(m=h+\eta\) and margins \(\eta,3\eta\). Apply Sobolev's
inequality successively in \(\log X',\log Y',t,s\) on the
\(O(H^2\log^2(2T))\) unit cubes meeting the nonempty annuli.
The differentiated weights have the same support and seminorms
bounded by powers of \(H\). This also treats \(J_v=Q_v\).

For \(J_v=P_v\) write
\[
 P_v(Y';s)=\sum_{q_d^2\ll Y'}
    \frac{\lambda_v(d)^2}{q_d}\,
    P_v^\flat(Y'/q_d^2;s)
\]
by the unique factorization \(n=d^2P\) with \(P\) squarefree,
allowing \((d,P)\ne1\). Since
\(\sum_{q_d^2\ll Y}q_d^{-1}\ll\log(2Y)\), the assertion follows
on taking \(\eta\) and the subsidiary losses sufficiently small.
\end{proof}

\subsection{Products with independent modulations}
In this subsection we extend Corollary~\ref{cor:sfmarked} to
products with independent heights and the twist of
Section~\ref{sec:highextra}. For the squarefree ideal \(X\)
of that section put
\[
 Q=q_X,\qquad \lambda_{v,X}(a)=\lambda_v(a)\chi_a(C_X).
\]
A subscript \(v,X\) indicates this substitution.

\begin{proposition}\label{prop:shared}
Let $k\ge1$ be fixed. For bounded $x,z_i\ge0$, put
\[
 z=\sum_{i=1}^kz_i,\qquad
 h=\max\{1,x+2z,(2x+8z)/3\}.
\]
For each \(i\) choose
\(J_{i,v,X}\in\{P_{v,X},Q_{v,X},P_{c_i,v,X}\}\), with independent
weights and \(|c_i(p)|\le1\) independent of \(v\).
Fix the weights and coefficients before taking the supremum.
For \(H\ge1\) we have
\begin{equation}\label{eq:shared}
 \sum_{v\sim T}\sup_{\substack{0<Y\le T^x,\ 0<Y_i\le T^{z_i}\\
 |t|,|s_i|\le H}}
 |Q_{v,X}(Y;t)|^2\prod_{i=1}^k|J_{i,v,X}(Y_i;s_i)|^2
 \ll_{\ep,k} H^{C_k} Q^{5/6}T^{1+5(h-1)/6+\ep}.
\end{equation}
Here $(v)$ is sixth-power-free and $Q$ is polynomial in $T$.
\end{proposition}
\begin{proof}
First take one squarefree factor. In \eqref{eq:sfdivisor} write
\((A,B)\) for \((X,L)\). With \(\lambda_{u,X}\) the same bound
holds provided
\[
 ABQ\le RT^{-\Delta},\qquad A^2B^6Q^3\le R^3T^{-\Delta}.
\]
The initial bound and the removal of primes use only complete
multiplicativity and the bound by one. In the first summation the
additional symbol is independent of the orbit. Its factors at
\(Ct_1\) cancel or vanish. Thus the changes in \eqref{eq:sffirst}
and the completion are
\[
 \Theta_k(x)\mapsto\Theta_k(x)\chi_x(C_X),\qquad
 \rho_k(b)\mapsto\rho_k(b)\chi_b(C_X)^3 .
\]
Now \(J_0=e^5t_1^4C^6C_X\), so \(q_{\operatorname{rad}(J_0)}\le Ct_1Q\).
After division by \(A/C\), \eqref{eq:onemark} gives, up to \(T^{O(\eta)}\),
\[
 \frac{AB}{R},\qquad
 \left(\frac{ABQ}{R}\right)^2 e^2t_1^3h_1^3,\qquad
 \left(\frac{A^2B^6Q^3}{R^3}\right)^{1/3}
 A^{-1/6}e\sqrt C\,t_1^{3/2}h_1^{3/2},
\]
where $h_1$ denotes the cube variable in that proof.

In the second summation \(\chi_{H_i}(C_X)^3\) enters the
coefficient of each cube \(H_i^3\). This preserves the modulus
and the zero-frequency bound. For \(x_i=A_iDz_i\) use
\[
 \chi_{x_i}(C_X)=\chi_{A_iD}(C_X)\chi_{z_i}(C_X),
\]
conjugating on the second side. The first factor enters the
coefficient. Common factors cancel or vanish. The second factor
gives \(\lambda_{u',X}\) with \(u'\) as in \eqref{eq:sfrow}.
The ratios of the length conditions are unchanged because \(Q\)
is fixed throughout the induction.

For the initial common divisor \(j\), take \(R=T^{h+\eta}Q\) and
\(\Delta=\eta/2\). Since \(A\ll T^{x+z}/q_j^2\), \(B\ll T^z/q_j\),
\[
 \frac{ABQ}{R}\ll\frac{T^{-\eta}}{q_j^3},\qquad
 \frac{A^2B^6Q^3}{R^3}\ll\frac{T^{-3\eta}}{q_j^{10}}.
\]
Averaging over \(vb^6\) for \(q_b\le(R/T)^{1/6}\) and applying
Sobolev's inequality as in Corollary~\ref{cor:sfmarked} gives
\[
 H^{C_1}T^\ep R(R/T)^{-1/6}
 =H^{C_1}T^{1+5(h-1+\eta)/6+\ep}Q^{5/6}.
\]
Choose the auxiliary exponents sufficiently small.

For \(|c(p)|\le k\), put \(c_w(p)=wc(p)/k\), \(|w|=1\).
With \(\omega(P)=\#\{p:p\mid P\}\), Fourier inversion gives
\[
 c(P)\one_{\omega(P)=l}
 =k^l\int_0^1 c_{\exp(2\pi\ii t)}(P)\exp(-2\pi\ii lt)\,dt.
\]
Apply Minkowski's inequality first to the supremum on each orbit
and then to the outer \(\ell^2\) norm. The ideal count gives
\[
 \prod_{p\mid P}q_p\ge\frac{l!}{C_K^l}
 \quad\Longrightarrow\quad
 l\ll\frac{\log T}{\log\log T},\qquad k^l=T^{o(1)},
 \qquad l=\#\{p:p\mid P\}.
\]

For a product, write each ordinary variable as \(d_i^2P_i\),
\(P_i\) squarefree, and take \(d_i=1\) for the other sums.
For \(|I|\ge2\) set
\[
 D_I=\prod_{p:\,\{i:p\mid P_i\}=I}p .
\]
By Minkowski's inequality we may sum over the \(d_i,D_I\)
outside the \(\ell^2\) norm. The absolute multipliers satisfy
\[
 \sum_{\substack{d_i,D_I\\
       q_{d_i}^2\prod_{I\ni i}q_{D_I}\ll T^{z_i}\ (1\le i\le k)}}
       \prod_i q_{d_i}^{-1}\prod_I q_{D_I}^{-|I|/2}\ll T^{o(1)}
\]
by the harmonic sum over ideals and $|I|\ge2$.
The remaining pairwise coprime factors have squarefree product $P$,
prime to all $D_I$. The distinguished inverse sum is unrestricted.

Put \(Y'_i=Y_i/(q_{d_i}^2\prod_{I\ni i}q_{D_I})\).
At length \(\prod_iY'_i\) insert a smooth cutoff equal to one on
the product of the supports. Separate the individual weights in
logarithmic coordinates. At fixed Fourier variables, summing over
the assignments of the primes of \(P\) gives the coefficient
\[
 c_{\mathbf u}(p)=\one_{p\nmid\prod_I D_I}
              \sum_{i=1}^k c_i(p)q_p^{\ii u_i},\qquad
 |c_{\mathbf u}(p)|\le k ,
\]
where \(c_i(p)=1,-1\) for ordinary and inverse sums, respectively.
The coefficient is independent of the orbit, lengths and modulations.
The transforms are
\(\ll_k(1+H)^{2k}\prod_i(1+|u_i|)^{-2}\).
Since \(\prod_iY'_i\le T^z\), the single-factor estimate and
Minkowski's inequality give \eqref{eq:shared}.
\end{proof}

\section{Reduction to a single orbit}\label{loc:red}
In this section we assume that \eqref{eq:strictnp} fails and
select an orbit on which the ordinary, inverse and mixed moment
estimates hold simultaneously. We use the notation of
Section~\ref{sec:highextra}, including the case \(X=1\) of
Section~\ref{sec:highnative}.

\subsection{The density range and the order of limits}\label{ss:densitylimits}
In this subsection we use the estimates of Sections~\ref{sec:highnative}
and~\ref{sec:highextra} to restrict the density parameter.
For fixed data, some \(\epsilon_0>0\) and a sequence \(Z\to\infty\),
suppose
\[
 |\mathcal P_{\rm np}|\ge Z^{\epsilon_0}\sqrt{D U_0}\,U_0^g .
\]
Retain the height index \(j\) of Lemma~\ref{lem:extradensity}.
Since \(q_X\le Z^{1+o(1)}\le T^{100+o(1)}\) for \(T\ge Z^{1/100}\),
we can fix a detector exponent \(C_0\ge3\) for all heights up to \(T\).

At step \(n\ge1\) take \((1+C_0)\eta\le1/n\). Consider products
of at most \(n\) factors, dyadic lengths up to \(T^n\) and the
first \(n\) height constants of Section~\ref{loc:norm}.
Choose the auxiliary exponents in the truncations and moments
so that the total loss in each estimate is \(T^{O(1/n)}\).

Fix the number \(J\) of height intervals and the seminorms of
the weights. Let \(C_n\ge1\) bound the degrees of the polynomial
height factors. Choose \(\kappa>0\), then the orders of Fourier decay
and finally \(Z\), subject to
\[
 (J+1)\kappa C_n\le1/n,\qquad
 T^\kappa\ge6n,\qquad T^{1/\sqrt n}\ge n .
\]
Take \(Z\) large enough to bound the product of the fixed constants,
the numbers of classes and the logarithmic factors by \(Z^{1/n}\).
For the local multiplicities use, with \(C'_n\ge1\),
\[
 \prod_{p\mid X}C'_n\le q_X^{1/n}
                   \prod_{q_p<(C'_n)^n} C'_n .
\]
The last product is fixed before choosing $Z$.

For \(T<Z^{1/100}\) or \(\delta>5/6\) apply Cauchy's inequality
before Fourier integration, as in Section~\ref{sec:highextra}.
The bounds correspond to \(\delta=0,5/6\), with an extra
\(Z^{1/240}\) only in the second bound for small \(T\).
After division by \(\sqrt{DU_0}\) the first bound is \(Z^{o(1)}\).
For \(5/7<\delta\le5/6\) we have \(d(\delta)>2/3\), so the
corresponding quotient is at most
\[
 Z^{o(1)}U_0^{-2/3}Z^{101/240}
 =Z^{101/240-2/(3R)+o(1)}\ll1 .
\]
For \(0\le\delta\le5/7\) the quotient is
\(\le Z^{o(1)}U_0^{g+f(\delta)}\) by \eqref{eq:unrefined}.
Since \(.010<g<.011\), we may pass to a subsequence with
\[
 T\ge Z^{1/100},\qquad f(\delta)>0,\qquad
 \delta\in\mathcal D
\]
for the limiting density $\delta$, by \eqref{eq:contactbracket}.

\subsection{A large inverse sum}\label{ss:large-inverse}
In this subsection we use the estimates of Section~\ref{sec:highextra}
to relate the cardinality of a density class to the size and
length of the inverse sum on each orbit.

Let \(\mathcal B^\dagger\) be the supremum in
Lemma~\ref{lem:extradensity} with the additional modulation
\(|t|\le T^{\kappa/20}\) and \(q_E\le Z^5\) for the product of
the omitted primes. For fixed auxiliary indices and density class,
\eqref{eq:phdyad} and \eqref{eq:highextralength} give the bound
\begin{align*}
 &Z^{o(1)}\sqrt{D/U_0}\,B_0^{1/3} b^4\ell v F_0
       \prod_{p\mid X} q_p^{\pi_p+\eta_p/2}\\
 &\qquad{}\times\sum_{w_0\in\mathcal V_\delta}
    \sup_{1\le Y\ll Z_1}\min(F_0,Y^{1/6})
                        \mathcal B^\dagger_{w_0,X}(Z_1/Y),
 \qquad Z_1=\frac{Z}{b^{12}\ell^6}\prod_{p\mid X}q_p^{z_p}.
\end{align*}
Here \(F_0\) counts the ideals \(f_0\) up to a constant factor,
with \(F_0=F\) for \(X=1\). The ideal \(v\) and the orbit \(w_0\)
are distinct variables.

To see that \(q_E\le Z^5\), let \(d'\) be the common divisor
of the free variables and take \(\nu''=\nu\) for \(X=1\). Then
\[
 E\mid\operatorname{rad}(\nu''GeLX d'),\qquad
 L=y^2t,\qquad w=\nu''G^2y^4t^5/\epsilon_\alpha,\qquad
 \nu''GL\mid(w).
\]
By \eqref{eq:highextralength},
\[
 q_w=q_{w_0}q_{f_0}^6\le U_0 Z^{o(1)},\qquad
 \max(q_e,q_X,q_{d'})\le Z^{1+o(1)},\qquad
 q_E\le q_wq_eq_Xq_{d'}\le Z^5 .
\]

Use a fixed smooth dyadic partition and an annular cutoff equal
to one on each support. Separate the remaining weights by Fourier
inversion as in Section~\ref{sec:highnative}. For absolute mass
\(\ll_n Z^{C'_n}\) before Fourier decay the tail in each variable is
\[
 \ll_{n,A} Z^{C'_n}T^{-(A-1)\kappa/20}
 \le Z^{C'_n-(A-1)\kappa/2000}\le Z^{-100}
\]
if \((A-1)\kappa>2000(C'_n+100)\), with integrable decay in
the other variables.

Subdivide \(Y\) dyadically. On each orbit take a term within
a factor of two of the supremum. Restore the omitted Euler factors
as in Section~\ref{sec:sum}. On \(\Re s=1/2\) the absolute
coefficient sum is \(\le Z^{o(1)}\), and the new length satisfies
\(N'\le N\ll Z_1/Y\).

For the remaining smooth inverse sum, partition the exponents of
its length and absolute value into \(Z^{o(1)}\) intervals of
width tending to zero. Use the same letters for the exponents
and their limits, writing
\[
 \begin{gathered}
 N'=T^{w+o(1)},\qquad
 \max\{T^{-1},|M_{w_0,X}(N';t)|\}=T^{w\delta/2-\beta+o(1)},\\
 \#\{\text{orbits in the class}\}=q_X T^{1-D_1+o(1)} .
 \end{gathered}
\]
By \eqref{eq:stand} and \eqref{eq:extradensity},
\(\beta\ge0\) and \(D_1\ge d(\delta)\). Suppress \(o(1)\) in
the exponents and put
\[
 e=\tfrac56,\qquad D_0=R\delta/2-g,\qquad
 c=\delta/2,\qquad \rho=(2/3-D_0)/R .
\]
Hereafter \(e=5/6\). By \eqref{eq:contactbracket},
\(D_0<.162,\ c\ge.077,\ \rho>.32\).
We claim that some limiting class satisfies
\begin{equation}\label{loc:params}
 \begin{gathered}
 d(\delta)\le D_1\le D_0,\quad
 0\le\beta\le S:=D_0-D_1,\qquad
 R-(S-\beta)/c\le w\le R+(S-\beta)/\rho.
 \end{gathered}
\end{equation}

Here \(S\) denotes a real number. The set of omitted places is fixed.

Since \(Rc-D_0=g\) and \(D_0+R\rho=2/3\),
\[
 \begin{aligned}
 \beta+c(R-w)\ge S
 &\ \Longrightarrow\ 1-D_1+cw-\beta\le 1+g,\\
 \beta+\rho(w-R)\ge S
 &\ \Longrightarrow\ 1-D_1+cw-\beta\le 1/3+(c+\rho)w .
 \end{aligned}
\]
Thus the corresponding sums over the class are bounded, up to
\(Z^{o(1)}\), by
\[
 q_X T^{1+g},\qquad q_X T^{1/3}(N')^{c+\rho},
\]
respectively. Both equal \(q_X U_0^{1+g}\) at
\((T,N')=(U_0,Z)\).

Write the two bounds as \(q_X T^{B'}(N')^{C'}\), with
\[
 (B',C')=(1+g,0),\qquad
          (B',C')=(1/3,(2/3+g)/R),
\]
respectively. We have \(B'>1\) in the first case and
\(C'>5/12\) in the second. Substituting
\(\min(F_0,Y^{1/6})Y^{-C'}\le F_0^{(1-6C')_+}\)
in \eqref{eq:highextralength} bounds the exponents of
\(B_0,F_0,b,\ell,v\), respectively, by
\[
 \tfrac13-B',\quad 1+(1-6C')_+-6B',\quad
 4-9B'-12C',\quad1-3B'-6C',\quad1-6B'.
\]
The exponents of \(b,\ell\) are \(<-1\), the others are
nonpositive, and \(B_0\ge Z^{-o(1)}\).

For $p\mid X$ the local exponent plus one is
\[
 2+\pi_p+B'\nu_p+C'z_p+(1/2-B')\eta_p.
\]
Since \(\nu_p,z_p\le0,\ 0\le\eta_p\le1\), the two upper
bounds are, in the notation of Section~\ref{sec:highextra},
\[
 E_0+g\nu_p-(1/2+g)\eta_p\le E_0\le-1/2,\qquad
 E_1+1/6\le-1/3 .
\]
The geometric increments in the first case are \(1/2-3B'\)
and \(8-21B'\). In the second case use those for \(E_1\).
This sums the factor \(q_X\) as well. The two classes of terms
therefore contribute in total
\[
 \le Z^{o(1)}\sqrt{DU_0}\,U_0^g .
\]

For each \(n\) discard the classes satisfying either inequality
with the current exponents. After division by the summable
factors some remaining class exceeds the proposed bound by a
fixed power of \(Z\). Since \(T\le U_0 Z^{o(1)}\) and
\(N'\le Z^{1+o(1)}\), a subsequence gives limiting exponents with
\[
 \beta+c(R-w)\le S,\qquad\beta+\rho(w-R)\le S .
\]
Since \(c,\rho>0\), these imply
\[
 0\le\beta\le\beta+\max\{c(R-w),\rho(w-R)\}\le S,
\]
and hence \eqref{loc:params}. The terms replaced by \(T^{-1}\)
would have \(\beta=1+cw\ge1>S\). The argument allows \(q_X\)
of polynomial size in \(T\).

\subsection{Moment bounds on the selected orbit}
In this subsection we choose one orbit on which both the separate
and the mixed moment bounds hold. Section~\ref{loc:long} uses
these estimates to split the inverse polynomial.

Write \(v=w_0\). For ideals prime to \(S\) put
\[
 \lambda(n)=\psi(n)\overline{\xi_{vB_X}(n)}\,{\bf1}_{(n,X)=1},
 \quad P(n)=\lambda(n)q_n^{-(1+\delta)/2},\quad Q(n)=\mu(n)P(n)
\]
with the sextic twist of Lemma~\ref{lem:extradensity}. Thus
\((PQ)(a)=P(a)\sum_{n\mid a}\mu(n)=\one_{a=1}\) under Dirichlet
convolution. Until the truncation in Section~\ref{loc:norm}
we use complete smooth annuli of scales up to \(T^{L_0}\),
with \(L_0>\max(C_0+2,102)\).

For \(q_n\asymp T^y\) let \(b_F(y)\) denote the limiting negative
logarithm to base \(T\) of the supremum of the annular sum of \(F\)
with modulation \(q_n^{-\ii t'}\), as made precise in
Section~\ref{loc:norm}. By \eqref{eq:stand}, \(b_P,b_Q\ge0\).
For the weight \(J_0\) of the selected dyadic interval choose the
sign of the modulation so that
\[
 (N')^{-\delta/2} M_{v,X}(N';t)=
 (N')^{\ii t}\sum_n Q(n)q_n^{-\ii t}
          (q_n/N')^{\delta/2}J_0(q_n/N').
\]
Fourier inversion on the bounded number of adjacent annuli gives
\(b_Q(w)\le\beta\).

Set \(m=D_1/(2\delta)\) and \(p=(e-D_1)/(e-\delta)\).
For fixed nonnegative exponents in bounded intervals, we have
\begin{align}
 2b_P(y)&\ge \delta(y-m),\notag\\
 2b_Q(y)&\ge \delta y-D_1-e(y-1)_+,\label{loc:single}\\
 2b_Q(a)+2\sum_i b_{F_i}(z_i)
 &\ge \delta(a+z)-D_1
   -e\max\{0,a+2z-1,(2a+8z)/3-1\},\label{loc:shared}\\[-2mm]
 &\hspace{24mm}z=\sum_i z_i,\quad F_i\in\{P,Q\}.\notag
\end{align}
The zero detector yields a length \(x\) such that
\begin{equation}\label{loc:det}
                  p-m\le x\le 2m,\qquad b_Q(x)=0 .
\end{equation}

\emph{The moment estimates.}
Let \(L_y,M_y\) be the ordinary and inverse sums on
\(q_n\asymp T^y\) at real part \(1/2\), with the smooth cutoffs
of Section~\ref{sec:density}. Given \(\eta'>0\), choose the
moment losses and the height exponent sufficiently small. The
proof of Lemma~\ref{lem:extradensity} and \eqref{eq:shared} give
\begin{align*}
 \sum_{v\sim T}\sup |L_y|^4&\ll q_XT^{1+\eta'},&
 \sum_{v\sim T}\sup |M_y|^2&\ll q_XT^{1+e(y-1)_++\eta'},\\
 \sum_{v\sim T}\sup |M_a|^2\prod_i\sup |J_{z_i}|^2
 &\ll q_X^{5/6} T^{1+e(h'-1)+\eta'},&
 h'&=\max\{1,a+2z,(2a+8z)/3\}.
\end{align*}
Here \(J_{z_i}\in\{L_{z_i},M_{z_i}\}\), with independent
modulations. As in Theorem~\ref{thm:density}, the factors from
Sobolev's inequality on the height intervals are absorbed in
\(T^{\eta'}\).

For each moment write \(H_v\ge0\) for the summand and \(B\) for
the upper bound. On the chosen class \(\mathcal V\), at step \(n\),
\[
 \frac1{\#\mathcal V}\#
 \left\{v\in\mathcal V:H_v>
         T^{1/\sqrt n}\frac{B}{\#\mathcal V}\right\}
 \le T^{-1/\sqrt n}.
\]
At step \(n\) each length has \(O(n\log T)\) dyadic choices.
For fixed \(n\) the number of weights and choices of factors
is bounded in terms of \(n\). In the final choice of \(Z\) we
may therefore arrange that
\[
 C'_n(1+\log T)^{n+1}\le T^{1/n}.
\]
The exceptional proportion is at most
\(T^{1/n-1/\sqrt n}=o(1)\) as \(n\to\infty\).
Choose an orbit outside the union before taking limits.
The inverse lower bound holds throughout \(\mathcal V\).
Since \(q_X^{5/6}\le q_X\), the limiting exponents give
\eqref{loc:single} and \eqref{loc:shared}.

\emph{The zero detector.}
Use the detector of Theorem~\ref{thm:density} with the conductor
bound of Lemma~\ref{lem:extradensity}, following OpenAI
\cite[\S8]{Q} and Hu \cite[Proposition~6.3 and \S7.1]{Hu}. We have
\[
 D_1\le D_0=R\delta/2-g<\delta<e/2,\qquad
 1<p=\frac{e-D_1}{e-\delta}<2 .
\]
Let \(\rho_0\) be the zero supplied by the density partition,
\(2\Re\rho_0-1=\delta+o(1)\), and take \(1<b_0<p\).
For a smooth \(g_0\) equal to one on \([0,1]\) and zero on
\([2,\infty)\), Mellin inversion as in Section~\ref{sec:density}
gives
\[
 \left(\sum_n\mu(n)\lambda(n)q_n^{-\rho_0}g_0(q_n/T^{b_0})\right)
 \left(\sum_h\lambda(h)q_h^{-\rho_0}g_0(q_h/T^{C_0})\right)=o(1).
\]
On the support of \(g_0(2q_nq_h/T^{b_0})\) both cutoffs equal
one, since \(C_0\ge3>b_0\). The corresponding contribution is
\[
 \sum_a\lambda(a)q_a^{-\rho_0}g_0(2q_a/T^{b_0})
       \sum_{n\mid a}\mu(n)=1 .
\]
Separating the complementary cutoff and using \eqref{eq:stand}
gives lengths \(x,y\) with
\[
 x+y\ge b_0,\qquad x\le b_0,\qquad b_Q(x)=b_P(y)=0.
\]
Indeed the complementary sum has modulus \(\gg1\) over
\(O((\log T)^2)\) rectangles and \(b_Q(x),b_P(y)\ge0\).
By \eqref{loc:single},
\[
 1\le x\le b_0\quad\Longrightarrow\quad
 2b_Q(x)\ge(e-\delta)(p-x)\ge(e-\delta)(p-b_0)>0 .
\]
Thus \(x<1\), and \eqref{loc:single} gives \(x\le2m,\ y\le m\).

Enumerate the rational cutoffs \(1<b_0<2\). At step \(n\) use the
first \(n\) cutoffs and an increasing finite list of moment orders,
with errors tending to zero. Choose the mesh, the exponents in the
moments, \(\kappa\) and finally \(Z\) in the order of
Section~\ref{ss:densitylimits}.

Once \(p\) is fixed, let \(b_0\uparrow p\) through these cutoffs.
Since \(b_0-m\le x\le2m\), compactness and the closedness of
the limiting sets of Section~\ref{loc:norm} give \eqref{loc:det}.

\section{The density and length parameters}\label{loc:intervals}
In this section we use \eqref{loc:params} to determine the ranges
of the two real shifts in Sections~\ref{loc:norm} and~\ref{loc:long}.
The bounds are uniform on each rectangle of
Section~\ref{loc:certificate}.

\subsection{Cardinality and length}\label{ss:rectangles}
In this subsection we express the restrictions of
Section~\ref{loc:red} in terms of the two parameters in
\eqref{eq:rectanglecount}. By Section~\ref{ss:densitylimits}
and \eqref{loc:params},
\[
 \Delta=D_1-d(\delta)\ge0,\qquad
 \Delta+S=f(\delta)>0,\qquad z_*=\Delta/f(\delta)\in[0,1].
\]
Fix a rectangle \(P=I\times[z_0,z_1]\) containing
\((\delta,z_*)\), with \(I=[a_-,a_+]\). By \eqref{eq:cap},
\[
 \Delta\le p_P,\quad S\le q_P,\quad
 m=\frac5{15-6\delta}+\frac{\Delta}{2\delta},\quad
 3-\frac pm=\left(\frac3{2\delta}+\frac1{e-\delta}\right)\frac{\Delta}{m}.
\]
Only the separate bounds on \(\Delta\) and \(S\) enter below.
When \(P\) denotes the ordinary polynomial, the rectangle occurs
only as a subscript.

Here and in Sections~\ref{loc:long} and~\ref{loc:certificate},
\(\lfloor\cdot\rfloor,\lceil\cdot\rceil\) denote rounding to
multiples of \(10^{-8}\) as in \eqref{eq:cap}, and
\(\lfloor\cdot\rfloor_{\mathbb Z}\) is the usual integer part. Put
\begin{equation}\label{loc:cell}
\begin{gathered}
 S_+=q_P,\qquad
 m_-=\left\lfloor\frac5{15-6a_-}\right\rfloor,\qquad
 m_+=\left\lceil\frac5{15-6a_+}+\frac{p_P}{2a_-}\right\rceil,\\
 y_0=\left\lfloor3-\left(\frac3{2a_-}+\frac1{e-a_+}\right)
                       \frac{p_P}{m_-}\right\rfloor,\qquad
 W=\left\lceil\frac{R_+}{m_-}\right\rceil,\qquad
 H=\left\lceil\frac{2e-a_+}{e-a_+}\right\rceil,\\
 G=10^{-6}\left\lfloor10^6
       \left(\frac{a_-}2-\frac{2a_+m_+(3-y_0)}{1-2m_+}\right)
           -10^{-8}\right\rfloor_{\mathbb Z}.
\end{gathered}
\end{equation}
In particular
\[
 m_-\le m\le m_+,\qquad p/m\ge y_0,\qquad
 w\ge R-(S-\beta)/c\ge R_--2S_+/a_- .
\]
For \(0<r<\rho\) put
\[
 I_r=\left\lceil\frac{2r}{a_-}\right\rceil,\qquad
 J_r=\left\lceil\frac{2r}{e-a_+}\right\rceil,\qquad
 \ell=\ell_r=\left\lceil\frac{S_+}{rm_-}\right\rceil .
\]
Since \(s(w-R)\le(s/\rho)(S-\beta)\) by \eqref{loc:params},
\begin{equation}\label{loc:moving}
 0\le\sigma\le1,\quad s=\sigma r
 \quad\Longrightarrow\quad sw+\beta\le sR+S_+\le rm(\sigma W+\ell).
\end{equation}

\subsection{The range at a real shift}
In this subsection we give the triangular region for the minimizing
length in Section~\ref{loc:norm}. For \(r=r_0=.035\) and for
each second shift in Section~\ref{loc:long}, put
\begin{equation}\label{eq:shiftcap}
 \begin{gathered}
 P_r=\ell_r(1+r/G),\qquad Z_r=5y_0/3-W-\ell_r,\qquad
 \Pi_*=\frac{(7y_0/5-4)(Z_r+P_r)}{7y_0/3-4},\\
 A_r=\left\lceil\frac9{16}+
            \left(\frac{y_0}5-\frac9{16}\right)\frac{P_r}{\Pi_*}
       \right\rceil.
 \end{gathered}
\end{equation}
Take \(\alpha_+=A_{r_0}\) initially. At the second shift
take the minimum of \(A_r\) and the bound from the first
minimizer in Section~\ref{loc:long}. At either shift put
\begin{equation}\label{eq:trianglepars}
 \begin{gathered}
 t_-=\left\lfloor\max\left\{
 \frac{e(1/m_+-2)-2r\alpha_+}{2e-a_--2r},\
 \frac1{2m_+}-1\right\}\right\rfloor,\\
 \mathcal T_r=\{(t,\alpha):t_-\le t\le\alpha\le\alpha_+\}.
 \end{gathered}
\end{equation}
For every rectangle with \(F_I>0\) and every shift used,
Section~\ref{loc:certificate} verifies
\begin{equation}\label{loc:allpars}
 \begin{gathered}
 .354<m_-\le m_+<.366,\quad 2.990<y_0\le3,\quad
 (y_0-1)m_->1/2,\quad 1<m_-y_0,\quad 3m_+<2,\\
 .075\le G<\frac{a_-}2-\frac{2a_+m_+(3-y_0)}{1-2m_+},\qquad
 w/m>4.25,\quad 4.25<W<4.40,\\
 G(R_--2S_+/a_--4m_+)>S_+,\quad Z_r>0,\quad
 0\le P_r<\Pi_*,\quad5\alpha_+<y_0,\\
 .36<t_-,\quad\alpha_+<.70,\quad m_+\alpha_+<1/4,\quad
 2\alpha_+<y_0-1,\quad 3\alpha_+<y_0,\\
 0<r<\min\{(e-a_+)/2,.32\},\qquad 0\le\ell_r<.038 .
 \end{gathered}
\end{equation}
On the initial triangle \(\mathcal T_{r_0}\) use
\begin{equation}\label{loc:ub}
 \begin{aligned}
 u_0(t,\alpha)&=\max\{2t,2-t+I_{r_0}(\alpha-t)\},\\
 b_0(t,\alpha)&=y_0-Ht-J_{r_0}(\alpha-t).
 \end{aligned}
\end{equation}
At the vertices round \(2-t+I_{r_0}(\alpha-t)\) up and \(b_0\)
down. Interpolate the rounded values affinely and take the maximum
of the first interpolant with \(2t\). Denote the resulting bounds
by \(\bar u_0,\bar b_0\). At the initial shift we also verify
\begin{equation}\label{loc:longpars}
 \begin{gathered}
 1<\bar u_0<\min\{\bar b_0,1.71\},\qquad 1.30<\bar b_0<2.20,\\
 \min\{y_0+\bar b_0,2y_0\}> W+\ell_{r_0},\qquad
 G\left(R_--2S_+/a_--m_+\max\{4,1+2\bar u_0\}\right)>S_+ .
 \end{gathered}
\end{equation}
The second affine entry of \(\bar u_0\) exceeds one at all
three vertices. The upper bounds follow by convexity of
\(\bar u_0\). Finally \eqref{loc:params} gives
\(1<w\le R_++\eta_0/.32<2\).

\section{Normalization and the least shifted exponent}\label{loc:norm}
In this section we use the mixed moments of Section~\ref{loc:red}
to bound the least shifted exponent of the ordinary polynomial.
The short reciprocal constructed below will also isolate the
long inverse sum in Section~\ref{loc:long}.

\subsection{Dyadic annuli and real shifts}\label{ss:annuli}
In this subsection we associate to each finite Dirichlet
polynomial \(F\) a concave function of the real shift \(s\).
Its behavior under multiplication and differentiation will be
used in Sections~\ref{loc:long} and~\ref{loc:forms}.

Choose \(\phi\in C_c^\infty(0,\infty)\) with
\(\sum_{j\in\mathbb Z}\phi(2^{-j}x)=1\) for \(x>0\).
Let \(j_0\ge1\) index the height interval of
Section~\ref{ss:densitylimits}. For \(C\in\mathbb Z_{\ge1}\)
we use \(|t'|\le CT^{j_0\kappa}\). Fix \(A_F,L_F\) with
\[
 \sum_n|F(n)|\le T^{A_F},\qquad 1\le q_n\le T^{L_F}
                \quad(n\in\operatorname{supp}F).
\]
The initial sums satisfy these estimates. They persist under
fixed sums, products and Euler derivatives, with new constants.

Write
\[
 S_j(F;t')=\sum_n F(n)\phi(q_n/2^j)q_n^{-\ii t'},\qquad
 d_{j,C}=-\log_T\sup_{|t'|\le CT^{j_0\kappa}}|S_j(F;t')|,
\]
with \(-\log_T0=+\infty\). On a common subsequence let \(K_C\)
be the Hausdorff limit of
\[
 \{(\log_T2^j,d_{j,C}):
   \operatorname{supp}\phi(\,\cdot\,/2^j)\cap[1,T^{L_F}]\ne\varnothing\}
\]
with the second coordinate compactified at \(+\infty\). Put
\[
 K_F=\overline{\bigcup_{C\ge1}K_C},\qquad
 b_F(y)=\min\{d:(y,d)\in K_F\},\qquad \min\varnothing=+\infty .
\]

Only countably many polynomials and height intervals occur.
For cutoffs depending on earlier limits, choose the cutoff
after taking the limit, then pass to a further subsequence.

Each point of \(K_C\) is approximated along the entire subsequence.
For points in \(K_{C_1},\ldots,K_{C_l}\) apply the joint moment
estimates with \(C=\max_i C_i\) before passing to the closure.
Indeed \(T^\kappa\ge6C\) suffices to replace \(4\) by \(C\)
in \eqref{eq:stand}.

Fourier inversion in \(\log q_n\) permits smooth multipliers
on annuli after a fixed increase in \(C\). We use dilates
of fixed cutoffs, their products, logarithmic powers and bounded
real powers, including \((q_n/T^y)^{-\delta/2}\) on \(q_n\asymp T^y\).

At step \(n\), fix \(\kappa\) and then choose the orders of Fourier
decay. For \(0\le s\le n\) the tails beyond \(T^\kappa\) must be
\(\le T^{-n}\) after including the absolute coefficient sums and
the inverse weights on overlapping dilates. Fix all the required
derivative bounds before increasing the lower bound for \(Z\).

Define, for \(s\ge0\),
\[
 \nu_s(F)=\min_y\{b_F(y)+sy\},\quad
 F\preceq l\ \Longleftrightarrow\
 b_F(y)\ge G(y-ml)\ \text{for all }y,\qquad
 (\D F)(n)=(\log_T q_n)F(n).
\]
We measure degree in units of \(m\). Separating the cutoff
of \(FH\) in the two variables and passing to limiting lengths gives
\[
 b_{FH}(y)\ge\inf_{a+b=y}\{b_F(a)+b_H(b)\},\qquad
 F\preceq l,\ H\preceq l'\ \Longrightarrow\ FH\preceq l+l'.
\]
The same argument applies to any fixed number of factors.

For \(s\ge0\) put
\[
 A_C(s)=\min_{(y,d)\in K_C}(d+sy),\qquad
 B_C(s,T)=-\log_T\sup_{|t'|\le CT^{j_0\kappa}}
       \left|\sum_n F(n)q_n^{-s-\ii t'}\right|.
\]
On \(q_n\asymp 2^j\) both \((q_n/2^j)^{\pm s}\) are bounded
smooth multipliers for fixed \(s\). Summation over \(j\) and
Fourier inversion on a single annulus give, respectively,
\[
 A_{C+1}(s)\le\liminf_T B_C(s,T),\qquad
 \limsup_T B_{C+1}(s,T)\le A_C(s).
\]
Since \(A_C(s)\downarrow\nu_s(F)\), we obtain
\[
 \lim_{C\to\infty}\liminf_T B_C(s,T)
 =\lim_{C\to\infty}\limsup_T B_C(s,T)=\nu_s(F).
\]
It follows that
\begin{align}
 \nu_s(FH)&\ge\nu_s(F)+\nu_s(H),&
 \nu_s(F^j)&=j\nu_s(F)\quad(j\ge1),\notag\\
 \nu_s(F+H)&\ge\min\{\nu_s(F),\nu_s(H)\},&
 \nu_s(\D F)&\ge\nu_s(F).\label{loc:laws}
\end{align}
For powers use the same height in every factor. Subtraction gives
equality in the sum estimate if the two orders differ.
The derivation preserves degree bounds. For fixed \(c>0\), smooth division by
\(\log_T q_n\) on the annuli gives
\[
 \operatorname{supp}F\subseteq\{q_n\ge T^c\}
 \quad\Longrightarrow\quad \nu_s(\D F)=\nu_s(F).
\]

As a minimum of affine functions of slopes in \([0,L_F]\),
\(\nu_s(F)\) is concave and either identically infinite or
\(L_F\)-Lipschitz. In particular, we shall use
\begin{equation}\label{loc:bound}
     F\preceq l,\quad \nu_r(F)\ge rmH
       \quad\Longrightarrow\quad
     \nu_0(F)\ge rm\frac{G}{G+r}(H-l).
\end{equation}
Indeed \(b_F(y)\ge\max\{G(y-ml),r(mH-y)\}\), whose minimum
over \(y\in\mathbb R\) is \(rmG(H-l)/(G+r)\).

\subsection{A short reciprocal and the normalized polynomials}\label{ss:normal}
In this subsection we remove the short terms of \(P\) using
the large inverse sum supplied by \eqref{loc:det} in
Section~\ref{loc:red}. We fix the same detector length \(x\)
on the chosen orbit for both real shifts. Put
\[
 a_0=\frac{1-x}{2},\qquad \frac18<a_0<\frac14,
\]
by \eqref{loc:allpars} and \(m(y_0-1)\le x\le2m\).
For \(0<z\le a_0\), put \(k=\lfloor a_0/z\rfloor_{\mathbb Z}\ge1\).
Then
\[
 \tfrac{1-x}2\le2kz\le1-x,\qquad 2x+8kz\le4-2x<3 .
\]
Apply \eqref{loc:shared} with \(a=x\) and \(k\) copies of
\(F=P\) or \(Q\). Since \(b_Q(x)=0\), we get
\(2kb_F(z)\ge\delta(x+kz)-D_1\), whence
\begin{equation}\label{loc:short}
 \frac{b_F(z)}z\ge
 \frac\delta2-\frac{2(D_1-\delta x)}{1-x}
 \ge \frac\delta2-\frac{2\delta(3m-p)}{1-2m}>G .
\end{equation}
The same estimate holds at a smooth transition, since Fourier
inversion with a larger height constant cannot decrease the
lower bound in \eqref{loc:short}.

For \(g_0\) smooth, equal to one on \([0,1]\) and zero on \([2,\infty)\), put
\[
 (P_0(n),Q_0(n))=g_0(q_n/T^{a_0})(P(n),Q(n)),\qquad
 Q_1(n)=g_0(q_n/T)Q(n).
\]
Retain \(P,Q\) for their truncations by \(g_0(q_n/T^8)\). Set
\[
 I=Q_0\sum_{a=0}^{70}(1-P_0 Q_0)^a,\quad N=(P-P_0)I,\quad
 A=P_0 Q_1,\quad
 Y=(1+N)A-1,\quad V=1-N+N^2-A.
\]
Since \(1-P_0Q_0\) vanishes below \(T^{a_0}\) and \(71a_0>8\),
\[
 P_0I=1-(1-P_0Q_0)^{71}=1\qquad\text{through }T^8 .
\]
The \(q\,d/dq\) seminorms of \(g_0(q/T^{a_0})\) are uniform in
the dilation. Passing to a further subsequence for these cutoffs
preserves the earlier limits. We obtain
\begin{equation}\label{loc:degrees}
 P_0,I\preceq0,\quad N\preceq1,\quad A,V\preceq2,
 \qquad \nu_r(Y)\ge rp .
\end{equation}
The degree bounds follow from \eqref{loc:single} and \eqref{loc:short}.
Through \(T^8\) we have \(Y=P(Q_1-Q)\). For \(y\ge1\) and
\(r<(e-\delta)/2\),
\[
 b_{Q_1-Q}(y)+ry
 \ge \max\{0,(e-\delta)(p-y)/2\}+ry\ge rp .
\]
For all finite products \(F\) here, \(b_F(y)\ge0\), so the
terms with \(y>8\) have order at least \(8r>rp\).

\subsection{An upper bound at every shift}\label{loc:unicap}
In this subsection we bound the least shifted exponent of \(N\)
before choosing a minimizing length. We use the parameters
\eqref{loc:allpars} and \eqref{eq:shiftcap} of
Section~\ref{loc:intervals}.

Since \(P_0Q_1=1\) below \(T^{a_0}\), both \(N\) and \(V\)
are supported away from exponent zero. Put
\begin{equation}\label{loc:capnotation}
 Z_1=3V\D N-N\D V,\quad K_1=NZ_1-\tfrac13V\D V,\quad
 F=-3K_1,\quad J_1=(\D V)^2-9(\D N) Z_1 .
\end{equation}
\begin{lemma}\label{lem:cap}
With \(\alpha=\nu_r(N)/(rm)\) we have
\begin{equation}\label{loc:ordcap}
 \min(7\alpha,2\alpha+y_0,2y_0)
     \le 4+(7y_0/3-4)\frac{P_r}{Z_r+P_r}.
\end{equation}
In particular \(5\alpha<y_0\).
\end{lemma}
\begin{proof}
Let \(0<s\le r\) and put
\[
 X=\frac{\nu_s(N)}{sm},\quad
 \Lambda=\frac{G(r-s)}{s(G+r)},\quad
 C=W+\frac{r\ell_r}{s}=W+\ell_r+\Lambda P_r .
\]
We have \((1+N)Q=I\) through \(T^8\). Since \(N\) is supported
on \(q_n\ge T^{a_0}\) and \(65a_0>8\),
\[
 Q=I\sum_{j=0}^{64}(-N)^j\qquad\text{through }T^8 .
\]
For \(j\le4\) we have \(IN^j\preceq j\), hence
\(b_{IN^j}(w)\ge G(w-4m)>S_+\ge\beta\).
Since \(b_Q(w)\le\beta\), \eqref{loc:moving} gives
\[
 5smX\le\min_{5\le j\le64}\nu_s(IN^j)\le sw+\beta\le smC ,
\]
and therefore
\begin{equation}\label{loc:fiveX}
 5X\le C.
\end{equation}
In particular \(\alpha\) is finite.

By \eqref{loc:degrees}, \(F,J_1\preceq4\). We have
\begin{align*}
 (1+N)V&=N^3-Y,\\
 (1+N)^2\D V&=(3N^2+2N^3+Y)\D N-(1+N)\D Y,\\
 (1+N)^2 Z_1&=(N^4-(3+4N)Y)\D N+N(1+N)\D Y .
\end{align*}
In \((1+N)^3 F,(1+N)^4 J_1\) the parts free of \(Y,\D Y\)
are \(-N^6\D N,-N^5(6+5N)(\D N)^2\), respectively.
Every other term has at least two factors from \(Y,\D Y\) or
one such factor and at least two from \(N,\D N\).

Since \(\nu_r(N)>0\), multiplication by \(1+N\) preserves \(\nu_r\).
With \(H=\min(7\alpha,2\alpha+y_0,2y_0)\) this gives
\[
 \min\{\nu_r(F),\nu_r(J_1)\}\ge rmH,\qquad
 \min\{\nu_s(F),\nu_s(J_1)\}\ge sm\bigl(H+\Lambda(H-4)\bigr)
\]
by \eqref{loc:bound} and concavity.

If \(\Lambda P_r<Z_r\), then \eqref{loc:fiveX} gives
\(3X<y_0\). Thus \(\nu_s(N^3)=3smX<\nu_s(Y)\), so
\(\nu_s(V)=3smX\). Since \(V\) is supported away from exponent
zero, \eqref{loc:laws} gives
\[
 \begin{aligned}
  6\nu_s(V)
  &=\nu_s\big((\D(V^3))^2\big)
    =\nu_s\big(9V^3\cdot V(\D V)^2\big)\\
  &\ge 3\nu_s(V)+\nu_s\big(V(\D V)^2\big)\ge6\nu_s(V).
 \end{aligned}
\]
Hence \(\nu_s(V(\D V)^2)=3\nu_s(V)\). Now
\begin{align*}
 3(\D N)F-NJ_1&=(\D V)Z_1,\\
 V(\D V)^2&=(\D V+9N\D N)F-3N^2J_1 .
\end{align*}
Consequently
\[
 9X\ge2X+H+\Lambda(H-4),\qquad
 H\le4+\frac{7X-4}{1+\Lambda}
 <4+\frac{7y_0/3-4}{1+\Lambda}.
\]
Let \(\Lambda\uparrow Z_r/P_r\), or \(\Lambda\to\infty\)
if \(P_r=0\). This proves \eqref{loc:ordcap}. Since
\(P_r<\Pi_*\), we get \(H<7y_0/5\), hence \(5\alpha<y_0\).
\end{proof}

\subsection{Three differential polynomials in the ordinary sum}
In this subsection we sharpen the upper bound for \(\alpha\)
and restrict the minimizing length in Section~\ref{loc:long}.
We determine the three differential polynomials by elimination
over \(\mathbb Q\). The file \texttt{ordinary.py} expands them
in the original variables.

Write \(X_j=\D^jX/j!\) for \(X=N,V,Y\), and put
\[
 M=N_1V_2-N_2V_1,\qquad T_3=N_1V_3-N_3V_1,\qquad
 R_X=X_1T_3-2X_2M\quad(X=N,V).
\]
Give \(N_i,V_i\) degrees \(1,2\), respectively.
For \((d,l,h)=(3,9,7),(4,12,10),(5,12,11)\) take a linear combination
\(F_d\) of
\[
 N^aV^bL,\qquad a,b\ge0,\quad a+2b+\deg L\le l ,
\]
where \(L\) ranges over
\[
 N_1^{d-i}V_1^i\ (0\le i\le d),\qquad
 M N_1^{d-3-i}V_1^i\ (0\le i\le d-3)
\]
and, for \(d=5\), also \(R_N,R_V\). Thus \(F_d\preceq l\).
For \(V=(N^3-Y)/(1+N)\), the denominator of \(V_j\) divides
\((1+N)^{j+1}\). Each monomial has differential order \(d\)
and at most \(\lfloor l/2\rfloor_{\mathbb Z}\) factors \(V_j\),
including \(V_0\). Thus
\[
 h=d+\lfloor l/2\rfloor_{\mathbb Z},\qquad
 \widehat F_d=(1+N)^hF_d\in\mathbb Q[N_i,Y_i:0\le i\le3] .
\]
Write \((i,j)\) for the bidegree in the two families, counting
derivatives with their variables, and put \(w'=i+5j\).

To determine the coefficients, first specialize
\(N_1=N,\ N_k=0\ (k\ge2),\ Y_k=Yu_k,\ u_0=1\).
For the coefficient of \(N^iY^j\prod_{\ell=1}^j u_{k_\ell}\)
we use
\[
 J_k=(1+N)^{k+1}V_k
 =(1+N)^k\left(\binom3k N^3-Yu_k\right)-N J_{k-1},
 \qquad J_{-1}=0.
\]
We impose the following vanishing and normalization conditions.
The last column gives the matrix dimensions after omitting
zero equations.
\[
\begin{array}{c|c|c|c}
 d&\text{coefficients set to zero}&\text{normalization}
                                      &\text{size}\\ \hline
 3&w'<16 &[N^{16}]=1&59\times59\\
 4&w'<21\ \text{or}\ (w'=21,\ j<2)&[N^{22}]=1&128\times127\\
 5&\text{as for }4,\ \text{also }[N^{11}Y^2u_3]=0
                         &[N^{22}]=24&176\times160
\end{array}
\]
The ranks are \(59,127,160\), respectively. The unique solutions
have \(23,57,79\) nonzero coefficients. In the original variables
the recurrence is
\[
 J_k=(1+N)^k\left(\sum_{a+b+c=k}N_aN_bN_c-Y_k\right)
   -\sum_{i=1}^k (1+N)^{i-1}N_iJ_{k-i}.
\]
Direct multiplication gives
\begin{equation}\label{loc:threeordinary}
 \begin{aligned}
 \widehat F_3&=N^{13}N_1^3+E_3,\\
 \widehat F_d&=n^d\big(c_dN^{22}+N^{11}Y^2 Q_d(u,v)\big)+E_d
     \quad(d=4,5),
 \end{aligned}
\end{equation}
where \(c_4=1,\ c_5=24\), and in the second line
\[
 \begin{gathered}
 n=N_1/N,\quad u=\frac{NY_1}{N_1Y},\quad
 v=\frac{N^2(N_1Y_2-N_2Y_1)}{N_1^3 Y},\\
 Q_4=1377-594u+12u^2+243v,\qquad
 Q_5=16047-5274u-65u^2+(936+48u)v .
 \end{gathered}
\]
After cancellation the identities are polynomial. The remainder
terms satisfy
\[
 \begin{array}{c|ccc}
 & j=0 & j=1,2 & j\ge3\\ \hline
 E_3&i>16&w'\ge16&w'\ge16\\
 E_4,E_5&i>22&w'\ge22&w'\ge21 .
 \end{array}
\]
Terms of weight \(w'>22\) do not enter the linear systems.
For the remainders we expand the recurrence in the original
variables without truncation.

\begin{lemma}\label{lem:fourlength}
For \(r\) as in \eqref{loc:allpars},
\[
 \alpha\le\frac9{16}
       +\left(\frac{y_0}5-\frac9{16}\right)\frac{P_r}{\Pi_*}
 \le A_r.
\]
For every minimizing length \(mt\) of \(P-P_0\) at \(r\),
\begin{equation}\label{loc:extraordinary}
                     (G+r)t\le9G/16+r\alpha .
\end{equation}
\end{lemma}
\begin{proof}
For \(0<s\le r\), take \(X=\nu_s(N)/(sm)\) and \(\Lambda\)
as in Lemma~\ref{lem:cap}. In its proof replace \(r\) by \(s\)
and put \(\ell_s=r\ell_r/s\), without further rounding. Then
\[
 P_s=(1+\Lambda)P_r,\qquad Z_s+P_s=Z_r+P_r .
\]
If \(P_s<\Pi_*\), then \(Z_s>0\).
The proof applies with \eqref{loc:moving} at shifts up to \(s\)
and \(G(w-4m)>S_+\), giving \(5X<y_0\). Thus every bidegree
\((i,j)\) in \(E_3\) satisfies \(iX+jy_0>16X\). Moreover,
\[
 \big(\D(N^{16})\big)^3=16^3N^{32}(N^{13}N_1^3)
 \quad\Longrightarrow\quad
 \nu_s(N^{13}N_1^3)=16smX
\]
by \eqref{loc:laws}. Hence \eqref{loc:threeordinary} gives
\(\nu_s(F_3)=16smX\). Applying \eqref{loc:bound} at \(r\)
and using concavity, we obtain
\[
 16\alpha+\Lambda(16\alpha-9)\le16X<16y_0/5 .
\]
Let \(P_s\uparrow\Pi_*\), or \(\Lambda\to\infty\) when \(P_r=0\).
This proves the first assertion.

The identities \(N=(P-P_0)I\) and \(P_0N=P-P_0\) through
\(T^8\), with \(m\alpha<1/4\), give
\(\nu_r(P-P_0)=rm\alpha\). For a minimizing length \(mt\)
and \(s<r\) sufficiently close to \(r\), the same identities give
\[
 smX=\nu_s(P-P_0)\le b_{P-P_0}(mt)+smt
     =m\big(r\alpha-(r-s)t\big).
\]
Thus \(s\Lambda(\alpha-9/16)\le(r-s)(\alpha-t)\).
Cancelling \(r-s\) gives \eqref{loc:extraordinary}.
\end{proof}

\subsection{The minimizing length}\label{ss:minlength}
In this subsection we locate an annulus of the ordinary polynomial
at which the minimum is attained. This annulus determines the
decomposition in Section~\ref{loc:long}.

By Lemma~\ref{lem:fourlength}, \(\alpha\le A_r\). Choose
a minimizing length \(mt\) of \(P-P_0\) at \(r\).
For \(\alpha\le\alpha_+\le A_r\) in \eqref{eq:trianglepars}
we claim that
\begin{equation}\label{loc:alpha}
 \nu_r(N)=rm\alpha,\quad
 t_-\le t\le\alpha\le\alpha_+,\qquad
 b_P(mt)\le b_{P-P_0}(mt)=rm(\alpha-t).
\end{equation}
Indeed \(\nu_r(P-P_0)=rm\alpha\) by the two identities
\(N=(P-P_0)I\), \(P-P_0=P_0N\) through \(T^8\).
The smooth cutoff estimate following \eqref{loc:short}
applies also at the transition. Hence
\[
 a_0\le mt\le m\alpha,\qquad
 b_P(mt)\le b_{P-P_0}(mt)=rm(\alpha-t).
\]
Since \(x\ge p-m\ge m(y_0-1)>1/2>2mt\),
\[
 x+2mt\ge1,\qquad x+2mt>(2x+8mt)/3 .
\]
Thus \eqref{loc:shared}, including the case \(x+2mt=1\), gives
\[
 \begin{aligned}
  2rm(\alpha-t)
  &\ge\delta(x+mt)-D_1-e(x+2mt-1)\\
  &\ge e(1-2m)-(2e-\delta)mt ,
 \end{aligned}
\]
where \(x\le2m\) and \(D_1=2m\delta\).
Together with \(2m+2mt\ge1\), this yields
\[
 t\ge\max\left\{\frac{e(1/m-2)-2r\alpha}{2e-\delta-2r},
                         \frac1{2m}-1\right\}\ge t_- ,
\]
proving \eqref{loc:alpha}.

\subsection{Two further length inequalities}\label{ss:twolength}
In this subsection we use the differential polynomials \(Z_1,K_1\)
of \eqref{loc:capnotation} to bound the minimizing length.
Section~\ref{loc:optold} uses both inequalities in the proof of
Proposition~\ref{prop:old23}.

\begin{lemma}\label{lem:twolength}
For \((k,l,j)=(5,3,4)\) or \((7,4,5)\) we have
\[
 j\alpha<y_0\quad\Longrightarrow\quad (G+r)t\le Gl/k+r\alpha .
\]
\end{lemma}
\begin{proof}
Take \(F=Z_1,K_1\), respectively, so \(F\preceq l\) by
\eqref{loc:degrees}. In the expansions of Lemma~\ref{lem:cap},
\(j\alpha<y_0\) makes the multiple of
\(N^{k-1}\D N\) the only term of least order. For \(s\) near \(r\),
continuity and \eqref{loc:laws} therefore give
\[
 \nu_s(F)=\nu_s\big(\D(N^k)\big)=k\nu_s(N).
\]
For \(s<r\) sufficiently close to \(r\), the minimizing annulus
\(mt\) and the identities \(N=(P-P_0)I,\ P_0N=P-P_0\) through \(T^8\)
give \(\nu_s(N)=\nu_s(P-P_0)\le m(r\alpha-(r-s)t)\).
By concavity and \eqref{loc:bound},
\[
 km(r\alpha-(r-s)t)\ge \nu_s(F)
 \ge smk\alpha+(r-s)m\frac{G}{G+r}(k\alpha-l).
\]
Cancel \(m(r-s)\) to obtain the assertion.
\end{proof}

\section{One inverse polynomial at two real shifts}\label{loc:long}
In this section the two affine bounds from the mixed moment
\eqref{loc:shared} determine a decomposition of \(Q_1\).
We compare this decomposition at two shifts on the same orbit.
Sections~\ref{loc:forms} and~\ref{loc:local} use the resulting
bounds for the same polynomials.

\subsection{The decomposition at the first shift}\label{ss:firstsplit}
In this subsection we use the minimizing annulus of
Section~\ref{ss:minlength} at \(r_0\) to separate two ranges
of inverse lengths. Write \((t_0,\alpha_0)\) for the pair
in \eqref{loc:alpha} at \(r_0\).

For an admissible shift \(r\) with pair \((t,\alpha)\) put
\begin{equation}\label{loc:exactsplit}
 \begin{aligned}
 u_r^*&=\max\{2t,2-t+2r(\alpha-t)/\delta\},\\
 b_r^*&=y_0-\frac{(2e-\delta)t+2r(\alpha-t)}{e-\delta}.
 \end{aligned}
\end{equation}
In particular \(u_{r_0}^*\le\bar u_0(t_0,\alpha_0)\) and
\(b_{r_0}^*\ge\bar b_0(t_0,\alpha_0)\).

\begin{lemma}\label{loc:split}
There are polynomials \(U,B\), supported away from exponent zero,
such that
\begin{equation}\label{loc:degb}
 A=1-N+U+B,\qquad U\preceq u_{r_0}^*,\quad B\preceq2,\quad
 \nu_{r_0}(B)\ge r_0mb_{r_0}^* .
\end{equation}
For \(\ee=B(NB-Y)\) we have
\begin{equation}\label{loc:longbound}
                  \nu_s(\ee)\le ws+\beta\qquad(s\ge0).
\end{equation}
\end{lemma}
\begin{proof}
At either shift apply \eqref{loc:shared} to lengths \(mt,ma\)
of \(P,Q\), respectively. For \(a>2t\) we have
\((2a+8t)/3<a+2t\), so
\begin{equation}\label{loc:twoaffine}
 \begin{aligned}
 \frac{2b_Q(ma)}m
 &\ge\min\{\delta(a-2+t),\
        (e-\delta)(p/m-a)-(2e-\delta)t\}-2r(\alpha-t)\\
 &\ge\min\{\delta(a-u_r^*),\ (e-\delta)(b_r^*-a)\}.
 \end{aligned}
\end{equation}
For \(a\le2t\) the last lower bound holds since \(a-u_r^*\le0\).

Take \(r=r_0,\ u=u_{r_0}^*,\ b=b_{r_0}^*\) and put
\[
 a_c=m(\delta u+(e-\delta)b)/e,\qquad
 Q_{\rm lo}(n)=Q_1(n)g_0(q_n/T^{a_c}),\quad Q_{\rm hi}=Q_1-Q_{\rm lo}.
\]
By \eqref{loc:longpars}, \(4/3\le u<b\le3-2t_0\), so
\(1/8<mu<a_c<mb<1\). In the last minimum of \eqref{loc:twoaffine},
\[
 \delta(a-u)-(e-\delta)(b-a)=e(a-a_c/m).
\]
Hence \(2b_{Q_{\rm lo}}(ma)\ge m\delta(a-u)\) and
\(2b_{Q_{\rm hi}}(ma)\ge m(e-\delta)(b-a)\), including the
transition. Since \(G<\delta/2\) and \(r_0<(e-\delta)/2\),
\[
 Q_{\rm lo}\preceq u,\qquad \nu_{r_0}(Q_{\rm hi})\ge r_0mb .
\]
Set \(B=P_0Q_{\rm hi}\), \(U=P_0Q_{\rm lo}-1+N\).
Now \(P_0Q_{\rm lo}=1\) below \(T^{1/8}\) and
\eqref{loc:single} gives \(B\preceq2\). This proves \eqref{loc:degb}.

The identities
\begin{equation}\label{loc:ident}
 \begin{aligned}
 Y&=(1+N)(U+B)-N^2,\\
 J:=YU+\ee&=(1+N)U^2-B^2-N^2 U+N^2 B
 \end{aligned}
\end{equation}
give \(J\preceq M=\max(4,1+2u)\). Through \(T^8\),
\[
 \begin{aligned}
 Q&=Q_1(1-Y)+Y^2Q\\
  &=Q_1-IY(1-N)-IJ+I\ee-IYB+Y^2Q .
 \end{aligned}
\]
Since \(w>1\), \(Q_1\) contributes nothing at length \(w\).
Using \(Y(1-N)=(1-N^2)A-1+N\preceq4\) and
\eqref{loc:longpars}, we obtain
\[
 \min\{b_{IY(1-N)}(w),b_{IJ}(w)\}\ge G(w-mM)>S_+ .
\]
Moreover
\[
 \min\{\nu_{r_0}(IYB),\nu_{r_0}(Y^2Q)\}
            \ge r_0m\min(y_0+b,2y_0)>r_0w+\beta .
\]
Thus \(b_Q(w)\le\beta\) forces \(b_{I\ee}(w)\le\beta\).
By \eqref{loc:laws},
\[
  \nu_s(\ee)\le\nu_s(I\ee)\le sw+\beta\qquad(s\ge0).
\]
\end{proof}

\subsection{Transfer to the second shift}\label{ss:transfer}
In this subsection we keep \(U,B\) from Section~\ref{ss:firstsplit}
and vary the minimizing annulus of the ordinary polynomial.
The resulting restrictions relate the two triangles in
Section~\ref{loc:certificate}.

Let \(r>r_0\), \(\lambda=r_0/r\). The minimizing length \(mt_0\) gives
\[
 \nu_r(P-P_0)\le m\big(r_0\alpha_0+(r-r_0)t_0\big)<r/4.
\]
As in Section~\ref{loc:norm}, the two identities through \(T^8\)
give \(\nu_r(N)=\nu_r(P-P_0)=rm\alpha\). Conversely, a minimizing
length \(mt\) of \(P-P_0\) at \(r\) gives
\[
 r_0m\alpha_0=\nu_{r_0}(P-P_0)\le m\big(r\alpha-(r-r_0)t\big).
\]
Combining the two inequalities yields
\begin{equation}\label{loc:transfer}
 \lambda\alpha_0+(1-\lambda)t\le\alpha\le
 \lambda\alpha_0+(1-\lambda)t_0,\quad
 t\le t_0,\quad r(\alpha-t)\ge r_0(\alpha_0-t_0).
\end{equation}
We use \(r\) only if the bound \(\alpha_+\) below satisfies
\eqref{loc:allpars}. Then \eqref{loc:alpha} holds at \(r\).

Consider a finite union of closed triangles in
\(\mathcal T_{r_0}\) on which \(t_0\le2/3\).
Using the interpolants of \eqref{loc:ub}, take the following
extrema over their vertices.
\begin{equation}\label{loc:groups}
 \begin{gathered}
 X_*=\lfloor\min\alpha_0\rfloor,\quad
 c_*=\lceil\max\alpha_0\rceil,\quad h_*=\lceil\max t_0\rceil,\quad
 V_*=\lceil\max\bar u_0\rceil,\quad B_*=\lfloor\min\bar b_0\rfloor,\\
 \alpha_+=\min\left\{A_r,\
  \lceil\max\{\lambda\alpha_0+(1-\lambda)t_0\}\rceil+10^{-8}\right\}.
 \end{gathered}
\end{equation}
We require \(h_*\le2/3\). By \eqref{loc:transfer} the second
pair lies in the region
\begin{equation}\label{loc:region}
 t_-\le t\le\min\{h_*,\alpha_+\},\qquad
 t+\lambda(X_*-t)_+\le\alpha\le\alpha_+ .
\end{equation}
Set
\[
 u_2=2-t+I_r(\alpha-t),\quad b_2=y_0-Ht-J_r(\alpha-t),\quad
 z'=\frac{\alpha-\lambda c_*}{1-\lambda}.
\]

\begin{lemma}\label{lem:samedecomposition}
At the second shift we have \(U\preceq u\) for each of
\begin{equation}\label{loc:four}
 V_*,\quad u_2,\quad
 \max\{2h_*,2-z'+I_{r_0}(c_*-z')\},\quad
 \max\{2h_*,2-t+I_{r_0}(c_*-t)\}.
\end{equation}
Moreover for \(s=r_0,r\),
\begin{equation}\label{loc:secondb}
 \begin{gathered}
 \frac{\nu_s(B)}{sm}\ge\min\{b_2,B_*+\chi_s(B_*-u_2)\},\\
 \chi_s=\left\lfloor\min_{d\in\{a_-,a_+\}}
             \frac d e\left(\frac{e-d}{2s}-1\right)\right\rfloor .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{loc:transfer},
\[
 t_0\ge\max\{z',t\},\qquad
 r_0(\alpha_0-t_0)\le r(\alpha-t),\qquad \alpha_0\le c_* .
\]
Since \(2t_0\le2-t_0\), we have
\[
 u_{r_0}^*=2-t_0+\frac{2r_0}{\delta}(\alpha_0-t_0)
 \le 2-t+\frac{2r}{\delta}(\alpha-t)\le u_2 .
\]
Substituting the two lower bounds for \(t_0\) and using
\eqref{loc:groups} gives \eqref{loc:four}.

For \(D(a)=2b_{Q_{\rm hi}}(ma)/m\), the original split and
\eqref{loc:twoaffine} at the new shift give
\[
 D(a)\ge(e-\delta)(B_*-a),\qquad
 D(a)\ge\min\{\delta(a-u_2),(e-\delta)(b_2-a)\}.
\]
If the second term attains the minimum, then
\(a+D(a)/(2s)\ge b_2\) since \(D(a)\ge0\) and \(2s<e-\delta\).
Otherwise \(\theta=(2s+\delta)/e\in(0,1)\) gives
\[
 \begin{aligned}
 D(a)&\ge\theta(e-\delta)(B_*-a)+(1-\theta)\delta(a-u_2),\\
 a+\frac{D(a)}{2s}
 &\ge B_*+\frac{\delta}e\left(\frac{e-\delta}{2s}-1\right)(B_*-u_2).
 \end{aligned}
\]
For \(B_*\ge u_2\), concavity in \(\delta\) bounds the coefficient
of \(B_*-u_2\) below by \(\chi_s\). For \(B_*<u_2\) the original split
alone gives \(a+D(a)/(2s)\ge B_*\ge B_*+\chi_s(B_*-u_2)\).
Taking the minimum over \(a\) and using \(\nu_s(P_0)\ge0\)
proves \eqref{loc:secondb}.
\end{proof}

\subsection{A new decomposition at the second shift}\label{ss:secondsplit}
In this subsection we give a second way to use the shift \(r\)
in Section~\ref{loc:certificate}. We keep the orbit, the
polynomials \(N,A,Y\) and the pair \((t,\alpha)\) of
\eqref{loc:region}, and repeat Lemma~\ref{loc:split} at \(r\).

For \(u=u_2,\ b=b_2\) we require
\begin{equation}\label{loc:fresh}
 \begin{gathered}
 1<u<b,\qquad \min(y_0+b,2y_0)>W+\ell_r,\\
 G\left(R_--2S_+/a_--m_+\max\{4,1+2u\}\right)>S_+ .
 \end{gathered}
\end{equation}
Since \(t\le2/3\), we have \(u_r^*\le u_2\), \(b_r^*\ge b_2\).
The decomposition of \(Q_1\) at
\(m(\delta u_r^*+(e-\delta)b_r^*)/e\) defines new \(U,B,\ee\).
By \eqref{loc:fresh} the proof of \eqref{loc:longbound} applies
independently of the first decomposition.

For either choice the hypotheses used below are
\begin{equation}\label{loc:sufficient}
 U\preceq u,\quad B\preceq2,\quad
 \nu_r(N)\ge rm\alpha,\quad \nu_r(Y)\ge rmy_0,\quad
 \nu_r(B)\ge rmb,\qquad \nu_s(\ee)\le sw+\beta\quad(s\ge0).
\end{equation}
We may increase \(u\) or decrease \(b\). In the Laurent
polynomials below we use the resulting value of \(b\)
consistently in every occurrence.

\section{Differential forms}\label{loc:forms}
In this section we use the estimates of Lemma~\ref{loc:split}
to bound the order at \(s=0\) of products of two polynomials
\(E\) and \(L\). The bounds depend on identities among differential
forms over \(\mathbb Q\). Section~\ref{loc:certificate} gives the
finite systems of forms used in the proof.

\subsection{Two weights}
In this subsection we associate two weights to a differential
polynomial. The first gives a degree bound in the sense of
Section~\ref{loc:norm}. The second gives a lower bound for the
order at the shift \(r\) of Section~\ref{loc:long}.

Put
\[
 \Rcal=\mathbb Q[n,v,b'],\quad
 \Omega=\Rcal\,\dfr n\oplus\Rcal\,\dfr v\oplus\Rcal\,\dfr b',
 \quad y=(1+n)(v+b')-n^2 .
\]
Write \([\,\cdot\,]\) for evaluation at
\[
 (n,v,b',\dfr n,\dfr v,\dfr b')=(N,U,B,\D N,\D U,\D B).
\]
Thus \([y]=Y\) and \([\dfr f]=\D[f]\) for \(f\in\Rcal\). Set
\begin{equation}\label{loc:target}
             E=b'(nb'-y),\qquad L=(b')^6-y^4 .
\end{equation}
We have \([E]=\ee\). To see why \(L\) occurs, suppose
\(1+cx+dx^2\mid1+ax^6\) with \(ad\ne0\). The quadratic has
distinct roots \(\xi_1,\xi_2\), and
\[
 d^{-6}=(\xi_1\xi_2)^6=a^{-2}
 \quad\Longrightarrow\quad
 \big((a/d)x^4\big)^6=(ax^6)^4 .
\]
Here \((a/d)x^4\) is the leading term of the quotient.
Our estimates for \(E^kL^j\) require no such factorization.

For \(X\in\{n,v,b'\}\) introduce commuting indeterminates \(X_j\)
of differential order \(j\), with
\[
 X_0=X,\qquad X_1=\dfr X,\qquad [X_j]=\D^j[X]/j!
       \quad(0\le j\le2).
\]
On polynomials of differential order at most one, extend
\(\dfr X_j=(j+1)X_{j+1}\) by the product rule.

For \(f\) homogeneous of differential order at most two, put
\[
 \operatorname{wt}_u(n_j,v_j,b'_j)=(1,u,2),\qquad
 g_f=\max_{M\text{ a monomial of }f}\operatorname{wt}_u M .
\]

For the second weight eliminate \(v\) using \eqref{loc:ident},
\begin{equation}\label{loc:replace}
  v=\frac{n^2+y}{1+n}-b',\qquad
  \dfr v=\frac{(2n+n^2-y)\dfr n+(1+n)\dfr y}{(1+n)^2}-\dfr b' .
\end{equation}
Similarly, put
\[
 v_2=[z^2]\left(\frac{n(z)^2+y(z)}{1+n(z)}-b'(z)\right),\qquad
 X(z)=X+X_1 z+X_2 z^2 .
\]
After substitution multiply by
\[
 (1+n)^{d_f},\qquad
 d_f=\max_{M\text{ a monomial of }f}
     \bigl(\deg_v M+2\deg_{v_1}M+3\deg_{v_2}M\bigr).
\]
Write \(\widehat f\) for the resulting polynomial, with like terms
collected. Put
\[
 \operatorname{wt}_r(n_j,y_j,b'_j)=(\alpha,y_0,b),\qquad
 H_f=\min_{M\text{ a monomial of }\widehat f}\operatorname{wt}_r M .
\]
Since \(\alpha>0\), further powers of \(1+n\) preserve \(H_f\).
By \eqref{loc:sufficient} and \(\nu_r(N)>0\),
\[
 [f]\preceq g_f,\qquad
 \nu_r([f])=\nu_r\big((1+N)^{d_f}[f]\big)
          =\nu_r([\widehat f])\ge rmH_f .
\]
It follows from \eqref{loc:bound} that
\begin{equation}\label{loc:initial}
          \nu_0([f])\ge rm\,\frac{G}{G+r}(H_f-g_f).
\end{equation}

\subsection{Integrating the forms}
In this subsection we deduce an estimate for \([E^kL^j]\) from
\eqref{loc:initial} and a relation among first differentials.
The systems in Section~\ref{loc:certificate} require at most
two iterations of the following construction.

For a finite family \(\mathcal F\) of scalars and one-forms,
let \(I_0\subset\Rcal\) be the ideal generated by its scalars
and \(M_{-1}\subset\Omega\) the submodule generated by its
one-forms. Define
\begin{equation}\label{loc:recur}
 M_i=M_{i-1}+I_i\Omega+\Rcal\,\dfr I_i,\qquad
 I_{i+1}=\{f\in\Rcal:f\Omega\subseteq M_i\}
                     \qquad (i\ge0).
\end{equation}
Since \(I_i\Omega\subseteq M_i\), we have \(I_i\subseteq I_{i+1}\).
It suffices to differentiate generators of \(I_i\), since
\[
 \dfr\Big(\sum_h a_hp_h\Big)\equiv\sum_h a_h\,\dfr p_h
   \pmod{I_i\Omega}\qquad(a_h\in\Rcal,\ p_h\in I_i).
\]

\begin{lemma}\label{loc:integrate}
Let \(\Delta=\min_{f\in\mathcal F}(H_f-g_f)>0\).
If \(\dfr(E^kL^j)\in M_i\) for integers \(i,k,j\ge0,\ k+j>0\), then
\[
           \nu_0([E^kL^j])\ge rm\,\frac{G\Delta}{(G+r)2^i}.
\]
\end{lemma}
\begin{proof}
Put \(\lambda_i=2^{-i}rmG\Delta/(G+r)\). We prove by induction that
\[
 \omega\in M_i\quad\Longrightarrow\quad\nu_0([\omega])\ge\lambda_i .
\]
For \(i=0\) use \eqref{loc:initial}, \eqref{loc:laws} and
\(\nu_0([f])\ge0\) for \(f\in\Rcal\).

Suppose the assertion holds for \(M_i\). For \(f\in I_{i+1}\)
put \(c=f(0)\). Then \(f\,\dfr f\in M_i\), and
\[
 \nu_0([f]^2-c^2)=\nu_0\big(\D([f]^2)\big)
                 =\nu_0\big(2[f\,\dfr f]\big)\ge\lambda_i.
\]
The first equality follows from \eqref{loc:laws} since \(N,U,B\)
are supported away from exponent zero.

If \(c=0\), the power identity gives \(\nu_0([f])\ge\lambda_i/2\).
If \(c\ne0\), put \(F=[f]-c\) and use
\[
 F=\frac{[f]^2-c^2}{2c}\sum_{a=0}^h\left(-\frac F{2c}\right)^a
          +F\left(-\frac F{2c}\right)^{h+1}.
\]
For some fixed \(\gamma>0\), the support of \(F\) lies in
\(T^\gamma\le q_n\le T^{L_F}\). Fix \(h\) with \((h+2)\gamma>L_F\).
The last term is supported on \(q_n\ge T^{(h+2)\gamma}\) and
the finite sum has nonnegative order. Thus \(b_F(y)\ge\lambda_i\)
for all \(y\).

In either case \(\nu_0([\dfr f])\ge\lambda_i/2=\lambda_{i+1}\).
Since \(I_{i+1}\Omega\subseteq M_i\), this proves the assertion
for \(M_{i+1}\). Finally \(E^kL^j\) has zero constant term, so
\eqref{loc:laws} gives
\[
 \nu_0([E^kL^j])=\nu_0([\dfr(E^kL^j)])\ge\lambda_i .
\]
\end{proof}

\subsection{Second derivatives}
For systems 9--11 and 16 in Section~\ref{loc:certificate}
we use a relation of differential order two. It gives a bound
for \(\nu_0(\ee)\) through the polynomial \(E(\dfr E)^2\).

For a finite family \(\mathcal F\) of homogeneous differential
polynomials of orders at most two, let \(M^{(2)}\) be the
\(\Rcal\)-module generated by
\[
       m'\dfr^a f,\quad f\in\mathcal F,\quad
       \operatorname{ord}(m')+a+\operatorname{ord}(f)=2 .
\]
Here \(a\ge0\) and \(m'\) ranges over monomials in the first and
second derivatives, including \(1\). The ambient free module has
rank nine, with basis
\[
 n_1^2,\ n_1v_1,\ n_1b'_1,\ v_1^2,\ v_1b'_1,\ (b'_1)^2,\quad
 n_2,\ v_2,\ b'_2.
\]

\begin{lemma}\label{loc:second}
Suppose \(\Delta=\min_{f\in\mathcal F}(H_f-g_f)>0\) and
\(E(\dfr E)^2\in M^{(2)}\). Then
\[
                  \nu_0(\ee)\ge rm\,\frac{G\Delta}{3(G+r)}.
\]
\end{lemma}
\begin{proof}
Put \(\lambda=rmG\Delta/(G+r)\). By \eqref{loc:initial}
and \eqref{loc:laws},
\[
 \nu_0([m'\dfr^a f])\ge\nu_0([f])\ge\lambda
 \quad\Longrightarrow\quad
 \nu_0\big(\ee(\D\ee)^2\big)\ge\lambda .
\]
We may assume \(\nu_0(\ee)<\infty\). Since \(\ee^2\) is supported
away from exponent zero, the power and derivative identities
in \eqref{loc:laws} give
\[
 4\nu_0(\ee)=\nu_0((\D(\ee^2))^2)
       =\nu_0(4\ee^2(\D\ee)^2)\ge\nu_0(\ee)+\lambda .
\]
\end{proof}

\section{A common height for products}\label{loc:local}
In this section we refine the estimates of Section~\ref{loc:forms}
by evaluating several Dirichlet polynomials near the same height.
The resulting order is additive on products. We shall also
control the logarithmic derivatives of the factors of \(NB^2\).

\subsection{A multiplicative order}
In this subsection we construct an order \(v_s\) which agrees
with \(\nu_s/(sm)\) on a prescribed polynomial and its Euler
derivative. The first application uses the decomposition
of Section~\ref{loc:long}.

For \(s=\sigma r\), \(0<\sigma<1\), put
\begin{equation}\label{loc:localC}
             C=W+\ell/\sigma,\qquad P_*=NB^2 .
\end{equation}
Since \(\ee=P_*-YB\), for \(C<y_0+b\) we obtain from
\eqref{loc:longbound}, \eqref{loc:moving} and concavity
\begin{equation}\label{loc:peak}
 \nu_s(\ee)\le smC<sm(y_0+b)\le \nu_s(YB),\qquad
                  \nu_s(P_*)=\nu_s(\ee).
\end{equation}

\begin{lemma}\label{loc:disc}
Let \(\mathcal A\) be the countable \(\mathbb Q\)-algebra
generated by the Dirichlet polynomials \(N,U,Y,B\) and all
their Euler derivatives. Let \(s>0\) and suppose
\(P_*\in\mathcal A\) is supported on \(q_n\ge T^{1/8}\),
with \(\nu_s(P_*)<\infty\). After passage to a subsequence
there is a function \(v_s\colon\mathcal A\to[0,\infty]\)
satisfying
\begin{align*}
 v_s(F)&\ge\nu_s(F)/(sm),&
 v_s(P_*)&=v_s(\D P_*)=\nu_s(P_*)/(sm),\\
 v_s(FH)&=v_s(F)+v_s(H),&
 v_s(F+H)&\ge\min\{v_s(F),v_s(H)\},\\
 v_s(\D F)&\ge v_s(F),&
 v_s(c)&=0\quad(c\in\mathbb Q^\times).
\end{align*}
\end{lemma}

\begin{proof}
Choose heights \(\tau_T\) in the intervals of
Section~\ref{loc:norm} such that
\[
 \left|\sum_n P_*(n)q_n^{-s-\ii\tau_T}\right|
                =T^{-\nu_s(P_*)+o(1)} .
\]
Enumerate the polynomials and the prescribed shifts, including
\(s\). At step \(j\) choose an integer \(C_j\) such that for
\(F=P_*\) and all sufficiently large \(T\) on the subsequence,
\[
   |B_{C_j}(s,T)-\nu_s(P_*)|<1/j .
\]
Take \(\tau_T\) attaining the supremum defining \(B_{C_j}\).
For the first \(j\) polynomials and shifts, fix the enlarged
height constant \(C_j+2\), then take \(T\) large enough that
\[
 B_{C_j+2}(s',T)\ge
 \begin{cases}
  \nu_{s'}(F)-1/j,&\nu_{s'}(F)<\infty,\\
  j,&\nu_{s'}(F)=\infty .
 \end{cases}
\]
The same holds with any larger fixed increment in place of two.
Along this diagonal subsequence, for each fixed \(F,s'\),
\[
 \sup_{|\tau-\tau_T|\le1}
 \left|\sum_n F(n)q_n^{-s'-\ii\tau}\right|
                  \le T^{-\nu_{s'}(F)+o(1)}
\]
when \(\nu_{s'}(F)<\infty\).

Write
\[
 F_T(z)=\sum_n F(n)q_n^{-s-\ii\tau_T-z},\qquad
 M_T(F,d)=\max_{|z|\le d}\log_T|F_T(z)|.
\]
Let \(d\) tend to zero through a fixed sequence in
\((0,\min(s/2,1/2))\). Include the shifts \(s\pm d\) and the
corresponding annular estimates in the preceding diagonal choice.
Fourier inversion on the annuli gives
\[
 M_T(F,d)\le-\nu_s(F)+dL_F+o(1)
 \qquad\bigl(q_n\le T^{L_F}\text{ on }\operatorname{supp}F\bigr).
\]
Indeed, on each annulus meeting the support the multiplier
\(T^{-dL_F}q_n^{-\Re z}\) and its scaled derivatives are
uniformly bounded. For \(\nu_s(F)=\infty\) this argument gives
\(M_T(F,d)\to-\infty\).

Pass to a common subsequence on which all the inner limits
below exist, and define
\[
            v_s(F)=-\frac1{sm}\lim_{d\downarrow0}
                         \lim_{T\to\infty} M_T(F,d).
\]
The outer limit exists by monotonicity in \(d\). This gives
\(v_s(F)\ge\nu_s(F)/(sm)\), with equality for \(P_*\) by the
choice of \(\tau_T\). The assertion for sums follows by the
triangle inequality. For \(0<d'<d\), Cauchy's estimate and
\(F_T'=-(\log T)(\D F)_T\) give
\[
 M_T(\D F,d')\le M_T(F,d)-\log_T\big((d-d')\log T\big),
 \qquad v_s(\D F)\ge v_s(F).
\]

Let \(v_s(F),v_s(H)<\infty\). For fixed \(d\) both limiting
maxima are finite. Thus \(F_T,H_T\) are eventually nonzero as
functions, and their logarithmic singularities are integrable.
Put
\[
  L_T(F,d)=\frac1{2\pi}\int_0^{2\pi}
            \log_T|F_T(de^{\ii t})|\,dt .
\]
Apply the Poisson inequality for the subharmonic function
\(\log_T|F_T|\) at a maximum on \(|z|\le d'<d\). We obtain
\[
 0\le M_T(F,d)-L_T(F,d)
 \le\frac{d+d'}{d-d'}\big(M_T(F,d)-M_T(F,d')\big).
\]
Indeed the Poisson kernel is at least \((d-d')/(d+d')\), and
\(M_T(F,d)-\log_T|F_T|\) is nonnegative on the circle.
Taking \(0<d'\le d/2\) from the same sequence gives
\[
  \lim_{d\downarrow0}\limsup_{T\to\infty}
   \big(M_T(J,d)-L_T(J,d)\big)=0 \qquad(J=F,H).
\]
Hence the inequalities
\[
 L_T(F,d)+L_T(H,d)\le M_T(FH,d)\le M_T(F,d)+M_T(H,d)
\]
give \(v_s(FH)=v_s(F)+v_s(H)\). The upper bound alone suffices
if either order is infinite.

Finally \(v_s(\D P_*)>v_s(P_*)\) would give, for some fixed
\(d,\eta>0\),
\[
 \max_{|z|\le d}|(\D P_*)_T(z)|\le T^{-\nu_s(P_*)-\eta}.
\]
Integration of \((P_*)_T'=-(\log T)(\D P_*)_T\) gives
\[
 |(P_*)_T(d)-(P_*)_T(0)|\le d(\log T)T^{-\nu_s(P_*)-\eta}.
\]
But \(q_n\ge T^{1/8}\) gives \(\nu_{s+d}(P_*)\ge\nu_s(P_*)+d/8\).
The choice of \(\tau_T\) therefore implies
\[
 T^{-\nu_s(P_*)+o(1)}=|(P_*)_T(d)|
               \le T^{-\nu_s(P_*)-d/8+o(1)},
\]
a contradiction.
\end{proof}

\subsection{Logarithmic derivatives}
In this subsection we use Lemma~\ref{loc:disc} to apply
the estimates of Section~\ref{loc:forms} to Laurent polynomials
in \(N,Y,B\) with coefficients in their normalized derivatives.

Suppose \(P_*=NB^2\) and \(C<y_0+b\). With \(v=v_s\) we have
\[
 x=v(N),\quad z=v(B),\qquad
 x\ge\alpha,\quad z\ge b,\quad x+2z\le C,\quad v(Y)\ge y_0.
\]
These bounds follow from \eqref{loc:peak}, concavity and
\eqref{loc:sufficient}. Since \(N,B\) have finite order we may
invert them, or equivalently clear their powers in each identity.
In particular
\begin{equation}\label{loc:logder}
          v\left(\frac{\D N}N+2\frac{\D B}B\right)
       =v(\D P_*)-v(P_*)=0 .
\end{equation}
For \(X=N,Y,B\) put \(X_i=\D^iX/i!\) and write formally
\(\xi_{X,i}=X_i/X\). If \(v(X)<\infty\), then
\(v(\xi_{X,i})\ge0\).

For any choice of \(P_*\) in Lemma~\ref{loc:disc} and each
polynomial \(f\) in Section~\ref{loc:forms}, concavity and
\eqref{loc:initial} give
\begin{equation}\label{loc:height}
 v([\widehat f])=v([f])\ge
 H_f+\lambda(H_f-g_f)_+,\qquad
 \lambda=\frac{G(1-\sigma)}{(G+r)\sigma}.
\end{equation}
Indeed \([\widehat f]=(1+N)^{d_f}[f]\), \(v(1+N)=0\), and
\[
  \nu_s([f])\ge(1-\sigma)\nu_0([f])+\sigma\nu_r([f]).
\]
The positive part comes from \(\nu_0([f])\ge0\). The bound also
holds for \(v(\D^d[\widehat f])\), \(d\ge0\).

Let \(K\in\{1,2\}\) and \(D'\) be a closed subinterval of
\([0,1]\). For \(C\ge\alpha+2b\) consider the polygon
\[
 \mathcal P(D')=\{(x,z): x\in\alpha+(C-\alpha-2b)D',\
                              b\le z\le(C-x)/2\}.
\]
For \(i,k\in\mathbb Z,\ j\in\mathbb Z_{\ge0}\), put
\[
     \omega(i,j,k)=\min_{\mathcal P(D')}(ix+jy_0+kz).
\]
As \(D'\) ranges over a subdivision of \([0,1]\), these polygons
cover the region \(x\ge\alpha,\ z\ge b,\ x+2z\le C\).

\begin{lemma}\label{loc:localtest}
Assume \(C<y_0+b\) and \((x,z)\in\mathcal P(D')\).
Suppose we have an identity over \(\mathbb Q\) of the form
\begin{equation}\label{loc:laurent}
 \left(\xi_{N,1}+2\xi_{B,1}\right)^K
 =\sum c\,N^iY^jB^k\,\xi^{\mathbf a}\D^d[\widehat f]
      +\sum c'\,N^{i'}Y^{j'}B^{k'}\,\xi^{\mathbf a'} .
\end{equation}
Here \(N\) and \(B\) may occur with negative powers, while
\(Y\) and the normalized derivatives \(\xi_{X,i}\) have only
nonnegative powers. If the terms in the two sums satisfy,
respectively,
\begin{equation}\label{loc:logtest}
 \omega(i,j,k)+H_f+\lambda(H_f-g_f)_+>0,\qquad
                  \omega(i',j',k')>0 ,
\end{equation}
then \eqref{loc:peak} is impossible.
\end{lemma}
\begin{proof}
If \(v(Y)<\infty\), then \eqref{loc:height} and \eqref{loc:logtest}
give positive order on the right of \eqref{loc:laurent},
contrary to \eqref{loc:logder}.

If \(v(Y)=\infty\), Lemma~\ref{loc:disc} gives
\[
  Y_i\in\mathfrak p=\{F\in\mathcal A:v(F)=\infty\}\quad(i\ge0),
  \qquad \mathfrak p\ \text{prime},\qquad N,B\notin\mathfrak p .
\]
Expand the derivatives in \eqref{loc:laurent} using
\(Y_i=Y\xi_{Y,i}\) for \(i\ge1\). In the quotient localized at
\(N,B\), setting \(Y=\xi_{Y,i}=0\) preserves the image of
each \(\D^d[\widehat f]\). The same inequalities apply.
\end{proof}

\subsection{Three forms and the induced derivation}\label{loc:logthree}
In this subsection we use the derivation induced by \(\D\)
on the residue field of \(v_s\). We apply it first to three
forms from system 3 of Section~\ref{loc:certificate}, and then
replace one of them by a form from system 1 or 2.

Within each system we number the entries from zero.
For entry \(i\) of system \(a\) write \(H_{a,i}=H_f\),
\(g_{a,i}=g_f\), and put
\[
 \Lambda=\frac{G(1-\sigma)}{(G+r)\sigma},\qquad
 L_{a,i}=H_{a,i}+\Lambda(H_{a,i}-g_{a,i})_+.
\]
By \eqref{loc:height}, \(v_s([\widehat f_{a,i}])\ge L_{a,i}\)
for every choice of \(P_*\) in Lemma~\ref{loc:disc}. We omit
the first subscript when working in a single system. In the next
lemma the omitted subscript is \(3\).

\begin{lemma}\label{lem:three}
The following inequalities cannot hold simultaneously.
\begin{equation}\label{loc:testthree}
 \begin{gathered}
 3C<5y_0,\qquad L_4>C,\qquad L_2>2C,\\
 2L_3>5C\quad\text{or}\quad7L_{1,13}>9C\quad\text{or}\quad7L_{2,1}>8C .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{loc:sufficient} and \eqref{loc:moving} we may apply
Lemma~\ref{loc:disc} with \(P_*=\ee=B(NB-Y)\). Thus
\[
 v(\ee)=v(\D\ee)\le C,\qquad
 x=v(N),\quad y=v(Y),\quad z=v(B)<\infty .
\]
Pass to the fraction field of the quotient by the prime ideal
of elements of infinite order. For \(b'\ne0\),
\[
  \D(a'/b')=\frac{b'\D a'-a'\D b'}{(b')^2},
  \qquad v(\D(a'/b'))\ge v(a'/b').
\]
Thus \(\D\) preserves the valuation ring and its maximal ideal.
Write \(h\mapsto\overline h\) for reduction. The residue field
has characteristic zero since \(v(\mathbb Q^\times)=\{0\}\).

We have \([f_4]=-J\) by \eqref{loc:ident}, and
\[
 (1+N)[f_4]=-N(1+N)B^2-N^2Y+2(1+N)BY-Y^2 .
\]
By \eqref{loc:height}, \(v([f_4])>C\).

\emph{The case \(y\le x+z\).} We have
\[
 y+z\le v(\ee)\le C<5y/3,\qquad x\ge y-z>z/2.
\]
The terms in \(N^2Y\) and \(Y^2\) have order \(>y+z\).
The terms in \(NB^2\) and \(BY\) must therefore cancel
after reduction, giving
\[
 y=x+z,\qquad \overline{Y/(NB)}=1/2 .
\]
Write \(n'=\overline{\D N/N},\ h'=\overline{\D B/B}\) and
\(d'=\overline{\D Y/Y}\). Differentiation gives
\(d'=n'+h'\) and \(\overline{\D\ee/\ee}=n'+2h'\ne0\).
For \(0<z<2x\) and \(y=x+z\), the terms of least weight in the
numerators from \eqref{loc:replace} are
\[
\begin{array}{c|cccc}
 (\text{system},i)&(3,2)&(3,3)&(1,13)&(2,1)\\
 \text{monomial}&YB^3&YB^4&B^3&YB\\
 \text{coefficient}&6d'-6h'&-18d'&3h'&6d'-9h'
\end{array}
\]
The respective minima on the two rays are
\[
 \begin{array}{c|rrrr}
   (x,y,z)&(3,2)&(3,3)&(1,13)&(2,1)\\ \hline
   (1,1,0)&1&1&0&1\\
   (1,3,2)&9&11&6&5
 \end{array}
\]
Only the indicated monomials attain both minima. Since
\(x+2z\le C\), their weights are at most
\(2C,5C/2,9C/7,8C/7\), respectively. The first coefficient
must vanish, giving
\(n'=0\). Each alternative in \eqref{loc:testthree} then
forces \(h'=0\), a contradiction.

\emph{The case \(y>x+z\).} Now \(NB^2\) is the term of least
order in \(\ee\), so \(x+2z\le C\) and \eqref{loc:logder}
holds. Only the first two terms in the identity for
\((1+N)[f_4]\) can have order at most \(x+2z\). Thus
\[
 v(Y)=2z-x,\qquad z>2x,\qquad \overline{NY/B^2}=-1 .
\]
With \(n',h'\) as above, differentiation of the last identity
and \eqref{loc:logder} give
\begin{equation}\label{loc:resder}
 \overline{\D Y/Y}=2h'-n',\qquad n'+2h'\ne0 .
\end{equation}

Suppose first that \(2L_3>5C\). The following table lists
the possible terms of least weight in the numerators
\(\widehat f_2,\widehat f_3\) from \eqref{loc:replace}.
The last column gives the residue of each group of terms
after division by the indicated monomial.
\[
\begin{array}{cccc}
 \toprule
 i&\text{weight}&\text{monomial}&\text{coefficient}\\
 \midrule
 2&2x+4z&N^2B^4&-20n'+6h'\\
 2&5z-x&B^5/N&-72n'+24h'\\
 3&6x+4z&N^6B^4&-18n'\\
 3&6z-x&B^6/N&864n'-324h'\\
 \bottomrule
\end{array}
\]
To obtain these coefficients write \(\D X=X\xi_{X,1}\) and group
the terms \(cN^aY^dB^j\xi_{X,1}\) by
\((l,k)=(a-d,2d+j)\). Each such term has weight \(lx+kz\) and
\[
 \overline{\frac{cN^aY^dB^j\xi_{X,1}}{N^lB^k}}
       =c(-1)^d\overline{\xi_{X,1}} .
\]
For instance, the contribution at \((l,k)=(2,4)\) in
\(\widehat f_2\), with \(d'=2h'-n'\), is
\[
 -(21n'+d'-10h')+(n'-4h')+d'=-20n'+6h'.
\]
Before grouping by \((l,k)\), the two expansions have \(120\)
and \(143\) terms, respectively, indexed by the three exponents
and the differentiated variable.

Put \(w=z/x\) and
\[
 m_2(w)=\min(2+4w,5w-1),\qquad
 m_3(w)=\min(6+4w,6w-1),\qquad (a_2,a_3)=(3,7/2).
\]
Each pair \((l,k)\) in \(\widehat f_i\) satisfies \(k\ge4\)
and \(l+kw\ge m_i(w)\) at \(w=2,a_i\). At \(a_i\) equality
holds only for the two displayed pairs. Linearity on
\([2,a_i]\) and the slope bound for \(w\ge a_i\) prove the
claim.

For \(i=2\) the smaller weight is at most \(2(x+2z)\).
For \(i=3\) the average of the two weights is \(5(x+2z)/2\).
Thus \eqref{loc:testthree} forces the terms of least weight
to cancel in each numerator. For \(w\ne3,7/2\) the coefficient
matrices in \((n',h')\) have determinants
\[
 \begin{array}{c|ccc}
    w&(2,3)&(3,7/2)&(7/2,\infty)\\ \hline
    \det&2592&1296&108
 \end{array}
\]
in contradiction to \eqref{loc:resder}.

At \(z=3x\), the equation for \(f_3\) gives \(h'=8n'/3\),
with \(n'\ne0\). The equation for \(f_2\) becomes
\[
 (-20n'+6h')+(-72n'+24h')\overline{B/N^3}=0,
 \qquad \overline{B/N^3}=-1/2.
\]
Differentiation gives \(h'=3n'\), a contradiction.

At \(2z=7x\), the equation for \(f_2\) gives \(h'=10n'/3\).
The equation for \(f_3\) becomes
\[
 864n'-324h'-18n'\overline{N^7/B^2}=0,\qquad
 \overline{N^7/B^2}=-12 .
\]
Differentiation gives \(7n'=2h'\), again contradicting
\eqref{loc:resder}.

For the other two alternatives in \eqref{loc:testthree}, replace
\(f_3\) by \(f_{1,13}\) or \(f_{2,1}\).
In the table \((i,j,a,c)\) denotes a contribution
\(N^iB^j(an'+ch')\) at the least weight. We include all three terms
when \(z=3x\).
\[
\begin{array}{c|ccc}
 &z<3x&\text{additional term at } z=3x&z>3x\\
\midrule
 (1,13)&(0,3,36,-6)&(3,2,8,3)&(6,1,3,0)\\
 (2,1)&(-1,3,6,-3)&(2,2,3,0)&(5,1,2,0)
\end{array}
\]
The same substitution, with the comparisons at \(z/x=2,3\)
and the slopes at infinity, gives respective minima at most
\(9(x+2z)/7\) and \(8(x+2z)/7\).
If \(z<3x\), then \(f_2\) gives \(h'=3n'\), incompatible
with either equation from the first column. If \(z>3x\),
then \(h'=10n'/3\) and \(n'=0\).

At \(z=3x\) put \(a=\overline{B/N^3}\ne0\).
The equation for \(f_2\) and the respective alternatives after
division by the monomial in the last column are
\[
 \begin{gathered}
  (-20-72a)n'+(6+24a)h'=0,\\
  \begin{array}{rl}
   (1,13)\quad &(3+8a+36a^2)n'+(3a-6a^2)h'=0,\\
   (2,1)\quad &(2+3a+6a^2)n'-3a^2h'=0 .
  \end{array}
 \end{gathered}
\]
The respective determinants at \(a=0\) are \(-18,-12\).
Since \(n'+2h'\ne0\), \(a\) is algebraic over \(\mathbb Q\).
By separability \(\D a=0\), whence \(h'=3n'\) and
\(-2n'=0\), a contradiction.
\end{proof}

\subsection{The two degree-twelve inequalities}\label{loc:twelve}
In this subsection we bound the minimizing length \(mt\) using
the two forms of degree twelve in \eqref{loc:threeordinary}
of Section~\ref{loc:norm}. Since \(V=N^2-U-B\), both forms
belong to the algebra of Lemma~\ref{loc:disc}, which we apply
with \(P_*=N\).

\begin{lemma}\label{lem:twelve}
Let \(0<s=\sigma r<r\),
\(H=\min\{22\alpha,11\alpha+2y_0\}\) and
\(X=t+(\alpha-t)/\sigma\). Then
\begin{equation}\label{loc:twelfth}
 5X<y_0\quad\Longrightarrow\quad H+\Lambda(H-12)\le22X .
\end{equation}
\end{lemma}

\begin{proof}
Assume \(5X<y_0\) and put \(x=\nu_s(N)/(sm)\).
By concavity, \(x\ge\alpha\). The minimizing annulus of
\(P-P_0\) at \(r\) gives
\[
 \nu_s(P-P_0)\le m\bigl(r\alpha-(r-s)t\bigr)=smX .
\]
Since \(mX<1\) and \(P_0N=P-P_0\) through \(T^8\), we have
\(x\le X\).

For \(d=4,5\) each bidegree \((i,j)\) of \(\widehat F_d\) satisfies
\[
 i+5j\ge
 \begin{cases}
    22,&j=0,1,\\
    21,&j\ge2 .
 \end{cases}
 \qquad\Longrightarrow\qquad
 i\alpha+jy_0\ge H
\]
since \(5\alpha<y_0\). Hence
\[
 \nu_r(F_d)\ge rmH,\qquad
 \nu_s(\widehat F_d)=\nu_s(F_d)\ge sm(H+\Lambda(H-12))
\]
by \(F_d\preceq12\), \eqref{loc:bound} and concavity.

Suppose \(H+\Lambda(H-12)>22x\). Apply Lemma~\ref{loc:disc}
with \(P_*=N\), and put \(\omega=v_s\), \(y=\omega(Y)\ge y_0\).
Then
\[
 \omega(N)=\omega(N_1)=x,\qquad \omega(n)=0,\qquad n=N_1/N .
\]
If \(2y>11x\), including \(y=\infty\), the unique term of least
order in \(\widehat F_4\) is \(N^{18}N_1^4\), of order \(22x\),
a contradiction. Thus \(5x<y\le11x/2\).

As in Section~\ref{loc:logthree}, pass to the residue field.
The derivation \(\partial=n^{-1}\D\) preserves the valuation
ring and its maximal ideal. Write \(u,v\) for the residues of
the fractions in \eqref{loc:threeordinary} and put
\(e'=\overline{N^{11}/Y^2}\). Then
\[
 \partial u=2v+u-u^2,\qquad \partial e'=(11-2u)e' .
\]
Divide \(\widehat F_d\) by \(n^dN^{11}Y^2\), of order
\(11x+2y\le22x\). Each term of \(E_d\) has larger order since
\(17x+y>11x+2y\) and \(y>5x\). Reduction gives
\(e'+Q_4=24e'+Q_5=0\). Eliminating \(v\) yields
\[
 \begin{gathered}
 A+Be'=0,\qquad 243\partial u=U-2e',\\
 A=870183-263898u+495u^2-192u^3,\quad B=1632-16u,\quad
 U=-2754+1431u-267u^2 .
 \end{gathered}
\]
Here \(A,B,U\) denote polynomials in \(u\).
Since \(A(102)=-224649369\), we have \(B\ne0\).
Differentiating \(e'=-A/B\) gives
\[
  (A'B-AB')(UB+2A)-243(11-2u)AB^2=0 .
\]
The constant coefficient is \(-5047301262733920\). Thus
\(u,e'\) are algebraic and \(\partial u=\partial e'=0\).
If \(e'=0\), then \(A=U=0\). This is impossible since
\(\operatorname{disc}(U)=-893511<0\) and division of \(A\)
by \(U\) modulo \(5\) leaves the remainder \(3u\).
Otherwise \(u=11/2\), whereas \((UB+2A)(11/2)=-11534157/2\).
\end{proof}

\subsection{A scalar and three differentials from system 19}
\label{loc:sys19}
In this subsection we determine the possible orders of \(N,Y,B\)
from a scalar equation in system 19 and use three first differentials to
exclude them. We use the residue derivation of
Section~\ref{loc:logthree}.

Write \(F_i=[\widehat f_{19,i}]\) and \(L_i=L_{19,i}\), so
that \(v(F_i)\ge L_i\) by \eqref{loc:height}. The expansions
and endpoint calculations are verified in \texttt{local\_lemmas.py}.

\begin{lemma}\label{lem:sys19}
The following conditions are incompatible.
\begin{equation}\label{loc:test19}
 \begin{gathered}
 C<y_0+b,\qquad C<\max\{9\alpha,3y_0/2\},\\
 L_{14}>4C-\alpha,\qquad
 \min(L_2,L_3,L_4)>94C/25 .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
At the common height for \(NB^2\), let
\[
 x=v(N),\quad y=v(Y),\quad z=v(B),\qquad
 n'=\overline{\D N/N},\quad
 d'=\overline{\D B/B}.
\]
By \eqref{loc:logder} and \eqref{loc:test19},
\[
 n'+2d'\ne0,\qquad y>x+z,\qquad x+2z\le C,\qquad
 z<4x\ \text{or}\ 3y>2x+4z .
\]
In particular \(z<4x\) or \(y>2x+z\). Among the terms of
\(F_{14}\) free of \(Y\), the unique one of least weight is
\(-N^3B^8\), of weight \(3x+8z\le4C-\alpha\). It follows that
\(y<\infty\). Put \(h'=\overline{\D Y/Y}\).

Write \(q=z/x,\ p=y/x\), so that the weight of a triple
\((i,j,k)\) is \(x(i+jp+kq)\). The terms of least weight in
\(F_{14}\) must cancel. We use the following notation for
the monomials that can occur at this weight.
\[
 \begin{array}{c|cccccc}
       &A&D&H&I&J&K\\\hline
 (i,j,k)&(0,3,4)&(1,4,2)&(2,2,5)&(3,0,8)&(3,5,0)&(7,3,2)\\
 \text{coefficient}&1&-3&-4&-1&-2&1
 \end{array}
\]
In the region \(q>0,\ p>1+q\) with \(q<4\) or \(p>2+q\),
the minimum is attained at least twice precisely as follows.
\[
 \begin{array}{ccc}
 \toprule
 q&p&\text{least terms}\\
 \midrule
 (0,3)&1+4q/3&A,I\\
 (2,3)&2q-1&A,D\\
 (3,4)&2q-2&D,J\\
 (3,11/3)&(1+3q)/2&D,H,I\\
 (11/3,4)&6&D,K\\
 (11/3,\infty)&2q-4/3&I,K\\
 3&5&A,D,H,I\\
 11/3&6&D,H,I,K\\
 \bottomrule
 \end{array}
\]
Indeed the expansion of \(F_{14}\) has fifteen coordinatewise
minimal triples. For any two of them, say \(v_1,v_2\), the
conditions on \(w=(1,p,q)\) are
\[
 v_1\cdot w=v_2\cdot w\le v_i\cdot w\quad(1\le i\le15),
 \qquad q>0,\quad p>1+q,\quad q<4\ \text{or}\ p>2+q .
\]
On the line of equality each alternative leaves only linear
inequalities in one variable.

For the differentials write
\[
 a=\overline{Y^2/(NB^3)},\qquad
 w'=\overline{N^5Y/B^3}
\]
whenever the corresponding quotient has order zero.
For the first six cases, in the order above, the equations
in the residue field are
\[
\begin{array}{ccc}
\toprule
 &\text{entries used}&\text{equations}\\
\midrule
1&2,3&-6d'=12(h'-d')=0\\
2&2,4&-1008h'+1626d'=60d'=0\\
3&2,3&1425n'-532h'=309n'-112h'=0\\
4&2,4&a(-1008h'+1626d')-6d'=(60a+30)d'=0\\
5&2,3&739n'+30d'=151n'+6d'=0\\
6&2,3&-49n'=-25n'+12d'=0\\
\bottomrule
\end{array}
\]
To see this, expand as in \eqref{loc:replace} and write each
differential as its variable times its logarithmic derivative.
The least weights, divided by \(x\), are
\[
 (2+8q,p+7q),\quad
 1+2p+5q,\quad 2+5p,\quad
 2+8q,\quad 6+3p+2q,\quad 7+p+5q ,
\]
respectively, with one value for both entries in cases 2--6.
At each endpoint compare these weights with the remaining
weights and with \(94(1+2q)/25\), using slopes at infinity.
This proves minimality and the upper bound throughout each
interval. Retain all terms attaining the minimum at both ends,
divide by a monomial of least weight and apply \eqref{loc:test19}.

In cases 1--3 the scalar equation and logarithmic differentiation
give, respectively,
\[
 \begin{array}{c|c|c}
    &\text{residue}&\text{relation}\\ \hline
  1&\overline{Y^3/(N^3B^4)}=1&3h'=3n'+4d'\\
  2&\overline{NY/B^2}=1/3&n'+h'=2d'\\
  3&\overline{N^2Y/B^2}=-3/2&2n'+h'=2d'
 \end{array}
\]
Together with the differential equations these give
\(n'=h'=d'=0\). In case 4 we have \((3a+1)(a+1)=0\), whence
\(d'=h'=0\) and then \(n'=0\) by differentiation of \(a\).
In cases 5 and 6 the equations give \(n'=d'=0\) directly.
Each conclusion contradicts \(n'+2d'\ne0\).

\emph{The point \(q=3,\ p=5\).} Put \(c'=\overline{Y^3/(N^3B^4)}\).
Then \(c'=(3a+1)(a+1)\), and the two equations of case 4
still hold. If \(d'\ne0\), they give \(a=-1/2\) and \(c'=-1/4\).
Differentiating these constants gives
\[
 2h'=n'+3d',\qquad 3h'=3n'+4d',\qquad h'=5d'/3 .
\]
The first equation of case 4 becomes \(21d'=0\). Thus \(d'=h'=0\).
In \(F_3\) the triples of least weight \(26x\) are
\((0,1,7),(1,2,5),(2,0,8)\). Only the second can contribute,
with coefficient \(-132n'\), so \(n'=0\).

\emph{The point \(q=11/3,\ p=6\).} Now \(aw'=(3a+1)(a+1)\).
The least weight in \(F_2,F_3,F_4\) is \(94x/3\). Dividing
by \(N^2B^8\) gives
\[
 \left[
 \begin{array}{rrrr}
 -1008h'+1626d'&-6d'&-739n'-30d'&-49n'\\
 -132n'-168h'+318d'&-6d'&-151n'-6d'&-25n'+12d'\\
 60d'&30d'&650n'+150d'&-595n'+189d'
 \end{array}\right]
 \begin{pmatrix}a\\1\\aw'\\w'\end{pmatrix}=0 .
\]
The determinant in \((n',h',d')\) is rational in \(a\) and
at \(a=-1,\ w'=0\) equals
\[
 \det\begin{pmatrix}
  0&1008&-1632\\
  132&168&-324\\
  0&0&-30
 \end{pmatrix}=3991680 .
\]
Since \(n'+2d'\ne0\), it follows that \(a,w'\) are algebraic
over \(\mathbb Q\). Differentiation gives
\[
 2h'=n'+3d',\quad 5n'+h'=3d'
 \quad\Longrightarrow\quad
 h'=6n',\quad d'=11n'/3,\quad n'\ne0.
\]
After division by \(n'\), the four signed maximal minors \((m_1,m_2,m_3,m_4)\) are
\[
 (-2369136,1360464,-48048,4379760).
\]
The signed minors span the kernel. But \(m_1m_4\ne m_2m_3\),
so the kernel cannot contain \((a,1,aw',w')^{\mathsf T}\).
\end{proof}

\subsection{Four forms of system 1}\label{loc:large}
In this subsection we apply Lemma~\ref{loc:disc} to \(\ee\)
from Section~\ref{loc:long}, allowing also \(C\ge y_0+b\).
We retain \(L_{a,i},C\) from Section~\ref{loc:logthree}
and write \(F_i=[\widehat f_{1,i}]\).

\begin{lemma}\label{lem:large}
The following inequalities are incompatible.
\begin{equation}\label{loc:testlarge}
 L_{1,4}>C,\qquad L_{1,1}>2C,\qquad
 23\min(L_{1,15},L_{1,16})>54C .
\end{equation}
In particular, with
\((M_4,M_1,M_{15},M_{16})=(1,2,54/23,54/23)\), the inequalities
\[
 \frac{G}{G+r}(H_{1,i}-g_{1,i})>M_i\ell_r
 \qquad(i=4,1,15,16)
\]
are incompatible.
\end{lemma}

\begin{proof}
For the last assertion, \(\sigma C=\sigma W+\ell_r\) gives
\[
 \lim_{\sigma\downarrow0}\sigma(L_{1,i}-M_iC)
 =\frac{G}{G+r}(H_{1,i}-g_{1,i})_+-M_i\ell_r>0 .
\]
Thus \eqref{loc:testlarge} holds for all sufficiently small
\(\sigma>0\).

To prove the first assertion take \(P_*=\ee\). By
\eqref{loc:longbound} and \eqref{loc:moving},
\[
 \varepsilon=v(\ee)=v(\D\ee)\le C,\qquad
 x=v(N)>0,\quad y=v(Y)>0,\quad z=v(B)>0 .
\]
Here \(z<\infty\). For each \(X=N,Y,B\) of finite order put
\(\xi_X=\D X/X\), and denote the corresponding residues by
\(n',h',d'\), respectively. As in Section~\ref{loc:logthree},
terms involving a variable of infinite order or any of its
derivatives vanish in the quotient.

By \eqref{loc:ident} and \eqref{loc:testlarge},
\begin{equation}\label{loc:largeJ}
 \begin{aligned}
 F_4&=-(1+N)^2J,\qquad J=YU+\ee,\qquad v(J)>\varepsilon,\\
 (1+N)J&=N^2Y+Y^2+(1+N)NB^2-2(1+N)YB .
 \end{aligned}
\end{equation}
In particular \(v(YU)=\varepsilon\), so \(y<\infty\).
In the expansions from \eqref{loc:replace}, collect the terms
as linear forms in \(\xi_N,\xi_Y,\xi_B\) and denote the
exponents of \(N,Y,B\) by \((i,j,k)\). The function
\texttt{large()} in \texttt{local\_lemmas.py} verifies the
support calculations and the final change of variables.

\emph{The range \(x+z<y\).}
Here \(\varepsilon=x+2z\) and \(n'+2d'\ne0\).
In \eqref{loc:largeJ} the orders of \(Y^2,YB\) exceed
\(\varepsilon\). Hence
\[
 x+y=2z,\qquad z>2x,\qquad \overline{NY/B^2}=-1,\qquad h'=2d'-n'.
\]
Substituting \(Y=-B^2/N\) in the terms of least weight gives
\((p,q)=(i-j,k+2j)\) as the exponents of \(N,B\). For
\(F_{15}\) and \(F_{16}\) the reduced coefficients are
\[
 \begin{array}{c|cc}
 &N^{-2}B^6&N^8B^3\\ \hline
 F_{15}&-24n'+24d'&2n'\\
 F_{16}&-204n'+114d'&-3n'
 \end{array}
\]
where both monomials contribute if their weights agree, and
otherwise only the one of smaller weight contributes.
Every remaining pair satisfies
\[
 p+2q\ge10,\qquad 3p+10q>54,\qquad q\ge3 .
\]
Comparison at \(z/x=2,10/3\) and the slope bound \(q\ge3\)
show that every such weight is strictly greater than the
smaller of the two displayed weights. Moreover
\[
 \min(-2x+6z,8x+3z)\le 54(x+2z)/23 .
\]
Thus \eqref{loc:testlarge} forces cancellation at this order.

If \(3z<10x\), the coefficients of \(N^{-2}B^6\) give
\[
 \begin{pmatrix}-24&24\\-204&114\end{pmatrix}
   \binom{n'}{d'}=0,\qquad -24\cdot114+24\cdot204=2160\ne0 .
\]
Hence \(n'=d'=0\), a contradiction.

Suppose \(3z\ge10x\), so \(z>3x\). In \(F_1\) the pair
\((2,4)\) gives \(3d'-10n'=0\) at order \(2\varepsilon\),
since all other pairs satisfy \(q\ge4,\ p+3q\ge14\).
The remaining equation is
\[
 \begin{cases}
  2n'=0 & (3z>10x,\ \text{from } F_{15}),\\
  -480n'+300d'=0 & (3z=10x,\ \text{from } 3F_{15}+2F_{16}).
 \end{cases}
\]
In either case \(n'=d'=0\), contrary to \(n'+2d'\ne0\).

\emph{The range \(z<y\le x+z\).}
Here \(y+z\le\varepsilon\). If \(2x<z\), the unique term
of least order in \eqref{loc:largeJ} is \(N^2Y\), of order
\(2x+y<y+z\), which is impossible.

If \(2x>z\), cancellation requires
\[
 y=x+z,\quad \overline{Y/(NB)}=1/2,\quad h'=n'+d',\quad
 \varepsilon=x+2z,\quad n'+2d'\ne0 .
\]
In the terms of least weight substitute \(Y=NB/2\) and put
\((p,q)=(i+j,j+k)\). For \(F_1\) the pair \((1,4)\) gives
\(3n'/2=0\) at order \(x+4z<2\varepsilon\), since all other
pairs satisfy \(p\ge1,\ p+2q\ge9\).
For \(F_{15},F_{16}\) we obtain
\[
 \begin{array}{c|cc}
 &NB^5&N^2B^4\\ \hline
 F_{15}&-n'-d'&-15n'+9d'\\
 F_{16}&3(n'+d')/2&3d'/2
 \end{array}
\]
with \(p\ge1,\ p+q>6,\ p+2q\ge10\) for the remaining pairs.
The smaller of the displayed weights is at most \(2\varepsilon\).
If \(z\ne x\), the coefficient of the term of smaller weight
forces \(d'=0\). If \(z=x\), then \(a=\overline{N/B}\) satisfies
\((-1+9a)d'=(1+a)d'=0\), again impossible.

Let \(z=2x\) and \(2x<y<3x\).
Equation \eqref{loc:largeJ} gives
\(\overline{N^2/B}=2\), so \(d'=2n'\). Also
\(\varepsilon=y+2x\), \(h'+d'\ne0\).
In both \(F_{15}\) and \(F_{16}\) the unique triple of least
weight is \((1,3,0)\), of weight \(x+3y<2\varepsilon\).
Its coefficients are
\[
                60n'-24h',\qquad 150n'-54h'.
\]
All other triples satisfy \(i+2j+2k>7,\ i+3j+2k\ge10\).
The determinant \(360\) forces \(n'=h'=0\), contradicting
\(h'+d'\ne0\). We treat \(y=3x,\ z=2x\) at the end.

\emph{The range \(z\ge y\).}
Here \(\varepsilon=y+z,\ h'+d'\ne0\). By \eqref{loc:largeJ}
we have \(2x\ge y\), with equality if \(z>y\).
If \(2x>y=z\), then \(\overline{Y/B}=2\) and \(h'=d'\).
The only term of weight \(3y\) in \(F_1\) is \(2Y^3\xi_Y\).
Every other triple has \(i+2j+2k>6\), hence weight \(>3y\).
Since \(3y<2\varepsilon\), we get \(h'=0\), a contradiction.
This also covers \(x=\infty\).

Suppose \(2x=y\) and put \(w'=z-2x\ge0\).
Divide \(F_{15},F_{16}\) by \(NY^3\).
The support bounds for \((1,3,0)\) above give, modulo terms
of order \(>w'\),
\[
 \left\{\begin{pmatrix}60&-24\\150&-54\end{pmatrix}
       +\mathcal A\right\}\begin{pmatrix}\xi_N\\ \xi_Y\end{pmatrix}
           \equiv0,\qquad
 v(\mathcal A_{ij})>0 .
\]
Indeed \(54\varepsilon/23>7x+w'\), and every term containing
\(\xi_B\) has \(k\ge1,\ i+2j+2k>7\).
The determinant is a unit, so \(v(\xi_N),v(\xi_Y)>w'\).

Differentiate \eqref{loc:largeJ} modulo terms of order
\(>\varepsilon=4x+w'\). Only \(-2YB\xi_B\) remains.
Thus \(d'=h'=0\), a contradiction.

\emph{The case \(y=3x,\ z=2x\).}
Put
\[
 T=U/B,\qquad K=J/B^2,\qquad w'=\varepsilon-5x\ge0 .
\]
Since \(v(YU)=\varepsilon\), we have \(v(T)=w'\).
Also \(v(K)>x+w'\). The identities
\begin{equation}\label{loc:largeT}
 Y(1-T)=NB-J/B,\qquad
 B\Delta=N^2(1-T),\qquad \Delta=1-(1+N)T^2+K
\end{equation}
give first \(v(1-T)=0\), since \(v(J/B)>3x\), and then
\(v(\Delta)=0\). In particular \(\bar T\ne\pm1\).

In the original forms \(f_{1,15},f_{1,16}\) substitute
\[
 B=N^2(1-T)/\Delta,\qquad U=BT .
\]
For each form clear denominators by \(\Delta^h\), where
\(h=\max(j+k+2\mathbf 1_{X\ne N})\) over its terms
\(N^iU^jB^k\D X\). Count each derivative as a factor of
its variable. The resulting exponents \((i,j,k)\) of \(N,T,K\)
satisfy
\[
 k=0\ \Longrightarrow\ i\ge10,\ j\ge1,\qquad
 k>0\ \Longrightarrow\ i+k\ge10 .
\]
Thus the terms involving \(K\) have order \(>10x+w'\).
Since \(10x+w'\le2\varepsilon\), only terms with \(k=0,\ i=10\)
remain after division by \(N^{10}T\) and reduction.

Put \(t=\bar T,\ \tau=\overline{\D T/T}\).
The two equations are \(A(t)n'+B_i(t)\tau=0\) for \(i=15,16\),
where
\begin{align*}
 A(t)&=-24(1-t)(1-t^2)^2,\\
 B_{15}(t)&=-96+120t+48t^2-96t^3+48t^4-24t^5,\\
 B_{16}(t)&=-6-90t-12t^2+204t^3+18t^4-114t^5 .
\end{align*}
The determinant at \(t=0\) is
\(A(0)(B_{16}(0)-B_{15}(0))=-2160\).
For \(t\ne0\) any nonzero solution makes \(t\) algebraic,
so \(\tau=0\), and then \(n'=0\) since \(t\ne\pm1\).
Thus \(n'=\tau=0\) in either case.

Now \(v(\D T)>v(T)\) and \(v(\D\Delta)>0\).
Differentiating \eqref{loc:largeT} gives
\[
 d'=2n'=0,\qquad h'=n'+d'=0,\qquad v(\D(YU))>\varepsilon .
\]
This contradicts
\(v(\D J)>\varepsilon=v(\D\ee)\) since \(J=YU+\ee\).
\end{proof}

\subsection{Simultaneous logarithmic derivatives}\label{loc:signedheight}
In this subsection we refine the choice of height in
Lemma~\ref{loc:disc}. The annular estimates of
Section~\ref{loc:norm} allow us to make several linear
combinations of logarithmic derivatives nonzero in the same
residue field. Write \(U_t(F)=\nu_t(F)/(tm)\) for \(t>0\).

\begin{lemma}\label{lem:signedheight}
Let \(s>0,\ P_*=NB^2\) and suppose
\[
 U_{2s}(N)\ge A>0,\qquad U_{2s}(B)\ge b>0,\qquad U_s(P_*)\le C .
\]
Fix finitely many triples \((k,p,q)\) with
\begin{equation}\label{loc:signedcond}
 k\in\mathbb Z_{>0},\quad
 \frac{k\pm p}{2},\ \frac{2k\pm q}{2}\in\mathbb Z_{\ge0},\qquad
                  (k+p)A+(2k+q)b>kC .
\end{equation}
One can choose the order \(v_s\) of Lemma~\ref{loc:disc}
for \(P_*\) so that in its residue field
\[
 p\,\overline{\D N/N}+q\,\overline{\D B/B}\ne0
\]
for all these triples simultaneously. Every linear combination
of these expressions with nonnegative rational coefficients,
not all zero, is also nonzero.
\end{lemma}

\begin{proof}
At the fixed real shift \(s\), write \(F(t)=\sum_n F(n)q_n^{-s-\ii t}\)
and \(F^*(z)=\overline{F(\bar z)}\). For real \(t\) we have
\[
 \D=\frac{\ii}{\log T}\frac d{dt},\qquad \D F^*=-(\D F)^* .
\]
Choose a nonnegative Schwartz function \(w\) with \(w(0)=1\)
and smooth compactly supported Fourier transform. For the
partition of Section~\ref{loc:norm} we may take
\[
 \Phi(u)=\phi(e^u),\qquad
 w(t)=\left|\frac{\widehat\Phi(t)}{\widehat\Phi(0)}\right|^2 .
\]
Indeed integrating the dyadic partition over one period in the
logarithmic variable gives \(\int_{\mathbb R}\Phi(u)\,du=\log2\).
For fixed \(A'>0\), the Fourier tail bounds of
Section~\ref{loc:norm}, taken after fixing \(\kappa\) at
each step, give
\[
 \sup_{|t|>T^\kappa}(|w(t)|+|w'(t)|)\ll_{A'}T^{-A'} .
\]
Indeed \(\widehat\Phi'\) is bounded and
\[
 |\widehat\Phi(t)|^2\le
 2\|\widehat\Phi'\|_\infty
 \int_{|u|\ge |t|}|\widehat\Phi(u)|\,du .
\]

Choose \(\tau_T\) as in Lemma~\ref{loc:disc} with
\(|P_*(\tau_T)|=T^{-\nu_s(P_*)+o(1)}\), including the annular
bounds at \(0,s,2s\) in the diagonal choice. Put
\(w_T(t)=w(t-\tau_T)\) and let \(t_T\) attain the supremum
\[
 M=\sup_{t\in\mathbb R}|w_T(t)P_*(t)|=T^{-\nu_s(P_*)+o(1)} .
\]
The decay of \(w\), the polynomial bounds for the sums of
absolute coefficients and \(w_T(\tau_T)=1\) give
\[
   |t_T-\tau_T|\le T^\kappa\le T^{j_0\kappa}.
\]
Increase the height constant in Lemma~\ref{loc:disc} by three.
The upper bounds then apply throughout this interval. Since
\[
 |P_*(\tau_T)|\le M\le\|w\|_\infty|P_*(t_T)| ,
\]
both \(M\) and \(|P_*(t_T)|\) have the stated order.

For each triple put
\[
 H=w_T^k
 N^{(k+p)/2}(N^*)^{(k-p)/2}
 B^{(2k+q)/2}(B^*)^{(2k-q)/2}.
\]
For real \(t\) we have \(|H(t)|=|w_T(t)P_*(t)|^k\).
Hence all the functions \(|H|\) attain their maxima at \(t_T\).

Expand the \(3k\) Dirichlet factors into dyadic annuli.
For each product let \(F_j=N\) or \(B\) be the underlying
polynomial of the \(j\)-th factor. If its dyadic scale is
\(D_j\), put
\[
 \ell_j=\log_T D_j,
 \qquad \Omega=\sum_j\epsilon_j\ell_j,
\]
where \(\epsilon_j=1\) for an unconjugated factor and \(-1\)
for a conjugated one. Denote its annular exponent at shift zero
on the enlarged height interval by \(d_j\). The diagonal choice
and Fourier inversion give, uniformly in the annuli,
\[
 d_j\ge-o(1),\qquad d_j+2s\ell_j\ge\nu_{2s}(F_j)-o(1).
\]
Indeed, at each step the enlarged height constant is fixed
before increasing \(T\). Passing to any joint limit, with the
same notation, gives
\[
 \sum_j(\ell_j+d_j/s)+\Omega
 =2\sum_{\epsilon_j=1}(\ell_j+d_j/(2s))
      +\sum_{\epsilon_j=-1}d_j/s
 \ge m\big((k+p)A+(2k+q)b\big).
\]
By \eqref{loc:signedcond} we may choose \(\gamma>0\) so that
the last expression exceeds \(mkC+4\gamma\) for every triple.
Let \(H_0\) be the sum of the products with \(\Omega\le2\gamma\),
including the factor \(w_T^k\). For these products the preceding
inequality gives \(\sum_j(s\ell_j+d_j)>ksmC+2s\gamma\) in the
limit. Fourier inversion on the annuli and the tail bounds give
\[
 \|H_0\|_\infty+\|\D H_0\|_\infty
 \le T^{-ksmC-2s\gamma+o(1)}
 \le M^k T^{-2s\gamma+o(1)} .
\]
Indeed on each annulus \(\D\) inserts a bounded smooth
multiplier, with sign determined by \(\epsilon_j\). The same
tail bound holds for \(w_T'\). Uniformity follows by passing
to limiting lengths along any exceptional subsequence. There
are only \(O((\log T)^{3k})\) products.

Use the convention \(e^{-\ii\omega t}\). In each product the
frequencies differ from \(\Omega\log T\) by \(O(1)\), including
the contribution of \(w_T^k\). Hence for some fixed \(L\),
\[
 Q=H-H_0,\qquad \operatorname{supp}\widehat Q
            \subset[\gamma\log T,L\log T].
\]
The Poisson kernel \(P_a(t)=a/(\pi(a^2+t^2))\), \(a>0\),
has \(\|P_a\|_1=1\) and Fourier multiplier \(e^{-a|\omega|}\).
Modulating by the lower and upper endpoints, respectively, and
applying this kernel with \(a=u/\log T\) gives, for \(u\ge0\),
\[
 |Q(t-\ii u/\log T)|\le e^{-\gamma u}\|Q\|_\infty,\qquad
 |Q(t+\ii u/\log T)|\le e^{Lu}\|Q\|_\infty .
\]
With \(\rho=T^{-s\gamma}\), the bound for \(H_0\) gives
\[
 \|Q\|_\infty\le(1+\rho)M^k,\qquad |Q(t_T)|\ge(1-\rho)M^k .
\]
Cauchy's estimates on the disc of radius \(1/\log T\) about
\(t_T\) give \(|\D Q(t_T)|\ll M^k\). Expanding
\(Q(t_T-\ii u/\log T)\) about \(t_T\), with \(u=\sqrt{\rho}\),
now yields
\[
 \left|1-u\frac{\D Q}{Q}(t_T)+O(u^2)\right|
        \le e^{-\gamma u}\frac{1+\rho}{1-\rho}.
\]
Taking real parts and using the bounds on \(H_0,\D H_0\) gives
\[
 \Re\frac{\D H}{H}(t_T)
  =\Re\frac{\D Q}{Q}(t_T)+O(\rho)
  \ge\gamma-O(u+\rho/u)=\gamma-o(1).
\]
Since \(w_T\) is real on the real axis and
\(\D F^*=-(\D F)^*\), we obtain
\[
 \Re\left(p\frac{\D N}N+q\frac{\D B}B\right)(t_T)
     =\Re\frac{\D H}{H}(t_T)\ge\gamma-o(1).
\]

Use \(t_T\) as the center of the discs in Lemma~\ref{loc:disc}.
Let \(R\) denote any of the asserted logarithmic expressions
or a nontrivial nonnegative rational linear combination of them.
Then \(P_*R\) belongs to the polynomial algebra of that lemma and
\[
 |(P_*R)(t_T)|\gg_R |P_*(t_T)|,\qquad
 v_s(P_*R)\le\frac{\nu_s(P_*)}{sm}=v_s(P_*) .
\]
But \(v_s(P_*R)=v_s(P_*)+v_s(R)\) and \(v_s(R)\ge0\), so
\(v_s(R)=0\). Conjugation enters only in the estimates at
real heights.
\end{proof}

For \(0<2s\le r\), concavity and \(\nu_0(F)\ge0\) give
\[
 U_{2s}(F)\ge U_r(F)\qquad(F=N,B).
\]
If \(U_{2s}(B)\ge b,\ U_s(Y)\ge y\) and \(U_s(\ee)\le C<y+b\),
then \(\ee=NB^2-YB\) gives \(U_s(NB^2)=U_s(\ee)\).
With \(n=\overline{\D N/N},\ d=\overline{\D B/B}\), we shall
use the following instances of \eqref{loc:signedcond}.
\[
 \begin{array}{c|c|c}
 (k,p,q)&\text{condition}&\text{nonzero residue}\\ \hline
 (2,2,0)&2(A+b)>C&2n\\
 (2,0,4)&A+4b>C&4d\\
 (1,1,0)&2(A+b)>C&n\\
 (1,-1,2)&4b>C&2d-n .
 \end{array}
\]
In particular the last two inequalities give \(d\ne0\), since
\(2d=n+(2d-n)\).

\subsection{Three first differentials at a common height}\label{loc:simultaneous}
In this subsection we apply Lemma~\ref{lem:signedheight}
to three differentials from system 5. We use the indexing
and the lower bounds \(L_{5,i}\) of Section~\ref{loc:logthree}.
Thus \(F_i=F_{5,i}=[\widehat f_{5,i}]\), the index \(i\)
starts at zero and \(\Lambda=G(1-\sigma)/((G+r)\sigma)\).

\begin{lemma}\label{lem:simultaneous}
Assume \eqref{loc:sufficient}, \(s=\sigma r\), \(0<\sigma\le1/2\).
The following inequalities are incompatible.
\begin{equation}\label{loc:testsimultaneous}
 \begin{gathered}
 C<\min\{y_0+b,\,2(\alpha+b),\,4b,\,3y_0/2\},\\
 \min\{L_{5,1},L_{5,2}\}>3(C-\alpha),\qquad 16L_{5,4}>27C .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
By concavity and \eqref{loc:peak},
\[
 U_{2s}(N)\ge\alpha,\qquad U_{2s}(B)\ge b,\qquad U_s(NB^2)\le C.
\]
For \((k,p,q)=(1,1,0),(1,-1,2)\) the strict inequalities in
Lemma~\ref{lem:signedheight} are \(2(\alpha+b)>C,\ 4b>C\),
respectively. Apply the lemma to both triples.
In the valued differential field of Section~\ref{loc:logthree} put
\[
 v=v_s,\quad x=v(N),\quad y=v(Y),\quad z=v(B),\qquad
 n=\D N/N,\quad h=\D Y/Y,\quad d=\D B/B .
\]
If \(y=\infty\), omit terms containing \(Y\) and put \(h=0\).
The residues of \(n,\ 2d-n\) and their sum \(2d\) are nonzero.
Since \(3(C-\alpha)\ge6z\), \eqref{loc:testsimultaneous} gives
\[
 \begin{gathered}
 v(n)=v(d)=0,\quad x\ge\alpha,\quad z\ge b,\quad
 x+2z\le C,\qquad 3y\ge3y_0>2x+4z,\\
 v(F_1),v(F_2)>6z,\qquad v(F_4)>27C/16.
 \end{gathered}
\]
We use the same notation for an element and its residue.

In \eqref{loc:replace} collect the terms as products of
\(N^iY^jB^k\) with linear forms in \(n,d,h\). This gives
\(57,93,39\) triples \((i,j,k)\) in \(F_1,F_2,F_4\),
respectively, with weights \(ix+jy+kz\).

If \(x\ge z/3\), or if \(x>2z/7\) and \(y>2x+z\), then
\(B^6d\) is the unique term of least weight in \(F_2\).
Indeed every other triple satisfies
\[
 3i+14j+9k\ge54,\qquad 2i+11j+7k\ge42,
\]
with equality possible only for \(j>0\) in the first inequality
and \(i+j>0\) in the second. This contradicts \(v(F_2)>6z\).

\emph{The case \(y>2x+z\).}
We now have \(x\le2z/7\), so \(3x+3z\le27(x+2z)/16\). Put
\[
 \xi=N^4/B,\quad p=v(\xi)=4x-z,\qquad
 J=N^3Y^2/B^4,\quad t=v(J)=3x+2y-4z .
\]
The expansion of \(F_4\) gives
\[
 F_4/(N^3B^3)=6n+2d-2\xi n+R_4,\qquad v(R_4)>\min(0,p).
\]
Since \(v(n)=0\) and the left side has positive order,
we have \(p\ge0\). Reduction gives \(d=(\xi-3)n\).
The other two expansions are
\[
 \begin{aligned}
 F_2/B^6&=d+\xi(-4n-d)+\xi^2 n+J(90n-24d-14h)+R_2,\\
 F_1/(B^6J)&=21n-10d-h+R_1\qquad(t\le0),
 \end{aligned}
\]
where \(v(R_2)>\min(0,t)\) and \(v(R_1)>0\) for \(t\le0\).

For the estimates of the remainders consider the rays
\[
 r_0=(0,1,1),\quad r_1=(1,6,4),\quad
 r_2=(2,13,8),\quad r_3=(2,11,7)
\]
in the coordinates \((x,y,z)\). Each omitted term in the
numerator has at least the indicated weight on the listed rays.
\[
 \begin{array}{c|c|c|c}
 &\text{range}&\text{weight}&\text{rays}\\ \hline
 F_4&p<0&7x+2z&r_0,r_1\\
 F_4&p\ge0&3x+3z&r_1,r_3\\
 F_1,F_2&p\ge0,\ t\le0&3x+2y+2z&r_1,r_2,r_3\\
 F_2&p\ge0,\ t>0&6z&r_2,r_3
 \end{array}
\]
For finite \(y\) in the first, second and last cases,
\((x,y,z)\) is a nonnegative combination of the listed rays
plus a positive multiple of \((0,1,0)\), giving strict inequality
for \(j>0\). For \(j=0\) the comparison is strict on both rays,
or on at least one in the first case, where \(0<x<z/4\).
In the third case it is strict at \(r_2\), whose coefficient
is \(y-2x-z>0\). For \(y=\infty\) only terms free of \(Y\)
remain.
These comparisons follow from the integer expansion
\eqref{loc:replace} and are verified in \texttt{simultaneous.py}.

If \(t>0\), reduction of \(F_2/B^6\) gives
\(0=d+\xi(-4n-d)+\xi^2n=-3n\), a contradiction.

For \(t\le0\), reduction of \(F_1/(B^6J)\) gives
\(h=(51-10\xi)n\), whence
\[
 90n-24d-14h=(116\xi-552)n,\qquad \D\xi=\xi(7-\xi)n
\]
in the residue field. If \(t<0\), dividing \(F_2/B^6\) by \(J\)
and reducing gives \(\xi=138/29\), whence
\(0=\D\xi=\xi(7-\xi)n\), a contradiction.

If \(t=0\), we have
\[
 (116\xi-552)J=3,\qquad \D J=(117-24\xi)nJ.
\]
Differentiating the first equality gives
\[
 116\xi(7-\xi)+(116\xi-552)(117-24\xi)=0 .
\]
Thus \(\xi\) is algebraic over \(\mathbb Q\) and \(\D\xi=0\).
This forces \(\xi=0\) or \(7\), neither of which satisfies
the equation.

\emph{The case \(y\le2x+z\).}
Here \(z/4<x<z/3\) and \(3z/2<y\le2x+z\). Put
\[
 q=N^2B/Y,\qquad O=NY^3B,\qquad \omega=(n,d,h)^{\mathsf T}.
\]
Then \(v(q)\ge0\) and
\[
 \begin{aligned}
 F_1&=O A_1(q)\omega+R_1,& A_1&=(-66+21q,6-10q,12-q),\\
 F_2&=O A_2(q)\omega+B^6d+R_2,& A_2&=(-246+90q,6-24q,55-14q),\\
 F_4&=NYB^2 A_4(q)\omega+R_4,& A_4&=(-9+6q,18+2q,-13).
 \end{aligned}
\]
The remainders satisfy
\[
 v(R_1)>v(O),\qquad v(R_2)>\min(v(O),6z),\qquad
 v(R_4)>x+y+2z .
\]
Indeed,
\[
 \begin{aligned}
 (x,y,z)={}&(z-3x)(1,6,4)+(2x+z-y)(2,9,6)\\
            &+(2y-3z)(1,5,3).
 \end{aligned}
\]
For \(R_2\) compare each term with either \(O\) or \(B^6\).
Each weight difference is nonnegative on all three rays
and positive on the first or last, whose coefficients
\(z-3x,2y-3z\) are both positive.

The term \(B^6d\) forces \(v(O)\le6z\), so \(3y\le5z-x\).
Consequently
\[
 x+y+2z\le\min\{3x+3z,(2x+11z)/3\}\le27(x+2z)/16 .
\]
Reducing the first and last equations after division by
\(O,NYB^2\), respectively, gives \(A_1\omega=A_4\omega=0\).
Write
\[
 A_1\times A_4=(U,V,Z)
  =(-294+124q+2q^2,-966+354q-6q^2,-1134+120q+102q^2).
\]
Since \(\gcd(U,V)=1\), there is a \(\theta\ne0\) such that
\(\omega=\theta(U,V,Z)^{\mathsf T}\), and \(V(q)\ne0\)
because \(d\ne0\). Put
\[
 \begin{aligned}
 L&=2U+V-Z=-420+482q-104q^2,\\
 H&=-U+5V-3Z=-1134+1286q-338q^2,\\
 M&=A_2(U,V,Z)^{\mathsf T}=4158-9180q+6066q^2-1104q^3 .
 \end{aligned}
\]
In the residue field \(\D q=q\theta L(q)\). Reducing \(F_2/O\)
gives \(\overline{B^6/O}=\mathcal R(q)\), where \(\mathcal R=-M/V\).
Since \(B^6/O=B^5/(NY^3)\), differentiation yields
\[
 qL(q)\mathcal R'(q)=H(q)\mathcal R(q).
\]
As \(V(0)H(0)M(0)\ne0\), this equation is nontrivial and
\(q\ne0\) is algebraic. Thus \(\D q=0\), which gives
\(L(q)=H(q)M(q)=0\), contrary to \(\gcd(L,VHM)=1\).
\end{proof}

\subsection{Two simultaneous ratios}\label{loc:signed014}
In this subsection we apply Lemma~\ref{lem:signedheight}
to \(F_i=F_{5,i}\), \(i=0,1,4\), with the lower bounds
\(L_{5,i}\) of Section~\ref{loc:logthree}. When two quotients
have order zero, we differentiate a determinant identity to
obtain a second equation for their residues.

\begin{lemma}\label{lem:signed014}
Assume \eqref{loc:sufficient}, \(s=\sigma r\), \(0<\sigma\le1/2\).
The following inequalities are incompatible.
\begin{equation}\label{loc:testsigned014}
 \begin{gathered}
 C<\min\{9\alpha,\,5b/2,\,y_0+b\},\\
 7L_{5,0}>17C,\qquad 7L_{5,1}>19C,\qquad 7L_{5,4}>12C .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Since \(2(\alpha+b)>2(1/9+2/5)C>C\) and \(10b>4C\),
concavity and \eqref{loc:peak} allow us to apply
Lemma~\ref{lem:signedheight} with the triples
\((1,1,0),(4,-4,2)\). Put
\[
 x=v(N),\quad y=v(Y),\quad z=v(B),\qquad
 n=\D N/N,\quad h=\D Y/Y,\quad d=\D B/B.
\]
The residues of \(n\) and \(2(d-2n)\) are nonzero.
Taking their nonnegative rational linear combinations gives
\[
 v(n)=v(d)=v(d-2n)=v(3n+d)=0 .
\]
Moreover \(x\ge\alpha>C/9\) and \(z\ge b>2C/5\), whence
\[
 x+2z\le C,\qquad z/4<x<z/2,\qquad y>x+z .
\]
Omit terms involving \(Y\) if \(y=\infty\).

The following terms are the unique ones of least weight in
the indicated ranges.
\[
\begin{array}{c|c|c|c}
 \text{range}&\text{form}&\text{term}&\text{weight}\\ \hline
 x<z/3,\ y>2x+z &F_4&2N^3B^3(3n+d)&3x+3z\le12C/7\\
 x>z/3,\ y>2z-x &F_4&2B^4d&4z\le12C/7\\
 x=z/3,\ y>5x &F_0&-34N^2B^5d&17x\le17C/7
\end{array}
\]
Each contradicts \eqref{loc:testsigned014}. Hence
\[
 x+z<y\le\min(2x+z,2z-x).
\]
The orders of
\[
 M_0=NY^2B^2,\qquad M_1=NY^3B,\qquad M_4=NYB^2
\]
are at most \(17C/7,19C/7,12C/7\), respectively. Write
\[
 A=N^2B/Y,\qquad B'=B^2/(NY),\qquad R=N^2Y/B^2.
\]
Then \(v(A),v(B')\ge0\) and, up to terms of positive order,
\[
 (F_0/M_0,F_1/M_1,F_4/M_4)^{\mathsf T}
     =J(A,B',R)(n,h,d)^{\mathsf T},
\]
where
\[
 J(a,c,r)=
 \begin{pmatrix}
 -390-39r&56-2c&18+34c-34ac\\
 -66+21a+ac&12-a+6c-ac&6-10a-6c-4ac\\
 -9-3r+6a&-13&18+2c+2a
 \end{pmatrix}.
\]

For the weight comparisons in \eqref{loc:replace} use the rays
\[
 P=(1,5,4),\quad Q=(1,6,4),\quad
 S=(1,5,3),\quad T=(1,3,2)
\]
in the coordinates \((x,y,z)\). Normalize by \(z=1\).
In the first two ranges of the table compare \(F_4\) with
\(N^3B^3\) on \(QS\) and with \(B^4\) on \(ST\), respectively.
The terms free of \(Y\) other than the two displayed ones
have strictly larger weight at \(S\), hence throughout the
interiors of both segments. Increasing \(y\) above the segment
makes the comparison strict for all terms containing \(Y\).
For \(x=z/3,\ y>5x\) use \(S\) and the same increase in \(y\).

In the remaining region the inequalities
\(7v(M_i)\le k_i(x+2z)\), with \((k_0,k_1,k_4)=(17,19,12)\),
hold at all four rays. Each term omitted from \(F_i/M_i\) has
nonnegative weight at all four and positive weight at \(S\).
Indeed one may subtract \(\epsilon S\) before decomposing the
point into rays, since for \(0<\epsilon<\min(4x-z,y-x-z)\)
the remaining point still satisfies \(x\ge z/4\) and
\(x+z\le y\le\min(2x+z,2z-x)\).
The integer calculations are given in \texttt{signed014.py}.

Since \(v(n)=0\), the first equation excludes \(v(R)<0\).
Denote the residues of \(A,B',R\) by \(a,c,r\), respectively,
and use the same notation for \(n,h,d\) and their residues.
Then
\[
 J(a,c,r)(n,h,d)^{\mathsf T}=0,\qquad ar=cr=0
\]
since \(AR=N^4/B\) and \(B'R=N\).
The determinants on the three axes are
\[
 \begin{aligned}
 \det J(0,0,r)&=-18(657r+1876),\\
 \det J(a,0,0)&=-12(402a^2-2939a+2814),\\
 \det J(0,c,0)&=-1608(c-3)(2c-7).
 \end{aligned}
\]
In particular the origin is excluded. On each axis the nonzero
coordinate is algebraic, hence has zero derivative.
Put \(D=d/n,\ H=h/n\).

If only \(r\) or only \(a\) is nonzero, logarithmic
differentiation and the first two equations give
\[
 \begin{array}{c|c|c|c|c}
 &H&D&\text{nonzero coordinate}&
       (J\cdot(1,H,D)^{\mathsf T})_3\\ \hline
 r\ne0&2D-2&3&r=-112/39&21/13\\
 a\ne0&2+D&139/37&a=474/413&-10800/15281
 \end{array}
\]
contradicting the third equation. If only \(c\ne0\), then
\(H=2D-1\), and the third equation gives
\[
 (c,D)\in\{(3,2),(7/2,4)\}.
\]
The first pair contradicts \(d-2n\ne0\). For the second,
the first equation gives \(-390+49\cdot7+137\cdot4=501\ne0\).

It remains to consider \(ac\ne0,\ r=0\). Set
\(P=\det J(a,c,0)\) and let \(U=(U_1,U_2,U_3)\) be the cross
product of the first two coefficient vectors of \(J(a,c,0)\).
Then \(P=0\) and
\[
 Q=aP_a(2U_1-U_2+U_3)+cP_c(-U_1-U_2+2U_3)=0 .
\]
Indeed \(\D a=a(2n-h+d)\) and \(\D c=c(-n-h+2d)\).
If \(U\ne0\), then \((n,h,d)\) is proportional to \(U\), so
differentiating \(P=0\) gives \(Q=0\). For \(U=0\) this last
equality is automatic.

In each variable the degrees of \(P,Q\) are \(3,5\), respectively.
Setting the other variable equal to one and reducing modulo
\(101\) gives the coefficients in ascending order
\[
 \begin{array}{c|c|c}
 &P&Q\\\hline
 a&(80,43,89,97)&(55,1,79,94,1,82)\\
 c&(9,64,30,4)&(14,30,61,82,48,77).
 \end{array}
\]
Both pairs are coprime and the degrees are preserved. Thus the
two resultants are nonzero polynomials and \(a,c\) are algebraic.
It follows that
\[
 2n-h+d=-n-h+2d=0\quad\Longrightarrow\quad D=3,\quad H=5 .
\]
The last equation of the system gives \(3c=10-6a\).
The first two then require
\[
 752-1572a+612a^2=156-274a+96a^2=0 .
\]
The two polynomials are coprime modulo \(101\), a contradiction.
\end{proof}

\subsection{A simultaneous choice of logarithmic derivatives}
\label{loc:highheight}
In this subsection we normalize the derivatives in the forms
used in Sections~\ref{loc:highjet} and~\ref{loc:highfour}.
Both arguments use Lemma~\ref{lem:signedheight} with \(P_*=NB^2\),
the bounds \(L_{a,i}\) of Section~\ref{loc:logthree} and the
decomposition of the inverse sum in Section~\ref{loc:long}.

Throughout these three subsections assume \eqref{loc:sufficient}
and \(s=\sigma r\), with
\begin{equation}\label{loc:highassume}
 0<2s<r,\qquad C<y_0+b,\qquad C<\alpha+4b,\qquad 9C<14y_0 .
\end{equation}
By \eqref{loc:peak}, \(\nu_s(P_*)=\nu_s(\ee)\le smC\).
We may choose \(v=v_s\) so that
\begin{equation}\label{loc:highunits}
 v(\D B/B)=0,\qquad
 v(\D N/N)=0\quad\text{if }C<2(\alpha+b).
\end{equation}

Indeed concavity gives \(U_{2s}(N)\ge\alpha\) and
\(U_{2s}(B)\ge b\). With \(A=\alpha\), the inequalities
of Lemma~\ref{lem:signedheight} become
\[
 \begin{array}{c|c|c}
 (k,p,q)&\text{condition}&\text{conclusion}\\ \hline
 (2,0,4)&C<\alpha+4b&v(4\D B/B)=0\\
 (2,2,0)&C<2(\alpha+b)&v(2\D N/N)=0 .
 \end{array}
\]
Use the first triple throughout, adding the second when its
condition holds.

In the valued field of Section~\ref{loc:logthree} put
\[
 \begin{gathered}
 x=v(N),\quad y=v(Y),\quad z=v(B),\quad
 x+2z\le C,\quad x\ge\alpha,\quad y\ge y_0,\quad z\ge b,\\
 X=x/z,\qquad H=y/z>9(X+2)/14,\qquad
 d=\D B/B,\quad a=\frac{\D N}{Nd},\quad c=\frac{\D Y}{Yd}.
 \end{gathered}
\]
We have \(v(d)=0\) and \(v(a),v(c)\ge0\). If \(y=\infty\),
omit the terms involving \(Y\) or its derivatives and put
\(c=0\). We use the same notation for elements and their residues
after reduction. If \(W'=N^iY^jB^k\) has order zero and
algebraic residue, then
\[
 0=\overline{\D W'/W'}=\overline d\,(ia+jc+k),
 \qquad ia+jc+k=0
\]
in the residue field.

Every term of differential order two in the forms below is a
product of two first derivatives times a scalar. For a form of
order \(q=1,2\) divide \([\widehat f]\) by \(d^q\).
In \eqref{loc:replace} this amounts to using
\[
 \begin{gathered}
 \D N/d=Na,\quad \D Y/d=Yc,\quad \D B/d=B,\\
 (1+N)^2\D U/d=(2N^2+N^3-NY)a+(1+N)Yc-(1+N)^2B.
 \end{gathered}
\]
Thus \(N^iY^jB^k a^l c^h\) has order at least \(z(iX+jH+k)\).
The script \texttt{lift\_checks.py} verifies the expansions
and determinants below using only \texttt{systems.json}.

In each Sylvester matrix we list coefficients in ascending
order, beginning with the shifted copies of the first polynomial.
We extend the lists by zeros to the stated degree bounds before
specialization. A common root therefore forces the determinant
to vanish even when the degree drops.

\subsection{Quadratic forms of systems 9 and 10}\label{loc:highjet}
In this subsection we use both conclusions of
\eqref{loc:highunits} in Section~\ref{loc:highheight}.
Four quadratic forms from system 9 give the initial equations.
A fifth, from system 10, bounds the order of \(3a-c\) when
\(X+H=2\) and \(X>1/3\).
Write \(F_i=[\widehat f_{9,i}]/d^2\) for \(1\le i\le4\) and
\(F_{36}=[\widehat f_{10,36}]/d^2\).

\begin{lemma}\label{lem:highjet}
Under \eqref{loc:highassume}, the following inequalities are incompatible.
\[
 \begin{gathered}
 C<2(\alpha+b),\qquad 7\min(L_{9,1},L_{9,2})>15C,\\
 7\min(L_{9,3},L_{9,4},L_{10,36})>16C .
 \end{gathered}
\]
\end{lemma}
\begin{proof}
By \eqref{loc:highunits}, \(v(a)=0\). Introduce the ratios
\[
 S=N^3/B,\qquad T_1=B/N^2,\qquad K=NY/B^2,\qquad
 (N,Y,B)=(ST_1,KS^3T_1^5,S^2T_1^3).
\]
Suppose first that \(X\ge1/3\). Then \(H>3/2,\ z\le3C/7\).
For the weight comparisons we use the points
\[
 A=(1/3,5/3),\qquad A'=(1/3,3/2),\qquad A''=(1/2,3/2).
\]

\emph{The open ranges \(X+H>2\) and \(X+H<2\).}
If \(X+H>2\), reduction of \(F_1,F_2\) divided by \(B^5\) gives
\[
       -624+(108-816a)S=0,\qquad 12-6S=0 .
\]
Indeed compare the weights with \(5\) at \(A,A''\) and on
the positive coordinate rays. Only terms independent of \(Y\)
attaining equality at \(A\) can remain. In the residue field
\(S=2\), so \(3a=1\) by differentiation. The first equation
then gives \(0=-624+2(108-272)=-952\).

If \(X+H<2\), divide \(F_1,F_2\) by \(N^2Y^2B\) and \(F_3\)
by \(NY^3\), of orders at most \(5z,16z/3\), respectively.
In the triangle \(AA'A''\) the coefficients of \(A,A'\) are
positive. Thus only triples attaining equality at both points
can contribute.

The third equation gives \(c(3a-c)=0\). For \(c=0,3a\),
respectively, division of the first two equations by \(a\)
gives the following augmented matrices in \(a,aS\).
\[
 \left(\begin{array}{rr|r}
 -118500&-20272&134196\\ 78&-26&1056
 \end{array}\right),\qquad
 \left(\begin{array}{rr|r}
 81804&-22702&44646\\ 204&-44&30
 \end{array}\right).
\]
The respective solutions are
\[
 (a,S)=\left(\frac{14639}{3809},-\frac{110787}{14639}\right),
 \qquad
 (a,S)=\left(-\frac{699}{562},\frac{1208}{233}\right).
\]
In both cases \(S\in\mathbb Q^\times\), so \(3a=1\) by
differentiation, a contradiction.

\emph{The boundary \(X+H=2\).}
Here \(v(T_1)>0,\ v(K)=0,\ \rho=v(S)=3x-z\ge0\).
Put \(p=2a,\ q=2c\) and
\[
 R_i=\frac{4F_i}{S^{10}T_1^{m_i}},\qquad
 m_1=m_2=15,\qquad m_3=m_4=m_{36}=16 .
\]
These expressions are polynomial in \(S,T_1,K,p,q\). Indeed,
for every original triple \((i',j,k)\) the new exponents of
\(S,T_1\) satisfy
\[
 i'+3j+2k-10\ge0,\qquad i'+5j+3k-m_i\ge0 .
\]
Since
\[
 v(S^{10}T_1^{15})=5z,\qquad v(S^{10}T_1^{16})=6z-2x,
\]
the bounds \(5z+\rho/2\le15C/7,\ 6z-2x+\rho\le16C/7\)
give
\[
 v(R_1),v(R_2)>\rho/2,\qquad
 v(R_3),v(R_4),v(R_{36})>\rho .
\]

Suppose \(\rho>0\). At \(S=0\) we obtain
\[
 \begin{pmatrix}R_3\\R_4\end{pmatrix}
   =\begin{pmatrix}-3012&4992\\20964&30912\end{pmatrix}
    \begin{pmatrix}K^2(q-3)^2\\ K^3q(3p-q)\end{pmatrix}.
\]
The matrix is invertible and \(v(K)=0\). Hence \(p=1,\ q=3\)
in the residue field, and \(R_2\) gives \(48(1-K)(1-3K)=0\).

Return to the unreduced variables. Denote by \(o_v(S)\) a term
of order \(>\rho\). We have
\[
 R_{36}=648K^3q(3p-q)+o_v(S).
\]
Indeed all other terms are divisible by \(S^2\) or \(ST_1\).
Since \(K,q\) are units, \(v(3p-q)>\rho\).

At \(S=0,\ q=3p\) the polynomial \(R_1+52R_2\) is divisible
by \(p-1\) identically in \(T_1,K\). At \(T_1=0,\ p=1\) the
quotient is \(92412K(1+K)\), a unit. Restoring \(S,q\) changes
the polynomial by terms of order at least \(\rho\). Hence
\(v(p-1),v(q-3)>\rho/2\). On the other hand,
\begin{align*}
 R_3={}&-3012K^2(q-3)^2+4992K^3q(3p-q)\\
       &+S(-2880+20736K-6336K^2)+o_v(S).
\end{align*}
The first two terms have order \(>\rho\), and the coefficient
of \(S\) reduces to \(11520\) or \(3328\). This contradicts
\(v(R_3)>\rho\).

Now suppose \(\rho=0\). At \(T_1=0\) the equation for \(R_{36}\)
gives \(c=la\), \(l\in\{0,3\}\). In \(R_1/4,R_2/4,R_3/4\)
set \(T_1=0,\ p=2a,\ q=2la\). The resulting polynomials
\(Q_i\) in \(K\) have degree at most two, with coefficients
of degrees at most \(1,2,2\) in \(a\), in ascending powers of
\(K\). Each nonzero term in the \(4\times4\) Sylvester determinant
contains a constant coefficient in \(K\) from the first column.
Thus
\[
 \deg_a\operatorname{Res}_K(Q_1,Q_j)\le1+2+2+2=7\qquad(j=2,3).
\]

Both resultants vanish at the same \(a\). At \(S=1\) their
\(14\times14\) Sylvester determinant in \(a\) is \(708\) or
\(152\) modulo \(1009\), according as \(l=0\) or \(3\).
Thus \(S\) is algebraic, so \(a=1/3\).
The constant coefficients of \(Q_1,Q_2\) are then
\(-624-164S,\ 12-6S\), which cannot vanish simultaneously.
Hence \(K\) is algebraic as well. Differentiation gives
\(c=2-a=5/3\), contrary to \(c=la\).

\emph{The range \(0<X<1/3\).}
Here \(H>4X\), \(3x+4z\le15C/7\) and \(4x+4z\le16C/7\).
Suppose \(H\le5X\). In both \(F_1\) and \(F_2\) the unique
monomial of least weight is \(N^5Y^2\), of weight at most
\(3x+4z\). This follows by comparison at
\((0,0),(1/3,4/3),A\), since the first and last vertices
occur with positive coefficients. The coefficients of \(N^5Y^2\)
\[
               a(-20272a-810c),\qquad a(-26a-6c)
\]
cannot both vanish since \(a\ne0\) and
\(20272\cdot6-810\cdot26=100572\ne0\).

Suppose now that \(H>5X\). Consider \(F_1,F_2,F_3/N,F_4/N\)
and put
\[
 (\mathsf T,\mathsf K,\mathsf U,\mathsf L,\mathsf P)
 =a^2(N^5Y^2,N^7YB,N^{11}Y,N^{10}B^2,N^3B^4),\qquad
 w'=c/a,\quad b'=1/a .
\]
Divide the four expressions by a term of least order among
these five. We use the same symbols for the residues of the
five ratios, at least one of which is nonzero. Before division we have
\(v(\mathsf P)=3x+4z\). By the bounds on \(F_1,F_2,F_3,F_4\),
all four quotients vanish after reduction. Thus
\[
 M\begin{pmatrix}
 \mathsf T\\w'\mathsf T\\\mathsf K\\w'\mathsf K\\b'\mathsf K\\
 \mathsf U\\\mathsf L
 \end{pmatrix}
 +P(b')\mathsf P=0 ,
\]
where
\[
 \begin{aligned}
 M&=\begin{pmatrix}
 -20272&-810&30861&-9924&11004&-732&-108\\
 -26&-6&-6&-72&114&18&6\\
 -585&-1536&5956&0&672&-1056&-420\\
 3169&-19204&5536&-3468&28704&-5472&2868
 \end{pmatrix},\\
 P(b')&=\begin{pmatrix}
 108(b')^2-816b'\\ -6(b')^2\\ -420(b')^2-2400b'\\
 -10404+16884b'+2868(b')^2
 \end{pmatrix}.
 \end{aligned}
\]

Indeed the least of the five orders, divided by \(z\), is
\[
 \min\{5X+2H,\,7X+H+1,\,11X+H,\,10X+2,\,3X+4\}.
\]
As \(H\) increases, the minimizing terms and the values of
\(H\) where they change are
\[
 \begin{array}{c|c|cc}
 X&\text{successive minima}&\multicolumn{2}{c}{\text{values of }H}\\ \hline
 (0,1/4)&\mathsf T,\mathsf U,\mathsf L&6X&2-X\\
 (1/4,2/7)&\mathsf T,\mathsf K,\mathsf L&2X+1&3X+1\\
 (2/7,1/3)&\mathsf T,\mathsf K,\mathsf P&2X+1&3-4X
 \end{array}
\]
The adjacent terms agree at each change. Moreover the orders
of \(\mathsf K,\mathsf U\) agree at \(X=1/4\), and those of
\(\mathsf L,\mathsf P\) at \(X=2/7\). Thus the terms of least
order belong to one of the sets
\[
 \{\mathsf T,\mathsf K,\mathsf U\},\qquad
 \{\mathsf K,\mathsf U,\mathsf L\},\qquad
 \{\mathsf P,\mathsf K,\mathsf L\}.
\]

For the other terms it suffices to compare the weights at
\[
 (0,0),\quad(0,2),\quad(1/4,3/2),\quad(1/4,7/4),\quad
 (2/7,13/7),\quad A .
\]
At all six vertices each omitted weight is at least the
minimum above and has nonnegative slope in \(H\).
For a fixed omitted term the vertices of equality all lie
on \(X=0\), all on \(X=1/3\), or all on \(H=5X\) with positive
slope in \(H\). Thus the inequality is strict for
\(0<X<1/3,\ H>5X\). For \(y=\infty\) only
\(\mathsf L,\mathsf P\) need be considered.

Write \(M_0,\ldots,M_6\) for the columns of \(M\). In the
following three cases we give numerical reductions modulo
\(101\). A nonzero determinant or resultant modulo \(101\)
is nonzero over \(\mathbb Q\).

\emph{Only \(\mathsf T,\mathsf K,\mathsf U\) can be nonzero.}
The minor of columns \(0,1,5\) in the first three equations
is \(65\), so \(\mathsf K\ne0\). Normalize \(\mathsf K=1\)
and put \(t=w'\mathsf T\). The determinant of columns
\(0,3,4,5\) is \(96\). Solving gives
\((\mathsf T,w',b',\mathsf U)\) as affine functions of \(t\)
whose coefficients reduce to
\[
                  (6,38,38,55)+t(26,87,38,33).
\]
Thus \(t-w'\mathsf T=0\) is a nonzero quadratic equation in
\(t\), and all four quantities are algebraic.
If \(\mathsf U\ne0\), differentiation of the residue of
\(\mathsf U/\mathsf K=N^4/B\) gives \(b'=4\).

For \(\mathsf U=0\) and \(b'=4\) the respective slopes
\(33,38\) are nonzero modulo \(101\), so \(t\) is rational with
denominator prime to \(101\). Reduction gives
\[
 \begin{array}{c|cc}
 &\mathsf U=0& b'=4\\ \hline
 t&32&31\\
 t-(38+87t)(6+26t)&10&100
 \end{array}
 \pmod{101},
\]
contrary to \(t=w'\mathsf T\).

\emph{Only \(\mathsf K,\mathsf U,\mathsf L\) can be nonzero.}
The determinant of columns \(3,4,5,6\) is \(41\), so
\(\mathsf K\ne0\). With \(\mathsf K=1\) the rational solution
for \((w',b',\mathsf U,\mathsf L)\) reduces to \((76,65,78,50)\).
Again \(\mathsf U\ne0\) but \(b'\ne4\), a contradiction.

\emph{Only \(\mathsf P,\mathsf K,\mathsf L\) can be nonzero.} Put
\[
             D(b')=(P(b'),M_2+b'M_4,M_3,M_6).
\]
For each of the two triples of columns of \(D(b')\), take
the minors omitting the first and last equations, respectively.
Their resultants in \(b'\) are
\[
 \begin{array}{c|cc}
   &\text{degree bounds}&\operatorname{Res}\bmod101\\ \hline
   \text{last three columns}&1,1&81\\
   \text{first three columns}&3,3&33
 \end{array}
\]
Thus each triple has rank three for every \(b'\), and
\[
 (\mathsf P,\mathsf K,w'\mathsf K,\mathsf L)^{\mathsf T}
        \in\ker D(b'),\qquad \mathsf P\mathsf L\ne0 .
\]
Since \(\det D(7/2)=33\) after reduction, \(b'\) is algebraic
and differs from \(7/2\). The kernel has dimension one, so
\(\mathsf L/\mathsf P\) is algebraic. Differentiating the
residue of \(N^7/B^2\) gives \(b'=7/2\), a contradiction.
\end{proof}

\subsection{Two linear and two quadratic forms}\label{loc:highfour}
In this subsection we combine two linear forms with two
quadratic forms. Of the two conclusions in
Section~\ref{loc:highheight} we need only \(v(\D B/B)=0\).
Retain \(X,H,S,T_1,K,a,c,d\) from Section~\ref{loc:highjet}
and put
\[
 (F,G_1,H_1,M)=
 \left(\frac{[\widehat f_{1,13}]}d,\frac{[\widehat f_{2,1}]}d,
       \frac{[\widehat f_{10,36}]}{d^2},\frac{[\widehat f_{11,2}]}{d^2}\right).
\]

\begin{lemma}\label{lem:highfour}
Under \eqref{loc:highassume}, the following inequalities are incompatible.
\[
 7L_{1,13}>9C,\qquad 7L_{2,1}>8C,\qquad
 7\min(L_{10,36},L_{11,2})>16C .
\]
\end{lemma}
\begin{proof}
We use the vertices \(A,A',A''\) from the proof of
Lemma~\ref{lem:highjet}. The function \texttt{four()} in
\texttt{lift\_checks.py} verifies the following comparisons.

\emph{The range \(X<1/3\).}
Suppose first that \(H>2X+1\). In \(G_1\) the least weight
among terms containing \(a\) occurs only at \(2aN^5B\).
All terms independent of \(a\) have weight \(>2x+2z\). Hence
\[
 v(G_1)>8C/7\ge2x+2z
 \quad\Longrightarrow\quad v(a)>z-3x .
\]
Using this bound in \(F\) gives \(\overline{F/(N^3B^2)}=3\),
contrary to \(v(F)>9C/7\ge3x+2z\). Both comparisons follow
from the weights at \((0,1),A\) and their slopes in \(H\).

Now let \(H\le2X+1\). Put \(R=N^2B/Y,\ D_0=aS\), so
\(v(R)\ge0\). In \(F/(NYB),G_1/(YB)\) the coefficients of
\(D_0\) have residues \(1+3R,-3+2R\), respectively.
The terms independent of \(D_0\) have nonnegative order, and
the denominators have orders at most \(3x+2z,2x+2z\).
The two coefficients cannot both vanish. Thus \(v(D_0)\ge0\)
and \(v(a)>0\).

It follows that \(H_1/(NY^3)\) has residue \(-648c^2\).
Since \(x+3y\le7x+3z\le16C/7\), we obtain \(c=0\) after
reduction. These comparisons follow by substituting
\(a=D_0B/N^3\) and comparing weights at \((4/19,27/19),A',A\).
The first and last vertices occur with positive coefficients.

The first two equations now give
\[
 -3+3R+(1+3R)D_0=0,\qquad -9+(-3+2R)D_0=0,
 \qquad R^2+2R+3=0 .
\]
Thus \(R\) has nonzero algebraic residue. Differentiating
\(R=N^2B/Y\) gives \(2a+1-c=0\) after reduction, contrary to
\(a=c=0\).

\emph{The range \(X\ge1/3,\ X+H\ne2\).}
Here \(H>3/2,\ z\le3C/7\).
If \(X+H>2\), divide \(F\) by \(B^3\).
Using \(A,A''\) and the positive coordinate rays gives
\[
                  3+(3+9a)S+3aS^2=0 .
\]
Thus \(S\ne0\) in the residue field and \(X=1/3\).
Dividing \(G_1\) by \(N^5B\) gives \(2a=0\), whence \(S=-1\).
Differentiation of \(S\) gives \(3a=1\), a contradiction.

If \(X+H<2\), divide \(F,G_1,H_1\) by \(NYB,YB,NY^3\),
respectively, of orders at most \(3z,8z/3,16z/3\).
Comparison at \(A,A',A''\) gives the initial equations
\[
     6c-30a-3+aS=0,\qquad 6c-9-3aS=0,\qquad c(3a-c)=0 .
\]
Consequently
\[
 2aS=15a-3,\qquad 4c=15a+3,\qquad
 (a,S)\in\{(-1/5,15),\,(-1,9)\}.
\]
Once again \(S\in\mathbb Q^\times\) gives \(3a=1\) by
differentiation, a contradiction.

\emph{The boundary \(X+H=2\).}
Here \(v(T_1)>0,\ v(K)=0,\ \rho=v(S)\ge0\). Put
\[
 f=\frac{F}{S^6T_1^9},\qquad
 g=\frac{G_1}{S^5T_1^8},\qquad
 h=\frac{H_1}{S^{10}T_1^{16}},\qquad m'=\frac{M}{S^{10}T_1^{16}} .
\]
These expressions are polynomial in \(S,T_1,K,a,c\).
Their denominators have respective orders
\(3z,3z-x,6z-2x,6z-2x\). Hence
\[
 \begin{aligned}
 3z&\le9C/7 &&\Longrightarrow\quad v(f)>0,\\
 3z-x+5\rho/7&\le8C/7 &&\Longrightarrow\quad v(g)>5\rho/7,\\
 6z-2x+\rho&\le16C/7 &&\Longrightarrow\quad v(h),v(m')>\rho .
 \end{aligned}
\]
At \(T_1=0\) the first three are
\begin{align*}
 f&=3+(6c-30a-3)K+(3+9a)S+aSK+3aS^2,\\
 g&=(6c-9)K-3aSK+2aS^2,\qquad h=648K^3c(3a-c).
\end{align*}

Suppose \(\rho>0\). Reduction gives \(c=3/2,\ a=1/2,\ K=1/3\).
In the original field we have
\begin{align*}
 g&=(6c-9)K+O_v(S),\\
 h&=648K^3c(3a-c)+o_v(S),\\
 m'&=36K^2(c-3/2)^2+144K^3c(3a-c)+24S+o_v(S).
\end{align*}
Here \(O_v(S)\) has order at least \(\rho\) and \(o_v(S)\)
has order \(>\rho\). Indeed the terms independent of \(S\)
are also independent of \(T_1\). At \(T_1=0\) the coefficient
of \(S\) in \(h\) vanishes, and that in \(m'\) reduces to \(24\).
Thus \(v(c-3/2)>5\rho/7\) and \(v(3a-c)>\rho\), so
\[
 v\big((c-3/2)^2\big)>10\rho/7>\rho,\qquad
 m'=24S+o_v(S).
\]
This gives \(v(m')=\rho\), a contradiction.

Finally suppose \(\rho=0\). In the residue field \(c=la\) for
\(l=0\) or \(3\). Setting \(T_1=0,\ c=la\) gives
\[
 f=f_0+f_1K,\qquad g=g_0+g_1K,\qquad m'/K=u_0+u_1K .
\]
Indeed the cubic term in \(m'\) vanishes by \(c(3a-c)=0\).
Elimination of \(K\) gives
\[
 P=f_0g_1-f_1g_0=0,\qquad Q=u_0g_1-u_1g_0=0,
 \qquad \deg_a P\le2,\quad\deg_a Q\le3 .
\]
At \(S=1\) their coefficient vectors and Sylvester determinants are
\[
 \begin{array}{c|c|c|c}
 l&P&Q&\det\bmod101\\ \hline
 0&(-54,-120,22)&(-729,-2835,-2547,807)&64\\
 3&(-54,-12,202)&(-729,-1377,1989,5037)&57
 \end{array}
\]
Both determinants are nonzero, so \(S\) is algebraic and
\(3a=1\). Since \(g_0=2aS^2\ne0\), we have
\(K=-g_0/g_1\), also algebraic. Differentiation gives
\[
  a+c-2=0,\qquad c=5/3\notin\{0,3a\},
\]
a contradiction.
\end{proof}

\section{A finite comparison of the differential inequalities}\label{loc:certificate}
In this section we apply the differential identities of
Sections~\ref{loc:forms} and~\ref{loc:local} to the triangles
of Section~\ref{loc:intervals}. We first state the inequalities
that suffice for the proof. We then verify them over \(\mathbb Q\)
and determine the exponent obtainable from the original
\(23\) systems alone.

\subsection{Alternatives at a real shift}\label{ss:alternatives}
In this subsection we collect the alternatives used in
Section~\ref{sec:strictproof}. They compare the upper bound
\eqref{loc:longbound} with lower bounds for the orders of
\(\ee\) and its products. Put
\[
 H_1=\min(y_0+b,4y_0/3+\alpha),\qquad
 H_2=\min(\alpha+2b,H_1).
\]
For a system of differential forms used to estimate \(E^kL^j\),
take \(a=2^i\) in Lemma~\ref{loc:integrate} and \(a=3\) in
Lemma~\ref{loc:second}. In the latter case \((k,j)=(1,0)\).
Write
\[
 D_{\mathcal F}=\frac{G\min_{f\in\mathcal F}(H_f-g_f)}
                           {(G+r)a(k+3j)} .
\]

\begin{proposition}\label{loc:finite}
Let \(P=I\times[z_0,z_1]\) be a rectangle in the final
subdivision with \(F_I>0\). For each
\((t_0,\alpha_0)\in\mathcal T_{r_0}\), one of the alternatives
below holds at \(r_0\) with \((u,b)=(\bar u_0,\bar b_0)\),
or there is a second shift \(r>r_0\) for which every point of
\eqref{loc:region} satisfies at least one of the alternatives.

The second shift may depend on the set of first triangles
containing the given pair. At that shift we use
\eqref{loc:four}--\eqref{loc:secondb} with the rounding of
Section~\ref{ss:verification}, or the new decomposition
\eqref{loc:fresh}. If \eqref{loc:region} is empty, the first pair
is already excluded.
\begin{enumerate}
 \item \(\min(\alpha+2b,y_0+b)>W+\ell\).
 \item A global system satisfies the module inclusion in
 Lemma~\ref{loc:integrate} or Lemma~\ref{loc:second}, \(D_{\mathcal F}>0\),
 and for some \(0\le\sigma<1\),
 \begin{equation}\label{loc:tests}
 \begin{gathered}
 (1-\sigma)D_{\mathcal F}+\sigma(H_2-W)>\ell,\\
 j=0\ \Longrightarrow\ \sigma=0,\qquad
 j>0\ \Longrightarrow\ \sigma(H_1-W)>\ell .
 \end{gathered}
 \end{equation}
 \item For some \(0<\sigma<1\) one has \(C<y_0+b\) in
 \eqref{loc:localC}. Either \(C<\alpha+2b\), or there is a subdivision
 of \([0,1]\) for which \eqref{loc:laurent} and \eqref{loc:logtest} hold
 on every subinterval.
 \item At least one of the following conditions holds.
 \begin{itemize}
 \item \eqref{loc:extraordinary} fails, or \eqref{loc:twelfth}
 fails for some \(0<\sigma<1\).
 \item For some \(0<\sigma<1\), one of
 \eqref{loc:testthree}, \eqref{loc:test19}, \eqref{loc:testlarge}
 holds. The last criterion of Lemma~\ref{lem:large} also
 suffices.
 \item For some \(0<\sigma<.4\), either
 \eqref{loc:testsimultaneous} or \eqref{loc:testsigned014}
 holds, or \eqref{loc:highassume} holds together with the
 inequalities of Lemma~\ref{lem:highjet} or~\ref{lem:highfour}.
 \end{itemize}
\end{enumerate}
In applying (1), (2) with \(j=0\), or the last criterion of
Lemma~\ref{lem:large}, we may also return to \(r_0\) using
\eqref{loc:secondb} at \(s=r_0\).
\end{proposition}

\subsection{Verification over the rationals}\label{ss:verification}
In this subsection we prove Proposition~\ref{loc:finite} by
reducing the module inclusions of Section~\ref{loc:forms}
and the Laurent identities of Section~\ref{loc:local} to exact
calculations. The file \texttt{systems.json} in
\texttt{ERH\_19\_22\_v3\_verification} contains the generators.
Its SHA-256 digest begins \texttt{ade457b2a1ca9f77}.

\begin{proof}[Proof of Proposition~\ref{loc:finite}]
Let \(c_i\) denote the number of generators of differential
order \(i\). Systems 1--16 concern the two module inclusions,
and systems 17--23 concern Lemma~\ref{loc:localtest}.
For this proposition we use systems 1--17 together with (4).
Section~\ref{loc:optold} uses all 23 systems.
\[
\begin{array}{rrrrrrr@{\qquad\qquad}rrrrr}
\toprule
 &c_0&c_1&c_2&a&k&j&&c_0&c_1&c_2&K\\
\midrule
 1&4&13&0&1&3&0 &17&1&0&0&1\\
 2&0&12&0&1&4&0 &18&2&7&0&1\\
 3&4&8&0&1&3&0 &19&3&17&0&1\\
 4&0&26&0&4&4&0 &20&3&16&0&1\\
 5&0&18&0&1&0&1 &21&3&10&54&2\\
 6&4&11&0&2&3&0 &22&1&12&14&2\\
 7&0&9&0&2&5&0 &23&2&10&27&2\\
 8&0&26&0&2&4&0\\
 9&0&9&62&3&1&0\\
10&5&14&59&3&1&0\\
11&0&9&67&3&1&0\\
12&0&12&0&1&4&0\\
13&0&12&0&2&3&0\\
14&0&26&0&1&4&0\\
15&4&8&0&2&1&1\\
16&4&11&36&3&1&0\\
\bottomrule
\end{array}
\]

Each entry \((i,j,k,T,c)\) in a generator represents
\(cn^iv^j(b')^k\prod_{h\in T}X_h\), with repetitions allowed and
\[
 (X_1,X_2,X_3,X_4,X_5,X_6)=(n_1,v_1,b'_1,n_2,v_2,b'_2).
\]
For systems \(1\)--\(8\) and \(12\)--\(15\), identify
\(\Omega\) with \(\Rcal^3\) using the basis \(e_1,e_2,e_3\)
of coordinate differentials. Compute Gr\"obner bases over
\(\mathbb Q\) with degree reverse lexicographic order in
\(n,v,b'\), using \textsc{Singular} \cite{Singular}.
Write \(\operatorname{NF}_M\) for reduction modulo the basis of \(M\).

At each step of \eqref{loc:recur} take generators \(h\) of
\(M_i:\Rcal^3\) and check
\[
 \operatorname{NF}_{M_i}(h e_l)=0\qquad(1\le l\le3).
\]
Thus adjoining these \(h\) to \(I_i\) and their differentials
to \(M_i\) gives only elements allowed by \eqref{loc:recur}.
At depth \(i\) with \(2^i=a\) the reduction gives
\[
 \operatorname{NF}_{M_i}\bigl(\dfr(E^kL^j)\bigr)=0 .
\]

For systems \(9\)--\(11\) and \(16\), use the nine coordinates
\(X_iX_j\), \(1\le i\le j\le3\), and
\(X_4,X_5,X_6\) of \(M^{(2)}\). Here
\[
 \operatorname{NF}_{M^{(2)}}\bigl(E(\dfr E)^2\bigr)=0 .
\]

For each system substitute \eqref{loc:replace} and its
second-order extension. Collect like terms before taking weights.
Let \(U_f,V_f\) be the sets of multidegrees of the nonzero
monomials in \(f,\widehat f\), respectively. Each derivative
has the same multidegree as the variable it differentiates. Thus
\[
 g_f=\max_{(i,j,k)\in U_f}(i+ju+2k),\qquad
 H_f=\min_{(i,j,k)\in V_f}(i\alpha+jy_0+kb).
\]

All weights are positive, so it suffices to retain the
coordinatewise maximal elements of \(U_f\) and the coordinatewise
minimal elements of \(V_f\). We identify equal linear forms
before taking differences.

For a local system the entry \((l,d,T,i,j,k,c,h)\)
contributes
\[
 \frac ch\,N^iY^jB^k
   \Bigl(\prod_{a\in T}\xi_a\Bigr)\D^d[\widehat f_l]
\]
to the first sum in \eqref{loc:laurent}. We number the \(f_l\)
from zero and use
\[
 (\xi_1,\ldots,\xi_6)
  =(\xi_{N,1},\xi_{Y,1},\xi_{B,1},\xi_{N,2},\xi_{Y,2},\xi_{B,2}).
\]
Differentiate \(\widehat f_l\)
before normalizing. Subtract this sum from
\((\xi_{N,1}+2\xi_{B,1})^K\) and collect terms to obtain the
second sum.

The endpoints are integral multiples of \(1/16\).
On \(D'=[a/16,d/16]\), put
\[
 M=\min_{l\in\{a,d\}}\{2il+\min(0,k)(16-l)\}.
\]
Minimizing first in \(z\), then in \(x\), gives
\[
 \omega(i,j,k)=i\alpha+jy_0+kb+
                    \frac{M}{32}(C-\alpha-2b).
\]
These are affine expressions for fixed \(\sigma\) when
\(\alpha,b\) are affine. We evaluate them at every vertex, even if
\(C<\alpha+2b\) at that vertex. They give the required minima
wherever the polygon is nonempty. In the empty case
\eqref{loc:peak} is already impossible.

\paragraph{Inequalities on a triangle.}
For \eqref{loc:tests} with \(j>0\) use
\[
 \sigma=\frac{10001}{10000}
     \frac{\ell}{\min_{\mathrm{vertices}}(H_1-W)}
\]
only if the denominator is positive and \(0<\sigma<1\).
We number the criteria as in \texttt{verify.py}. For criteria
17--19, 21--22, 25--28 and 31, multiply by \(\sigma\) and
intersect the resulting strict linear inequalities with
\(0<\sigma<.4\).

Criterion 17 uses system 17. Criteria 18 and 19 are the first
two choices in \eqref{loc:testthree}. Criteria 21 and 22 use
\eqref{loc:test19} with \(2C<3y_0\) and \(C<9\alpha\),
respectively. The remaining criteria correspond to the following
lemmas.
\[
 \begin{array}{c|ccccc}
 \text{criterion}&25&26&27&28&31\\ \hline
 \text{lemma}&\ref{lem:highjet}&\ref{lem:highfour}
 &\ref{lem:signed014}&\ref{lem:simultaneous}&\ref{lem:large}.
 \end{array}
\]
For example, \(C=W+\ell/\sigma\) by \eqref{loc:localC}.
Thus criterion 18 requires \(\sigma(5y_0-3W)>3\ell\)
together with
\[
 \sigma(H_{f_i}-k_iW)+(1-\sigma)\frac G{G+r}(H_{f_i}-g_{f_i})_+
   >k_i\ell,\quad (i,k_i)=(4,1),(2,2),(3,5/2).
\]
For each form write \(H_f=\min h,\ g_f=\max d\) over the
terms in the two supports. Since
\[
 H_f+\Lambda(H_f-g_f)_+
       =\min_{h,d}\{h+\Lambda(h-d)_+\},
\]
we consider every pair \((h,d)\).
For each triangle \(\mathcal T\) we use the affine lower bound
\[
 (h-d)_+\ge
 \begin{cases}
  0 & h\le d\ \text{at all three vertices},\\
  h-d & \text{otherwise}.
 \end{cases}
\]
Fix the system, the alternative and \(\sigma\) on the triangle.
The resulting lower bound \(L\) is a minimum of affine functions,
using both affine terms in \(\bar u_0\). Hence for vertices \(v_l\),
\[
 L\Bigl(\sum_{l=1}^3\lambda_l v_l\Bigr)
 \ge\sum_{l=1}^3\lambda_l L(v_l)
 \ge\min_l L(v_l)
 \qquad\Bigl(\lambda_l\ge0,\ \sum_l\lambda_l=1\Bigr).
\]

Criterion \(-16\) requires \(5\alpha<y_0\) and the strict reverse of
\eqref{loc:extraordinary}. For criterion \(-22\) put
\(H=\min(22\alpha,11\alpha+2y_0)\) and intersect the intervals
in \(0<\sigma<1\) given by
\[
 \begin{aligned}
 5(\alpha-t)&<\sigma(y_0-5t),\\
 0&<(1-\sigma)\big\{G(H-12)-22(G+r)(\alpha-t)\big\}
          +\sigma(G+r)(H-22\alpha).
 \end{aligned}
\]
This is exactly the exclusion from Lemma~\ref{lem:twelve}.

\paragraph{The two shifts.}
Start with \(\mathcal T_{r_0}\). If no alternative holds at the
three vertices with the same parameters, join the midpoints
and repeat on the four smaller triangles. After eight subdivisions
(nine in the cases specified below), attach to each remaining
triangle the three integers
\[
 \lfloor200\min\bar u_0\rfloor_{\mathbb Z},\qquad
 \lfloor200\min\alpha_0\rfloor_{\mathbb Z},\qquad
 \lfloor400\min t_0\rfloor_{\mathbb Z},
\]
with minima over its vertices. Group the triangles by the first
integer. If necessary, refine each group by the second and then
the third.

Each set of triangles may have its own shift \(r>r_0\),
subject to \eqref{loc:allpars} and \(h_*\le2/3\).
For \(h=\min(h_*,\alpha_+)\) we have
\[
 t_->h\quad\text{or}\quad (1-\lambda)t_-+\lambda X_*>\alpha_+
 \quad\Longrightarrow\quad\eqref{loc:region}\text{ is empty}.
\]
If
\((1-\lambda)h+\lambda X_*>\alpha_+\), replace
\[
 h\ \text{by}\
 \left\lceil\frac{\alpha_+-\lambda X_*}{1-\lambda}\right\rceil,
 \qquad\text{then increase }\alpha_+\text{ by }10^{-8}.
\]
The new region contains all admissible points of
\eqref{loc:region} with \(t\le h\). In \(t_-\) and in
\eqref{loc:allpars} we keep the original value of \(\alpha_+\).
Again \(t_->h\) implies emptiness.

Divide \eqref{loc:region} at the interior values
\(t=X_*,.44,.45,\ldots,.62\) and draw the diagonal from the
lower left to the upper right in each piece. The vertex
coordinates are exact. At the vertices round the four bounds
in \eqref{loc:four} upwards and \(b_2\) downwards, and then
round the lower bound in \eqref{loc:secondb} downwards.
Interpolate these bounds affinely on each triangle.

For the new decomposition of Section~\ref{ss:secondsplit}
we use only (1). On each triangle where we use this estimate,
we verify at the vertices that
\[
\begin{gathered}
 2t\le u_2,\qquad
 1<u_2<\min\left\{b_2,\
  \left\lfloor\frac{(R_--2S_+/a_--S_+/G)/m_+-1}{2}\right\rfloor\right\},\\
 \min\{\alpha+2b_2,y_0+b_2,2y_0\}>W+\ell_r .
\end{gathered}
\]
Together with \(G(R_--2S_+/a_--4m_+)>S_+\) from
\eqref{loc:allpars}, these give \eqref{loc:fresh} and (1).
The bounds in \eqref{loc:four} are convex and the lower
bound in \eqref{loc:secondb} is concave. Thus the affine
interpolants remain valid after subdivision. We take one
degree bound on each triangle and subdivide by midpoints
at most twelve times at the second shift.

For criterion \(-2\) return to \(r_0\) with the original
decomposition and \((\alpha,u)=(X_*,V_*)\). We use (1),
the systems in (2) with \(j=0\), or the last criterion of
Lemma~\ref{lem:large}. For each choice the strict inequalities
in \(b\) include \(b>1.30\) and give only lower bounds on \(b\).
Discard any choice for which an inequality independent of \(b\)
fails. For each remaining choice \(i\) write the inequalities as
\(b>c_{ij}\) and put
\[
 b_{\min}=\min_i\max_j\lceil c_{ij}\rceil .
\]
At every vertex require
\[
 b_{\min}<\min\{2.20,b_2,B_*+\chi_{r_0}(B_*-u_2)\}.
\]
By affine interpolation we may take a common \(b>b_{\min}\)
satisfying \eqref{loc:secondb} at \(s=r_0\) throughout the triangle.

\paragraph{Redundant inequalities.}
To compare the linear forms we first use the common domain
\[
 \begin{gathered}
 (\alpha,y_0,b,u,W,\ell)\in
 [.36,.70]\times[2.990,3]\times[1.30,2.20]\\
 {}\times[1,1.71]\times[4.25,4.40]\times[0,.038].
 \end{gathered}
\]
A lower bound can be omitted if another is smaller throughout
this domain. For a local inequality put
\(v=(\alpha,y_0,b,u,1,W,\ell)\). The relevant expression for
two coefficient vectors \(A,B\) is
\[
 \sigma A\cdot v+(1-\sigma)
 \left(A_7\ell+\frac G{G+r}B\cdot v\right).
\]
A pair \((A',B')\) may be omitted whenever, throughout the domain,
\[
 (A-A')\cdot v\le0,\qquad (B-B')\cdot v\le0,\qquad A_7\le A'_7.
\]
The same implication holds with \((B\cdot v)_+\) in place of
\(B\cdot v\), by monotonicity.

At the second shift, for fixed \(y_0,W,\ell,G,r\), we may
restrict this comparison to
\[
 [.39,.58]\times[1.60,2.15]\times[1,1.56]
       \quad\text{in }(\alpha,b,u),
\]
provided the triangle lies in this domain.

For the global inequalities we compare values at the vertices
both at \(u=1\) and at the original upper bound for \(u\).
At the latter bound a local inequality may be omitted if its
left side is nonnegative at \(\sigma=0\) and positive at
\(\sigma=.4\), using \(B\cdot v\) without taking its positive
part. This follows from affinity in \(\sigma\) and monotonicity
in \(u\).

With the original decomposition we may always take \(u\le V_*\).
For the new decomposition the direct estimate uses no such
omissions. All four bounds are at least one, since
\(t\le2/3\), \(c_*<.71\), \(I_{r_0}<.455\) and
\(r_0/r\le35/36\). Indeed \(\alpha_+\le c_*+2\cdot10^{-8}\) gives
\[
 z'\le c_*+72\cdot10^{-8},\qquad
 2-z'+I_{r_0}(c_*-z')\ge 2-c_*-1.455\cdot72\cdot10^{-8}>1.28 .
\]
When we retain the original decomposition, we replace the
affine interpolant for \(u\) by its pointwise minimum with
\(V_*\). This preserves the inequalities already proved and
implies the omitted ones.

\paragraph{Subdivision of the rectangles.}
Start with the 66 intervals \([i/1000,(i+1)/1000]\) for
\(154\le i\le219\), each with \([z_0,z_1]=[0,1]\).
If \(F_I=0\), stop. Otherwise verify \eqref{loc:allpars}
and \eqref{loc:longpars} and apply the criteria on each triangle.
When these do not suffice, bisect in \(z_*\) at even depths
and in \(\delta\) at odd depths, starting at depth zero.
For \(181\le i\le206\) start at depth 1. Along the branch
\(z_0=0\), start at least at the following depths.
\[
 \begin{array}{c|cc}
 i&185\text{--}189&190\text{--}205\\ \hline
 \text{depth}&3&4
 \end{array}
\]
There are at most eleven successive bisections. At depths
8 through 11 we subdivide the first triangle to depth 9.

Let \(t_{\min}\) be the least \(t_0\) among the vertices in
a given set of triangles. The initial choices of \(1000r\), in
order, are
\[
 \begin{array}{c|l}
 t_{\min}\ge.555&55,75,85,100,90,120\\
 .52\le t_{\min}<.555&75,90,85,100,120,55,95\\
 t_{\min}<.52&120,160,135,75,90,300
 \end{array}
\]
For \(t_{\min}\ge.54\) we next consider \(38,40,36,42\).
In all cases we continue with the following list, omitting
repetitions and shifts \(r\le r_0\),
\[
 1000r=120,75,135,90,55,130,70,145,110,160,
\]
followed by \(80,220,275\) at depths below 5. At depths 5
and above continue instead with
\[
 \begin{gathered}
 155,165,170,175,180,190,200,65,80,85,95,60,125,140,150,100,115,\\
 220,250,275,295,300,210,230,240,260,280,290 .
 \end{gathered}
\]
The rational calculation gives
\begin{center}
\begin{tabular}{lr}
\toprule
Final rectangles with \(F_I>0\)&244\\
Triangles excluded at \(r_0\)&131\,652\\
Triangles requiring a second shift&611\,524\\
Final triangles at the second shift&113\,789\\
\bottomrule
\end{tabular}
\end{center}
Every final comparison used to exclude a point is strict.
Both coordinates of each minimizer remain exact under subdivision.
\end{proof}

\paragraph{Reproduction of the finite calculations.}
With Python~3.10 or later, run
\texttt{python3 -B verify.py} in the directory
\texttt{ERH\_19\_22\_v3\_verification}.
The two options below give separate calculations.
\[
 \begin{array}{ll}
 \texttt{--arithmetic}&\text{rational inequalities and Laurent identities},\\
 \texttt{--modules}&\text{sixteen module inclusions over }\mathbb Q.
 \end{array}
\]
For the second calculation we used \textsc{Singular}~4.4.1
\cite{Singular}. The executable must be on the search path
or specified by the environment variable \texttt{SINGULAR}.

For the other calculations run \texttt{python3 -B} followed by
the indicated file name.
\[
 \begin{array}{ll}
 \texttt{ordinary.py}&\eqref{loc:threeordinary},\
       \text{Lemma~\ref{lem:twelve}}\\
 \texttt{initial\_terms.py}&\text{Lemma~\ref{lem:three}}\\
 \texttt{local\_lemmas.py}&\text{Lemmas~\ref{lem:sys19} and
                   \ref{lem:large}}\\
 \texttt{signed014.py}&\text{Lemma~\ref{lem:signed014}}\\
 \texttt{simultaneous.py}&\text{Lemma~\ref{lem:simultaneous}}\\
 \texttt{lift\_checks.py}&\text{Lemmas~\ref{lem:highjet} and
                    \ref{lem:highfour}}\\
 \texttt{comparison.py}&\text{Proposition~\ref{prop:old23}}
 \end{array}
\]
The scripts check the stated polynomial and rational calculations.
The passage to a limiting orbit and the order comparisons are
proved in the text.

\subsection{Sharpness for the original 23 systems}
\label{loc:optold}
In this subsection we determine how far one can go without the
additional estimates of Sections~\ref{loc:norm} and~\ref{loc:local}.
We retain the direct estimate, two restrictions on lengths,
sixteen module inclusions and seven systems of Laurent identities.
Here we optimize the differential inequalities themselves.
Proposition~\ref{prop:fixedopt} optimizes the subsequent estimate
for the first moment under specified counting inequalities.

For \(\theta\in\Theta\) write \(X=1/(2-\theta)\) and let
\(g'\ge0\). The bounds to be compared are
\begin{equation}\label{loc:oldobjective}
 \frac92-\frac{17}{6X},\qquad
 \frac{g'+4/3}{2X}.
\end{equation}
These are the exponents \(b_-(\theta)\) and
\(4/3-2\theta/3+(1-\theta/2)g'\) of the two evaluations.
We impose the following conditions.
\begin{enumerate}
\item For \(0\le\delta\le5/7\) and \(F=X\delta-g'-d(\delta)>0\),
take
\[
 0\le\Delta\le F,\quad S=F-\Delta,\quad
 D_1=d(\delta)+\Delta,\quad D_0=d(\delta)+F,\quad R=2X .
\]
Let \((\beta,w)\) range over \eqref{loc:params}. With \(m,p\)
as in Section~\ref{loc:red}, take
\[
 p-m\le x\le2m,\qquad (t,\alpha)\in\mathcal T_r,\qquad
 mt\ge a_0=(1-x)/2 .
\]
We use the coordinates of \eqref{loc:alpha} without assuming
that the pair arises from a polynomial.
\item Choose an admissible \(r_0\). For every pair
\((t_0,\alpha_0)\) in (1) still possible at \(r_0\), choose an
admissible \(r>r_0\) such that every pair \((t,\alpha)\)
in (1) at \(r\) satisfying \eqref{loc:transfer} is excluded.

The second shift may depend on the first pair. At either shift
we use \eqref{loc:exactsplit} or Lemma~\ref{lem:samedecomposition}.
The minimizing coordinate is \(\alpha\) itself. We may take
the exact parameters
\[
 y_0=p/m,\qquad W=2X/m,\qquad\ell=S/(rm).
\]
\item Exclusion uses alternatives (1)--(3) of Proposition~\ref{loc:finite} or
Lemma~\ref{lem:twolength}. In (2) and (3) use exactly the
indicated systems with their specified generators, targets
and identities on their prescribed subintervals or refinements.
\end{enumerate}
In this comparison we use the following original length bounds.
At the first shift take
\[
 \alpha_+=\left\lceil\frac{W+\ell-y_0}2\right\rceil .
\]
At the second shift take just the second entry in the minimum
in \eqref{loc:groups}. At either shift use only the first
entry in the maximum defining \(t_-\) in \eqref{eq:trianglepars}.
Use \eqref{loc:allpars} without \(Z_r,P_r,\Pi_*,5\alpha_+<y_0\),
and require \(2\alpha_+<y_0-1\) and \(3\alpha_+<y_0\).
Use \eqref{loc:secondb} only at \(s=r\), and use
\(H_f+\lambda(H_f-g_f)\) in \eqref{loc:logtest}.
The corresponding exact parameters omit rounding.

For the first length bound, suppose \(\nu_r(N)>rm\alpha_+\).
Since \((1+N)V=N^3-Y\), we have
\(\nu_r(V)>3rm\alpha_+\). Through \(T^8\),
\[
 Q=Q_1(1-Y)+Y^2Q,\qquad Q_1=I(1-N+N^2-V).
\]
At length \(w\), \(Q_1\) is absent. Since
\(Y(1-N)=(1-N^2)A-1+N\), we have
\[
 IY(1-N)\preceq4,\qquad b_{IY(1-N)}(w)\ge G(w-4m)>S_+\ge\beta .
\]
The other terms \(Y^2Q,IYN^2,IYV\) have orders at \(r\)
strictly greater than \(rm(y_0+2\alpha_+)\ge rw+\beta\).
This contradicts \(b_Q(w)\le\beta\). The remaining length
bounds follow as in Sections~\ref{loc:norm} and~\ref{loc:long}.

A shift is admissible if it satisfies the length and separation
inequalities of the estimate being applied.

\begin{proposition}\label{prop:old23}
The least possible maximum in \eqref{loc:oldobjective} for
this comparison is
\[
 B_{\rm o}=\frac{159812}{185229}=.8627806660944\ldots .
\]
The unique minimizing pair is
\[
 (X_{\rm o},g_{\rm o})=(61743/79261,9X_{\rm o}-7).
\]
In particular \(b_\dagger<B_{\rm o}<b_*\).
\end{proposition}

\begin{proof}
\emph{Lower bound.}
Let
\[
 \delta_{\rm o}=\frac{20}{99},\quad d_{\rm o}=\frac{40}{273},\quad
 X_{\rm o}=\frac{7-d_{\rm o}}{9-\delta_{\rm o}}.
\]
The two entries of \eqref{loc:oldobjective} equal \(B_{\rm o}\)
at the stated pair. Moreover,
\[
 \max\left\{\frac92-\frac{17}{6X},\frac{g'+4/3}{2X}\right\}
 \le B_{\rm o}
 \ \Longrightarrow\
 X\le X_{\rm o},\qquad g'\le2XB_{\rm o}-4/3 .
\]
Consequently
\[
 X\delta_{\rm o}-g'-d_{\rm o}\ge
 (X_{\rm o}-X)(2B_{\rm o}-\delta_{\rm o})\ge0,
\]
and \(X\delta_{\rm o}-g'-d_{\rm o}=0\) only at
\((X,g')=(X_{\rm o},g_{\rm o})\).

If the left side is positive, take \(\delta=\delta_{\rm o}\),
\(\Delta=\beta=0,\ w=2X,\ x=2m\). For every shift use
\begin{equation}\label{loc:oldpoint}
 m=\frac{33}{91},\qquad p/m=3,\qquad
 t=\alpha=T_*=\frac{25}{48},\qquad
 u=2-T_*=\frac{71}{48},\qquad b=\frac{43}{24}.
\end{equation}
Indeed \((2e-\delta)/(e-\delta)=58/25\) and
\(b=3-(58/25)T_*\). The minimum inequalities hold
simultaneously since \(r\alpha=rT_*\). The ordinary lower
endpoint at \(t=\alpha\) is \(25/58<T_*\), and
\[
 a_0/m=25/66<T_*<4/7,\quad\qquad
 \max\{3+2T_*,T_*+18/5\}<\frac{176}{113m}\le W .
\]
Thus \eqref{loc:oldpoint} satisfies the two restrictions on the
minimizing length and is not excluded by the direct estimate.
Changing the shift does not lower \(u\) or raise \(b\), by
\eqref{loc:four} and the first entry in \eqref{loc:secondb}.

For each of the sixteen systems, take the generator in the
following list, in system order, starting at zero within each system.
\[
 (14,7,10,18,0,1,3,16,25,37,41,4,8,20,9,38).
\]
One term in each of the two supports of that generator gives
the following upper bounds.
\[
 \begin{array}{cccc}
 \toprule
 \text{systems}& V_f\text{ contains}&U_f\text{ contains}&H_f-g_f\text{ at most}\\
 \midrule
 3,15&(9,1,1)&(0,1,4)&10T_*+b-7=0\\
 5,6 &(2,0,5)&(0,0,5)&2T_*+5b-10=0\\
 \text{others}&(6,1,1)&(1,2,2)&8T_*+b-6=-1/24\\
 \bottomrule
 \end{array}
\]
For systems \(17,\ldots,23\) the polygon on the first subinterval
contains \((T_*,9/5)\). Use the respective generator indices
\((0,0,14,14,18,1,15)\) in the first sums of \eqref{loc:laurent},
with \(j=0\) and the following pairs \((i,k)\).
\[
 (-1,-4),\ (-1,-6),\ (-3,-8),\ (-3,-8),\ (-3,-6),\
 (0,-6),\ (-4,-4).
\]
Substitution gives, in order,
\[
 \begin{aligned}
 -iT_*-9k/5-H_f&=
 (1/30,1/20,1/15,1/15,97/240,1/20,13/40),\\
 g_f-H_f&=(5/16,5/24,5/48,5/48,1/24,1/4,1/24).
 \end{aligned}
\]
Thus \eqref{loc:logtest} fails for every \(\lambda\ge0\).
The same obstructions persist if \(y_0,b\) decrease, \(u,W\)
increase or \(\ell\) increases. This proves necessity, even if
we permit arbitrarily many consistent minimizing pairs at
different shifts.

\emph{Attainment.}
Put \(X=X_{\rm o}\), \(g'=g_{\rm o}\),
\(\theta=44225/61743\) and \(F=X\delta-g'-d(\delta)\).
Since \(F(.170)<0<F(.198)\), \(F(\delta_{\rm o})=0\) and
\(F''<0\), only \(.170<\delta<\delta_{\rm o}\) is needed.
We give the calculation near the zero of \(F\) explicitly.

Suppose \(.198\le\delta<\delta_{\rm o}\) and
\(.510\le t\le\alpha\le.540\) at the second shift \(r=.09\),
with \(t_0\le2/3,\ B_*\ge1.710\) in \eqref{loc:groups}
and initial \(G\ge.09\). Since the annular exponents are
nonnegative, we may take \(G=.09\) in the degree estimates. Put
\[
 \begin{gathered}
 \rho_*=\frac{150}{(15-6\delta_{\rm o})^2}-X,\quad
 q=\alpha-t,\quad K=\frac1r+\frac1G=\frac{200}9,\quad
 \kappa_*=\frac3{2\delta}+\frac1{e-\delta},\\
 Y_*=\frac pm=3-\frac{\kappa_*\Delta}m,\qquad
 H_*=\frac{2e-\delta}{e-\delta},\quad I_*=\frac{2r}\delta,\quad
 J_*=\frac{2r}{e-\delta}.
 \end{gathered}
\]
The tangent at \(\delta_{\rm o}\) gives
\(F\le\rho_*(\delta_{\rm o}-\delta)<.0000405\). Consequently
\[
 .3619<m<.3628,\quad Y_*>2.9989,\quad
 2.31<H_*<2.32,\quad I_*<.91,\quad J_*<.286 .
\]
We can use the exact bounds
\(u=2-t+I_*q<1.518,\ b=Y_*-H_*t-J_*q\).
Indeed the coefficient before rounding in \eqref{loc:secondb}
exceeds \(.59\), and
\[
 1.710+.59(1.710-1.518)>3-2.31\cdot.510\ge b.
\]
Here we have kept the original split and applied
\eqref{loc:twoaffine} with \(p/m\) at the second shift.

Use the exact \(W=2X/m,\ \ell=S/(rm)\) and \(y_0=Y_*\).
For systems \(3,6,10\), the condition in \eqref{loc:tests}
is \(mD>k'KS\) for every support difference \(D\),
where \(k'=3,6,3\), respectively.
On \(.518\le t\le\alpha\le.5225\) isolate
\[
 D_3=9\alpha+Y_*+b-u-8,\qquad D_6=2\alpha+5b-10 .
\]
Then
\begin{align*}
 m(5D_3+4D_6)-39KS
 &=m(58-25H_*)t-30\kappa_*\Delta\\
 &\quad{}+m(53-5I_*-25J_*)q-39KS\\
 &>(\delta_{\rm o}-\delta)+591\Delta+14q>0.
\end{align*}
For the last line use \(S\le\rho_*(\delta_{\rm o}-\delta)-\Delta\),
\(58-25H_*=25e(\delta_{\rm o}-\delta)/((e-\delta_{\rm o})(e-\delta))\)
and the bounds above. Thus \(mD_3>3KS\) or \(mD_6>6KS\).

For all other differences substitute
\[
 Y_*=2.9989,\quad b=2.9989-2.32t-.286q,\quad u=2-t+.91q
\]
as lower, lower and upper bounds, respectively.
Check \(.3619D>k'K\cdot.0000405\) at all vertices of the
indicated intersections with \(.510\le t\le\alpha\le.540\).
\[
 \begin{array}{lcr}
 \toprule
 \text{additional conditions}&\text{system}&\text{differences}\\
 \midrule
 t\le.518&6&529\\
 .518\le t\le.536,\quad\alpha\ge.5225&3&350\\
 t\ge.536&10&1060\\
 .518\le t\le\alpha\le.5225&3&349\ \text{apart from }D_3\\
 .518\le t\le\alpha\le.5225&6&528\ \text{apart from }D_6\\
 \bottomrule
 \end{array}
\]
This verifies one complete system at every such point.

On the remaining triangles use only systems 1--23, the direct
estimate and Lemma~\ref{lem:twolength}. Take
\(r_0=.029\). In \eqref{loc:cell} take \(R_-=R_+=2X\)
and use thousandths in place of millionths for \(G\), keeping
the subtraction of \(10^{-8}\) inside the integer part.
Take \(.001<\sigma<.4\) in the local inequalities. The program
restricts the shifts further by
\[
 r(m_+\alpha_+-1/8)<\min\{G/8,\ a_-/16-a_+m_+(3-y_0)/2\}.
\]
Start with \([.170,\delta_{\rm o}]\) at spacings \(.001\),
shortening the last interval. Replace \(F_I\) by the positive
part of the larger endpoint value of \(F\), rounded up, on
intervals of monotonicity. On the remaining interval use the
larger endpoint value of the tangent at \(.18724\), rounded up.

We retain the original decomposition throughout. We first
seek a second shift for the full set of triangles and then
for each subset. The choices, in order, are
\[
\begin{array}{c|l|l}
 &1000r&\text{additional subdivisions in }t\\ \hline
 a_-\ge.198&90,70,110,130,55&.44,.45,\ldots,.52\\
 a_-<.198&70,55,90,110,130,45,60,80&\text{none}
\end{array}
\]
In both cases divide at \(t=X_*\). Put \(z_*=\Delta/F\).
For \(a_-\ge.198\) bisect in \(z_*\) at depths divisible by
three and in \(\delta\) otherwise. For \(a_-<.198\) alternate
the bisections, beginning with \(z_*\). Start at depth one
for \(.188\le a_-<.194\).

We use at most nine bisections. The first triangle subdivision
has depth 8, increasing to 9 from bisection depth 7 onwards.
The second has depth 13.

The calculation in \texttt{comparison.py} gives
\[
 \begin{array}{lr}
 \toprule
 \text{Rectangles with }F_I>0&77\\
 \text{First triangles excluded at }r_0&28\,811\\
 \text{First triangles requiring a second shift}&18\,213\\
 \text{Final triangles at the second shift}&27\,021\\
 \text{Of these, triangles covered by the estimate near }\delta_{\rm o}&64\\
 \bottomrule
 \end{array}
\]
This proves attainment.

Finally, at \(X_c=R/2\) of \eqref{eq:newconstants} one has
\[
 f(\delta_{\rm o})=(9-\delta_{\rm o})(X_{\rm o}-X_c)>0.
\]
To test the extremal configuration
\(\Delta=\beta=0,\ w=2X_c\), apply \eqref{eq:rectanglecount}
with any \(P\) containing \((\delta_{\rm o},1/2)\).
This count holds for every such \(P\) independently of
\(\Delta\). Since \(F_I>0\) and \(z_0\le1/2\le z_1\),
\(p_P,q_P\ge F_I/2>0\). Hence
\[
 \#\{i:M_i(2X_c)\ge T^{X_c\delta_{\rm o}}\}
 \le T^{1-d_{\rm o}-p_P}<T^{1-d_{\rm o}} .
\]
Thus the extremal configuration above violates the stronger
counting inequality.
\end{proof}

\section{Proof of the improved zero-free half-plane}\label{sec:strictproof}
In this section we prove the nonprincipal estimate
\eqref{eq:strictnp} by comparing the upper bound of
Section~\ref{loc:long} with the alternatives of
Proposition~\ref{loc:finite}. We then combine the result with
the reflected estimate of Section~\ref{sec:prescribed}.

\begin{proof}[Proof of Proposition~\ref{prop:strictnp}]
Choose a final rectangle containing \((\delta,z_*)\).
Since \(f(\delta)>0\), we have \(F_I>0\).
Apply Proposition~\ref{loc:finite} at the first pair.
If a second shift is needed, choose it after fixing this pair
and on the same limiting orbit. By \eqref{loc:transfer} the new
pair belongs to \eqref{loc:region}. At each shift we use the
decomposition specified in the proposition. On returning to
\(r_0\) we use \eqref{loc:secondb} at \(s=r_0\).

In case (1), \eqref{loc:longbound} and \eqref{loc:moving} give
\[
 rw+\beta\ge\nu_r(\ee)\ge rm\min\{\alpha+2b,y_0+b\}
                >rm(W+\ell)\ge rw+\beta,
\]
a contradiction. In case (3), \eqref{loc:peak} and
Lemma~\ref{loc:disc} give
\[
 x\ge\alpha,\quad z\ge b,\quad x+2z\le C
 \quad\Longrightarrow\quad
 C\ge\alpha+2b,\quad (x,z)\in\mathcal P(D')
\]
for some subinterval \(D'\), contrary to Lemma~\ref{loc:localtest}.

Case (4) contradicts one of Lemmas~\ref{lem:fourlength},
\ref{lem:twelve}, \ref{lem:three}, \ref{lem:sys19},
\ref{lem:large}, \ref{lem:simultaneous}, \ref{lem:signed014},
\ref{lem:highjet} and~\ref{lem:highfour}.

It remains to treat case (2). Set \(s=\sigma r,\ F=[E^kL^j]\).
By \eqref{loc:sufficient},
\[
 \nu_r(\ee)\ge rm\min(\alpha+2b,y_0+b),\qquad
 \nu_r([L])\ge rm\min(6b,4y_0).
\]
Consequently,
\[
 \begin{aligned}
 \frac{\nu_r(F)}{rm}+3j\alpha
 &\ge k\min(\alpha+2b,y_0+b)+j\min(3\alpha+6b,3\alpha+4y_0)\\
 &\ge(k+3j)H_2 .
 \end{aligned}
\]
Lemma~\ref{loc:integrate} or Lemma~\ref{loc:second}, concavity,
\eqref{loc:tests} and \eqref{loc:moving} give
\begin{align*}
 \nu_s(F)+3jsm\alpha
&\ge (1-\sigma)\nu_0(F)+\sigma\big(\nu_r(F)+3jrm\alpha\big)\\
 &\ge rm(k+3j)\big((1-\sigma)D_{\mathcal F}+\sigma H_2\big)\\
 &> rm(k+3j)(\sigma W+\ell)\ge (k+3j)(sw+\beta).
\end{align*}
For \(j=0\) this contradicts \eqref{loc:longbound} by
\(\nu_s(\ee^k)=k\nu_s(\ee)\).

For \(j>0\) put \(v=\nu_s(\ee)\le sw+\beta\).
The last inequality in \eqref{loc:tests} gives \(smH_1>sw+\beta\).
By concavity and the nonnegativity of the orders at \(s=0\),
\[
  \nu_s(YB)\ge sm(y_0+b)>v,\qquad
  \nu_s(N^3Y^4)\ge sm(3\alpha+4y_0)>3v .
\]
Expand the identity
\[
          N^{3j}F=\ee^k\big((\ee+YB)^3-N^3Y^4\big)^j .
\]
Since \(\nu_s(\ee^a)=av\) for \(a\ge1\), the unique term of least
order in this expansion is \(\ee^{k+3j}\). Thus
\[
 (k+3j)v=\nu_s(N^{3j}F)
     \ge \nu_s(F)+3jsm\alpha>(k+3j)(sw+\beta),
\]
again a contradiction.

This proves \eqref{eq:strictnp}.
\end{proof}

\paragraph{The count in Proposition~\ref{prop:fixedopt}.}
Let \(P=I\times[z_0,z_1]\) be a final rectangle and
\(\delta\in I\) the limiting density of a class as in
Section~\ref{loc:red}. Fix a smooth annular weight. Take
\(M_i(R)\) to be the supremum of the absolute values of its
inverse sums on orbit \(i\), over lengths at most \(T^R\) and
modulations \(|t|\le T^{\kappa/20}\), where
\[
 Z^{1/100}\le T\le U_0 Z^{o(1)},\qquad q_X\le Z^{1+o(1)} .
\]
We retain the twist by \(X\) and restore the other omitted Euler
factors of product norm at most \(Z^5\) as in
Section~\ref{ss:large-inverse}. The arithmetic form of
\eqref{eq:rectanglecount} is
\[
 \#\{i:M_i(R)>T^{R\delta/2-q_P}\}
       \le q_X T^{1-d(\delta)-p_P+o(1)} .
\]
For \(F_I=0\) this follows from the original density estimate.
Otherwise, if the bound fails by a fixed power, dyadic
subdivision gives a class with
\[
 0\le D_1-d(\delta)\le p_P,\qquad
 w\le R,\qquad \beta+(R-w)\delta/2\le q_P .
\]
In particular
\[
 w\ge R_--2q_P/a_-,\qquad sw+\beta\le sR+q_P\qquad(s\ge0).
\]
These are the bounds in \eqref{loc:cell}--\eqref{loc:longpars}
with \(S_+=q_P\). Take limits in the order of
Section~\ref{ss:densitylimits}. The detector and the moment
estimates apply as before. For a fixed excess in the mixed
moment exponent the exceptional proportion is
\(\ll q_X^{-1/6}T^{-\ep+o(1)}\) for some \(\ep>0\).

The same contradiction proves the count. The two separate
bounds supplied by \(P\) suffice even at a common endpoint
of rectangles. Neither \(D_1\le D_0\) nor \(f(\delta)>0\)
is required here.

\begin{proof}[Proof of Theorem~\ref{thm:strict}]
Take $\theta=\theta_c$ in both evaluations of
Section~\ref{sec:prescribed}. By Theorem~\ref{thm:prescribed}
we can take $\sigma_0=7/8$ in Proposition~\ref{prop:phprincipal}.
The principal error and zero frequencies satisfy
\[
 \frac{E(7/8)+D(M_0/Z)^{1/6}}{\sqrt{DU_0}}
 = Z^{(82\theta-59)/120}+Z^{(5\theta-4)/6}\ll1 .
\]
By Proposition~\ref{prop:dualestimate} and \eqref{eq:strictnp},
\[
 \mathcal I_I(Z)\al
 D^{-11/12}\bigl(\sqrt{DU}+\sqrt{DU_0}\,U_0^g\bigr)
 \ll Z^{b_\dagger-5/6}.
\]
Indeed $4/3-2\theta/3+h_0g=b_-(\theta)=b_\dagger$.
Apply \eqref{eq:mellincriterion} for every $I$ and use conjugation
to obtain the assertion also for $\psi_0$.
\end{proof}

\section{Descent and unitary Weil representations}\label{sec:descent}
In this section we descend the estimates of
Sections~\ref{sec:prescribed} and~\ref{sec:strictproof}
from \(F(\mu_{12})\) to \(F\). Since \(b_\dagger\) is independent
of the field, the resulting Hecke bound applies to every unitary
inducing character in the proof for \(W_F\).

\subsection{Descent of Hecke characters}\label{ss:heckedescent}
In this subsection we prove the Hecke assertion of
Theorem~\ref{thm:main}. We first factor the \(L\)-function of
the pullback. Theorem~\ref{thm:strict} applies to characters
of infinite order modulo norm powers, and
Section~\ref{ss:finiteorder} treats the other characters.

\begin{proof}[Proof of Theorem~\ref{thm:main}(1)]
Let $F$ be a number field and put
\[
 K=F(\mu_{12}),\qquad G=\operatorname{Gal}(K/F)
                        \subset(\Z/12\Z)^\times .
\]
Let \(\omega\) be a unitary Hecke character of \(F\).
Under reciprocity, restriction gives
\(\omega|_{W_K}\leftrightarrow\omega\circ\N_{K/F}\)
\cite[(1.2.2)]{TateWeil}. Since \(G\) is abelian,
\[
 \operatorname{Ind}_{W_K}^{W_F}(\omega|_{W_K})
  \simeq\omega\otimes\C[G]
  \simeq\bigoplus_{\nu\in\widehat G}\omega\nu
\]
Local induction \cite[(2.3.5), (3.3.1)--(3.3.2)]{TateWeil}
therefore gives
\[
 L_K(s,\omega\circ\N_{K/F})=\prod_{\nu\in\widehat G}L_F(s,\omega\nu).
\]

For clarity, fix a finite \(v\), a place \(w\mid v\) and write
\(D_v,I_v\subset G\) for the decomposition and inertia groups.
Let \(J_v\subset W_{F_v}\) be local inertia. If
\(\omega_v|_{\ker(J_v\to I_v)}\ne1\), the factors at \(v\) on
both sides equal \(1\). Otherwise choose \(\nu_0\) so that
\((\omega\nu_0)_v\) is unramified. Such a character exists since
every character of \(I_v\) extends to \(G\). Thus
\[
 \{\nu\in\widehat G:(\omega\nu)_v\text{ unramified}\}
   =\nu_0\widehat{G/I_v}.
\]
Put \(a=(\omega\nu_0)_v(\pi_v)\), \(f=|D_v/I_v|\).
The local denominators multiply to
\[
 \prod_{\zeta^f=1}(1-a\zeta q_v^{-s})^{[G:D_v]}
       =(1-a^f q_v^{-fs})^{[G:D_v]} .
\]
Here $a^f$ is the Frobenius value of the restriction at $w$,
as every $\nu\in\widehat G$ is trivial on $W_K$. This is the denominator for
the $[G:D_v]$ places above $v$.

Suppose $\omega$ has infinite order modulo norm powers.
Every factor on the right is entire by Section~\ref{sec:not}.
Indeed, for $a=\operatorname{ord}(\nu)$,
\[
 \omega\nu=\N_F^{\ii t}\quad\Longrightarrow\quad
 \omega^a=\N_F^{\ii at},
\]
contrary to the hypothesis.
The pullback also has infinite order modulo norm powers,
since restriction to the diagonally embedded id\`ele classes gives
\[
 (\omega\circ\N_{K/F})^a=\N_K^{\ii t}
 \quad\Longrightarrow\quad
 \omega^{a[K:F]}=\N_F^{\ii t[K:F]} .
\]
Here $a$ is a positive integer. Choose $S$ as in
Section~\ref{sec:not} for this pullback. Theorems~\ref{thm:prescribed}
and~\ref{thm:strict} give
\[
 0\ne L_K(s,\omega\circ\N_{K/F})
    =\prod_{\nu\in\widehat G}L_F(s,\omega\nu)
 \qquad(\Re s>b_\dagger).
\]
Indeed conjugation preserves the real parts of zeros, and
the omitted finite Euler factors are regular and nonzero
on $\Re s>0$. The factor with $\nu=1$ gives the assertion.

Finally let $\omega=\chi\N_F^{\ii t}$ with $\chi$ of finite
order. Then
\[
 L_F(s,\omega)=L_F(s-\ii t,\chi).
\]
Apply \cite[Theorem~1.1 and Corollary~1.2]{E} in
$1/2<\Re s<1$, Section~\ref{ss:finiteorder} on $\Re s=1$,
and absolute convergence for $\Re s>1$. The only possible pole
is the simple pole at $s=1+\ii t$ when $\chi=1$.
\end{proof}

\subsection{Induction of Weil representations}\label{ss:weilinduction}
In this subsection we apply the Hecke result of
Section~\ref{ss:heckedescent} over finite extensions of $F$.
We follow Hu's unitary induction argument
\cite[Lemma~9.1 and Proposition~9.2]{Hu}. As in
\cite[\S8.2]{Gao13}, Frobenius reciprocity gives the order
at \(s=1+\ii t\). For the order relation above a fixed
Hecke character and its consequence in the open strip, see
\cite[Theorem~9.3 and Corollary~9.4(2)]{V}.

\begin{proof}[Proof of Theorem~\ref{thm:main}(2)]
Let $V$ be a finite-dimensional continuous unitary representation
of $W_F$. By \cite[Proposition~(2.3.1)]{TateWeil},
\[
 [V]=\sum_i n_i
  [\operatorname{Ind}_{W_{F_i}}^{W_F}\chi_i],\qquad n_i\in\Z,
\]
for finite extensions $F_i/F$ and quasicharacters $\chi_i$.
By compactness of the norm-one id\`ele class group
\cite[\S4.3]{TateThesis}, \(|\chi_i|\) factors through
\(\N_{F_i}\). Write
\[
 \begin{aligned}
 \chi_i&=\chi_i^0\N_{F_i}^{u_i},
       &|\chi_i^0|&=1,\quad u_i\in\mathbb R,\\
 V_i&=\operatorname{Ind}_{W_{F_i}}^{W_F}\chi_i^0,
       &\operatorname{Ind}_{W_{F_i}}^{W_F}\chi_i
             &\simeq V_i\otimes\N_F^{u_i}.
 \end{aligned}
\]
Here \(\N_F|_{W_{F_i}}=\N_{F_i}\). The orthogonal sum over the
cosets gives an invariant inner product on \(V_i\).

If $U$ is an irreducible constituent of
$V_i\otimes\N_F^{u_i}$, then
\[
 |\det U(w)|=\N_F(w)^{u_i\dim U}.
\]
For $u_i\ne0$ this is nonconstant, so $U$ cannot occur in a
unitary representation. Comparing irreducible multiplicities
in the Grothendieck group gives
\[
 [V]=\sum_{i:\,u_i=0}n_i[V_i].
\]

Let \(\Sigma\) be a finite set containing the archimedean
places and all primes
ramified in \(V\), the \(F_i/F\) or the \(\chi_i^0\).
Write \(\Sigma_i\) for the places of \(F_i\) over \(\Sigma\).
For \(\p\notin\Sigma\) let \(\operatorname{Frob}_{\p}\) lift the
inverse of arithmetic Frobenius. In Tate's convention
\cite[(1.4.1), (3.3.1)--(3.3.2)]{TateWeil},
\[
 |\operatorname{Frob}_{\p}|=q_\p^{-1},\qquad
 \N_F=|\cdot|^{-1}.
\]
The cycles of \(\operatorname{Frob}_{\p}\) on \(W_F/W_{F_i}\) give
\[
 \det(1-X\operatorname{Frob}_{\p}\mid V_i)
 =\prod_{\mathfrak P\mid\p}
 (1-\chi_i^0(\mathfrak P)X^{f(\mathfrak P/\p)}).
\]
Let \(T_f\) denote the action on the subspace corresponding
to a cycle of length \(f=f(\mathfrak P/\p)\). Its successive
multipliers \(c_j\) satisfy
\[
 \prod_{j=1}^f c_j=\chi_i^0(\mathfrak P),\qquad
 \det(1-XT_f)=1-\chi_i^0(\mathfrak P)X^f .
\]
Taking \(X=q_\p^{-s}\) gives the induction formula
\cite[(2.3.5), (3.5.3)]{TateWeil},
\[
 L_F^\Sigma(s,V)=
   \prod_{i:\,u_i=0}L_{F_i}^{\Sigma_i}(s,\chi_i^0)^{n_i}
 \qquad(\Re s>1),
\]
and hence meromorphic continuation. The Frobenius eigenvalues
on inertia invariants have modulus one. Restoring the omitted
finite factors therefore gives
\[
 \ord_s L_F(s,V)=\sum_{i:\,u_i=0} n_i\ord_s L_{F_i}(s,\chi_i^0)
 \qquad(\Re s>0).
\]
For \(\Re s>b_\dagger\), part (1) makes each summand zero
off the line \(\Re s=1\).
On that line use $\N_F|_{W_{F_i}}=\N_{F_i}$ and Frobenius
reciprocity as in \mbox{\cite[Proposition~9.2, (9.6)]{Hu}} to obtain
\begin{align*}
 -\ord_{1+\ii t}L_F(s,V)
 &=\sum_{i:\,u_i=0} n_i\one_{\chi_i^0=\N_{F_i}^{\ii t}}\\
 &=\sum_{i:\,u_i=0} n_i
   \dim\operatorname{Hom}_{W_F}\bigl(\N_F^{\ii t},
       \operatorname{Ind}_{W_{F_i}}^{W_F}\chi_i^0\bigr)
 =m_V(t).
\end{align*}
Finite-dimensional unitary representations are completely
reducible. Thus the multiplicity of $\N_F^{\ii t}$ extends
additively to virtual unitary representations, including the
terms with $n_i<0$.
\end{proof}

\appendix
\bookmarksetup{startatroot}
\section{The quadratic large sieve for the prescribed generators}
\label{app:exterior-quadratic}

In this appendix we prove \eqref{eq:cubquadsieve} for the generators
of Section~\ref{sec:not}. We follow Goldmakher and Louvel
\cite[Theorems~1.1 and~4.1, Lemma~4.2]{GL} and give the induction
for these generators. Its main step is the cancellation of the two
residues in \eqref{eq:qs-squares} on their common range.

We retain \(K\) and \(S\) and put \(\mathfrak s=\prod_{\p\in S_f}\p\).
For every nonzero integral ideal \(a\) of \(\mathcal O_K\), including
those supported in \(S_f\), write \(q_a=\N a\).
We identify exterior ideals with the ideals prime to \(\mathfrak s\).
A star denotes summation over squarefree exterior ideals.

\begin{theorem}\label{thm:exterior-quadratic}
For \(M,N\ge1\), \(\ep>0\) and arbitrary complex coefficients
\(\lambda_b\) on squarefree exterior ideals of norm at most \(N\),
\[
 \sum_{q_a\le M}^{*}
    \left|\sum_{q_b\le N}^{*}\lambda_b\chi_a(b)^3\right|^2
 \ll_{K,S,\ep}(2MN)^\ep(M+N)\sum_b|\lambda_b|^2 .
\]
Here \(\chi_a(b)^3=0\) if \((a,b)\ne1\).
\end{theorem}

\begin{proof}
Put \(\theta_b(a)=\chi_a(b)^3\) and denote the supremum of the
left-hand side over \(\|\lambda\|_2=1\) by \(\mathcal B(M,N)\).
By \cite[Proposition~3.1(ii)--(iii), (3.1)]{Hu} and duality,
\[
 \theta_b(a)=\theta_a(b),\qquad \mathcal B(M,N)=\mathcal B(N,M).
\]

Write \(X=2MN\). In this proof \(D\al_X E\) means
\(D\ll_\ep X^\ep E\) for every \(\ep>0\), with \(K,S\) and the
auxiliary parameters fixed. Consider the estimates
\[
 (E_\alpha)\qquad \mathcal B(M,N)\al_X M+N^\alpha
                    \qquad(M,N\ge1).
\]
We prove \(E_2\) and the implication
\[
 E_\alpha\ \Longrightarrow\ E_{2-1/\alpha}\qquad(1<\alpha\le2).
\]

\subsection{The primitive quadratic character}
In this subsection we use the generators of Section~\ref{sec:not}
to compute the primitive character in \eqref{eq:qs-reflection}.
We group the indices by their local square classes so that this
character is trivial at every place of \(S\).

For squarefree exterior \(b\), let \(\eta_b\) be the quadratic
character of \(K(\sqrt{\ell(b)})/K\), where \(\ell(b)\) is the
prescribed generator. By the power residue formula and
skew-symmetry \cite[Ch.~VIII, 5.1--5.5, 5.7--5.9]{Milne},
\[
 \eta_{b,\p}(\varpi_\p)=\chi_\p(\ell(b))^3
       \quad(\p\nmid b\mathfrak s),\qquad
 \eta_{b,\p}(t)=\chi_\p(t)^{-3}
       \quad(\p\mid b,\ t\in\mathcal O_\p^\times).
\]
Indeed \(\ord_\p\ell(b)=1\) for \(\p\mid b\), and the residue
characteristic is odd. The second character factors through
\((\mathcal O_K/\p)^\times\) and has order two. Thus the exterior
conductor is \(b\) and \(\eta_b(a)=\theta_b(a)\) on exterior ideals,
with value zero at ideals not prime to \(b\). For \(b=1\) the
character is trivial.

By Section~\ref{ss:generators}, the map
\[
 b\longmapsto [b]=[\ell(b)]\in K_S^\times/K_S^{\times2}
\]
is multiplicative with finite image. By Cauchy's inequality it
suffices to consider one class. For distinct indices in it write
\[
 b_1=gu,\quad b_2=gv,\quad g=(b_1,b_2),\quad
 F=uv,\quad G=g\mathfrak s .
\]
The ideals \(g,u,v\) are squarefree and pairwise coprime. Put
\(\xi=\eta_{uv}\). Then
\[
 [u]=[v],\qquad [uv]=1,\qquad
 \xi_w=1\ (w\in S),\qquad \mathfrak f_\xi=F\ne1 .
\]
In particular \(\xi\) is nonprincipal. For exterior \(a\),
\[
 \theta_{b_1}(a)\overline{\theta_{b_2}(a)}
    =\one_{(a,g)=1}\xi(a),\qquad
 \xi(a)=\theta_u(a)\theta_v(a).
\]

\subsection{Reflection and the initial bound}\label{ss:qs-reflect}
In this subsection we derive the reflection formula for
Theorem~\ref{thm:exterior-quadratic} and prove \(E_2\).
We use the strip bounds of Section~\ref{sec:not} for each fixed
character. Compare \cite[Lemma~3.2]{GL}.

Fix a nonnegative \(W\in C_c^\infty([0,\infty))\) with \(W=1\)
on \([0,1]\). Put
\[
 \mathcal G(s)=|d_K|^{s/2}(2\pi)^{-r_2s}\Gamma(s)^{r_2},
 \qquad
 \widehat{W^\vee}(s)=\widehat W(1-s)
                       \frac{\mathcal G(s)}{\mathcal G(1-s)},
\]
where \(d_K\) is the discriminant of \(K\),
\(r_2=[K:\mathbb Q]/2\) and
\(\widehat W(s)=\int_0^\infty W(x)x^s\,dx/x\).
Integration by parts gives
\[
 s\widehat W(s)=-\int_0^\infty W'(x)x^s\,dx,\qquad
 \operatorname*{Res}_{s=0}\widehat W(s)=1 .
\]
The integral is entire and rapidly decreasing in closed vertical
strips since \(W'\in C_c^\infty((0,\infty))\). The zero of
\(1/\mathcal G(1-s)\) at \(s=1\) cancels the pole of \(\widehat W(1-s)\).
By Stirling's formula, \(\widehat{W^\vee}\) is holomorphic and
rapidly decreasing in closed vertical strips in \(\Re s>0\).
Mellin inversion gives
\[
 W^\vee(x)\ll_\delta x^{-\delta}\quad(\delta>0),\qquad
 \widehat{W^\vee}(1/2)=\widehat W(1/2).
\]

We record two elementary estimates used also in
Appendix~\ref{app:exterior-higher}. For \(L\ge1\), Mellin inversion
and the shift from \(\Re s=2\) to \(\Re s=1/2\) give
\[
 \sum_{q_a\le L}1\le\sum_a W(q_a/L)
 =\rho_K\widehat W(1)L+O_{K,W}(L^{1/2})\ll_{K,W}L,\qquad
 \rho_K=\operatorname*{Res}_{s=1}\zeta_K(s).
\]
For the divisor bound, use
\[
 \sum_{e\mid a}1=\prod_{\p^j\parallel a}(j+1)\ll_{K,\ep}q_a^\ep ,
\]
since \(j+1\le2^j\le q_\p^{j\ep}\) outside finitely many primes
and \(\sup_{j\ge0}(j+1)q_\p^{-j\ep}<\infty\) at each remaining prime.

By \cite[Theorem~4.4.1 and \S4.5]{TateThesis},
\[
 \Lambda(s,\xi)=q_F^{s/2}\mathcal G(s)L(s,\xi)
   =\varepsilon(\xi)\Lambda(1-s,\xi)
\]
is entire. To compute \(\varepsilon(\xi)\), put
\(K'=K(\sqrt{\ell(uv)})\) and use the completed Dedekind zeta
functions with the same gamma convention. The Euler factors and
\(r_2(K')=2r_2(K)\) give
\[
 \frac{\Lambda_{K'}(s)}{\Lambda_K(s)}
  =D^{s/2}\Lambda(s,\xi),\qquad D=\frac{|d_{K'}|}{|d_K|^2q_F}.
\]
The quotient is invariant under \(s\mapsto1-s\) by the trivial
character case of the same functional equation. Hence
\(D^{s-1/2}\varepsilon(\xi)\equiv1\), so \(D=\varepsilon(\xi)=1\).

Since \(L(s,\xi)\) vanishes at \(s=0\), the pole of \(\widehat W\)
contributes no residue. For \(A>0\), M\"obius inversion gives
\[
 \sum_{(a,G)=1}\xi(a)W(q_a/A)
 =\sum_{e\mid G}\mu(e)\xi(e)
   \int_{(2)}\widehat W(s)L(s,\xi)(A/q_e)^s\frac{ds}{2\pi\ii}.
\]
Shift to \(\Re s=-1\), apply the functional equation and replace
\(s\) by \(1-s\). We obtain
\begin{equation}\label{eq:qs-reflection}
 \sum_{(a,G)=1}\xi(a)W(q_a/A)
 =\sum_{e\mid G}\frac{\mu(e)\xi(e)A}{q_e\sqrt{q_F}}
       \sum_t \xi(t)W^\vee\!\left(\frac{Aq_t}{q_e q_F}\right).
\end{equation}
Here \(t\) runs through all nonzero integral ideals. Absolute
convergence on \(\Re s=2\) after reflection gives the uniform
estimates below.

By positivity, sum over all exterior \(a\) with weight
\(W(q_a/M)\). The diagonal contributes \(O(M)\|\lambda\|_2^2\).
For \(b_1\ne b_2\), \eqref{eq:qs-reflection} with \(A=M\) and
\(W^\vee(x)\ll_\delta x^{-1-\delta}\) gives
\[
 \left|\sum_{(a,G)=1}\xi(a)W(q_a/M)\right|
 \ll_\delta M^{-\delta}q_F^{1/2+\delta}
                 \sum_{e\mid G}q_e^\delta\al_X N,
\]
since \(q_F\le N^2\), \(q_G\ll_S N\) and \(\delta>0\) is arbitrary.
Now \(\|\lambda\|_1^2\ll N\|\lambda\|_2^2\) gives \(E_2\).

\subsection{A bilinear consequence of the induction hypothesis}\label{ss:bil-qs}
In this subsection we apply \(E_\alpha\) by duality to the
characters in \eqref{eq:qs-reflection} of Section~\ref{ss:qs-reflect}.
This puts the exponent \(\alpha\) on the norm of the squarefree part.

Assume \(E_\alpha\) with \(1<\alpha\le2\). Fix \(0<\eta<1\) and put
\[
 A=X^\eta\max(M,N^{2-1/\alpha}),\qquad
 K_0=X^\eta N^2/A .
\]
Then
\begin{equation}\label{eq:qs-lengths}
 K_0\le N^{1/\alpha},\qquad K_0^\alpha\le N\le A,\qquad
 K_0^{2\alpha-1}\le N^{2-1/\alpha}\le A .
\end{equation}
A second application of Cauchy's inequality reduces the sum in
each square class to dyadic intervals \(N_0\le q_b<2N_0\).
Fix one class and one interval and extend the coefficients by zero.
Writing \(\lambda_g(u)=\lambda_{gu}\) and \(U=\max(1,N_0/q_g)\),
we have \(q_u\asymp U\) on the support of \(\lambda_g\).
The divisor bound gives
\begin{equation}\label{eq:qs-gcd}
 \sum_g\|\lambda_g\|_2^2
 =\sum_b|\lambda_b|^2\sum_{g\mid b}1\al_X\|\lambda\|_2^2 .
\end{equation}
For \(1\le B\ll X^2\) and
\(|z_u|,|z'_u|\le|\lambda_g(u)|\) we have
\begin{equation}\label{eq:qs-bilinear}
 \sum_{B\le q_d<2B}^{*}
 \left|\sum_{\substack{(u,v)=1\\u\ne v}}
 z_u\overline{z'_v}\theta_u(d)\theta_v(d)\right|
 \al_X (U+B^\alpha)\|\lambda_g\|_2^2 .
\end{equation}
Include the diagonal and use
\[
 \one_{(u,v)=1}=\sum_{j\mid u,v}\mu(j),\qquad
 \mathcal B(2B,2U)=\mathcal B(2U,2B)\al_X U+B^\alpha .
\]
For each \(j\), Cauchy's inequality in \(d\) applies to the two
sums with coefficients restricted to \(j\mid u\) and \(j\mid v\).
Summing over \(j\), we obtain, up to \(X^\ep\), the bound
\[
 (U+B^\alpha)\sum_j\sum_{u:\,j\mid u}|\lambda_g(u)|^2
 =(U+B^\alpha)\sum_u|\lambda_g(u)|^2\sum_{j\mid u}1
 \al_X (U+B^\alpha)\|\lambda_g\|_2^2 .
\]
Under \((u,v)=1\) the only diagonal pair is \(u=v=1\), whose
contribution is \(O(B)\|\lambda_g\|_2^2\). This proves
\eqref{eq:qs-bilinear}, also with a bounded weight or a further
restriction on \(d\).

\subsection{Removal of small squarefree parts}\label{ss:remove}
In this subsection we separate the ideals with small squarefree
part before applying \eqref{eq:qs-reflection}. By
\eqref{eq:qs-lengths} of Section~\ref{ss:bil-qs} we may use the
same cutoff \(K_0\) in both sums.

Write each nonzero integral ideal uniquely as
\[
 a=d_0df^2,\qquad d_0\mid\mathfrak s,\qquad
 d\text{ squarefree and exterior},\qquad s(a)=d,
\]
where \(f\) is integral. When \(K_0\ge1\), the squarefree exterior
ideals \(a\) with \(q_a\le K_0\) contribute at most
\[
 \mathcal B(N,K_0)\|\lambda\|_2^2
 \al_X (N+K_0^\alpha)\|\lambda\|_2^2\ll A\|\lambda\|_2^2.
\]
Since \(A\ge M\), positivity allows us to extend the remaining
sum to all exterior \(a\) with \(q_{s(a)}>K_0\), weighted by
\(W(q_a/A)\). The diagonal contributes \(O(A)\|\lambda\|_2^2\).
For \(b_1\ne b_2\) write the sum as
\[
 \sum_{(a,G)=1}\xi(a)W(q_a/A)
 -\sum_{\substack{(a,G)=1\\q_{s(a)}\le K_0}}\xi(a)W(q_a/A)
\]
and apply \eqref{eq:qs-reflection} to the first term.

On the reflected side the terms \(q_{s(t)}>K_0\) are negligible.
Indeed \(q_e\le q_g q_{\mathfrak s}\) and \(q_F\le N^2/q_g^2\),
so
\[
 \frac{A K_0}{q_e q_F}\gg_S X^\eta q_g.
\]
For \(q_{s(t)}>K_0\) and \(J>0\) we therefore have
\[
 W^\vee\!\left(\frac{Aq_t}{q_e q_F}\right)
 \ll_{J,S}(X^\eta q_g)^{-J}
           \left(\frac{q_e q_F}{A}\right)^2q_t^{-2}.
\]
As \(\sum_t q_t^{-2}<\infty\) and
\(\|\lambda\|_1^2\ll N\|\lambda\|_2^2\), the omitted terms total
\(O_{\eta,L}(X^{-L})\|\lambda\|_2^2\) for any \(L>0\) on taking
\(J\) sufficiently large. This proves the bound when \(K_0<1\).

For \(H=W,W^\vee\) put
\[
 S_H(T,L)=\sum_{(f,L)=1}H(q_f^2/T),\qquad
 P_L(z)=\prod_{\p\mid L}(1-q_\p^{-z}).
\]
For \(K_0\ge1\) the off-diagonal sum for a fixed pair is thus
\(D_{u,v}-C_{u,v}\), up to a negligible error, where
\begin{equation}\label{eq:qs-difference}
\begin{aligned}
 D_{u,v}&=\sum_{e\mid G}\frac{\mu(e)\xi(e)A}{q_e\sqrt{q_F}}
   \sum_{d_0\mid\mathfrak s}\sum_{q_d\le K_0}^{*}
   \xi(d_0d)\,
   S_{W^\vee}\!\left(\frac{q_e q_F}{Aq_{d_0}q_d},F\right),\\
 C_{u,v}&=\sum_{\substack{q_d\le K_0\\(d,g)=1}}^{*}
       \xi(d) S_W(A/q_d,GF).
\end{aligned}
\end{equation}
Here \(\xi(f^2)=\one_{(f,F)=1}\), and the original sum also
requires \((f,G)=1\). The ideal \(f\) may share prime factors
with the squarefree part in either sum.

\subsection{The two remainders}\label{ss:rem-qs}
In this subsection we separate the residues in
\eqref{eq:qs-difference} of Section~\ref{ss:remove} and apply
\eqref{eq:qs-bilinear} to both remaining integrals.

Mellin inversion on \(\Re z=1/2+\delta\) and a shift to
\(\Re z=\delta\), with \(0<\delta<1/2\), give
\begin{equation}\label{eq:qs-squares}
\begin{aligned}
 S_H(T,L)&=c_H\sqrt T\,P_L(1)+I_H(\delta;T,L),\\
 c_H&=\tfrac12\rho_K\widehat H(1/2),\\
 I_H(\sigma;T,L)
   &=\int_{(\sigma)}\widehat H(z)\zeta_K(2z)P_L(2z)
                      T^z\,\frac{dz}{2\pi\ii}.
\end{aligned}
\end{equation}
In particular \(c_W=c_{W^\vee}\) and
\[
 I_H(\delta;T,L)=I_H(1/2+\delta;T,L)-c_H\sqrt T\,P_L(1).
\]
Both lines lie in the domain of holomorphy of
\(\widehat H\), including when \(H=W^\vee\).

Fix \(g\) and a dyadic interval \(B\le q_d<2B\),
\(1\le B\le K_0\), subject to the restrictions in
\eqref{eq:qs-difference}. For the coprime pairs we have
\[
 P_F=P_uP_v,\qquad P_{GF}=P_G P_uP_v,\qquad q_F^z=q_u^zq_v^z.
\]
Write \(e=e_0e_1\), \(e_0\mid\mathfrak s\), \(e_1\mid g\).
Before imposing \((u,v)=1\) by M\"obius inversion we use
\[
 \xi(d_0)=1,\qquad \xi(e)=\theta_u(e_1)\theta_v(e_1),\qquad
 \xi(d)=\theta_u(d)\theta_v(d).
\]
The remaining weights separate in \(u,v,d\), and for \(\Re z\ge0\)
\[
 |P_L(z)|\le\prod_{\p\mid L}2\le\sum_{e\mid L}1\ll_\ep q_L^\ep.
\]
Apply \eqref{eq:qs-bilinear} under the integral. The rapid decay
of \(\widehat H\) dominates the vertical growth of \(\zeta_K\).
Taking \(\delta\) sufficiently small in terms of \(\ep\) absorbs
the factors \(X^{O(\delta)}\).

Thus the remainder from \(C_{u,v}\) is
\(\al_X(U+B^\alpha)\|\lambda_g\|_2^2\).
For \(D_{u,v}\) fix \(e,d_0\). The line \(\Re z=\delta\) gives
the factor \(A/(q_e\sqrt{q_F})\asymp A/(q_e U)\).
On writing \(I_H(\delta;T,L)=I_H(1/2+\delta;T,L)-c_H\sqrt T\,P_L(1)\),
both terms on the right give the additional factor
\[
 \left(\frac{q_e q_F}{Aq_{d_0}q_d}\right)^{1/2}
 \asymp_S U\sqrt{\frac{q_e}{AB}} .
\]
For the residue we again use \(P_F(1)=P_u(1)P_v(1)\).
Taking the smaller of the two bounds on the entire dyadic
interval gives, apart from \(X^\ep\|\lambda_g\|_2^2\),
\[
 \frac{A}{q_e U}\min\left(1,U\sqrt{\frac{q_e}{AB}}\right)
                         (U+B^\alpha)
 \le \frac A{q_e}+\sqrt{\frac A{q_e}}\,B^{\alpha-1/2}
 \ll A
\]
by \eqref{eq:qs-lengths}. Since \(U\le N\) and \(B^\alpha\le N\),
the same bound holds for the remainder from \(C_{u,v}\).

\subsection{Cancellation of the pole terms}
In this subsection we compare the residues computed in
\eqref{eq:qs-squares} of Section~\ref{ss:rem-qs} for the two
terms of \eqref{eq:qs-difference}. They cancel except on
intervals determined by the divisors of \(g\).

As \(\xi_\p=1\) for \(\p\mid\mathfrak s\), the sum over
\(e_0,d_0\) in the residue of \(D_{u,v}\) gives
\[
 \prod_{\p\mid\mathfrak s}(1-q_\p^{-1/2})(1+q_\p^{-1/2})
 =P_{\mathfrak s}(1).
\]
Both residues contain \(c_W\sqrt A\,P_F(1)P_{\mathfrak s}(1)\).
In the reflected residue write the exterior squarefree ideal
as \(hd\), with \(h\mid g\) and \((d,g)=1\). After removing the
common factor and writing \(e\) for \(e_1\), their difference is
\begin{align*}
 &\sum_{h,e\mid g}\frac{\mu(e)\xi(he)}{\sqrt{q_hq_e}}
     \sum_{\substack{q_d\le K_0/q_h\\(d,g)=1}}^*
                              \frac{\xi(d)}{\sqrt{q_d}}
   -P_g(1)\sum_{\substack{q_d\le K_0\\(d,g)=1}}^*
                              \frac{\xi(d)}{\sqrt{q_d}}\\
 &\qquad=-\sum_{h,e\mid g}\frac{\mu(e)\xi(he)}{\sqrt{q_hq_e}}
     \sum_{\substack{K_0/q_h<q_d\le K_0\\(d,g)=1}}^*
                              \frac{\xi(d)}{\sqrt{q_d}} .
\end{align*}
Indeed, \((g,F)=1\) gives \(\xi(\p)^2=1\) for \(\p\mid g\), whence
\[
 \sum_{h,e\mid g}\frac{\mu(e)\xi(he)}{\sqrt{q_h q_e}}
 =\prod_{\p\mid g}(1+\xi(\p)q_\p^{-1/2})(1-\xi(\p)q_\p^{-1/2})
 =P_g(1).
\]

Restore the common factor and apply \eqref{eq:qs-bilinear} with
\(P_F(1)=P_u(1)P_v(1)\) and \(\xi(he)=\theta_u(he)\theta_v(he)\).
Every nonempty dyadic interval satisfies
\(K_0/q_h<2B,\ B\le K_0\), also when \(q_h>K_0\). Its contribution,
apart from \(X^\ep\|\lambda_g\|_2^2\), is bounded by
\[
 \sqrt{\frac{A}{q_hq_eB}}\,(U+B^\alpha)
 \ll \sqrt{\frac{A}{q_e K_0}}\,U+\sqrt A\,K_0^{\alpha-1/2}
 \ll A ,
\]
since \(U\le N\), \(AK_0=X^\eta N^2\) and
\eqref{eq:qs-lengths} holds.

The divisor sums and dyadic subdivisions contribute \(\ll_\ep X^\ep\).
Summing over \(g\) by \eqref{eq:qs-gcd} gives
\[
 \mathcal B(M,N)\al_X A=X^\eta\max(M,N^{2-1/\alpha}).
\]
For a given \(\ep>0\), take \(0<\eta<\min(1,\ep/2)\) and use
this bound with exponent \(\ep/2\). This proves \(E_{2-1/\alpha}\).

Starting with \(E_2\) gives \(E_{1+1/j}\) for every integer
\(j\ge1\). Choosing \(j>2/\ep\) and applying the latter estimate
with exponent \(\ep/2\) proves the theorem.
\end{proof}

\bookmarksetup{startatroot}
\section{The cubic large sieve}
\label{app:exterior-higher}

In this appendix we prove \eqref{eq:cubsieve} for the prescribed
generators of Section~\ref{sec:not}. We adapt de Faveri's proof
\cite[Theorem~1.1 and \S\S3--7]{dF} to sums with upper norm bounds.
We compute the root number in \eqref{eq:higher-root} for these
generators.

As in Appendix~\ref{app:exterior-quadratic}, we identify exterior
ideals with integral ideals of \(\mathcal O_K\) prime to
\(\mathfrak s=\prod_{\p\in S_f}\p\) and write \(q_a=\N a\) for
every nonzero integral ideal \(a\).

\begin{theorem}\label{thm:exterior-higher}
Let \(n=3\), \(A,B\ge1\) and \(\ep>0\). A superscript \((n)\)
restricts a sum to exterior \(n\)th-power-free ideals. Put
\[
 \theta_b(a)=\chi_a(\ell(b))^{6/n},\qquad
 \mathcal M(A,B)=A^{1-1/n}B^{2/n}+A^{2/n}B^{1-1/n}=2(AB)^{2/3},
\]
where \(\ell(b)\) is the prescribed generator and
\(\theta_b(a)=0\) for \((a,b)\ne1\).
For arbitrary complex coefficients \(\lambda_b\) we have
\[
 \sum_{q_a\le A}^{(n)}
 \left|\sum_{q_b\le B}^{(n)}\lambda_b\theta_b(a)\right|^2
 \ll_{K,S,\ep}(2AB)^\ep
      \big(A+B+\mathcal M(A,B)\big)\sum_b|\lambda_b|^2 .
\]
\end{theorem}

\begin{proof}
Let \(T(A,B)\) be the squared operator norm of
\((\theta_b(a))\) in the theorem, and \(U(A,B)\) the corresponding
quantity with all exterior \(a\) of norm at most \(A\).
By \cite[Proposition~3.1(ii)--(iii), (3.1)]{Hu},
\[
 \ell(bc)\equiv\ell(b)\ell(c)\pmod{(R^\times)^6},\qquad
 \theta_{bc}(a)=\theta_b(a)\theta_c(a),\qquad
 \theta_b(a)=\theta_a(b).
\]
These character identities include the prescribed zeros. Both norms
are nondecreasing in each argument, and duality gives
\[
 T(A,B)=T(B,A)\le U(A,B).
\]
For \(X=2AB\) we keep the notation \(\al_X\) of
Appendix~\ref{app:exterior-quadratic}. Compare
\cite[Lemmas~4.1--4.3]{dF}.

\subsection{The primitive cubic quotient}
In this subsection we compute the conductor of the quotient of two
cubic characters in one local cube class, as in
\cite[Lemma~2.4]{dF}. For the generators of Section~\ref{sec:not},
the map \(b\mapsto[b]=[\ell(b)]\in K_S^\times/K_S^{\times n}\)
is multiplicative.

Normalize the Hilbert symbol by
\((x,\varpi_\p)_{n,\p}=\chi_\p(x)^{6/n}\) for \(\p\notin S\)
and \(x\in\mathcal O_\p^\times\). By reciprocity
\cite[Ch.~VIII, 5.7--5.10]{Milne},
\[
 \eta_b(t)=\prod_v\eta_{b,v}(t_v),\qquad
 \eta_{b,v}(t_v)=(\ell(b),t_v)_{n,v}
\]
defines an id\`ele class character. Write
\(\ell(b)=\varpi_\p^j w\) at an exterior prime, with \(w\) a unit.
Since \(\p\nmid n\), two units pair trivially. Skew-symmetry gives
\[
 \eta_{b,\p}(t)=(t,\varpi_\p)_{n,\p}^{-j}
       =\chi_\p(t)^{-6j/n}\qquad(t\in\mathcal O_\p^\times).
\]
For \(j=1,2\) this character has order three on
\((\mathcal O_K/\p)^\times\) and is trivial on the principal units.
Thus for \(n\)th-power-free \(b\),
\[
 (\mathfrak f_{\eta_b})_{\rm ext}=\operatorname{rad}(b),\qquad
 \eta_b(a)=\theta_b(a)\quad(a\text{ exterior}),
\]
including the zeros at noncoprime ideals.

For coprime \(n\)th-power-free ideals \(b_1,b_2\) in the same
class, write
\[
 \xi=\eta_{b_1}\bar\eta_{b_2},\qquad
 r_i=\operatorname{rad}(b_i),\qquad b_i=h_i r_i,\qquad F=q_{r_1r_2}.
\]
In primitive form, since \([b_1]=[b_2]\) and \((b_1,b_2)=1\),
\[
 \xi_v=1\ (v\in S),\qquad \mathfrak f_\xi=r_1r_2,\qquad
 \xi=1\ \Longleftrightarrow\ b_1=b_2=1.
\]
For \(a=s a_0\), with \(s\) supported in \(S_f\) and \(a_0\) exterior,
\[
 \xi(a)=\theta_{b_1}(a_0)\overline{\theta_{b_2}(a_0)} .
\]

\subsection{Separation of the root number}\label{ss:root-cubic}
In this subsection we separate the dependence of the root number
on \(b_1,b_2\), following \cite[Lemma~3.3]{dF}. With the reciprocity
convention of Section~\ref{sec:not}, the two remaining cubic
symbols are those of \eqref{eq:higher-root}.

For \(r=\operatorname{rad}(b)\), the generator \(d=\ell(r)\)
is a uniformizer at every \(\p\mid r\). Put
\[
 \tau_\p(\lambda,d)=q_\p^{-1/2}
    \sum_{t\bmod\p}^{\times}\lambda(t)e_\p(-t/d),
 \qquad
 \beta_b=\prod_{\p\mid r}\overline{\tau_\p(\eta_{b,\p},d)} .
\]
For a nontrivial residue character \(\lambda\) of order three,
orthogonality gives
\[
 q_\p|\tau_\p(\lambda,d)|^2
 =\sum_{u\bmod\p}^{\times}\lambda(u)
   \sum_{t\bmod\p}^{\times}e_\p((1-u)t/d)=q_\p .
\]
Since \(\lambda(-1)=1\),
\(\overline{\tau_\p(\lambda,d)}=\tau_\p(\bar\lambda,d)\). Write
\[
 d_i=\ell(r_i),\qquad m=[K:\mathbb Q]/2,\qquad
 \Delta_K=|d_K|/(2\pi)^{[K:\mathbb Q]} .
\]
With the trace character and self-dual measures, the global functional
equation \cite[Theorem~4.4.1 and \S4.5]{TateThesis} takes the form
\begin{align*}
 L(z,\xi)
 &=\varepsilon(\xi)(\Delta_K F)^{1/2-z}
     \left(\frac{\Gamma(1-z)}{\Gamma(z)}\right)^{m}
                         L(1-z,\bar\xi),\\
 \varepsilon(\xi)
 &=\beta_{b_1}\bar\beta_{b_2}
           \prod_{i=1,2}\prod_{\p\mid r_i}\xi_\p(d_i).
\end{align*}
For the local factors use
\cite[Theorem~2.4.1 and \S2.5]{TateThesis}. At \(\p\mid r_i\)
take \(\Phi=\xi_\p\one_{\mathcal O_\p^\times}\).
The different is a unit at \(\p\), so \(\mathcal O_\p\) has
volume one. With kernel \(e_\p(-xy)\), additive orthogonality gives
\(\operatorname{supp}\widehat\Phi\subset d_i^{-1}\mathcal O_\p^\times\)
and
\[
 \widehat\Phi(d_i^{-1}u)
  =q_\p^{-1/2}\tau_\p(\xi_\p,d_i)\bar\xi_\p(u)
       \qquad(u\in\mathcal O_\p^\times).
\]
For \(Z_\p(\Phi,z,\lambda)=
\int_{K_\p^\times}\Phi(t)\lambda(t)|t|_\p^z\,d^\times t\)
we obtain
\[
 \frac{Z_\p(\widehat\Phi,z,\xi_\p)}
      {Z_\p(\Phi,1-z,\bar\xi_\p)}
     =q_\p^{z-1/2}\xi_\p(d_i)^{-1}\tau_\p(\xi_\p,d_i).
\]
The products of the numerators and denominators over all places
are equal. Solving for \(L(z,\xi)\) introduces the inverse ratios.
On \(\mathcal O_\p^\times\) the character \(\xi_\p\) equals
\(\eta_{b_1,\p}\) for \(\p\mid r_1\) and \(\bar\eta_{b_2,\p}\)
for \(\p\mid r_2\). The inverse Gauss sums therefore give
\(\beta_{b_1}\bar\beta_{b_2}\).

For \(\p\in S_f\) we have \(\xi_\p=1\). If the different
\(\mathfrak D_\p\) has exponent \(a_\p\), then
\[
 \widehat{\one_{\mathcal O_\p}}
   =q_\p^{-a_\p/2}\one_{\mathfrak D_\p^{-1}} .
\]
After removing the Euler factors, the inverse local ratio is
\(q_\p^{a_\p(1/2-z)}\). At the remaining finite primes the unit
ball is self-dual. The complex places give the gamma quotient
and the power of \(2\pi\) in \(\Delta_K\).

Since \(d_i\) is a unit at the primes of \(r_j\) for \(j\ne i\),
the tame formula and the principal id\`ele relation give
\[
 \begin{aligned}
 \prod_{\p\mid r_1}\xi_\p(d_1)
   &=\prod_{\p\mid r_2}\xi_\p(d_1)^{-1}
     =\overline{\theta_{r_1}(b_2)}=\overline{\theta_{b_2}(r_1)},\\
 \prod_{\p\mid r_2}\xi_\p(d_2)
   &=\prod_{\p\mid r_1}\xi_\p(d_2)^{-1}
     =\theta_{r_2}(b_1)=\theta_{b_1}(r_2).
 \end{aligned}
\]
Now \(b_i=h_i r_i\) and
\(\theta_{r_1}(r_2)\overline{\theta_{r_2}(r_1)}=1\). Hence
\begin{equation}\label{eq:higher-root}
 \varepsilon(\xi)=\beta_{b_1}\bar\beta_{b_2}
               \theta_{h_1}(r_2)\overline{\theta_{h_2}(r_1)} .
\end{equation}

Take \(W\) as in Section~\ref{ss:qs-reflect}. Define \(W^\vee\)
by Mellin inversion on any line \(\Re z>0\), with
\[
 \widehat{W^\vee}(z)=\widehat W(1-z)\Delta_K^{z-1/2}
           \left(\frac{\Gamma(z)}{\Gamma(1-z)}\right)^{m} .
\]
As in Section~\ref{ss:qs-reflect}, the zero of \(1/\Gamma(1-z)^m\)
at \(z=1\) cancels the pole of \(\widehat W(1-z)\). Stirling's
formula gives rapid decay in closed vertical strips in \(\Re z>0\).

For \(\xi\ne1\), the completed function is entire, so
\(L(0,\xi)=0\). Thus \(\widehat W(z)L(z,\xi)\) is entire.
Mellin inversion and the shift \(\Re z=2\) to \(\Re z=-1\)
give, by the functional equation and \(z\mapsto1-z\),
\begin{equation}\label{eq:higher-reflect}
 \sum_a W(q_a/x)\xi(a)
  =\frac{x\varepsilon(\xi)}{\sqrt F}
     \sum_a W^\vee(xq_a/F)\bar\xi(a).
\end{equation}
Both sums range over all nonzero integral ideals. As in
\cite[Lemma~3.1]{dF}, we shift for each fixed character and
obtain uniform estimates from the reflected sum.

\subsection{The common divisor}
In this subsection we separate the common divisor in
Theorem~\ref{thm:exterior-higher}, following
\cite[Lemma~4.4]{dF}. Before applying \eqref{eq:higher-reflect}
of Section~\ref{ss:root-cubic} we impose coprimality also at
the primes of the common divisor outside the conductor.

Group the indices \(b\) by \([b]\) and by dyadic intervals
\(B_0\le q_b<2B_0\), \(B_0\le B\). The local cube-class groups
at \(S\) are finite, so Cauchy's inequality introduces a factor
\(O_{K,S}(\log(2B))\). For each resulting sum, positivity allows
us to sum over all exterior \(a\) with weight \(W(q_a/A)\).

Expand the square and write the two indices as \(gb_1,gb_2\)
with \((b_1,b_2)=1\). Then \([b_1]=[b_2]\), and for exterior \(a\),
\[
 \theta_{gb_1}(a)\overline{\theta_{gb_2}(a)}
 =|\theta_g(a)|^2\theta_{b_1}(a)\overline{\theta_{b_2}(a)}
 =\one_{(a,g)=1}\xi(a).
\]
This holds even if \((g,b_1b_2)\ne1\). In particular,
\[
 \p\mid g,\quad\p\nmid b_1b_2
 \quad\Longrightarrow\quad
 \ord_\p(gb_1)=\ord_\p(gb_2)>0,\qquad\p\nmid\mathfrak f_\xi .
\]
Thus the restriction \((a,g)=1\) is essential.

Insert \(\one_{(a,\mathfrak s g)=1}
=\sum_{t\mid (a,\mathfrak s g)}\mu(t)\) and replace \(a\) by \(ta\).
If \(t_0\) is the exterior part of \(t\), the coefficient becomes
\(\lambda_{gb}\theta_b(t_0)\) on the original support for \(gb\).
By the divisor bound,
\[
 \sum_g\sum_{t\mid\mathfrak s g}\sum_b
        |\lambda_{gb}\theta_b(t_0)|^2
 \le\sum_c|\lambda_c|^2\sum_{g\mid c}\sum_{t\mid\mathfrak s g}1
 \al_X\|\lambda\|_2^2 .
\]
It therefore suffices to bound
\[
 V(x,y)=
 \left|\sum_{(b_1,b_2)=1}z_{b_1}\bar z_{b_2}
                         \sum_a W(q_a/x)\xi(a)\right|,
 \qquad x=A/q_t,\quad y=B_0/q_g,
\]
for \(\|z\|_2=1\) supported on a single class of exterior
\(n\)th-power-free ideals with \(y\le q_b<2y\).
Compact support and Cauchy's inequality give
\[
 x<1\ \Longrightarrow\ V(x,y)\ll1+y,\qquad
 y\le1\ \Longrightarrow\ V(x,y)\ll1+x .
\]
In the second case only \(b=1\) can occur.

\subsection{Two character sums on the reflected side}\label{ss:two-cubic}
In this subsection we use \eqref{eq:higher-root} of
Section~\ref{ss:root-cubic} to express the reflected sum
\eqref{eq:higher-reflect} in terms of two shorter character sums,
as in \cite[Lemma~5.1]{dF}. We estimate their mean squares separately.

Suppose \(x\ge1\) and \(y>1\), so every \(\xi\) in the sum is
nonprincipal. Apply \eqref{eq:higher-reflect} and restrict
\(q_{h_i}\) to dyadic intervals \([H_i,2H_i)\).
Write the dual ideal as \(s a_0\) with \(s\) supported in \(S_f\)
and \(a_0\) exterior. For fixed sufficiently small \(\delta>0\)
we may restrict the sum to
\[
 q_s q_{a_0}\le Y=X^\delta y^2/(xH_1H_2).
\]
Indeed \(F\le4y^2/(H_1H_2)\), so for \(q_a>Y\) and \(J>0\),
\[
 W^\vee(xq_a/F)\ll_J X^{-J\delta}(F/x)^2q_a^{-2}.
\]
Since \(\sum_a q_a^{-2}<\infty\), taking \(J\) large after fixing
\(\delta\) makes the error \(O_L(X^{-L})\) for any \(L>0\).
The number of possible \(s\) is \(O_{K,S}((1+\log X)^{|S_f|})\).

Mellin inversion on \(\Re z=\delta\) separates the variables.
The integral converges absolutely, and
\((F/(xq_a))^\delta\ll X^{2\delta}\).
For \((b_1,b_2)=1\), reciprocity and \eqref{eq:higher-root} give
\[
 \varepsilon(\xi)\bar\xi(sa_0)
  =\beta_{b_1}\bar\beta_{b_2}
    \overline{\theta_{h_1}(a_0)}\theta_{h_2}(a_0)
    \overline{\theta_{r_1}(h_2a_0)}\theta_{r_2}(h_1a_0).
\]

Extend the right-hand side to all pairs and insert
\[
 \one_{(b_1,b_2)=1}=\sum_{l\mid r_1,\,l\mid r_2}\mu(l),\qquad r_i=lu_i .
\]
The extension vanishes after summation over \(l\) on noncoprime
pairs, where we have used no functional equation.
For \(j\ne i\), up to complex conjugation and factors of modulus
at most one depending only on \(l,h_1,h_2,a_0\), the inner sums are
\[
 S_i=\sum_{u_i}c_i(h_i,l,u_i)\theta_{u_i}(h_j a_0),\qquad
 |c_i|\le |z_{h_i l u_i}|/\sqrt{q_{l u_i}}
\]
after removing the norm powers just estimated. The coefficient
retains every restriction on \(b_i\). In particular, since \(n=3\),
\[
 b_i=h_i l u_i,\qquad l u_i\ \text{squarefree},\qquad
 h_i\mid l u_i,\qquad l u_i=\operatorname{rad}(b_i).
\]

Apply Cauchy's inequality in \(h_1,h_2,l,a_0\). For fixed
\(h_i,l\), the multiplicity of \(c=h_j a_0\) is at most
\(\sum_{d\mid c}1\). Since
\[
 q_{h_j a_0}\le K_i=2H_jY,\qquad q_{u_i}\le L_i=2y/H_i,
\]
only \(K_i,L_i\ge1\) contribute. The definition of \(U\) gives
\[
 \sum_{h_1,h_2,l,a_0}|S_i|^2
 \al_X U(K_i,L_i)\sum_{h_i,l,u_i}|c_i|^2
 \al_X \frac{H_i}{y}U(K_i,L_i).
\]
For the second bound, \(b_i\) determines both \(h_i\) and \(r_i\),
so only the choice of \(l\mid r_i\) remains. Since
\(q_{r_i}=q_{b_i}/q_{h_i}\ge y/(2H_i)\), we have
\[
 \sum_{h_i,l,u_i}|c_i|^2
 \le \frac{2H_i}{y}\sum_{b_i}|z_{b_i}|^2\sum_{l\mid r_i}1
 \al_X H_i/y .
\]
Consequently, apart from a negligible error,
\[
 V(x,y)\al_X X^{2\delta}
     \max_{H_1,H_2}\frac{x\sqrt{H_1H_2}}{y}
       \sqrt{U(K_1,L_1)U(K_2,L_2)} .
\]
We take the maximum to be zero if the range is empty.
All lengths are bounded by fixed powers of \(X\), and
\(\delta\) may be arbitrarily small.

\subsection{Iteration of the sieve exponent}
In this subsection we use the two mean squares of
Section~\ref{ss:two-cubic} to improve the exponent of \(B\)
in the bound for \(T(A,B)\). We follow
\cite[Lemma~6.1, Proposition~7.1 and Lemma~7.2]{dF}.
The limiting exponent \(1+1/n\) gives the mixed term of
Theorem~\ref{thm:exterior-higher} by duality.

Since \(K_i=2X^\delta y^2/(xH_i)\) and \(L_i=2y/H_i\),
the trivial estimate \(U(K,L)\ll KL\) gives
\[
 \frac{x\sqrt{H_1H_2}}{y}\sqrt{K_1L_1K_2L_2}
 =\frac{4X^\delta y^2}{\sqrt{H_1H_2}} .
\]
Taking \(\delta\) arbitrarily small gives \(V(x,y)\al_X x+y^2\)
for \(x\ge1,\ y>1\). Including the two short ranges gives
\(T(A,B)\al_X A+B^2\).

Suppose now that \(1+1/n<\alpha\le2\) and
\[
 T(A,B)\al_X A+B^\alpha+\mathcal M(A,B).
\]
Write each exterior ideal uniquely as \(df^n\) with \(d\)
\(n\)th-power-free. Since
\(\theta_b(df^n)=\theta_b(d)\one_{(b,f)=1}\),
we may restrict the coefficients to \((b,f)=1\) for each \(f\).
Applying the bound for \(T\) with the arguments interchanged gives
\[
 U(A,B)\le\sum_{q_f\le A^{1/n}}T(A/q_f^n,B)
 \al_X A^\alpha+A^{1/n}B+\mathcal M(A,B)
 \ll A^\alpha+A^{1/n}B .
\]
Indeed \(\sum_f(q_f^{1-n}+q_f^{-2})<\infty\), and for \(n=3\),
\[
 \mathcal M(A,B)=2(AB)^{2/3}
 \le 2(A^\alpha)^{1/3}(A^{1/3}B)^{2/3}
 \ll A^\alpha+A^{1/3}B
 \qquad(\alpha\ge4/3,\ A\ge1).
\]

Substituting \(K_i,L_i\) gives
\[
 H_i U(K_i,L_i)
 \al_X X^{\alpha\delta}
 \left(\frac{y^{2\alpha}}{x^\alpha}H_i^{1-\alpha}
       +\frac{y^{1+2/n}}{x^{1/n}}H_i^{-1/n}\right).
\]
Since \(H_i\ge1\) and \(\delta>0\) is arbitrary,
\[
 V(x,y)\al_X x^{1-\alpha}y^{2\alpha-1}
                    +x^{1-1/n}y^{2/n}+1
 \qquad(x\ge1,\ y>1).
\]
For \(x=A/q_t,\ y=B_0/q_g\), use
\[
 t\mid\mathfrak s g\quad\Longrightarrow\quad
 \frac{q_t^{\alpha-1}}{q_g^{2\alpha-1}}
 \le q_{\mathfrak s}^{\alpha-1}q_g^{-\alpha}\ll_S1 .
\]
The second term increases with both lengths. Including the short
ranges gives
\[
 T(A,B)\al_X A+B+A^{1-\alpha}B^{2\alpha-1}+A^{1-1/n}B^{2/n}.
\]
Put
\[
 \vartheta=2-\frac{n}{n\alpha-1},\qquad
 \beta=2-\frac{n-1}{n\alpha-1}.
\]
Since
\[
 \frac{A^{1-\alpha}B^{2\alpha-1}}{A^{1-1/n}B^{2/n}}
 =\left(\frac{B^\vartheta}{A}\right)^{\alpha-1/n},
\]
the last term dominates the preceding one when \(A\ge B^\vartheta\).
For \(A<B^\vartheta\), monotonicity gives
\[
 T(A,B)\le T(B^\vartheta,B)\al_X B^\beta,\qquad
 \beta=\vartheta(1-1/n)+2/n>\vartheta>1 .
\]
Thus the estimate holds with \(\beta\) in place of \(\alpha\).
Moreover,
\[
 \beta-1-\frac1n=\frac{n-1}{n\alpha-1}
                          \left(\alpha-1-\frac1n\right).
\]
Starting with \(\alpha=2\), the exponents decrease to \(1+1/n\).
All intermediate lengths are bounded by fixed powers of \(X\).
For any \(\ep>0\), choose finitely many steps with
\(\alpha-1-1/n<\ep/2\), taking \(\delta\) and the exponents
in \(\al_X\) sufficiently small at each step. This gives
\[
 T(A,B)\ll_\ep X^{\ep/2}\big(A+B^\alpha+\mathcal M(A,B)\big).
\]

For \(A\ge B\) the bound follows from
\(B^{1+1/n}\le A^{1-1/n}B^{2/n}\), and for \(A<B\) from
\(T(A,B)=T(B,A)\).
\end{proof}

\bookmarksetup{startatroot}

\address{Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA\newline}
\email{liu2053@purdue.edu}

\begin{thebibliography}{99}

\bibitem{Bombieri}
E.~Bombieri, \emph{Counting points on curves over finite fields},
S\'eminaire Bourbaki, 1972/73, Exp.~430, \textbf{15} (1974),
\href{https://numdam.org/item/SB_1972-1973__15__234_0/}{234--241}.

\bibitem{BB} B.~Brubaker and D.~Bump, \emph{On Kubota's Dirichlet series},
J. Reine Angew. Math. \textbf{598} (2006),
\href{https://doi.org/10.1515/CRELLE.2006.073}{159--184}. Numbering follows the
March 8, 2006 preprint.

\bibitem{BBFHIII}
B.~Brubaker, D.~Bump, S.~Friedberg and J.~Hoffstein,
\emph{Weyl group multiple Dirichlet series III: Eisenstein series
and twisted unstable \(A_r\)}, Ann. of Math. \textbf{166} (2007),
\href{https://doi.org/10.4007/annals.2007.166.293}{293--316}.

\bibitem{DH} H.~Davenport and H.~Hasse,
\emph{Die Nullstellen der Kongruenzzetafunktionen in gewissen
zyklischen F\"allen}, J. Reine Angew. Math. \textbf{172} (1935),
\href{https://doi.org/10.1515/crll.1935.172.151}{151--182}.

\bibitem{Singular} W.~Decker, G.-M.~Greuel, G.~Pfister and H.~Sch\"onemann,
\emph{Singular 4-4-1, a computer algebra system for polynomial
computations}, \href{https://www.singular.uni-kl.de/}{2025}.

\bibitem{dF} A.~de Faveri, \emph{Optimal large sieve for fixed order characters},
\href{https://arxiv.org/abs/2610.04045v1}{arXiv:2610.04045v1}, 2026.

\bibitem{Evans} L.~C.~Evans, \emph{Partial Differential Equations},
2nd ed., Graduate Studies in Mathematics \textbf{19},
Amer. Math. Soc., Providence, RI,
\href{https://doi.org/10.1090/gsm/019}{2010}.

\bibitem{Gao13} Z.~Gao, \emph{A \(13/15\) half-plane for unitary Weil
\(L\)-functions and signed Gaussian prime pairs},
\href{https://hexagonmath.org/2612.03421v1}{Hexagon 2612.03421v1},
17 December 2026.

\bibitem{Gao} Z.~Gao, \emph{Unitary character moments and a zero-free
half-plane for unitary Weil $L$-functions},
preprint, \href{https://hexagonmath.org/2611.00334v1}{Hexagon 2611.00334v1}, 2026.

\bibitem{GL}
L.~Goldmakher and B.~Louvel, \emph{A quadratic large sieve inequality over
number fields}, Math. Proc. Cambridge Philos. Soc. \textbf{154} (2013),
\href{https://doi.org/10.1017/S0305004112000370}{193--212}.

\bibitem{HK} A.~Hoshi and K.~Kanai,
\emph{Davenport and Hasse's theorems and lifts of multiplication
matrices of Gaussian periods}, Finite Fields Appl. \textbf{84} (2022),
\href{https://doi.org/10.1016/j.ffa.2022.102101}{102101}.
Theorem numbering follows
\href{https://arxiv.org/abs/2105.14872v2}{arXiv:2105.14872v2}.

\bibitem{Hu} B.~Hu, \emph{A seven-eighths zero-free half-plane for unitary
Weil $L$-functions}, \href{https://hexagonmath.org/pdf/2610.00216v2}{Hexagon 2610.00216v2}, 2026.

\bibitem{IR} K.~Ireland and M.~Rosen,
\emph{A Classical Introduction to Modern Number Theory}, 2nd ed.,
Graduate Texts in Mathematics \textbf{84}, Springer, New York, 1990.

\bibitem{KP} D.~A.~Kazhdan and S.~J.~Patterson,
\emph{Metaplectic forms}, Publ. Math. Inst. Hautes \'Etudes Sci.
\textbf{59} (1984),
\href{https://doi.org/10.1007/BF02698770}{35--142}.

\bibitem{KPcorr} D.~A.~Kazhdan and S.~J.~Patterson,
\emph{Corrections to \textquotedblleft Metaplectic forms\textquotedblright},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{62} (1985),
\href{https://www.numdam.org/item/PMIHES_1985__62__203_0.pdf}{203}.

\bibitem{Kubota} T.~Kubota,
\emph{Some results concerning reciprocity law and real analytic
automorphic functions}, in 1969 Number Theory Institute,
Proc. Sympos. Pure Math. \textbf{20}, Amer. Math. Soc., Providence,
RI, 1971, 382--395.

\bibitem{Lang} S.~Lang, \emph{Algebraic Number Theory}, 2nd ed.,
Graduate Texts in Mathematics \textbf{110}, Springer, New York, 1994,
\href{https://doi.org/10.1007/978-1-4612-0853-2_6}{Ch.~VI, 123--135}.

\bibitem{V} B.~Liu, \emph{A zero-free half-plane for unitary Hecke and Weil
$L$-functions and the quasi-Riemann hypothesis}, \href{https://hexagonmath.org/2612.03527v1}{Hexagon 2612.03527v1},
17 December 2026.

\bibitem{LiuCoversV1} B.~Liu, \emph{A zero-free half-plane for unitary
Hecke and Weil $L$-functions via cubic and sextic metaplectic covers},
\href{https://hexagonmath.org/pdf/2612.04021v1\#page=5}{Hexagon 2612.04021v1},
18 December 2026.

\bibitem{LiuERH} B.~Liu, \emph{An alternative proof of the extended
Riemann hypothesis for Dedekind zeta functions},
\href{https://arxiv.org/abs/2612.21460v2}{arXiv:2612.21460v2}
(187~pp.), 2026.

\bibitem{LiuMixed} B.~Liu, \emph{Mixed character moments and a zero-free
half-plane for unitary Hecke $L$-functions},
\href{https://hexagonmath.org/2611.00741v1}{Hexagon 2611.00741v1}, 2026.

\bibitem{MilneANT} J.~S.~Milne, \emph{Algebraic Number Theory},
\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{version 3.08}, 2020.

\bibitem{Milne} J.~S.~Milne, \emph{Class Field Theory},
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{version 4.03}, 2020.

\bibitem{DLMF} National Institute of Standards and Technology,
\emph{Digital Library of Mathematical Functions},
\href{https://dlmf.nist.gov/10}{Ch.~10, Bessel Functions}.

\bibitem{Neukirch} J.~Neukirch, \emph{Algebraic Number Theory},
translated by N.~Schappacher, Grundlehren Math. Wiss. \textbf{322},
Springer, Berlin, \href{https://doi.org/10.1007/978-3-662-03983-0}{1999}.

\bibitem{Noguchi}
J.~Noguchi, \emph{A brief proof of Bochner\textquoteright s tube theorem},
\href{https://www.ms.u-tokyo.ac.jp/~noguchi/BochnerTT_Noguchi20200709.pdf}{July 9, 2020}.

\bibitem{PRtheta} OpenAI,
\emph{Primitive roots for every admissible integer base},
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Primitive-roots-for-every-admissible-integer-base-October-4-2026/primitive-roots-all-integer-bases.pdf}{October 4, 2026}.

\bibitem{Q} OpenAI, \emph{The quasi-Riemann hypothesis: a zero-free half-plane
$\Re s>7/8$}, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-Quasi-Riemann-Hypothesis-September-30-2026/paper.pdf}{September 30, 2026}.

\bibitem{E} OpenAI, \emph{The extended Riemann hypothesis for Dedekind
zeta functions}, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{December 11, 2026}.

\bibitem{Patterson} S.~J.~Patterson,
\emph{A cubic analogue of the theta series},
J. Reine Angew. Math. \textbf{296} (1977),
\href{https://doi.org/10.1515/crll.1977.296.125}{125--161}.

\bibitem{Stepanov}
S.~A.~Stepanov, \emph{On the number of points of a hyperelliptic
curve over a finite prime field}, Math. USSR-Izv. \textbf{3} (1969),
\href{https://doi.org/10.1070/IM1969v003n05ABEH000834}{1103--1114}.

\bibitem{TateThesis}
J.~T.~Tate, \emph{Fourier analysis in number fields and Hecke's zeta-functions},
in J.~W.~S.~Cassels and A.~Fr\"ohlich (eds.), Algebraic Number Theory,
Academic Press, London, 1967, 305--347. Numbering follows the
\href{https://sites.math.rutgers.edu/~alexk/2023S572/Tate1950.pdf}{1950 thesis}.

\bibitem{TateWeil}
J.~T.~Tate, \emph{Number theoretic background}, in Automorphic Forms,
Representations and $L$-Functions, Proc. Sympos. Pure Math. \textbf{33},
Part~2, Amer. Math. Soc., 1979,
\href{https://doi.org/10.1090/pspum/033.2/546607}{3--26}.

\bibitem{Titchmarsh} E.~C.~Titchmarsh,
\emph{The Theory of Functions}, 2nd ed.,
Oxford University Press, Oxford, 1939.

\bibitem{WatkinsJ} M.~Watkins, \emph{Jacobi sums and Gr\"ossencharacters},
Publ. Math. Besan\c con Alg\`ebre Th\'eorie Nr. (2018),
\href{https://www.numdam.org/article/PMB_2018____111_0.pdf}{111--122}.

\bibitem{WeilJacobi} A.~Weil, \emph{Jacobi sums as ``Gr\"ossencharaktere''},
Trans. Amer. Math. Soc. \textbf{73} (1952),
\href{https://doi.org/10.1090/S0002-9947-1952-0051263-0}{487--495}.

\end{thebibliography}
\end{document}